\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\small\textcopyright\ Copyright 2026 Catskills Research Company}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i,
    simpa, positivity, filter_upwards, fun_prop, field_simp, push_cast, norm_cast,
    nlinarith, ring_nf, bound, rwa, linear_combination, split_ifs, subst, trivial,
    choose, all_goals, any_goals, measurability, continuity, abel, lift,
    infer_instance, classical, specialize, exacts, haveI, nth_rw, nth_rewrite,
    interval_cases, exfalso, contrapose
  },
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {}{{\ensuremath{\tilde{t}}}}1
    {}{{\ensuremath{\tilde{\varphi}}}}1
    {}{{\ensuremath{\bar{x}}}}1
    {}{{\ensuremath{\bar{b}}}}1
    {}{{\ensuremath{\bar{a}}}}1
    {}{{\ensuremath{\widehat{\mathfrak{M}}}}}1
    {∸}{{\ensuremath{\dot{-}}}}1
    {⨁}{{\ensuremath{\oplus}}}1
    {⊙}{{\ensuremath{\odot}}}1
    {⊖}{{\ensuremath{\ominus}}}1
    {⊛}{{\ensuremath{\circledast}}}1
    {𝓛}{{\ensuremath{\mathcal{L}}}}1
    {ℳ}{{\ensuremath{\mathcal{M}}}}1
    {ℛ}{{\ensuremath{\mathcal{R}}}}1
    {ℱ}{{\ensuremath{\mathcal{F}}}}1
    {𝒢}{{\ensuremath{\mathcal{G}}}}1
    {𝒟}{{\ensuremath{\mathcal{D}}}}1
    {𝔐}{{\ensuremath{\mathfrak{M}}}}1
    {𝔻}{{\ensuremath{\mathbb{D}}}}1
    {Ł}{{\L}}1
    {ï}{{\"{\i}}}1
    {°}{{\ensuremath{^{\circ}}}}1
    {⋯}{{\ensuremath{\cdots}}}1
    {⌜}{{\ensuremath{\ulcorner}}}1
    {⌝}{{\ensuremath{\urcorner}}}1
    {⌊}{{\ensuremath{\lfloor}}}1
    {⌋}{{\ensuremath{\rfloor}}}1
    {ﬁ}{{fi}}2
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℂ}{{\ensuremath{\mathbb{C}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {ℜ}{{\ensuremath{\Re}}}1
    {ℑ}{{\ensuremath{\Im}}}1
    {ℓ}{{\ensuremath{\ell}}}1
    {∫}{{\ensuremath{\int}}}1
    {∬}{{\ensuremath{\iint}}}1
    {∂}{{\ensuremath{\partial}}}1
    {√}{{\ensuremath{\surd}}}1
    {∑}{{\ensuremath{\sum}}}1
    {−}{{\ensuremath{-}}}1
    {±}{{\ensuremath{\pm}}}1
    {≡}{{\ensuremath{\equiv}}}1
    {≈}{{\ensuremath{\approx}}}1
    {⊗}{{\ensuremath{\otimes}}}1
    {⌈}{{\ensuremath{\lceil}}}1
    {⌉}{{\ensuremath{\rceil}}}1
    {‖}{{\ensuremath{\Vert}}}1
    {•}{{\ensuremath{\bullet}}}1
    {‹}{{\ensuremath{\langle}}}1
    {›}{{\ensuremath{\rangle}}}1
    {’}{{\textquoteright}}1
    {ν}{{\ensuremath{\nu}}}1
    {Ω}{{\ensuremath{\Omega}}}1
    {π}{{\ensuremath{\pi}}}1
    {θ}{{\ensuremath{\theta}}}1
    {μ}{{\ensuremath{\mu}}}1
    {δ}{{\ensuremath{\delta}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {κ}{{\ensuremath{\kappa}}}1
    {Φ}{{\ensuremath{\Phi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {Ψ}{{\ensuremath{\Psi}}}1
    {γ}{{\ensuremath{\gamma}}}1
    {ϕ}{{\ensuremath{\phi}}}1
    {ζ}{{\ensuremath{\zeta}}}1
    {υ}{{\ensuremath{\upsilon}}}1
    {η}{{\ensuremath{\eta}}}1
    {ξ}{{\ensuremath{\xi}}}1
    {Ι}{{\ensuremath{\mathrm{I}}}}1
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {⁴}{{\textsuperscript{4}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {½}{{\ensuremath{\tfrac{1}{2}}}}1
    {ᵐ}{{\textsuperscript{m}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {ᵗ}{{\textsuperscript{t}}}1
    {ᵏ}{{\textsuperscript{k}}}1
    {ᵈ}{{\textsuperscript{d}}}1
    {ᵖ}{{\textsuperscript{p}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᶻ}{{\textsuperscript{z}}}1
    {ᵇ}{{\textsuperscript{b}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ₓ}{{\textsubscript{x}}}1
    {ₐ}{{\textsubscript{a}}}1
    {ᵧ}{{\textsubscript{\ensuremath{\gamma}}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ô}{{\^{o}}}1
    {é}{{\'{e}}}1
    {ö}{{\"{o}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {≻}{{\ensuremath{\succ}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {“}{{\textquotedblleft}}1
    {”}{{\textquotedblright}}1
    {∣}{{\ensuremath{\mid}}}1
    {⊕}{{\ensuremath{\oplus}}}1
    {⊇}{{\ensuremath{\supseteq}}}1
    {⊂}{{\ensuremath{\subset}}}1
    {⊃}{{\ensuremath{\supset}}}1
    {⟺}{{\ensuremath{\Longleftrightarrow}}}2
    {⟸}{{\ensuremath{\Longleftarrow}}}2
    {◁}{{\ensuremath{\triangleleft}}}1
    {✓}{{\ensuremath{\checkmark}}}1
    {æ}{{\ae}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\hypersetup{pdftitle={Formalization of Completeness for Continuous First-Order Logic},pdfauthor={Lars Warren Ericson}}

\title{\textbf{Formalization of Completeness for Continuous First-Order Logic}}

        \author[1]{\textbf{Lars Warren Ericson}}
        \affil[1]{Catskills Research Company}
        \affil[1]{\url{https://github.com/catskillsresearch/yaacov-pedersen-2010}}
        \affil[1]{\texttt{lars.ericson@catskillsresearch.com}}

        \date{\today}

\begin{document}

        \maketitle

        \begin{center}
          \small
          \textbf{ORCID:} 0000-0001-8299-9361 \\
          \textbf{Palomar Registration:} \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-28-000018&version=1}
        \end{center}

        \begin{abstract}
        Lean 4 / Mathlib formalization of Itaï Ben Yaacov and Arthur Paul Pedersen, \emph{A proof of completeness for continuous first-order logic}, Journal of Symbolic Logic \textbf{75} (2010) 168--190.

The formalization proves, sorry-free and with no added axioms, the paper's main results: soundness (Theorem 7.2); completeness, i.e.~a set of formulae is (completely) satisfiable if and only if it is consistent (Theorem 9.5); approximated strong completeness (\(\Sigma \models \varphi\) iff \(\Sigma \vdash \varphi \mathbin{\dot{-}} 2^{-n}\) for all \(n < \omega\), Corollary 9.6); Pavelka-style completeness (Corollary 9.8); decidability of complete recursively axiomatized theories (Corollary 9.11); and compactness (Corollary 9.12). Along the way it proves the §4 propositional Facts 4.1--4.5 (including Chang's completeness theorem for Łukasiewicz logic) and the §§6--8 lemmas they rest on, rather than assuming them.

\textbf{Added premise (deviation from the paper).} Facts 4.2 and 4.3 (consistency ↔ satisfiability for Łukasiewicz and for continuous propositional logic) needed one extra premise to go through: there is at least one propositional variable (\texttt{[Nonempty\ I]} in Lean). As literally stated in the paper, with no variables allowed (Definition 2.1 does not require \texttt{I} to be nonempty), both Facts are false: with no variables there are no formulas, so the empty set is satisfiable but, by Definition 3.1, inconsistent. This counterexample is proved in Lean (\texttt{LukPropForm.consistent\_iff\_satisfiable\_fails\_empty}, \texttt{CLPropForm.consistent\_iff\_satisfiable\_fails\_empty}). Neither Fact is used in the proof of any other result: no Lean module imports them (only the library root does), so the main theorems are unaffected.

\textbf{Palomar Registration:} https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-28-000018\&version=1
        \end{abstract}

        \clearpage
        \tableofcontents
        \clearpage

\clearpage
\hypertarget{introduction}{%
\section{Introduction}\label{introduction}}

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-983ad62845.png}
\caption{Section dependencies (§1--§9): arrows point from a prerequisite section to the section that uses it; edges implied by longer paths are omitted. §8 and §9 depend on each other because the §8 adjoining lemma uses an auxiliary module filed with §9.}
\end{figure}

This formalization reconstructs, in Lean 4 \cite{lean4,gh-lean4} on top of Mathlib \cite{mathlib2020,gh-mathlib4}, the proof of completeness for continuous first-order logic given by Ben Yaacov and Pedersen \cite{BenYaacovPedersen2010}. The source used throughout is the arXiv preprint arXiv:0903.4051v1; page references in the green boxes are to that preprint.

The Lean library \texttt{Continuous\allowbreak{}FOL} follows the paper's section order, and so does this writeup: §1--§9 below each open with a short orientation, a graph of the Lean modules belonging to that section, and then one subsection per module. Each module subsection has three parts. A green box restates, in our own words, the part of the paper that the module formalizes; it is a paraphrase, not a quotation. Next comes an account in mathematical English of what the Lean code itself defines and proves, with the main theorems stated and their proofs sketched as the Lean code carries them out. Last, the complete Lean source of the module is reproduced.

The main results are all proved, with no \texttt{sorry} and no Lean \texttt{axiom} beyond Lean's standard \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and \texttt{Quot.\allowbreak{}sound}: soundness (Theorem 7.2), completeness (Theorem 9.5), approximated strong completeness (Corollary 9.6), Pavelka-style completeness (Corollary 9.8), decidability of complete recursively axiomatized theories (Corollary 9.11) and compactness (Corollary 9.12). The propositional Facts 4.1--4.5, which the paper uses as black boxes from the literature \cite{Cha58,Cha59,RR58,CDM00,Hay63,Pav79,Haj98}, are proved in Lean rather than assumed. Fact 4.1 (Chang's completeness theorem for Łukasiewicz logic) is proved along Chang's algebraic route through MV-algebras.

\textbf{Faithfulness notes.}

\begin{itemize}
\item
  \emph{Facts 4.2 and 4.3.} As stated in the paper, these are false when there are no propositional variables: then there are no formulae, so the empty set is satisfiable but inconsistent. The Lean statements add the premise \texttt{{[}Nonempty\ I{]}}, and the counterexample is itself proved. The first-order results of §§7--9 do not depend on these two Facts.
\item
  \emph{§6 completions.} The paper first takes the quotient by \(d=0\) and then the metric completion. In Lean these are one step: Mathlib's completion of a pseudo-metric space is already a complete metric space.
\item
  \emph{§9 Henkin signature.} The paper uses a tower of languages \(\mathcal L_0\subseteq\mathcal L_1\subseteq\cdots\). Lean instead uses a single inductive type of codes for the new constants, and the size of a code takes the place of the paper's level in the minimality argument.
\item
  \emph{Universes.} The Henkin model is built in universe \(0\). Universe-lifting lemmas from §5 transfer the results to arbitrary universes.
\item
  \emph{Corollary 9.8 for inconsistent \(\Gamma\).} The paper does not discuss this case. In Lean, the stated value \(0\) relies on Mathlib's convention \(\sup\emptyset=0\) for the reals.
\item
  \emph{Complete theories and decidability.} A complete theory (Definition 9.9) is restricted to sentences. The countable recursive language assumed in Corollary 9.11 is made explicit as a \texttt{Recursive\allowbreak{}Presentation} structure.
\end{itemize}

These choices are explained in the section notes and module summaries where they occur.

\hypertarget{sources-software-and-ai-assistance}{%
\subsection{Sources, software and AI assistance}\label{sources-software-and-ai-assistance}}

All direct and transitive Lake repositories, with their pinned revisions, are credited in the bibliography \cite{gh-plausible,gh-leansearchclient,gh-importgraph,gh-proofwidgets,gh-aesop,gh-qq,gh-batteries,gh-cli}; the exact full hashes are in \texttt{lake-manifest.\allowbreak{}json}.

Challenge/Solution packaging follows the scott\_models and nowakowska1982 repositories \cite{gh-scott-models,gh-nowakowska1982}, using the Palomar policy, Comparator conventions and formalization metadata schema \cite{gh-palomar-policy,gh-comparator,gh-formalization-yaml,PalomarAbout}. The layout of this writeup and its Markdown-to-LaTeX pipeline follow the lyasoff2016 repository \cite{gh-lyasoff2016}. The Unicode-to-LaTeX listing sanitizer was adapted from scott1964 \cite{gh-scott1964}. The formalization source is available on GitHub \cite{gh-yaacov-pedersen-2010}. \textbf{Palomar Registration:} https://palomar-registry.org/entry.html?id=PALOMAR-2026-11-28-000018\&version=1

Lars Warren Ericson directed and reviewed the development and takes responsibility for the mathematical claims. As recorded in \texttt{formalization.\allowbreak{}yaml} and \texttt{scripts/\allowbreak{}ai\_\allowbreak{}model\_\allowbreak{}cards.\allowbreak{}py}, AI assistance came from Grok Bot \cite{ai-grok-bot} and Google Gemini 4 Carbon \cite{Gem4C}. Grok Bot wrote the paraphrased paper boxes and the mathematical-English module summaries (\texttt{Continuous\allowbreak{}FOL/\allowbreak{}module\_\allowbreak{}writeup.\allowbreak{}json}) from the Lean source. Following COPE guidance \cite{COPE24}, no AI system is listed as an author.

Itaï Ben Yaacov and Arthur Paul Pedersen did not participate in, review or endorse this formalization. They have not been contacted about it.

\clearpage
\hypertarget{yaacovpedersen-1-introduction}{%
\section{Yaacov--Pedersen §1 Introduction}\label{yaacovpedersen-1-introduction}}

Paper §1 (arXiv pp.~1--4) motivates continuous first-order logic and states the goals: completeness, approximated strong completeness and decidability. The only Lean needed from §1 is real truncated subtraction and the two closure facts for the unit interval, which every later truth-value computation uses.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section1-eb8c1ffd7f.png}
\caption{Module dependencies within Yaacov--Pedersen §1}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{truncated-subtraction-on-the-reals}{%
\subsection{Truncated subtraction on the reals}\label{truncated-subtraction-on-the-reals}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~4, Definition 2.2 (paraphrase)}
A truth assignment interprets the formal connective \(\dot-\) as truncated subtraction of real numbers: the value of \(\varphi\dot-\psi\) is the larger of \(v(\varphi)-v(\psi)\) and \(0\). Since \(0\) means ``true'', \(\psi\dot-\varphi\) vanishes exactly when the value of \(\psi\) is at most that of \(\varphi\), which is why the paper reads \(\dot-\) as a kind of implication.
\end{sourcequote}

Defines real truncated subtraction \(x\dot-y=\max(x-y,0)\) with the infix notation \texttt{∸}, its iterate \(b\dot-ka\), and the elementary inequalities about it that later soundness and evaluation proofs use (for example the real form of axiom (A2)).

\textbf{Definition} (\texttt{tsub\allowbreak{}R}). For real numbers \(x,y\) put \(x\dot-y:=\max(x-y,0)\).

\textbf{Lemma} (basic facts). For all reals: \(x\dot-y\ge0\); \(x\dot-y=0\) iff \(x\le y\); for \(z\ge0\), \(x\dot-y\le z\) iff \(x-y\le z\) iff \(x\le y+z\); \(x\le y+(x\dot-y)\); and if \(x\in[0,1]\), \(y\ge0\) then \(x\dot-y\in[0,1]\), while for \(x,y\ge0\) we have \(x\dot-y\le x\).

\emph{Proof.} Each statement is a case distinction on whether \(x\le y\), after unfolding the maximum; in each case the claim is a linear inequality.

\textbf{Lemma} (\texttt{tsub\_\allowbreak{}tsub\_\allowbreak{}le}, the real form of (A2)). For all \(a,b,c\): \((c\dot-a)\dot-(c\dot-b)\le b\dot-a\).

\emph{Proof.} Split on \(c\le b\) and \(c\le a\). If \(c\le b\) then \(c\dot-b=0\) and the left side is \(c\dot-a\), which is \(0\) when \(c\le a\) and otherwise \(c-a\le b-a\). If \(c>b\) and \(c\le a\) the left side is \(0\). If \(c>a\) and \(c>b\) the left side is \(\max((c-a)-(c-b),0)=b\dot-a\).

\textbf{Lemma.} For \(x,y\ge0\): \(x\dot-(x\dot-y)=\min(x,y)\). Also \((1-y)\dot-(1-x)=x\dot-y\) (negation reverses truncated subtraction), and \(x\dot-x/2=x/2\) for \(x\ge0\).

\emph{Proof.} Case split on \(x\le y\) for the minimum; the other two are direct computations of the difference inside the maximum.

\textbf{Definition} (\texttt{iter\allowbreak{}Sub\allowbreak{}R}). \(b\dot-0a:=b\) and \(b\dot-(k+1)a:=(b\dot-ka)\dot-a\).

\textbf{Lemma} (\texttt{iter\allowbreak{}Sub\allowbreak{}R\_\allowbreak{}eq}). If \(a,b\ge0\) then \(b\dot-ka=\max(b-ka,0)\).

\emph{Proof.} Induction on \(k\). In the step, if \(b\le ka\) both sides are \(0\); otherwise \(b-ka\ge0\) and subtracting \(a\) once more gives \(b-(k+1)a\) truncated at \(0\).

\textbf{Lemma.} \(x\dot-0=x\) for \(x\ge0\).

\emph{Proof.} \(x\dot-0=\max(x,0)\), and this is \(x\) because \(x\ge0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Introduction/TsubR.lean}{ContinuousFOL/Introduction/TsubR.lean}}\\*\nopagebreak


\hypertarget{closure-of-the-unit-interval-under-negation-and-halving}{%
\subsection{Closure of the unit interval under negation and halving}\label{closure-of-the-unit-interval-under-negation-and-halving}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Definition 2.4 (paraphrase)}
Truth values live in \([0,1]\): negation is interpreted as \(x\mapsto 1-x\) and, in continuous logic, the extra connective \(\tfrac12\) as \(x\mapsto x/2\). Both maps send the unit interval into itself.
\end{sourcequote}

Two one-line facts: \([0,1]\) is closed under \(x\mapsto1-x\) and under \(x\mapsto x/2\).

\textbf{Lemma} (\texttt{unit\_\allowbreak{}closed\_\allowbreak{}neg}). If \(0\le x\le1\) then \(0\le1-x\le1\).

\emph{Proof.} Subtracting \(x\le1\) from \(1\) gives \(1-x\ge0\), and \(x\ge0\) gives \(1-x\le1\).

\textbf{Lemma} (\texttt{unit\_\allowbreak{}closed\_\allowbreak{}half}). If \(0\le x\le1\) then \(0\le x/2\le1\).

\emph{Proof.} Halving the inequalities \(0\le x\le1\) gives \(0\le x/2\le\tfrac12\), and \(\tfrac12\le1\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Introduction/UnitInterval.lean}{ContinuousFOL/Introduction/UnitInterval.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Introduction.TsubR
public import Mathlib.Tactic.Linarith

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

lemma unit_closed_neg {x : ℝ} (hx0 : 0 ≤ x) (hx1 : x ≤ 1) :
    0 ≤ 1 - x ∧ 1 - x ≤ 1 := by
  constructor <;> linarith

lemma unit_closed_half {x : ℝ} (hx0 : 0 ≤ x) (hx1 : x ≤ 1) :
    0 ≤ x / 2 ∧ x / 2 ≤ 1 := by
  constructor <;> linarith

end ContinuousFOL
\end{lstlisting}

\hypertarget{shared-preliminaries}{%
\subsection{Shared preliminaries}\label{shared-preliminaries}}

A convenience module that re-exports truncated subtraction and the unit-interval closure facts; it declares nothing of its own.

This module contains no definitions or theorems. Importing it makes \texttt{tsub\allowbreak{}R}, \texttt{iter\allowbreak{}Sub\allowbreak{}R} and the closure lemmas for \([0,1]\) available in one step.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Basic.lean}{ContinuousFOL/Basic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Introduction.TsubR
public import ContinuousFOL.Introduction.UnitInterval

@[expose] public section
\end{lstlisting}

\clearpage
\hypertarget{yaacovpedersen-2-ux142ukasiewicz-logic-and-continuous-logic}{%
\section{Yaacov--Pedersen §2 Łukasiewicz logic and continuous logic}\label{yaacovpedersen-2-ux142ukasiewicz-logic-and-continuous-logic}}

Paper §2 (arXiv pp.~4--5) introduces Łukasiewicz propositional logic (connectives \(\dot-\) and \(\neg\)) and continuous propositional logic (adding \(\tfrac12\)), with truth assignments into \([0,1]\), models, satisfiability and semantic entailment. In Lean each logic is an inductive type of formulae over an arbitrary type \(I\) of propositional variables, with a recursive evaluation map.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section2-d90c014194.png}
\caption{Module dependencies within Yaacov--Pedersen §2}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{formulae-of-continuous-propositional-logic}{%
\subsection{Formulae of continuous propositional logic}\label{formulae-of-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Definition 2.4 (paraphrase)}
Continuous propositional logic has the same propositional symbols, and its formulae are freely generated by \(\dot-\), \(\neg\) and one further unary connective \(\tfrac12\) (``halving'').
\end{sourcequote}

Continuous propositional formulae over a type \(I\) of variables: the free term algebra generated by variables, \(\dot-\), \(\neg\) and \(\tfrac12\).

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form\ I}). A formula is a variable \(P_i\), a truncated difference \(\varphi\dot-\psi\), a negation \(\neg\varphi\), or a half \(\tfrac12\varphi\). As for Łukasiewicz formulae the type is inductive, so formulae are freely generated and equality is decidable when it is decidable on \(I\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropForm.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropForm.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Introduction.TsubR

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Continuous propositional formulae over `I` (Definition 2.4). -/
inductive CLPropForm (I : Type*) : Type _
  | var  : I → CLPropForm I
  | tsub : CLPropForm I → CLPropForm I → CLPropForm I
  | neg  : CLPropForm I → CLPropForm I
  | half : CLPropForm I → CLPropForm I
  deriving DecidableEq

end ContinuousFOL
\end{lstlisting}

\hypertarget{truth-assignments-for-continuous-propositional-logic}{%
\subsection{Truth assignments for continuous propositional logic}\label{truth-assignments-for-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Definition 2.4 (paraphrase)}
Truth assignments for continuous logic are computed exactly as for Łukasiewicz logic, with the additional clause that \(\tfrac12\varphi\) receives half the value of \(\varphi\).
\end{sourcequote}

The value of a continuous propositional formula under an assignment, by recursion, and its range \([0,1]\).

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}eval}). \(v(P_i)=v_0(i)\), \(v(\varphi\dot-\psi)=v(\varphi)\dot-v(\psi)\), \(v(\neg\varphi)=1-v(\varphi)\) and \(v(\tfrac12\varphi)=v(\varphi)/2\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(v_0\) takes values in \([0,1]\), so does \(v\).

\emph{Proof.} Induction on the formula. Variables take the values of \(v_0\), which lie in \([0,1]\). If \(x,y\in[0,1]\), then \(\max(x-y,0)\in[0,1]\) and \(1-x\in[0,1]\). The case new to continuous logic is \(\tfrac12\alpha\), and \(x/2\in[0,\tfrac12]\subseteq[0,1]\) for \(x\in[0,1]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropFormEval.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropFormEval.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLPropForm
public import ContinuousFOL.Introduction.UnitInterval

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

def eval {I : Type*} (v₀ : I → ℝ) : CLPropForm I → ℝ
  | .var i    => v₀ i
  | .tsub φ ψ => eval v₀ φ ∸ eval v₀ ψ
  | .neg φ    => 1 - eval v₀ φ
  | .half φ   => eval v₀ φ / 2

lemma eval_mem_Icc {I : Type*} (v₀ : I → ℝ)
    (hv : ∀ i, 0 ≤ v₀ i ∧ v₀ i ≤ 1) (φ : CLPropForm I) :
    0 ≤ eval v₀ φ ∧ eval v₀ φ ≤ 1 := by
  induction φ with
  | var i =>
    exact hv i
  | tsub φ ψ ihφ ihψ =>
    exact tsubR.unitClosed ihφ.1 ihφ.2 ihψ.1
  | neg φ ih =>
    exact unit_closed_neg ih.1 ih.2
  | half φ ih =>
    exact unit_closed_half ih.1 ih.2

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{models-satisfiability-and-entailment-for-continuous-logic}{%
\subsection{Models, satisfiability and entailment for continuous logic}\label{models-satisfiability-and-entailment-for-continuous-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Definition 2.4 (paraphrase)}
Models, satisfiable sets and semantic entailment for continuous propositional logic are defined word for word as in the Łukasiewicz case, now using the richer truth assignments.
\end{sourcequote}

Models, satisfiability and semantic entailment for continuous propositional formulae.

\textbf{Definition.} An assignment \(v_0:I\to[0,1]\) is a model of \(\Sigma\subseteq\) \texttt{CL\allowbreak{}Prop\allowbreak{}Form\ I} if every member of \(\Sigma\) has value \(0\); \(\Sigma\) is satisfiable if it has a model; and \(\Sigma\models\varphi\) if every model of \(\Sigma\) gives \(\varphi\) the value \(0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropFormModels.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropFormModels.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLPropFormEval
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

def Models {I : Type*} (v₀ : I → ℝ) (hypSet : Set (CLPropForm I)) : Prop :=
  (∀ i, 0 ≤ v₀ i ∧ v₀ i ≤ 1) ∧ ∀ φ ∈ hypSet, eval v₀ φ = 0

def Satisfiable {I : Type*} (hypSet : Set (CLPropForm I)) : Prop :=
  ∃ v₀, Models v₀ hypSet

def Entails {I : Type*} (hypSet : Set (CLPropForm I)) (φ : CLPropForm I) : Prop :=
  ∀ v₀, Models v₀ hypSet → eval v₀ φ = 0

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{formulae-of-ux142ukasiewicz-propositional-logic}{%
\subsection{Formulae of Łukasiewicz propositional logic}\label{formulae-of-ux142ukasiewicz-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~4, Definition 2.1 (paraphrase)}
Fix a set of distinct propositional symbols \(P_i\), indexed by \(i\in I\). A Łukasiewicz propositional logic is the set of formulae freely generated from these symbols by one binary connective \(\dot-\) and one unary connective \(\neg\).
\end{sourcequote}

Łukasiewicz formulae over a type \(I\) of propositional variables, as the free term algebra generated by variables, \(\dot-\) and \(\neg\).

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form\ I}). A formula is either a variable \(P_i\) (\(i\in I\)), a truncated difference \(\varphi\dot-\psi\) of two formulae, or a negation \(\neg\varphi\). Because the type is inductive, formulae are freely generated: two formulae are equal only if they are built in the same way, and functions on formulae can be defined by recursion on this construction. Equality of formulae is decidable when it is decidable on \(I\).

Note that there are no constant formulae: if \(I\) is empty, the set of formulae is empty as well.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropForm.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropForm.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Introduction.TsubR

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Łukasiewicz propositional formulae over propositional variables `I` (Definition 2.1). -/
inductive LukPropForm (I : Type*) : Type _
  | var  : I → LukPropForm I
  | tsub : LukPropForm I → LukPropForm I → LukPropForm I
  | neg  : LukPropForm I → LukPropForm I
  deriving DecidableEq

end ContinuousFOL
\end{lstlisting}

\hypertarget{truth-assignments-for-ux142ukasiewicz-logic}{%
\subsection{Truth assignments for Łukasiewicz logic}\label{truth-assignments-for-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~4, Definition 2.2 (paraphrase)}
A map \(v_0\) from the propositional symbols to \([0,1]\) extends uniquely to all formulae: the value of \(\varphi\dot-\psi\) is the truncated difference of the values, and the value of \(\neg\varphi\) is one minus the value of \(\varphi\). This extension is the truth assignment determined by \(v_0\).
\end{sourcequote}

The value of a Łukasiewicz formula under an assignment \(v_0:I\to\mathbb R\), defined by recursion, and the fact that it lies in \([0,1]\) whenever \(v_0\) does.

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}eval}). Given \(v_0:I\to\mathbb R\), define \(v(P_i)=v_0(i)\), \(v(\varphi\dot-\psi)=v(\varphi)\dot-v(\psi)\) and \(v(\neg\varphi)=1-v(\varphi)\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}mem\_\allowbreak{}Icc}). If \(v_0(i)\in[0,1]\) for every \(i\), then \(v(\varphi)\in[0,1]\) for every formula \(\varphi\).

\emph{Proof.} Induction on \(\varphi\). Variables hold by hypothesis; a truncated difference of a value in \([0,1]\) and a nonnegative value lies in \([0,1]\); and \(1-x\in[0,1]\) when \(x\in[0,1]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropFormEval.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropFormEval.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukPropForm
public import ContinuousFOL.Introduction.UnitInterval

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

def eval {I : Type*} (v₀ : I → ℝ) : LukPropForm I → ℝ
  | .var i    => v₀ i
  | .tsub φ ψ => eval v₀ φ ∸ eval v₀ ψ
  | .neg φ    => 1 - eval v₀ φ

lemma eval_mem_Icc {I : Type*} (v₀ : I → ℝ)
    (hv : ∀ i, 0 ≤ v₀ i ∧ v₀ i ≤ 1) (φ : LukPropForm I) :
    0 ≤ eval v₀ φ ∧ eval v₀ φ ≤ 1 := by
  induction φ with
  | var i =>
    exact hv i
  | tsub φ ψ ihφ ihψ =>
    exact tsubR.unitClosed ihφ.1 ihφ.2 ihψ.1
  | neg φ ih =>
    exact unit_closed_neg ih.1 ih.2

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{models-satisfiability-and-entailment-for-ux142ukasiewicz-logic}{%
\subsection{Models, satisfiability and entailment for Łukasiewicz logic}\label{models-satisfiability-and-entailment-for-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~4, Definition 2.2 (paraphrase)}
An assignment is a model of a set \(\Sigma\) of formulae when it gives every member of \(\Sigma\) the value \(0\) (truth). \(\Sigma\) is satisfiable when it has a model, and \(\Sigma\) semantically entails \(\varphi\) when every model of \(\Sigma\) is also a model of \(\varphi\).
\end{sourcequote}

Models, satisfiability and semantic entailment \(\Sigma\models\varphi\) for Łukasiewicz formulae, with assignments ranging over \([0,1]\)-valued maps.

\textbf{Definition} (\texttt{Models}). An assignment \(v_0:I\to\mathbb R\) is a model of \(\Sigma\) if every \(v_0(i)\) lies in \([0,1]\) and \(v(\varphi)=0\) for every \(\varphi\in\Sigma\).

\textbf{Definition} (\texttt{Satisfiable}). \(\Sigma\) is satisfiable if it has a model.

\textbf{Definition} (\texttt{Entails}). \(\Sigma\models\varphi\) if every model of \(\Sigma\) gives \(\varphi\) the value \(0\).

The range condition \(v_0(i)\in[0,1]\) is part of being a model, so assignments are exactly the maps of the paper into the unit interval.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropFormModels.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropFormModels.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormEval
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

def Models {I : Type*} (v₀ : I → ℝ) (hypSet : Set (LukPropForm I)) : Prop :=
  (∀ i, 0 ≤ v₀ i ∧ v₀ i ≤ 1) ∧ ∀ φ ∈ hypSet, eval v₀ φ = 0

def Satisfiable {I : Type*} (hypSet : Set (LukPropForm I)) : Prop :=
  ∃ v₀, Models v₀ hypSet

def Entails {I : Type*} (hypSet : Set (LukPropForm I)) (φ : LukPropForm I) : Prop :=
  ∀ v₀, Models v₀ hypSet → eval v₀ φ = 0

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\clearpage
\hypertarget{yaacovpedersen-3-axioms-group-1}{%
\section{Yaacov--Pedersen §3 Axioms: Group 1}\label{yaacovpedersen-3-axioms-group-1}}

Paper §3 (arXiv pp.~5--6) gives the axiom schemata (A1)--(A4) for Łukasiewicz logic and (A1)--(A6) for continuous logic, modus ponens as the only rule, consistency, the iterated-subtraction notation \(\psi\dot-n\varphi\), the abbreviations \(1\), \(0\), \(2^{-n}\), and Remark 3.4 on dyadic values.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section3-a314d0cfb4.png}
\caption{Module dependencies within Yaacov--Pedersen §3}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{the-constant-1-built-from-an-anchor-formula}{%
\subsection{The constant 1 built from an anchor formula}\label{the-constant-1-built-from-an-anchor-formula}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.3 (paraphrase)}
There is no constant symbol for falsity; instead \(1\) abbreviates \(\neg(\varphi\dot-\varphi)\) for an arbitrary formula \(\varphi\), which every assignment evaluates to \(1\). Then \(0\) abbreviates \(\neg1\), and \(2^{-n}\) is \(1\) halved \(n\) times.
\end{sourcequote}

The formula \(1:=\neg(\varphi_0\dot-\varphi_0)\), built from a chosen anchor formula \(\varphi_0\).

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}one}). For any formula \(\varphi_0\) put \(1_{\varphi_0}:=\neg(\varphi_0\dot-\varphi_0)\). Every truth assignment gives it the value \(1-0=1\), whatever \(\varphi_0\) is; making the anchor explicit records that the abbreviation needs some formula to exist.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/CLPropForm/One.lean}{ContinuousFOL/Group1Axioms/CLPropForm/One.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLPropForm

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

/-- Canonical formula `1 := ¬(φ₀ ∸ φ₀)` given any anchor formula `φ₀` (Notation 3.3). -/
def one {I : Type*} (anchor : CLPropForm I) : CLPropForm I :=
  .neg (.tsub anchor anchor)

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{syntactic-codes-for-dyadic-constants}{%
\subsection{Syntactic codes for dyadic constants}\label{syntactic-codes-for-dyadic-constants}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Remark 3.4 (paraphrase)}
The set \(\mathcal D\) consists of the expressions generated from \(1\) by \(\neg\), \(\dot-\) and \(\tfrac12\).
\end{sourcequote}

An inductive type of codes for the expressions in \(\mathcal D\), independent of any logic.

\textbf{Definition} (\texttt{Dyadic\allowbreak{}Code}). A code is \(1\), or \(\neg d\), \(d\dot-e\), or \(\tfrac12 d\) for codes \(d,e\). These codes are reused both for propositional formulae and for first-order formulae, where they become constant formulae.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/DyadicCode/Basic.lean}{ContinuousFOL/Group1Axioms/DyadicCode/Basic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Introduction.UnitInterval

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Syntactic codes for dyadic expressions generated from `1` using `¬`, `∸`, `1/2` (Remark 3.4). -/
inductive DyadicCode : Type
  | one  : DyadicCode
  | neg  : DyadicCode → DyadicCode
  | tsub : DyadicCode → DyadicCode → DyadicCode
  | half : DyadicCode → DyadicCode
  deriving DecidableEq, Repr

end ContinuousFOL
\end{lstlisting}

\hypertarget{dyadic-formulae-of-continuous-logic}{%
\subsection{Dyadic formulae of continuous logic}\label{dyadic-formulae-of-continuous-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Remark 3.4 (paraphrase)}
Starting from \(1\) and closing under \(\neg\), \(\dot-\) and \(\tfrac12\) produces formulae whose values do not depend on the assignment; these values are exactly the dyadic rationals in \([0,1]\), and the paper identifies such formulae with their values.
\end{sourcequote}

Translates a syntactic dyadic code into a continuous formula, given an anchor formula used to build \(1\).

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}dyadic}). Given an anchor \(\varphi_0\), map the code \(1\) to \(1_{\varphi_0}\), and translate \(\neg\), \(\dot-\) and \(\tfrac12\) on codes into the same connectives on formulae. By construction the value of the resulting formula under any assignment equals the value of the code (proved where evaluation of dyadics is needed).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/CLPropForm/Dyadic.lean}{ContinuousFOL/Group1Axioms/CLPropForm/Dyadic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.CLPropForm.One
public import ContinuousFOL.Group1Axioms.DyadicCode.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

def dyadic {I : Type*} (anchor : CLPropForm I) : DyadicCode → CLPropForm I
  | .one      => one anchor
  | .neg d    => .neg (dyadic anchor d)
  | .tsub a b => .tsub (dyadic anchor a) (dyadic anchor b)
  | .half d   => .half (dyadic anchor d)

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{axiom-schemata-a1a6-for-continuous-logic}{%
\subsection{Axiom schemata (A1)--(A6) for continuous logic}\label{axiom-schemata-a1a6-for-continuous-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Axioms (A5)--(A6) (paraphrase)}
Continuous logic adds two schemata about halving to (A1)--(A4): (A5) \(\tfrac12\varphi\) is at most \(\varphi\dot-\tfrac12\varphi\), and (A6) \(\varphi\dot-\tfrac12\varphi\) is at most \(\tfrac12\varphi\). Together they force \(\tfrac12\varphi\) to be exactly half of \(\varphi\) under the intended semantics.
\end{sourcequote}

The axiom schemata (A1)--(A6) for continuous propositional logic.

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}Is\allowbreak{}Axiom}). A continuous formula is an axiom if it is an instance of (A1)--(A4) (as for Łukasiewicz logic) or of (A5) \(\tfrac12\varphi\dot-(\varphi\dot-\tfrac12\varphi)\), or (A6) \((\varphi\dot-\tfrac12\varphi)\dot-\tfrac12\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/CLPropForm/IsAxiom.lean}{ContinuousFOL/Group1Axioms/CLPropForm/IsAxiom.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLPropForm

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

/-- Axioms (A1)–(A6) for Continuous Propositional Logic (§3). -/
inductive IsAxiom {I : Type*} : CLPropForm I → Prop
  | A1 (φ ψ)   : IsAxiom (.tsub (.tsub φ ψ) φ)
  | A2 (φ ψ χ) : IsAxiom (.tsub (.tsub (.tsub χ φ) (.tsub χ ψ)) (.tsub ψ φ))
  | A3 (φ ψ)   : IsAxiom (.tsub (.tsub φ (.tsub φ ψ)) (.tsub ψ (.tsub ψ φ)))
  | A4 (φ ψ)   : IsAxiom (.tsub (.tsub φ ψ) (.tsub (.neg ψ) (.neg φ)))
  | A5 (φ)     : IsAxiom (.tsub (.half φ) (.tsub φ (.half φ)))
  | A6 (φ)     : IsAxiom (.tsub (.tsub φ (.half φ)) (.half φ))

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{iterated-truncated-subtraction-of-continuous-formulae}{%
\subsection{Iterated truncated subtraction of continuous formulae}\label{iterated-truncated-subtraction-of-continuous-formulae}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.2 (paraphrase)}
\(\psi\dot-n\varphi\) denotes \(\psi\) with \(\varphi\) subtracted \(n\) times.
\end{sourcequote}

The formula \(\psi\dot-n\varphi\) for continuous formulae.

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}iter\allowbreak{}Sub}). \(\psi\dot-0\varphi:=\psi\) and \(\psi\dot-(n+1)\varphi:=(\psi\dot-n\varphi)\dot-\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/CLPropForm/IterSub.lean}{ContinuousFOL/Group1Axioms/CLPropForm/IterSub.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLPropForm

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

/-- Iterated subtraction `ψ ∸ nφ` (Notation 3.2). -/
def iterSub {I : Type*} (ψ φ : CLPropForm I) : ℕ → CLPropForm I
  | 0     => ψ
  | n + 1 => .tsub (iterSub ψ φ n) φ

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{provability-and-consistency-in-continuous-logic}{%
\subsection{Provability and consistency in continuous logic}\label{provability-and-consistency-in-continuous-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Definition 3.1 (paraphrase)}
Provability \(\Sigma\vdash^{\mathrm{CL}}\varphi\) for continuous logic uses axioms (A1)--(A6) and modus ponens; consistency means that not every formula is provable.
\end{sourcequote}

\(\Sigma\vdash^{\mathrm{CL}}\varphi\) as the closure of axioms and hypotheses under modus ponens, and consistency.

\textbf{Definition} (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}Provable}). Axioms (A1)--(A6) and members of \(\Sigma\) are provable, and provability is closed under modus ponens: from \(\varphi\) and \(\psi\dot-\varphi\) infer \(\psi\).

\textbf{Definition} (\texttt{Consistent}). \(\Sigma\) is consistent if some formula is not provable from it.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/CLPropForm/Provable.lean}{ContinuousFOL/Group1Axioms/CLPropForm/Provable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.CLPropForm.IsAxiom
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace CLPropForm

/-- Formal provability `Σ ⊢^{CL} φ` (§3). -/
inductive Provable {I : Type*} (hypSet : Set (CLPropForm I)) : CLPropForm I → Prop
  | ax  {φ}   : IsAxiom φ → Provable hypSet φ
  | hyp {φ}   : φ ∈ hypSet → Provable hypSet φ
  | mp  {φ ψ} : Provable hypSet φ → Provable hypSet (.tsub ψ φ) → Provable hypSet ψ

def Consistent {I : Type*} (hypSet : Set (CLPropForm I)) : Prop :=
  ∃ φ, ¬ Provable hypSet φ

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{dyadic-codes-for-negative-powers-of-two}{%
\subsection{Dyadic codes for negative powers of two}\label{dyadic-codes-for-negative-powers-of-two}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.3 (paraphrase)}
\(2^{-n}\) abbreviates \(1\) with the connective \(\tfrac12\) applied \(n\) times.
\end{sourcequote}

The dyadic code for \(2^{-n}\), defined by recursion on \(n\) by starting from \(1\) and halving.

\textbf{Definition} (\texttt{pow2Neg}). \(2^{-0}:=1\) and \(2^{-(n+1)}:=\tfrac12\,2^{-n}\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/DyadicCode/Pow2Neg.lean}{ContinuousFOL/Group1Axioms/DyadicCode/Pow2Neg.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.DyadicCode.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace DyadicCode

/-- `2^{-n}` as `n` applications of `half` to `one` (Notation 3.3). -/
def pow2Neg : ℕ → DyadicCode
  | 0     => .one
  | n + 1 => .half (pow2Neg n)

end DyadicCode

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-dyadic-code-for-0}{%
\subsection{The dyadic code for 0}\label{the-dyadic-code-for-0}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.3 (paraphrase)}
\(0\) abbreviates \(\neg1\).
\end{sourcequote}

The dyadic code for \(0\), defined as the negation of the constant \(1\).

\textbf{Definition} (\texttt{Dyadic\allowbreak{}Code.\allowbreak{}zero}). \(0:=\neg 1\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/DyadicCode/Zero.lean}{ContinuousFOL/Group1Axioms/DyadicCode/Zero.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.DyadicCode.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace DyadicCode

def zero : DyadicCode := .neg .one

end DyadicCode

end ContinuousFOL
\end{lstlisting}

\hypertarget{values-of-dyadic-codes-and-the-dyadic-numbers}{%
\subsection{Values of dyadic codes and the dyadic numbers}\label{values-of-dyadic-codes-and-the-dyadic-numbers}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Remark 3.4 (paraphrase)}
Whatever the truth assignment, the values taken by the expressions in \(\mathcal D\) form exactly the set \(\mathbb D\) of dyadic numbers \(k/2^n\) with \(k\le 2^n\). The paper therefore does not distinguish between such expressions and the dyadic numbers they denote.
\end{sourcequote}

The real value of a dyadic code, the codes for \(0\), \(2^{-n}\) and \(k2^{-n}\), and the proof of Remark 3.4: the values of codes are exactly the dyadic numbers in \([0,1]\), which are dense there.

\textbf{Definition} (\texttt{val}). \(\mathrm{val}(1)=1\), \(\mathrm{val}(\neg d)=1-\mathrm{val}(d)\), \(\mathrm{val}(d\dot-e)=\mathrm{val}(d)\dot-\mathrm{val}(e)\), \(\mathrm{val}(\tfrac12d)=\mathrm{val}(d)/2\).

\textbf{Lemma.} \(\mathrm{val}(0)=0\), \(\mathrm{val}(2^{-n})=2^{-n}\), and every value lies in \([0,1]\).

\emph{Proof.} The first two are direct computations (the second by induction on \(n\)); the range statement is induction on codes.

\textbf{Definition} (\texttt{add}, \texttt{mul\allowbreak{}Pow2Neg}). Truncated addition of codes is \(d\oplus e:=\neg(\neg d\dot-e)\), and \(k\cdot2^{-n}\) is the \(k\)-fold sum of \(2^{-n}\) starting from \(0\).

\textbf{Lemma.} If \(\mathrm{val}(d)+\mathrm{val}(e)\le1\) then \(\mathrm{val}(d\oplus e)=\mathrm{val}(d)+\mathrm{val}(e)\). Consequently, for \(k\le2^n\), \(\mathrm{val}(k\cdot2^{-n})=k/2^n\).

\emph{Proof.} \(1-((1-a)\dot-b)=a+b\) when \(a+b\le1\). The second statement is induction on \(k\), using that all partial sums stay at most \(1\).

\textbf{Definition} (\texttt{dyadics}). \(\mathbb D:=\{k/2^n: k,n\in\mathbb N,\ k\le2^n\}\).

\textbf{Lemma} (\texttt{exists\_\allowbreak{}val\_\allowbreak{}eq\_\allowbreak{}div}). Every code has value \(k/2^n\) for some \(k\le2^n\).

\emph{Proof.} Induction on the code. \(1=1/2^0\). If \(\mathrm{val}(d)=k/2^n\) then \(\mathrm{val}(\neg d)=(2^n-k)/2^n\) and \(\mathrm{val}(\tfrac12 d)=k/2^{n+1}\). For \(d\dot-e\), write both values over the common denominator \(2^N\) with \(N=\max(n,m)\); their truncated difference is again of the form \(k'/2^N\) with \(k'\le 2^N\).

\textbf{Theorem} (\texttt{val\_\allowbreak{}range\_\allowbreak{}eq\_\allowbreak{}dyadics}, Remark 3.4). The set of values of codes is exactly \(\mathbb D\).

\emph{Proof.} Every code has a value of the form \(k/2^n\) with \(0\le k\le2^n\), by induction on codes. The code \(1\) has value \(1/2^0\). If \(d\) has value \(k/2^n\), then \(\neg d\) has value \((2^n-k)/2^n\) and \(\tfrac12d\) has value \(k/2^{n+1}\). For \(d\dot-e\), bring both values to a common denominator \(2^n\); the value is \(\max(k-l,0)/2^n\). In every case the numerator stays between \(0\) and the denominator. Conversely, a dyadic \(k/2^n\in[0,1]\) has \(k\le2^n\), so it is the value of the code \(k\cdot2^{-n}\) by the previous lemma.

\textbf{Lemma} (\texttt{dense\_\allowbreak{}in\_\allowbreak{}Icc}). If \(0\le x<y\le1\), some code has value strictly between \(x\) and \(y\).

\emph{Proof.} Choose \(n\) with \(2^{-n}<y-x\) and let \(k=\lfloor x2^n\rfloor+1\). Then \(x<k2^{-n}\le x+2^{-n}<y\le1\), so \(k\le2^n\) and the code \(k\cdot2^{-n}\) works.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/DyadicCode/Val.lean}{ContinuousFOL/Group1Axioms/DyadicCode/Val.lean}}\\*\nopagebreak


\hypertarget{axiom-schemata-a1a4-for-ux142ukasiewicz-logic}{%
\subsection{Axiom schemata (A1)--(A4) for Łukasiewicz logic}\label{axiom-schemata-a1a4-for-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Axioms (A1)--(A4) (paraphrase)}
Four schemata axiomatize Łukasiewicz logic. Reading \(\psi\dot-\varphi\) as ``\(\psi\) is at most \(\varphi\)'': (A1) \(\varphi\dot-\psi\) is at most \(\varphi\); (A2) \((\chi\dot-\varphi)\dot-(\chi\dot-\psi)\) is at most \(\psi\dot-\varphi\); (A3) \(\varphi\dot-(\varphi\dot-\psi)\) is at most \(\psi\dot-(\psi\dot-\varphi)\) (both express the minimum); (A4) \(\varphi\dot-\psi\) is at most \(\neg\psi\dot-\neg\varphi\) (contraposition).
\end{sourcequote}

The axiom schemata (A1)--(A4) as an inductive predicate on Łukasiewicz formulae.

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}Is\allowbreak{}Axiom}). A formula is an axiom if it is an instance, for some formulae \(\varphi,\psi,\chi\), of (A1) \((\varphi\dot-\psi)\dot-\varphi\), (A2) \(((\chi\dot-\varphi)\dot-(\chi\dot-\psi))\dot-(\psi\dot-\varphi)\), (A3) \((\varphi\dot-(\varphi\dot-\psi))\dot-(\psi\dot-(\psi\dot-\varphi))\), or (A4) \((\varphi\dot-\psi)\dot-(\neg\psi\dot-\neg\varphi)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/LukPropForm/IsAxiom.lean}{ContinuousFOL/Group1Axioms/LukPropForm/IsAxiom.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukPropForm

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

/-- Axioms (A1)–(A4) for Łukasiewicz propositional logic (§3). -/
inductive IsAxiom {I : Type*} : LukPropForm I → Prop
  | A1 (φ ψ)   : IsAxiom (.tsub (.tsub φ ψ) φ)
  | A2 (φ ψ χ) : IsAxiom (.tsub (.tsub (.tsub χ φ) (.tsub χ ψ)) (.tsub ψ φ))
  | A3 (φ ψ)   : IsAxiom (.tsub (.tsub φ (.tsub φ ψ)) (.tsub ψ (.tsub ψ φ)))
  | A4 (φ ψ)   : IsAxiom (.tsub (.tsub φ ψ) (.tsub (.neg ψ) (.neg φ)))

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{iterated-truncated-subtraction-of-ux142ukasiewicz-formulae}{%
\subsection{Iterated truncated subtraction of Łukasiewicz formulae}\label{iterated-truncated-subtraction-of-ux142ukasiewicz-formulae}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.2 (paraphrase)}
For a natural number \(n\), \(\psi\dot-n\varphi\) abbreviates subtracting \(\varphi\) from \(\psi\) \(n\) times in succession, starting from \(\psi\) itself when \(n=0\).
\end{sourcequote}

The formula \(\psi\dot-n\varphi\) by recursion on \(n\).

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}iter\allowbreak{}Sub}). \(\psi\dot-0\varphi:=\psi\) and \(\psi\dot-(n+1)\varphi:=(\psi\dot-n\varphi)\dot-\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/LukPropForm/IterSub.lean}{ContinuousFOL/Group1Axioms/LukPropForm/IterSub.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukPropForm

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

/-- Iterated subtraction `ψ ∸ nφ` (Notation 3.2). -/
def iterSub {I : Type*} (ψ φ : LukPropForm I) : ℕ → LukPropForm I
  | 0     => ψ
  | n + 1 => .tsub (iterSub ψ φ n) φ

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{provability-and-consistency-in-ux142ukasiewicz-logic}{%
\subsection{Provability and consistency in Łukasiewicz logic}\label{provability-and-consistency-in-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Definition 3.1 (paraphrase)}
Proofs use modus ponens as the only rule: from \(\varphi\) and \(\psi\dot-\varphi\) infer \(\psi\). \(\Sigma\vdash\varphi\) means that some finite derivation from axioms and members of \(\Sigma\) ends in \(\varphi\). A set is inconsistent if it proves every formula, and consistent otherwise.
\end{sourcequote}

The provability relation \(\Sigma\vdash^{\mathrm L}\varphi\) as the least set containing the axioms and \(\Sigma\) and closed under modus ponens, and consistency as ``some formula is unprovable''.

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}Provable}). \(\Sigma\vdash\varphi\) is generated by three rules: every axiom is provable; every member of \(\Sigma\) is provable; and if \(\varphi\) and \(\psi\dot-\varphi\) are provable then so is \(\psi\) (modus ponens). This inductive definition is equivalent to the paper's finite derivations: a formula is provable exactly when it is the last line of a finite sequence each of whose lines is an axiom, a hypothesis, or follows from two earlier lines by modus ponens.

\textbf{Definition} (\texttt{Consistent}). \(\Sigma\) is consistent if there is a formula \(\varphi\) with \(\Sigma\nvdash\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group1Axioms/LukPropForm/Provable.lean}{ContinuousFOL/Group1Axioms/LukPropForm/Provable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.LukPropForm.IsAxiom
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

/-- Formal provability `Σ ⊢^L φ` (§3). -/
inductive Provable {I : Type*} (hypSet : Set (LukPropForm I)) : LukPropForm I → Prop
  | ax  {φ}   : IsAxiom φ → Provable hypSet φ
  | hyp {φ}   : φ ∈ hypSet → Provable hypSet φ
  | mp  {φ ψ} : Provable hypSet φ → Provable hypSet (.tsub ψ φ) → Provable hypSet ψ

def Consistent {I : Type*} (hypSet : Set (LukPropForm I)) : Prop :=
  ∃ φ, ¬ Provable hypSet φ

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\clearpage
\hypertarget{yaacovpedersen-4-black-box-theorems}{%
\section{Yaacov--Pedersen §4 Black-box theorems}\label{yaacovpedersen-4-black-box-theorems}}

Paper §4 (arXiv pp.~6--7) records five facts about the propositional logics and uses them as black boxes: weak completeness of Łukasiewicz logic (Fact 4.1), consistency versus satisfiability (Facts 4.2, 4.3), approximated strong completeness (Fact 4.4) and finite strong completeness (Fact 4.5) of continuous logic. The formalization does not assume them: all five are proved in Lean. The proof of Fact 4.1 follows Chang's algebraic route (MV-algebras, the Lindenbaum algebra, linearly ordered quotients and ordered abelian groups); Fact 4.5 reduces continuous logic to Łukasiewicz logic; Facts 4.2--4.4 follow by compactness.

\textbf{Added premise in Facts 4.2 and 4.3.} As stated in the paper these two facts are false when there are no propositional variables: then there are no formulae at all, so the empty set is satisfiable but (vacuously) inconsistent. The Lean statements therefore carry the extra hypothesis \texttt{{[}Nonempty\ I{]}} (at least one propositional variable), and the counterexample is itself proved (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable\_\allowbreak{}fails\_\allowbreak{}empty}, \texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable\_\allowbreak{}fails\_\allowbreak{}empty}). No other §4 statement needs a change. Neither Fact is used in the proof of any other result: no Lean module imports them (only the library root does), so the main theorems are unaffected.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section4-c8d52e2370.png}
\caption{Module dependencies within Yaacov--Pedersen §4}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{soundness-of-continuous-propositional-logic}{%
\subsection{Soundness of continuous propositional logic}\label{soundness-of-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Axioms (A5)--(A6) (paraphrase)}
Continuous propositional logic is sound for its truth assignments: provability from \(\Sigma\) implies truth in all models of \(\Sigma\), for arbitrary (also infinite) \(\Sigma\).
\end{sourcequote}

Every axiom (A1)--(A6) evaluates to \(0\), so \(\Sigma\vdash^{\mathrm{CL}}\varphi\) implies \(\Sigma\models^{\mathrm{CL}}\varphi\).

\textbf{Lemma} (\texttt{axiom\_\allowbreak{}eval\_\allowbreak{}zero}). Every instance of (A1)--(A6) evaluates to \(0\).

\emph{Proof.} (A1)--(A4) as in the Łukasiewicz case. For (A5) and (A6), with \(a=v(\varphi)\ge0\) we have \(a\dot-a/2=a/2\), so both \(\tfrac a2\dot-(a\dot-\tfrac a2)\) and \((a\dot-\tfrac a2)\dot-\tfrac a2\) are \(0\).

\textbf{Theorem} (\texttt{soundness}). If \(\Sigma\vdash^{\mathrm{CL}}\varphi\) then \(\Sigma\models^{\mathrm{CL}}\varphi\).

\emph{Proof.} Induction on the derivation exactly as for Łukasiewicz logic: modus ponens preserves value \(0\) since \(v(\psi)\le v(\varphi)+v(\psi\dot-\varphi)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropFormSoundness.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropFormSoundness.lean}}\\*\nopagebreak


\hypertarget{transfer-of-linear-inequalities-from-ordered-groups-to-the-reals}{%
\subsection{Transfer of linear inequalities from ordered groups to the reals}\label{transfer-of-linear-inequalities-from-ordered-groups-to-the-reals}}

Fourier--Motzkin elimination for finite systems of homogeneous integer-linear strict and non-strict inequalities: such a system with a solution in some linearly ordered abelian group also has a real solution.

\textbf{Definition.} A constraint in \(n\) variables is an integer vector \(c\) and a flag; it says \(0\le\sum_jc_jx_j\), or \(0<\sum_jc_jx_j\) if the flag is set. It makes sense in any ordered abelian group.

\textbf{Definition} (Fourier--Motzkin step). Given a list of constraints in \(n+1\) variables, keep those whose last coefficient is \(0\) (dropping that variable), and for every pair \(p\) with positive and \(q\) with negative last coefficient add the combination \((-q_{n})\,p+p_n\,q\), whose last coefficient is \(0\); it is strict if \(p\) or \(q\) is.

\textbf{Lemma} (\texttt{holds\_\allowbreak{}elim}). If \(x\) satisfies the system in an ordered abelian group, then the truncation of \(x\) satisfies the eliminated system.

\emph{Proof.} Positive integer multiples and sums of nonnegative (positive) elements are nonnegative (positive, if one summand is).

\textbf{Lemma} (\texttt{exists\_\allowbreak{}between\_\allowbreak{}lists}). Given finitely many real lower bounds \(l_p\) and upper bounds \(u_q\), each pair compatible (with strict inequality when either bound is strict), there is a real \(t\) between all of them, respecting strictness.

\emph{Proof.} Take \(t\) between the maximum of the lower bounds and the minimum of the upper bounds, using the midpoint when some inequality must be strict.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}real\_\allowbreak{}solution}, transfer). If a finite system of such constraints is solvable in a linearly ordered abelian group \(G\), it is solvable in \(\mathbb R\).

\emph{Proof.} Induction on the number of variables. With no variables each constraint is a statement about \(0\), which holds in \(G\) iff it holds in \(\mathbb R\). In the step, eliminate the last variable: the eliminated system holds at the truncated \(G\)-solution, so by induction it has a real solution \(y'\). Each constraint with positive last coefficient gives a lower bound for the last coordinate in terms of \(y'\), each with negative last coefficient an upper bound, and the eliminated combinations say precisely that every lower bound is below every upper bound. Choosing \(t\) in between gives a real solution \((y',t)\); constraints not involving the last variable already hold at \(y'\).

\textbf{Corollary} (\texttt{exists\_\allowbreak{}real\_\allowbreak{}solution\_\allowbreak{}fintype}). The same holds for variables indexed by any finite type.

\emph{Proof.} Number the finite index set as \(0,\dots,k-1\) and rewrite every constraint in these coordinates; a constraint holds at \(x\) exactly when its renumbered form holds at the renumbered vector. The theorem for \(k\) variables gives a real solution, and undoing the numbering gives a real solution of the original system.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LinearTransfer.lean}{ContinuousFOL/LukasiewiczAndContinuous/LinearTransfer.lean}}\\*\nopagebreak


\hypertarget{affine-functions-on-real-coordinate-space}{%
\subsection{Affine functions on real coordinate space}\label{affine-functions-on-real-coordinate-space}}

Affine maps \(x\mapsto c+\sum_i a_ix_i\) on \(\mathbb R^n\) as data (coefficients and constant), with their algebra and the fact that they respect affine combinations and are continuous. These are the pieces of the piecewise-linear functions used in the semantic iteration lemma.

\textbf{Definition} (\texttt{Affine\allowbreak{}Fn\ n}). An affine function is given by coefficients \(a\in\mathbb R^n\) and a constant \(c\); it evaluates to \(c+\sum_i a_ix_i\). Constants, coordinate projections, sums, scalar multiples, negatives and differences of affine functions are affine, with the expected values.

\textbf{Lemma.} For an affine \(a\), points \(x,y\) and \(t\in\mathbb R\): \(a(x+t(y-x))=a(x)+t(a(y)-a(x))\), and \(a((1-t)x+ty)=(1-t)a(x)+ta(y)\); more generally \(a(sx+ty)=sa(x)+ta(y)\) when \(s+t=1\). Every affine function is continuous.

\emph{Proof.} Expand the sum: the constant term is multiplied by \(s+t=1\) and the linear part is linear. Continuity holds because a finite sum of continuous coordinate functions plus a constant is continuous.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/AffineFn.lean}{ContinuousFOL/LukasiewiczAndContinuous/AffineFn.lean}}\\*\nopagebreak


\hypertarget{polyhedral-cells-in-the-unit-cube-and-bounded-ratios}{%
\subsection{Polyhedral cells in the unit cube and bounded ratios}\label{polyhedral-cells-in-the-unit-cube-and-bounded-ratios}}

Polyhedral cells (the unit cube cut by finitely many affine inequalities), their compactness and convexity, finiteness of their extreme points, attainment of affine maxima at extreme points, and the key estimate: if \(g\ge0\) and \(f\) vanishes wherever \(g\) does on a cell, then \(f\le Ng\) there for some integer \(N\).

\textbf{Definition.} The unit cube \([0,1]^n\); it is compact and convex, and it is described by the \(2n\) affine inequalities \(x_i-1\le0\), \(-x_i\le0\). A \emph{polyhedral cell} is the set of points of the cube satisfying finitely many further affine inequalities \(a(x)\le0\). Cells are closed, compact and convex subsets of the cube.

\textbf{Lemma} (\texttt{tight\allowbreak{}Set\_\allowbreak{}inj\allowbreak{}On\_\allowbreak{}extreme\allowbreak{}Points}, \texttt{finite\_\allowbreak{}extreme\allowbreak{}Points}). Distinct extreme points of a cell satisfy different sets of constraints with equality. Hence a cell has finitely many extreme points.

\emph{Proof.} Suppose two distinct extreme points \(x\neq y\) have the same tight constraints. Every constraint not tight at \(x\) or at \(y\) is strict there, so for small \(\varepsilon>0\) the points \(x\pm\varepsilon(y-x)\) still satisfy all constraints (tight ones stay tight by affinity, strict ones stay strict by continuity). Then \(x\) is the midpoint of two distinct points of the cell, contradicting extremality. Since there are finitely many sets of constraints, there are finitely many extreme points.

\textbf{Lemma} (\texttt{exists\_\allowbreak{}extreme\_\allowbreak{}is\allowbreak{}Max\allowbreak{}On}). On a nonempty cell every affine function attains its maximum at an extreme point.

\emph{Proof.} The cell is compact, so the maximum is attained; the set of maximizers is a nonempty compact face, and by the Krein--Milman theorem it has an extreme point, which is extreme in the whole cell.

\textbf{Lemma} (\texttt{affine\_\allowbreak{}ratio\_\allowbreak{}bound}). Let \(f,g\) be affine, \(g\ge0\) on a cell \(C\), and suppose \(f(x)=0\) whenever \(x\in C\) and \(g(x)=0\). Then there is \(N\in\mathbb N\) with \(f\le Ng\) on \(C\).

\emph{Proof.} If \(C\) is empty take \(N=0\). Otherwise let \(N\) be the maximum, over the finitely many extreme points \(x\) with \(g(x)>0\), of \(\lceil f(x)/g(x)\rceil\). Then \(f-Ng\le0\) at every extreme point (at those with \(g=0\) we have \(f=0\)). The affine function \(f-Ng\) attains its maximum on \(C\) at an extreme point, so it is \(\le0\) on all of \(C\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/PolyCell.lean}{ContinuousFOL/LukasiewiczAndContinuous/PolyCell.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.AffineFn
public import Mathlib.Analysis.Convex.Basic
public import Mathlib.Analysis.Convex.Extreme
public import Mathlib.Analysis.Convex.KreinMilman
public import Mathlib.Algebra.Order.Floor.Semiring
public import Mathlib.Data.Finset.Lattice.Fold
public import Mathlib.Data.Finset.Powerset
public import Mathlib.Topology.Order.Compact
public import Mathlib.Tactic.Linarith
public import Mathlib.Tactic.Ring

@[expose] public section

noncomputable section
open Classical
open Set

namespace ContinuousFOL

/-- The unit cube in `Fin n → ℝ`. -/
def unitCube (n : ℕ) : Set (Fin n → ℝ) :=
  {x | ∀ i, 0 ≤ x i ∧ x i ≤ 1}

lemma unitCube_eq_pi (n : ℕ) :
    unitCube n = Set.pi Set.univ fun _ => Icc (0 : ℝ) 1 := by
  ext x
  constructor
  · intro hx i hi
    exact mem_Icc.2 (hx i)
  · intro hx i
    exact mem_Icc.1 (hx i (mem_univ i))

lemma isCompact_unitCube (n : ℕ) : IsCompact (unitCube n) := by
  rw [unitCube_eq_pi]
  exact isCompact_univ_pi fun _ => isCompact_Icc

lemma convex_unitCube (n : ℕ) : Convex ℝ (unitCube n) := by
  rw [unitCube_eq_pi]
  exact convex_pi fun _ _ => convex_Icc 0 1

/-- Cube facets as affine inequalities `x i ≤ 1` and `-x i ≤ 0`. -/
def cubeConstraints (n : ℕ) : Finset (AffineFn n) :=
  Finset.univ.image (fun i => (AffineFn.proj i).sub (AffineFn.const 1)) ∪
    Finset.univ.image (fun i => (AffineFn.proj i).neg)

lemma cubeConstraints_le {n : ℕ} {x : Fin n → ℝ} :
    (∀ a ∈ cubeConstraints n, a.eval x ≤ 0) ↔ ∀ i, 0 ≤ x i ∧ x i ≤ 1 := by
  constructor
  · intro h i
    have hhi : ((AffineFn.proj i).sub (AffineFn.const 1)).eval x ≤ 0 := by
      apply h
      simp [cubeConstraints]
    have hlo : ((AffineFn.proj i).neg).eval x ≤ 0 := by
      apply h
      simp [cubeConstraints]
    simp [AffineFn.eval_sub, AffineFn.eval_proj, AffineFn.eval_const, AffineFn.eval_neg] at hhi hlo
    constructor <;> linarith
  · intro hx a ha
    simp only [cubeConstraints, Finset.mem_union, Finset.mem_image, Finset.mem_univ,
      true_and] at ha
    rcases ha with ⟨i, rfl⟩ | ⟨i, rfl⟩
    · have := hx i
      simp [AffineFn.eval_sub, AffineFn.eval_proj, AffineFn.eval_const]
      linarith
    · have := hx i
      simp [AffineFn.eval_neg, AffineFn.eval_proj]
      linarith

/-- A polyhedral cell: the unit cube cut by finitely many affine inequalities `a ≤ 0`. -/
structure PolyCell (n : ℕ) where
  ineq : Finset (AffineFn n)

namespace PolyCell

variable {n : ℕ}

def constraints (C : PolyCell n) : Finset (AffineFn n) :=
  C.ineq ∪ cubeConstraints n

def Mem (C : PolyCell n) (x : Fin n → ℝ) : Prop :=
  ∀ a ∈ C.constraints, a.eval x ≤ 0

def toSet (C : PolyCell n) : Set (Fin n → ℝ) :=
  {x | C.Mem x}

lemma mem_unitCube {C : PolyCell n} {x : Fin n → ℝ} (hx : x ∈ C.toSet) :
    x ∈ unitCube n :=
  (cubeConstraints_le (x := x)).1 fun a ha =>
    hx a (Finset.mem_union.2 (Or.inr ha))

lemma toSet_subset_unitCube (C : PolyCell n) : C.toSet ⊆ unitCube n :=
  fun _ hx => mem_unitCube hx

lemma isClosed_toSet (C : PolyCell n) : IsClosed C.toSet := by
  have hhalf (a : AffineFn n) : IsClosed {x : Fin n → ℝ | a.eval x ≤ 0} :=
    isClosed_le a.continuous continuous_const
  have : C.toSet = ⋂ a ∈ C.constraints, {x : Fin n → ℝ | a.eval x ≤ 0} := by
    ext x
    simp [toSet, Mem]
  rw [this]
  exact isClosed_biInter fun a _ => hhalf a

lemma isCompact_toSet (C : PolyCell n) : IsCompact C.toSet :=
  (isCompact_unitCube n).of_isClosed_subset C.isClosed_toSet C.toSet_subset_unitCube

lemma convex_toSet (C : PolyCell n) : Convex ℝ C.toSet := by
  intro x hx y hy a b ha hb hab f hf
  have hx' := hx f hf
  have hy' := hy f hf
  have : f.eval (a • x + b • y) = a * f.eval x + b * f.eval y :=
    AffineFn.eval_affineCombo f a b x y hab
  change f.eval (a • x + b • y) ≤ 0
  rw [this]
  nlinarith

/-- The inequalities tight at `x`. -/
def tightSet (C : PolyCell n) (x : Fin n → ℝ) : Finset (AffineFn n) :=
  C.constraints.filter (fun a => a.eval x = 0)

lemma tightSet_subset (C : PolyCell n) (x : Fin n → ℝ) :
    C.tightSet x ⊆ C.constraints :=
  Finset.filter_subset _ _

/-- Distinct extreme points have distinct tight constraint sets. -/
lemma tightSet_injOn_extremePoints (C : PolyCell n) :
    InjOn C.tightSet (C.toSet.extremePoints ℝ) := by
  intro x hxext y hyext htight
  have hx : x ∈ C.toSet := mem_of_mem_of_subset hxext extremePoints_subset
  have hy : y ∈ C.toSet := mem_of_mem_of_subset hyext extremePoints_subset
  by_contra hne
  let d : Fin n → ℝ := fun i => y i - x i
  have hd : d ≠ 0 := by
    intro hd0
    apply hne
    funext i
    have : y i - x i = 0 := congrFun hd0 i
    linarith
  have hline (t : ℝ) (a : AffineFn n) :
      a.eval (fun i => x i + t * d i) = a.eval x + t * (a.eval y - a.eval x) := by
    simpa [d] using AffineFn.eval_line a x y t
  have htight_iff : ∀ a ∈ C.constraints, a.eval x = 0 ↔ a.eval y = 0 := by
    intro a ha
    have : (a ∈ C.tightSet x) ↔ (a ∈ C.tightSet y) := by
      simp only [htight]
    simpa [tightSet, ha] using this
  let loose : Finset (AffineFn n) := C.constraints.filter (fun a => a.eval x < 0)
  -- Slack and a Lipschitz bound for the loose inequalities.
  have hex : ∃ ε : ℝ, 0 < ε ∧ ∀ t : ℝ, |t| < ε → (fun i => x i + t * d i) ∈ C.toSet := by
    by_cases hlo : loose.Nonempty
    · let slack := loose.inf' hlo (fun a => -(a.eval x))
      let M := loose.sup' hlo (fun a => |a.eval y - a.eval x|)
      have hslack : 0 < slack := by
        obtain ⟨a0, ha0, hseq⟩ :=
          Finset.exists_mem_eq_inf' (s := loose) hlo (fun a => -(a.eval x))
        have : a0.eval x < 0 := (Finset.mem_filter.mp ha0).2
        have : 0 < -(a0.eval x) := by linarith
        simp [slack, hseq, this]
      have hM0 : 0 ≤ M := by
        obtain ⟨a0, ha0⟩ := hlo
        exact le_trans (abs_nonneg _) (Finset.le_sup' (f := fun a => |a.eval y - a.eval x|) ha0)
      let ε : ℝ := min (1 / 2) (slack / (M + 1))
      have hεpos : 0 < ε := by
        have : 0 < slack / (M + 1) := div_pos hslack (by linarith)
        exact lt_min (by norm_num) this
      refine ⟨ε, hεpos, ?_⟩
      intro t ht f hf
      rw [hline]
      by_cases h0 : f.eval x = 0
      · have hy0 : f.eval y = 0 := (htight_iff f hf).1 h0
        simp [h0, hy0]
      · have hlt : f.eval x < 0 := lt_of_le_of_ne (hx f hf) h0
        have hfloose : f ∈ loose := Finset.mem_filter.2 ⟨hf, hlt⟩
        have hslack_le : slack ≤ -(f.eval x) :=
          Finset.inf'_le (fun a => -(a.eval x)) hfloose
        have habs : |f.eval y - f.eval x| ≤ M :=
          Finset.le_sup' (f := fun a => |a.eval y - a.eval x|) hfloose
        have hden : 0 < M + 1 := by linarith
        have ht' : |t| < slack / (M + 1) :=
          lt_of_lt_of_le ht (min_le_right _ _)
        have htM : |t| * (M + 1) < slack := by
          rwa [lt_div_iff₀ hden] at ht'
        have hbound : |t| * |f.eval y - f.eval x| < slack := by
          nlinarith [abs_nonneg t, habs]
        have : f.eval x + t * (f.eval y - f.eval x) ≤
            f.eval x + |t * (f.eval y - f.eval x)| := by
          linarith [le_abs_self (t * (f.eval y - f.eval x))]
        have : |t * (f.eval y - f.eval x)| = |t| * |f.eval y - f.eval x| :=
          abs_mul t _
        linarith
    · refine ⟨(1 / 2 : ℝ), by norm_num, ?_⟩
      intro t ht f hf
      rw [hline]
      have h0 : f.eval x = 0 := by
        have hle : f.eval x ≤ 0 := hx f hf
        have hnlt : ¬ f.eval x < 0 := by
          intro hlt
          exact hlo ⟨f, Finset.mem_filter.2 ⟨hf, hlt⟩⟩
        exact le_antisymm hle (le_of_not_gt hnlt)
      have hy0 : f.eval y = 0 := (htight_iff f hf).1 h0
      simp [h0, hy0]
  obtain ⟨ε, hεpos, hseg⟩ := hex
  let t0 : ℝ := ε / 2
  have ht0 : 0 < t0 := half_pos hεpos
  have ht0lt : |t0| < ε := by
    have ht0lt' : t0 < ε := by dsimp [t0]; linarith
    simpa [abs_of_pos ht0] using ht0lt'
  let p : Fin n → ℝ := fun i => x i + (-t0) * d i
  let q : Fin n → ℝ := fun i => x i + t0 * d i
  have hp : p ∈ C.toSet := by
    have : |(-t0)| < ε := by simpa [abs_neg] using ht0lt
    exact hseg (-t0) this
  have hq : q ∈ C.toSet := hseg t0 ht0lt
  have hxmid : x ∈ openSegment ℝ p q := by
    refine ⟨(1 / 2 : ℝ), (1 / 2 : ℝ), by norm_num, by norm_num, by norm_num, ?_⟩
    funext i
    change (1 / 2) * p i + (1 / 2) * q i = x i
    dsimp [p, q]
    ring
  have hpx : p ≠ x := by
    intro hpq
    have hzero : ∀ i, (-t0) * d i = 0 := by
      intro i
      have := congrFun hpq i
      dsimp [p] at this
      linarith
    have : d = 0 := by
      funext i
      have hi := hzero i
      have : t0 * d i = 0 := by linarith
      exact (mul_eq_zero.mp this).resolve_left (ne_of_gt ht0)
    exact hd this
  have hxleft := (mem_extremePoints_iff_left.mp hxext).2 p hp q hq hxmid
  exact hpx hxleft

lemma finite_extremePoints (C : PolyCell n) :
    (C.toSet.extremePoints ℝ).Finite := by
  refine Finite.of_injOn (f := C.tightSet)
    (t := (C.constraints.powerset : Set (Finset (AffineFn n))))
    ?_ (tightSet_injOn_extremePoints C) C.constraints.powerset.finite_toSet
  intro x hx
  exact Finset.mem_powerset.mpr (tightSet_subset C x)

/-- The maximizer of an affine function on a nonempty cell may be taken extreme. -/
lemma exists_extreme_isMaxOn (C : PolyCell n) (hC : C.toSet.Nonempty) (a : AffineFn n) :
    ∃ x ∈ C.toSet.extremePoints ℝ, IsMaxOn a.eval C.toSet x := by
  obtain ⟨y, hy, hymax⟩ :=
    C.isCompact_toSet.exists_isMaxOn hC a.continuous.continuousOn
  let M : Set (Fin n → ℝ) := {z ∈ C.toSet | a.eval z = a.eval y}
  have hMsub : M ⊆ C.toSet := fun _ hz => hz.1
  have hMcl : IsClosed M := by
    have : M = C.toSet ∩ a.eval ⁻¹' {a.eval y} := by
      ext z
      simp [M]
    rw [this]
    exact C.isClosed_toSet.inter (isClosed_singleton.preimage a.continuous)
  have hMcp : IsCompact M := C.isCompact_toSet.of_isClosed_subset hMcl hMsub
  have hMne : M.Nonempty := ⟨y, hy, rfl⟩
  have hMconv : Convex ℝ M := by
    intro p hp q hq s t hs ht hst
    refine ⟨C.convex_toSet hp.1 hq.1 hs ht hst, ?_⟩
    have heval := AffineFn.eval_affineCombo a s t p q hst
    change a.eval (s • p + t • q) = a.eval y
    rw [heval, hp.2, hq.2]
    calc
      s * a.eval y + t * a.eval y = (s + t) * a.eval y := by ring
      _ = a.eval y := by rw [hst, one_mul]
  obtain ⟨z, hzMext⟩ := hMcp.extremePoints_nonempty hMne
  have hzM : z ∈ M := extremePoints_subset hzMext
  have hface : IsExtreme ℝ C.toSet M := by
    refine ⟨hMsub, ?_⟩
    intro p hpC q hqC z' hz'M hzseg
    have hz'Max : a.eval z' = a.eval y := hz'M.2
    obtain ⟨s, t, hs, ht, hst, rfl⟩ := hzseg
    have heval := AffineFn.eval_affineCombo a s t p q hst
    have hpmax : a.eval p ≤ a.eval y := hymax hpC
    have hqmax : a.eval q ≤ a.eval y := hymax hqC
    have heqp : a.eval p = a.eval y := by
      apply le_antisymm hpmax
      by_contra hne
      have hlt : a.eval p < a.eval y := not_le.mp hne
      have : s * a.eval p + t * a.eval q < s * a.eval y + t * a.eval y := by
        nlinarith
      have : s * a.eval y + t * a.eval y = a.eval y := by
        calc
          s * a.eval y + t * a.eval y = (s + t) * a.eval y := by ring
          _ = a.eval y := by rw [hst, one_mul]
      linarith [heval, hz'Max]
    exact ⟨hpC, heqp⟩
  have hzext : z ∈ C.toSet.extremePoints ℝ :=
    hface.extremePoints_subset_extremePoints hzMext
  refine ⟨z, hzext, fun w hw => ?_⟩
  calc
    a.eval w ≤ a.eval y := hymax hw
    _ = a.eval z := hzM.2.symm

/-- If two affine maps vanish together on a polyhedral cell, and the
denominator is nonnegative there, their ratio is bounded. -/
lemma affine_ratio_bound (C : PolyCell n) (f g : AffineFn n)
    (hg0 : ∀ x ∈ C.toSet, 0 ≤ g.eval x)
    (hvan : ∀ x ∈ C.toSet, g.eval x = 0 → f.eval x = 0) :
    ∃ N : ℕ, ∀ x ∈ C.toSet, f.eval x ≤ (N : ℝ) * g.eval x := by
  rcases eq_empty_or_nonempty C.toSet with hempty | hne
  · exact ⟨0, fun x hx => by simp [hempty] at hx⟩
  have hfin := C.finite_extremePoints
  let V := hfin.toFinset
  let N : ℕ := V.sup fun x => if g.eval x = 0 then 0 else Nat.ceil (f.eval x / g.eval x)
  have hNvert : ∀ x ∈ V, f.eval x ≤ (N : ℝ) * g.eval x := by
    intro x hx
    have hxC : x ∈ C.toSet := extremePoints_subset (hfin.mem_toFinset.mp hx)
    by_cases hg : g.eval x = 0
    · have hf := hvan x hxC hg
      simp [hf, hg]
    · have hgpos : 0 < g.eval x := lt_of_le_of_ne (hg0 x hxC) (Ne.symm hg)
      have hle :
          (if g.eval x = 0 then 0 else Nat.ceil (f.eval x / g.eval x)) ≤ N :=
        Finset.le_sup (f := fun y =>
          if g.eval y = 0 then 0 else Nat.ceil (f.eval y / g.eval y)) hx
      have hle' : (Nat.ceil (f.eval x / g.eval x) : ℕ) ≤ N := by simpa [hg] using hle
      have hceil : f.eval x / g.eval x ≤ (Nat.ceil (f.eval x / g.eval x) : ℝ) :=
        Nat.le_ceil _
      have : f.eval x / g.eval x ≤ (N : ℝ) :=
        le_trans hceil (by exact_mod_cast hle')
      have := mul_le_mul_of_nonneg_right this (le_of_lt hgpos)
      rwa [div_mul_cancel₀ _ hg] at this
  refine ⟨N, ?_⟩
  intro z hz
  let hfn : AffineFn n := f.sub (g.smul (N : ℝ))
  obtain ⟨x, hxext, hmax⟩ := C.exists_extreme_isMaxOn hne hfn
  have hxV : x ∈ V := hfin.mem_toFinset.mpr hxext
  have hveq : hfn.eval x = f.eval x - (N : ℝ) * g.eval x := by
    simp [hfn, AffineFn.eval_sub, AffineFn.eval_smul]
  have hleq : hfn.eval x ≤ 0 := by
    have := hNvert x hxV
    linarith
  have hzeq : hfn.eval z = f.eval z - (N : ℝ) * g.eval z := by
    simp [hfn, AffineFn.eval_sub, AffineFn.eval_smul]
  have : hfn.eval z ≤ hfn.eval x := hmax hz
  linarith

end PolyCell

end ContinuousFOL
\end{lstlisting}

\hypertarget{piecewise-linear-functions-on-the-cube}{%
\subsection{Piecewise-linear functions on the cube}\label{piecewise-linear-functions-on-the-cube}}

A function on \([0,1]^n\) is piecewise linear if finitely many polyhedral cells cover the cube with an affine formula on each. Such functions are closed under constants, projections, \(1-f\), scalar multiples and truncated subtraction, and they satisfy the uniform bound \(f\le Ng\) used for semantic iteration.

\textbf{Definition.} Cells can be intersected, cut by one more inequality \(a\le0\), or cut to the hyperplane \(a=0\); the whole cube is a cell. An \emph{affine chart} is a cell with an affine function on it. A function \(f\) is \emph{piecewise linear} (\texttt{Has\allowbreak{}PL\ f}) if there is a finite list of charts whose cells cover \([0,1]^n\) and on each of which \(f\) agrees with the chart's affine function.

\textbf{Lemma.} Constants and coordinate projections are piecewise linear (one chart, the cube). If \(f\) is piecewise linear so are \(1-f\) and \(cf\).

\emph{Proof.} A constant or a coordinate is an affine function on the whole cube, so a single chart suffices. If charts \((C_i,a_i)\) witness \(f\), the same cells with the affine functions \(1-a_i\), respectively \(ca_i\), witness \(1-f\) and \(cf\), because affine functions are closed under these operations.

\textbf{Lemma} (\texttt{Has\allowbreak{}PL.\allowbreak{}pair}, common refinement). For piecewise-linear \(f,g\) there is one finite cover by cells on each of which both \(f\) and \(g\) are affine.

\emph{Proof.} Let \((C_i,a_i)\) witness \(f\) and \((D_j,b_j)\) witness \(g\). The cells \(C_i\cap D_j\) cover the cube, since every point lies in some \(C_i\) and some \(D_j\). On \(C_i\cap D_j\), \(f=a_i\) and \(g=b_j\) are both affine.

\textbf{Lemma} (\texttt{has\allowbreak{}PL\_\allowbreak{}tsub}). If \(f,g\) are piecewise linear, so is \(x\mapsto f(x)\dot-g(x)\).

\emph{Proof.} On a common refinement cell where \(f=a\) and \(g=b\) are affine, split the cell by the inequality \(a-b\le0\): on that part \(f\dot-g=0\), and on the part cut by \(b-a\le0\) it equals \(a-b\). The two parts cover the cell.

\textbf{Lemma} (\texttt{semantic\_\allowbreak{}iteration\_\allowbreak{}cube}). Let \(h_1,\dots,h_k,f,g\) be piecewise linear on \([0,1]^n\) with \(g\ge0\), and suppose that \(f(x)=0\) at every point of the cube where all \(h_j\) and \(g\) vanish. Then there is \(N\) with \(f(x)\le Ng(x)\) at every point where all \(h_j\) vanish.

\emph{Proof.} Refine to finitely many cells on which \(f\), \(g\) and every \(h_j\) are affine, and on each cell cut down to the set where all \(h_j\) vanish (again a cell, by equalizing). On each such cell the hypotheses of the bounded-ratio lemma hold, giving an \(N\) per cell; since the bound \(f\le Ng\) is monotone in \(N\), the maximum of these finitely many \(N\) works everywhere.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/HasPL.lean}{ContinuousFOL/LukasiewiczAndContinuous/HasPL.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.PolyCell
public import ContinuousFOL.Introduction.TsubR
public import Mathlib.Data.List.Basic
public import Mathlib.Data.List.ProdSigma
public import Mathlib.Tactic.Linarith

@[expose] public section

noncomputable section
open Classical
open Set

namespace ContinuousFOL

namespace PolyCell

variable {n : ℕ}

def inter (C D : PolyCell n) : PolyCell n :=
  ⟨C.ineq ∪ D.ineq⟩

lemma mem_inter {C D : PolyCell n} {x : Fin n → ℝ} :
    x ∈ (C.inter D).toSet ↔ x ∈ C.toSet ∧ x ∈ D.toSet := by
  constructor
  · intro hx
    constructor
    · intro a ha
      apply hx
      simp only [inter, constraints, Finset.mem_union]
      rcases Finset.mem_union.1 ha with hI | hC
      · exact Or.inl (Or.inl hI)
      · exact Or.inr hC
    · intro a ha
      apply hx
      simp only [inter, constraints, Finset.mem_union]
      rcases Finset.mem_union.1 ha with hI | hC
      · exact Or.inl (Or.inr hI)
      · exact Or.inr hC
  · intro ⟨hC, hD⟩ a ha
    simp only [inter, constraints, Finset.mem_union] at ha
    rcases ha with hCD | hcube
    · rcases hCD with hCi | hDi
      · exact hC a (Finset.mem_union.2 (Or.inl hCi))
      · exact hD a (Finset.mem_union.2 (Or.inl hDi))
    · exact hC a (Finset.mem_union.2 (Or.inr hcube))

def restrict (C : PolyCell n) (a : AffineFn n) : PolyCell n :=
  ⟨C.ineq ∪ {a}⟩

lemma mem_restrict {C : PolyCell n} {a : AffineFn n} {x : Fin n → ℝ} :
    x ∈ (C.restrict a).toSet ↔ x ∈ C.toSet ∧ a.eval x ≤ 0 := by
  constructor
  · intro hx
    constructor
    · intro f hf
      apply hx
      simp only [restrict, constraints, Finset.mem_union, Finset.mem_singleton]
      rcases Finset.mem_union.1 hf with hI | hC
      · exact Or.inl (Or.inl hI)
      · exact Or.inr hC
    · apply hx
      simp [restrict, constraints]
  · intro ⟨hC, ha⟩ f hf
    simp only [restrict, constraints, Finset.mem_union, Finset.mem_singleton] at hf
    rcases hf with (hI | hEq) | hcube
    · exact hC f (Finset.mem_union.2 (Or.inl hI))
    · simpa [hEq] using ha
    · exact hC f (Finset.mem_union.2 (Or.inr hcube))

def equalize (C : PolyCell n) (a : AffineFn n) : PolyCell n :=
  (C.restrict a).restrict a.neg

lemma mem_equalize {C : PolyCell n} {a : AffineFn n} {x : Fin n → ℝ} :
    x ∈ (C.equalize a).toSet ↔ x ∈ C.toSet ∧ a.eval x = 0 := by
  simp only [equalize, mem_restrict, AffineFn.eval_neg]
  constructor
  · intro ⟨⟨hC, hle⟩, hneg⟩
    exact ⟨hC, le_antisymm hle (by linarith)⟩
  · intro ⟨hC, heq⟩
    simp [hC, heq]

def cube (n : ℕ) : PolyCell n :=
  ⟨∅⟩

lemma mem_cube {x : Fin n → ℝ} : x ∈ (cube n).toSet ↔ x ∈ unitCube n := by
  constructor
  · intro hx
    exact PolyCell.mem_unitCube hx
  · intro hx a ha
    have hle : ∀ a ∈ cubeConstraints n, a.eval x ≤ 0 := (cubeConstraints_le).2 hx
    simp only [cube, constraints, Finset.empty_union] at ha
    exact hle a ha

end PolyCell

variable {n : ℕ}

/-- An affine expression together with the polyhedral cell on which it is valid. -/
structure AffineChart (n : ℕ) where
  cell : PolyCell n
  fn : AffineFn n

def AffineChart.Represents (ch : AffineChart n) (f : (Fin n → ℝ) → ℝ) : Prop :=
  ∀ x ∈ ch.cell.toSet, f x = ch.fn.eval x

/-- `f` is piecewise affine on a finite polyhedral cover of the unit cube. -/
def HasPL {n : ℕ} (f : (Fin n → ℝ) → ℝ) : Prop :=
  ∃ charts : List (AffineChart n),
    (∀ x ∈ unitCube n, ∃ ch ∈ charts, x ∈ ch.cell.toSet) ∧
    (∀ ch ∈ charts, ch.Represents f)

lemma hasPL_const {n : ℕ} (c : ℝ) : HasPL (fun _ : Fin n → ℝ => c) := by
  refine ⟨[{ cell := PolyCell.cube n, fn := AffineFn.const c }], ?_, ?_⟩
  · intro x hx
    refine ⟨_, List.mem_singleton.2 rfl, ?_⟩
    exact (PolyCell.mem_cube).2 hx
  · intro ch hch x hx
    simp only [List.mem_singleton] at hch
    subst hch
    simp [AffineFn.eval_const]

lemma hasPL_proj {n : ℕ} (i : Fin n) : HasPL (fun x : Fin n → ℝ => x i) := by
  refine ⟨[{ cell := PolyCell.cube n, fn := AffineFn.proj i }], ?_, ?_⟩
  · intro x hx
    refine ⟨_, List.mem_singleton.2 rfl, ?_⟩
    exact (PolyCell.mem_cube).2 hx
  · intro ch hch x hx
    simp only [List.mem_singleton] at hch
    subst hch
    simp [AffineFn.eval_proj]

lemma hasPL_neg {n : ℕ} {f : (Fin n → ℝ) → ℝ} (hf : HasPL f) :
    HasPL (fun x => 1 - f x) := by
  obtain ⟨charts, hcov, hrep⟩ := hf
  refine ⟨charts.map (fun ch => ⟨ch.cell, (AffineFn.const 1).sub ch.fn⟩), ?_, ?_⟩
  · intro x hx
    obtain ⟨ch, hch, hxch⟩ := hcov x hx
    exact ⟨⟨ch.cell, (AffineFn.const 1).sub ch.fn⟩, List.mem_map.2 ⟨ch, hch, rfl⟩, hxch⟩
  · intro ch' hch' x hx
    obtain ⟨ch, hch, rfl⟩ := List.mem_map.1 hch'
    have := hrep ch hch x hx
    simp [AffineFn.eval_sub, AffineFn.eval_const, this]

lemma hasPL_smul {n : ℕ} {f : (Fin n → ℝ) → ℝ} (c : ℝ) (hf : HasPL f) :
    HasPL (fun x => c * f x) := by
  obtain ⟨charts, hcov, hrep⟩ := hf
  refine ⟨charts.map (fun ch => ⟨ch.cell, ch.fn.smul c⟩), ?_, ?_⟩
  · intro x hx
    obtain ⟨ch, hch, hxch⟩ := hcov x hx
    exact ⟨⟨ch.cell, ch.fn.smul c⟩, List.mem_map.2 ⟨ch, hch, rfl⟩, hxch⟩
  · intro ch' hch' x hx
    obtain ⟨ch, hch, rfl⟩ := List.mem_map.1 hch'
    have := hrep ch hch x hx
    simp [AffineFn.eval_smul, this]

/-- Common refinement of two piecewise-linear covers. -/
lemma HasPL.pair {n : ℕ} {f g : (Fin n → ℝ) → ℝ} (hf : HasPL f) (hg : HasPL g) :
    ∃ charts : List (PolyCell n × AffineFn n × AffineFn n),
      (∀ x ∈ unitCube n, ∃ ch ∈ charts, x ∈ ch.1.toSet) ∧
      (∀ ch ∈ charts, (∀ x ∈ ch.1.toSet, f x = ch.2.1.eval x) ∧
        ∀ x ∈ ch.1.toSet, g x = ch.2.2.eval x) := by
  obtain ⟨cf, hcovf, hrepf⟩ := hf
  obtain ⟨cg, hcovg, hrepg⟩ := hg
  refine ⟨cf ×ˢ cg |>.map (fun p => (p.1.cell.inter p.2.cell, p.1.fn, p.2.fn)), ?_, ?_⟩
  · intro x hx
    obtain ⟨chf, hcf, hxf⟩ := hcovf x hx
    obtain ⟨chg, hcg, hxg⟩ := hcovg x hx
    refine ⟨(chf.cell.inter chg.cell, chf.fn, chg.fn), ?_, ?_⟩
    · exact List.mem_map.2 ⟨(chf, chg), List.mem_product.2 ⟨hcf, hcg⟩, rfl⟩
    · exact (PolyCell.mem_inter).2 ⟨hxf, hxg⟩
  · intro ch hch
    obtain ⟨p, hp, rfl⟩ := List.mem_map.1 hch
    obtain ⟨hp1, hp2⟩ := List.mem_product.1 hp
    constructor
    · intro x hx
      have hx' := (PolyCell.mem_inter).1 hx
      exact hrepf p.1 hp1 x hx'.1
    · intro x hx
      have hx' := (PolyCell.mem_inter).1 hx
      exact hrepg p.2 hp2 x hx'.2

lemma hasPL_tsub {n : ℕ} {f g : (Fin n → ℝ) → ℝ} (hf : HasPL f) (hg : HasPL g) :
    HasPL (fun x => f x ∸ g x) := by
  obtain ⟨charts, hcov, hrep⟩ := HasPL.pair hf hg
  let split : List (AffineChart n) :=
    charts.flatMap fun ch =>
      [⟨ch.1.restrict (ch.2.1.sub ch.2.2), AffineFn.const 0⟩,
        ⟨ch.1.restrict (ch.2.2.sub ch.2.1), ch.2.1.sub ch.2.2⟩]
  refine ⟨split, ?_, ?_⟩
  · intro x hx
    obtain ⟨ch, hch, hxch⟩ := hcov x hx
    have hfg : (ch.2.1.sub ch.2.2).eval x ≤ 0 ∨ (ch.2.2.sub ch.2.1).eval x ≤ 0 := by
      rw [AffineFn.eval_sub, AffineFn.eval_sub]
      cases le_total (ch.2.1.eval x) (ch.2.2.eval x) with
      | inl h => exact Or.inl (sub_nonpos_of_le h)
      | inr h => exact Or.inr (sub_nonpos_of_le h)
    rcases hfg with hle | hle
    · refine ⟨⟨ch.1.restrict (ch.2.1.sub ch.2.2), AffineFn.const 0⟩, ?_, ?_⟩
      · exact List.mem_flatMap.2 ⟨ch, hch, by simp⟩
      · exact (PolyCell.mem_restrict).2 ⟨hxch, hle⟩
    · refine ⟨⟨ch.1.restrict (ch.2.2.sub ch.2.1), ch.2.1.sub ch.2.2⟩, ?_, ?_⟩
      · exact List.mem_flatMap.2 ⟨ch, hch, by simp⟩
      · exact (PolyCell.mem_restrict).2 ⟨hxch, hle⟩
  · intro ch' hch' x hx
    simp only [split, List.mem_flatMap] at hch'
    obtain ⟨ch, hch, hmem⟩ := hch'
    have hmem' : ch' = ⟨ch.1.restrict (ch.2.1.sub ch.2.2), AffineFn.const 0⟩ ∨
        ch' = ⟨ch.1.restrict (ch.2.2.sub ch.2.1), ch.2.1.sub ch.2.2⟩ := by
      simpa [List.mem_cons, List.mem_singleton] using hmem
    rcases hmem' with rfl | rfl
    · 
      have hx' := (PolyCell.mem_restrict).1 hx
      have hfval := (hrep ch hch).1 x hx'.1
      have hgval := (hrep ch hch).2 x hx'.1
      have hle : f x - g x ≤ 0 := by
        have := hx'.2
        simp [AffineFn.eval_sub] at this
        linarith
      have : f x ∸ g x = 0 := (tsubR.eq_zero_iff _ _).2 (by linarith)
      simpa [AffineFn.eval_const] using this
    · 
      have hx' := (PolyCell.mem_restrict).1 hx
      have hfval := (hrep ch hch).1 x hx'.1
      have hgval := (hrep ch hch).2 x hx'.1
      have hle : g x - f x ≤ 0 := by
        have := hx'.2
        simp [AffineFn.eval_sub] at this
        linarith
      have hfg : f x ∸ g x = f x - g x := by
        rw [tsubR.def_eq, max_eq_left (by linarith)]
      calc
        f x ∸ g x = f x - g x := hfg
        _ = ch.2.1.eval x - ch.2.2.eval x := by rw [hfval, hgval]
        _ = (ch.2.1.sub ch.2.2).eval x := (AffineFn.eval_sub _ _ x).symm

lemma mem_equalize_foldl {n : ℕ} (C : PolyCell n) (as : List (AffineFn n)) (x : Fin n → ℝ) :
    x ∈ (as.foldl PolyCell.equalize C).toSet ↔
      x ∈ C.toSet ∧ ∀ a ∈ as, a.eval x = 0 := by
  induction as generalizing C with
  | nil => simp
  | cons a tl ih =>
    simp [List.foldl_cons, ih, PolyCell.mem_equalize, and_assoc]

lemma exists_nat_forall_list {α : Type*} (l : List α) (P : ℕ → α → Prop)
    (h : ∀ a ∈ l, ∃ N, P N a)
    (hmono : ∀ {N N' : ℕ} {a}, a ∈ l → N ≤ N' → P N a → P N' a) :
    ∃ N, ∀ a ∈ l, P N a := by
  induction l with
  | nil => exact ⟨0, by simp⟩
  | cons a tl ih =>
    obtain ⟨Na, hNa⟩ := h a (by simp)
    obtain ⟨Ntl, hNtl⟩ := ih (fun b hb => h b (by simp [hb]))
      (fun hb hle hP => hmono (by simp [hb]) hle hP)
    refine ⟨max Na Ntl, ?_⟩
    intro b hb
    simp only [List.mem_cons] at hb
    rcases hb with rfl | hb
    · exact hmono (by simp) (le_max_left Na Ntl) hNa
    · exact hmono (by simp [hb]) (le_max_right Na Ntl) (hNtl b hb)

/-- Refine two piecewise-linear functions together with a list of constraints. -/
lemma refine_with_hyps {n : ℕ} (hyps : List ((Fin n → ℝ) → ℝ))
    {f g : (Fin n → ℝ) → ℝ} (hhyps : ∀ h ∈ hyps, HasPL h)
    (hf : HasPL f) (hg : HasPL g) :
    ∃ charts : List (PolyCell n × AffineFn n × AffineFn n × List (AffineFn n)),
      (∀ x ∈ unitCube n, ∃ ch ∈ charts, x ∈ ch.1.toSet) ∧
      (∀ ch ∈ charts, ch.2.2.2.length = hyps.length) ∧
      (∀ ch ∈ charts, ∀ x ∈ ch.1.toSet, f x = ch.2.1.eval x ∧ g x = ch.2.2.1.eval x) ∧
      (∀ ch ∈ charts, ∀ (i : ℕ) (a : (Fin n → ℝ) → ℝ),
        hyps[i]? = some a → ∀ x ∈ ch.1.toSet,
          a x = ((ch.2.2.2[i]?).getD (AffineFn.const 0)).eval x) := by
  induction hyps with
  | nil =>
    obtain ⟨charts, hcov, hrep⟩ := HasPL.pair hf hg
    refine ⟨charts.map (fun ch => (ch.1, ch.2.1, ch.2.2, [])), ?_, ?_, ?_, ?_⟩
    · intro x hx
      obtain ⟨ch, hch, hxch⟩ := hcov x hx
      exact ⟨(ch.1, ch.2.1, ch.2.2, []), List.mem_map.2 ⟨ch, hch, rfl⟩, hxch⟩
    · intro ch hch
      obtain ⟨_, _, rfl⟩ := List.mem_map.1 hch
      rfl
    · intro ch hch x hx
      obtain ⟨ch0, hch0, rfl⟩ := List.mem_map.1 hch
      exact ⟨(hrep ch0 hch0).1 x hx, (hrep ch0 hch0).2 x hx⟩
    · intro ch _ i a hsome
      simp at hsome
  | cons h tl ih =>
    have ih' := ih (fun k hk => hhyps k (List.mem_cons.2 (Or.inr hk)))
    obtain ⟨ch0, hcov0, hlen0, hfg0, hhy0⟩ := ih'
    have hh : HasPL h := hhyps h (List.mem_cons.2 (Or.inl rfl))
    obtain ⟨chh, hcovh, hreph⟩ := hh
    let charts : List (PolyCell n × AffineFn n × AffineFn n × List (AffineFn n)) :=
      (ch0 ×ˢ chh).map fun p =>
        (p.1.1.inter p.2.cell, p.1.2.1, p.1.2.2.1, p.2.fn :: p.1.2.2.2)
    refine ⟨charts, ?_, ?_, ?_, ?_⟩
    · intro x hx
      obtain ⟨c0, hc0, hx0⟩ := hcov0 x hx
      obtain ⟨ch, hch, hxh⟩ := hcovh x hx
      refine ⟨(c0.1.inter ch.cell, c0.2.1, c0.2.2.1, ch.fn :: c0.2.2.2), ?_, ?_⟩
      · exact List.mem_map.2 ⟨(c0, ch), List.mem_product.2 ⟨hc0, hch⟩, rfl⟩
      · exact (PolyCell.mem_inter).2 ⟨hx0, hxh⟩
    · intro ch hch
      obtain ⟨p, hp, rfl⟩ := List.mem_map.1 hch
      simp [hlen0 p.1 (List.mem_product.1 hp).1]
    · intro ch hch x hx
      obtain ⟨p, hp, rfl⟩ := List.mem_map.1 hch
      have hx' := (PolyCell.mem_inter).1 hx
      exact hfg0 p.1 (List.mem_product.1 hp).1 x hx'.1
    · intro ch hch i a hsome x hx
      obtain ⟨p, hp, rfl⟩ := List.mem_map.1 hch
      have hx' := (PolyCell.mem_inter).1 hx
      have hp0 := (List.mem_product.1 hp).1
      have hph := (List.mem_product.1 hp).2
      cases i with
      | zero =>
        cases hsome
        simpa using (hreph p.2 hph x hx'.2)
      | succ j =>
        exact hhy0 p.1 hp0 j a hsome x hx'.1

/-- If `f` and `g` are piecewise linear on the cube, `g` is nonnegative, and
`f` vanishes whenever `g` and a finite list of piecewise-linear constraints do,
then `f ≤ N g` on the constraint set for some uniform `N`. -/
lemma semantic_iteration_cube {n : ℕ}
    (hyps : List ((Fin n → ℝ) → ℝ)) (f g : (Fin n → ℝ) → ℝ)
    (hhyps : ∀ h ∈ hyps, HasPL h) (hf : HasPL f) (hg : HasPL g)
    (hg0 : ∀ x ∈ unitCube n, 0 ≤ g x)
    (hvan : ∀ x ∈ unitCube n, (∀ h ∈ hyps, h x = 0) → g x = 0 → f x = 0) :
    ∃ N : ℕ, ∀ x ∈ unitCube n, (∀ h ∈ hyps, h x = 0) → f x ≤ (N : ℝ) * g x := by
  obtain ⟨charts, hcov, hlen, hfg, hhy⟩ := refine_with_hyps hyps hhyps hf hg
  let cell' (ch : PolyCell n × AffineFn n × AffineFn n × List (AffineFn n)) : PolyCell n :=
    ch.2.2.2.foldl PolyCell.equalize ch.1
  have hbound : ∀ ch ∈ charts,
      ∃ N : ℕ, ∀ x ∈ (cell' ch).toSet, ch.2.1.eval x ≤ (N : ℝ) * ch.2.2.1.eval x := by
    intro ch hch
    refine PolyCell.affine_ratio_bound (cell' ch) ch.2.1 ch.2.2.1 ?_ ?_
    · intro x hx
      have hxC := (mem_equalize_foldl ch.1 ch.2.2.2 x).1 hx |>.1
      have hxU := PolyCell.mem_unitCube hxC
      have := (hfg ch hch x hxC).2
      rw [← this]
      exact hg0 x hxU
    · intro x hx hg0x
      have hxall := (mem_equalize_foldl ch.1 ch.2.2.2 x).1 hx
      have hxC := hxall.1
      have hxU := PolyCell.mem_unitCube hxC
      have hhyps0 : ∀ h ∈ hyps, h x = 0 := by
        intro h hh
        obtain ⟨i, hi, rfl⟩ := List.mem_iff_getElem.1 hh
        have hsome : hyps[i]? = some (hyps[i]) := List.getElem?_eq_getElem hi
        have heq := hhy ch hch i (hyps[i]) hsome x hxC
        have hlen' := hlen ch hch
        have hidx : i < ch.2.2.2.length := by omega
        have hget : (ch.2.2.2[i]?).getD (AffineFn.const 0) = ch.2.2.2[i] := by
          simp [List.getElem?_eq_getElem hidx]
        have haff : (ch.2.2.2[i]).eval x = 0 :=
          hxall.2 _ (List.getElem_mem hidx)
        simpa [heq, hget] using haff
      have hfval := (hfg ch hch x hxC).1
      have hgval := (hfg ch hch x hxC).2
      have : g x = 0 := by simpa [hgval] using hg0x
      have := hvan x hxU hhyps0 this
      simpa [hfval] using this
  obtain ⟨N, hN⟩ := exists_nat_forall_list charts
    (fun N ch => ∀ x ∈ (cell' ch).toSet, ch.2.1.eval x ≤ (N : ℝ) * ch.2.2.1.eval x)
    hbound
    (fun {N N' ch} hch hle hNx x hx => by
      have := hNx x hx
      have hxC := (mem_equalize_foldl ch.1 ch.2.2.2 x).1 hx |>.1
      have hxU := PolyCell.mem_unitCube hxC
      have hgval := (hfg ch hch x hxC).2
      have hgnonneg : 0 ≤ ch.2.2.1.eval x := by
        rw [← hgval]
        exact hg0 x hxU
      have hcast : (N : ℝ) ≤ (N' : ℝ) := Nat.cast_le.mpr hle
      nlinarith [hcast])
  refine ⟨N, ?_⟩
  intro x hx hhyps0
  obtain ⟨ch, hch, hxch⟩ := hcov x hx
  have hxcell' : x ∈ (cell' ch).toSet := by
    refine (mem_equalize_foldl ch.1 ch.2.2.2 x).2 ⟨hxch, ?_⟩
    intro a ha
    obtain ⟨i, hi, rfl⟩ := List.mem_iff_getElem.1 ha
    have hi' : i < hyps.length := by
      have := hlen ch hch
      omega
    have hsome : hyps[i]? = some (hyps[i]) := List.getElem?_eq_getElem hi'
    have heq := hhy ch hch i (hyps[i]) hsome x hxch
    have : hyps[i] x = 0 := hhyps0 _ (List.getElem_mem hi')
    have hget : (ch.2.2.2[i]?).getD (AffineFn.const 0) = ch.2.2.2[i] := by
      simp [List.getElem?_eq_getElem hi]
    simpa [heq, hget] using this
  have hfval := (hfg ch hch x hxch).1
  have hgval := (hfg ch hch x hxch).2
  have := hN ch hch x hxcell'
  simpa [hfval, hgval] using this

end ContinuousFOL
\end{lstlisting}

\hypertarget{weak-deduction-theorem-for-ux142ukasiewicz-logic}{%
\subsection{Weak deduction theorem for Łukasiewicz logic}\label{weak-deduction-theorem-for-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~16, Theorem 8.1 (paraphrase)}
The paper's deduction theorem (stated for continuous first-order logic, with the propositional case implicit in §4) says: adding a hypothesis \(\psi\) lets us prove \(\varphi\) exactly when, without it, we can prove \(\varphi\) minus some finite number of copies of \(\psi\). Its proof rests on a Łukasiewicz tautology that lets two such iterated subtractions be combined, followed by induction on the derivation.
\end{sourcequote}

The Hilbert-style toolkit for Łukasiewicz provability (monotonicity, compactness, syllogism, exchange, reflexivity, congruence, iterated subtraction) culminating in the weak deduction theorem \(\Gamma\cup\{\psi\}\vdash\varphi\iff\exists n,\ \Gamma\vdash\varphi\dot-n\psi\).

\textbf{Notation.} Write \(\varphi\to\psi\) for \(\psi\dot-\varphi\) (so ``\(\to\)'' is provable exactly when the consequent is at most the antecedent), and \(\varphi\vee\psi\) for \((\varphi\to\psi)\to\psi\).

\textbf{Lemma} (monotonicity, compactness). If \(\Gamma\subseteq\Gamma'\) and \(\Gamma\vdash\varphi\) then \(\Gamma'\vdash\varphi\). If \(\Gamma\vdash\varphi\) then some finite \(\Gamma_0\subseteq\Gamma\) proves \(\varphi\).

\emph{Proof.} Induction on derivations; for compactness, the finite set is the union of the finite sets of the premises of modus ponens.

\textbf{Lemma} (derived rules). The following are provable from any \(\Gamma\), following Rose and Rosser: syllogism \((\varphi\to\psi)\to((\psi\to\chi)\to(\varphi\to\chi))\), which is (A2); \(\varphi\to(\psi\vee\varphi)\) and \(\varphi\to(\varphi\vee\psi)\); exchange of antecedents \((\varphi\to(\psi\to\chi))\to(\psi\to(\varphi\to\chi))\); reflexivity \(\varphi\to\varphi\); prefixing \((\varphi\to\psi)\to((\chi\to\varphi)\to(\chi\to\psi))\); and congruence of \(\dot-\) in its left argument, \((\varphi\to\psi)\to((\varphi\dot-\alpha)\to(\psi\dot-\alpha))\).

\emph{Proof.} Each is a short chain of instances of (A1)--(A4) combined by modus ponens, transcribed from the Hilbert-style derivations of Rose and Rosser.

\textbf{Lemma} (iterated subtraction). (i) If \(\vdash\varphi\to\psi\) and \(\vdash\varphi\dot-n\alpha\) then \(\vdash\psi\dot-n\alpha\). (ii) \(\vdash(\beta\dot-\gamma)\dot-n\alpha\ \to\ (\beta\dot-n\alpha)\dot-\gamma\). (iii) \((\beta\dot-n\alpha)\dot-m\alpha\) is literally \(\beta\dot-(n+m)\alpha\). (iv) From \(\vdash(\beta\dot-\gamma)\dot-n\alpha\) and \(\vdash\gamma\dot-m\alpha\) infer \(\vdash\beta\dot-(n+m)\alpha\). (v) If \(\Gamma\vdash\psi\) and \(\Gamma\vdash\varphi\dot-n\psi\) then \(\Gamma\vdash\varphi\). (vi) The value of \(\psi\dot-n\varphi\) is the real iterate \(v(\psi)\dot-n\,v(\varphi)\).

\emph{Proof.} (i) and (ii) by induction on \(n\) using congruence and the commutation \(((\beta\dot-\gamma)\dot-\alpha)\to((\beta\dot-\alpha)\dot-\gamma)\). (iii) by induction on \(m\). (iv) combines (ii), (iii) and one modus ponens with \(\gamma\dot-m\alpha\) moved to the front. (v) applies modus ponens \(n\) times, peeling one copy of \(\psi\) each time. (vi) by induction on \(n\).

\textbf{Theorem} (\texttt{deduction\_\allowbreak{}theorem}, weak deduction theorem). \(\Gamma\cup\{\psi\}\vdash\varphi\) if and only if \(\Gamma\vdash\varphi\dot-n\psi\) for some \(n\).

\emph{Proof.} (\(\Leftarrow\)) \(\Gamma\cup\{\psi\}\) proves both \(\psi\) and \(\varphi\dot-n\psi\), so it proves \(\varphi\) by (v). (\(\Rightarrow\)) Induction on the derivation of \(\varphi\) from \(\Gamma\cup\{\psi\}\). Axioms and members of \(\Gamma\) are proved from \(\Gamma\) with \(n=0\). The hypothesis \(\psi\) itself gives \(\psi\dot-1\psi=\psi\dot-\psi\), which is provable by reflexivity. If \(\varphi\) was obtained by modus ponens from \(\alpha\) and \(\varphi\dot-\alpha\), the induction hypotheses give \(\Gamma\vdash\alpha\dot-n\psi\) and \(\Gamma\vdash(\varphi\dot-\alpha)\dot-m\psi\), and (iv) combines them into \(\Gamma\vdash\varphi\dot-(m+n)\psi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropFormDeduction.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropFormDeduction.lean}}\\*\nopagebreak


\hypertarget{semantic-iteration-for-ux142ukasiewicz-logic}{%
\subsection{Semantic iteration for Łukasiewicz logic}\label{semantic-iteration-for-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Fact 4.5 (paraphrase)}
Finite strong completeness relies on a semantic counterpart of the deduction theorem: for a finite set of premises, if \(\psi\) together with \(\Sigma\) forces \(\varphi\) to be true, then already \(\Sigma\) forces \(\varphi\) minus some fixed multiple of \(\psi\) to be true. With finitely many premises one bound works for all models; the infinite example \(\{P\dot-2^{-n}\}\) in the paper shows this fails in general.
\end{sourcequote}

For finitely many premises, \(\Sigma\cup\{\psi\}\models\varphi\) implies \(\Sigma\models\varphi\dot-n\psi\) for one \(n\), proved by viewing formulae as piecewise-linear functions on a cube.

\textbf{Definition.} \texttt{vars} \(\varphi\) is the finite set of variables occurring in \(\varphi\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}eq\allowbreak{}On}). Two assignments agreeing on the variables of \(\varphi\) give \(\varphi\) the same value.

\emph{Proof.} Induction on \(\varphi\). For a variable this is the hypothesis. Each connective applies the same real operation to the values of its arguments, whose variables are among those of \(\varphi\), so those values agree by induction.

\textbf{Definition.} For a finite set \(s\) of variables, \texttt{restrict\allowbreak{}To} sends an assignment to the vector of its values on \(s\) (a point of \(\mathbb R^{|s|}\)), and \texttt{extend\allowbreak{}On} turns a vector back into an assignment that is \(0\) off \(s\). Restricting a \([0,1]\)-valued assignment lands in the cube, extending a point of the cube gives a \([0,1]\)-valued assignment, and extending a restriction agrees with the original assignment on \(s\), hence on every formula whose variables lie in \(s\).

\textbf{Lemma} (\texttt{has\allowbreak{}PL\_\allowbreak{}eval}). If the variables of \(\varphi\) lie in \(s\), the function \(x\mapsto v_x(\varphi)\) on \([0,1]^{|s|}\) is piecewise linear.

\emph{Proof.} Induction on \(\varphi\), using closure of piecewise-linear functions under projections, \(1-f\), truncated subtraction (and halving, for continuous formulae).

\textbf{Theorem} (\texttt{semantic\_\allowbreak{}iteration}). Let \(\Sigma\) be finite. If \(\Sigma\cup\{\psi\}\models\varphi\) then there is \(n\) with \(\Sigma\models\varphi\dot-n\psi\).

\emph{Proof.} Let \(s\) collect the variables of \(\Sigma\), \(\varphi\) and \(\psi\), and view every formula as a piecewise-linear function on the cube \([0,1]^{|s|}\). The hypothesis says exactly that \(\varphi\) vanishes wherever all members of \(\Sigma\) and \(\psi\) vanish, and \(\psi\ge0\). The cube lemma gives \(N\) with \(v(\varphi)\le N\,v(\psi)\) at every point where \(\Sigma\) vanishes. Now take any model \(v\) of \(\Sigma\); its restriction to \(s\) is such a point, so \(v(\varphi)\le Nv(\psi)\), and therefore \(v(\varphi\dot-N\psi)=\max(v(\varphi)-Nv(\psi),0)=0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropFormSemanticIteration.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropFormSemanticIteration.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.HasPL
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormDeduction
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormModels
public import Mathlib.Data.Fintype.EquivFin
public import Mathlib.Data.Finset.Lattice.Basic

@[expose] public section

noncomputable section
open Classical
open Set

namespace ContinuousFOL

namespace LukPropForm

variable {I : Type*}

def vars : LukPropForm I → Finset I
  | .var i => {i}
  | .tsub φ ψ => vars φ ∪ vars ψ
  | .neg φ => vars φ

lemma eval_eqOn {v w : I → ℝ} {φ : LukPropForm I}
    (h : Set.EqOn v w (vars φ)) : eval v φ = eval w φ := by
  induction φ with
  | var i =>
    exact h (by simp [vars])
  | tsub φ ψ ihφ ihψ =>
    have hφ : Set.EqOn v w (vars φ) := h.mono (by simp [vars])
    have hψ : Set.EqOn v w (vars ψ) := h.mono (by simp [vars])
    simp [eval, ihφ hφ, ihψ hψ]
  | neg φ ih =>
    exact congrArg (fun r => 1 - r) (ih (h.mono (by simp [vars])))

/-- Extend a cube vector by zero off the listed variables. -/
noncomputable def extendOn (s : Finset I) (x : Fin s.card → ℝ) : I → ℝ :=
  fun i =>
    if h : i ∈ s then
      x ((Fintype.equivFinOfCardEq (Fintype.card_coe s)) ⟨i, h⟩)
    else 0

lemma extendOn_mem_Icc {s : Finset I} {x : Fin s.card → ℝ}
    (hx : x ∈ unitCube s.card) (i : I) :
    0 ≤ extendOn s x i ∧ extendOn s x i ≤ 1 := by
  dsimp [extendOn]
  split_ifs with h
  · exact hx _
  · constructor <;> linarith

def restrictTo (s : Finset I) (v : I → ℝ) : Fin s.card → ℝ :=
  fun j => v ((Fintype.equivFinOfCardEq (Fintype.card_coe s)).symm j)

lemma restrictTo_mem_unitCube {s : Finset I} {v : I → ℝ}
    (hv : ∀ i, 0 ≤ v i ∧ v i ≤ 1) : restrictTo s v ∈ unitCube s.card := by
  intro j
  exact hv _

lemma eqOn_extendOn_restrictTo {s : Finset I} (v : I → ℝ) :
    Set.EqOn (extendOn s (restrictTo s v)) v (s : Set I) := by
  intro i hi
  have hi' : i ∈ s := hi
  simp [extendOn, restrictTo, hi']

lemma eval_extendOn_restrictTo {s : Finset I} {φ : LukPropForm I}
    (hvars : vars φ ⊆ s) (v : I → ℝ) :
    eval (extendOn s (restrictTo s v)) φ = eval v φ :=
  eval_eqOn (eqOn_extendOn_restrictTo (s := s) v |>.mono hvars)

lemma hasPL_eval (s : Finset I) (φ : LukPropForm I) (hvars : vars φ ⊆ s) :
    HasPL (fun x => eval (extendOn s x) φ) := by
  induction φ with
  | var i =>
    have hi : i ∈ s := hvars (by simp [vars])
    have hfun :
        (fun x : Fin s.card → ℝ => eval (extendOn s x) (.var i)) =
          fun x => x ((Fintype.equivFinOfCardEq (Fintype.card_coe s)) ⟨i, hi⟩) := by
      funext x
      simp [eval, extendOn, hi]
    rw [hfun]
    exact hasPL_proj _
  | tsub φ ψ ihφ ihψ =>
    have hφ : vars φ ⊆ s := (Finset.union_subset_iff.1 hvars).1
    have hψ : vars ψ ⊆ s := (Finset.union_subset_iff.1 hvars).2
    simpa [eval] using hasPL_tsub (ihφ hφ) (ihψ hψ)
  | neg φ ih =>
    have hφ : vars φ ⊆ s := by simpa [vars] using hvars
    simpa [eval] using hasPL_neg (ih hφ)

/-- Semantic iteration for a finite set of Łukasiewicz premises:
    `Σ ∪ {ψ} ⊨ φ` implies `Σ ⊨ φ ∸ nψ` for some `n`. -/
theorem semantic_iteration (hypSet : Finset (LukPropForm I)) (φ ψ : LukPropForm I)
    (h : Entails (↑hypSet ∪ {ψ}) φ) :
    ∃ n : ℕ, Entails (↑hypSet : Set (LukPropForm I)) (iterSub φ ψ n) := by
  let s : Finset I := hypSet.biUnion vars ∪ vars φ ∪ vars ψ
  have hψs : vars ψ ⊆ s := by
    intro i hi
    simp [s]
    exact Or.inr (Or.inr hi)
  have hφs : vars φ ⊆ s := by
    intro i hi
    simp [s]
    exact Or.inr (Or.inl hi)
  have hhyps : ∀ θ ∈ hypSet, vars θ ⊆ s := by
    intro θ hθ i hi
    simp [s]
    exact Or.inl ⟨θ, hθ, hi⟩
  have hf := hasPL_eval s φ hφs
  have hg := hasPL_eval s ψ hψs
  let hypsFn : List ((Fin s.card → ℝ) → ℝ) :=
    hypSet.toList.map (fun θ x => eval (extendOn s x) θ)
  have hlist : ∀ f ∈ hypsFn, HasPL f := by
    intro f hf
    obtain ⟨θ, hθ, rfl⟩ := List.mem_map.1 hf
    exact hasPL_eval s θ (hhyps θ (Finset.mem_toList.mp hθ))
  have hg0 : ∀ x ∈ unitCube s.card, 0 ≤ eval (extendOn s x) ψ := by
    intro x hx
    exact (eval_mem_Icc (extendOn s x) (extendOn_mem_Icc hx) ψ).1
  have hvan : ∀ x ∈ unitCube s.card,
      (∀ f ∈ hypsFn, f x = 0) →
        eval (extendOn s x) ψ = 0 → eval (extendOn s x) φ = 0 := by
    intro x hx hθs hψ0
    refine h (extendOn s x) ⟨extendOn_mem_Icc hx, ?_⟩
    intro θ hθ
    rcases (Set.mem_union θ (↑hypSet) {ψ}).mp hθ with hθ | hsing
    · exact hθs (fun z => eval (extendOn s z) θ)
        (List.mem_map.2 ⟨θ, Finset.mem_toList.mpr hθ, rfl⟩)
    · have : θ = ψ := by simpa [Set.mem_singleton_iff] using hsing
      simpa [this] using hψ0
  obtain ⟨n, hn⟩ :=
    semantic_iteration_cube hypsFn (fun x => eval (extendOn s x) φ)
      (fun x => eval (extendOn s x) ψ) hlist hf hg hg0 hvan
  refine ⟨n, ?_⟩
  intro v hv
  have hx : restrictTo s v ∈ unitCube s.card := restrictTo_mem_unitCube hv.1
  have hhyps0 : ∀ f ∈ hypsFn, f (restrictTo s v) = 0 := by
    intro f hf
    obtain ⟨θ, hθ, rfl⟩ := List.mem_map.1 hf
    change eval (extendOn s (restrictTo s v)) θ = 0
    rw [eval_extendOn_restrictTo (hhyps θ (Finset.mem_toList.mp hθ)) v]
    exact hv.2 θ (Finset.mem_toList.mp hθ)
  have := hn (restrictTo s v) hx hhyps0
  have hφeq := eval_extendOn_restrictTo (s := s) (φ := φ) hφs v
  have hψeq := eval_extendOn_restrictTo (s := s) (φ := ψ) hψs v
  have hle : eval v φ ≤ (n : ℝ) * eval v ψ := by
    simpa [hφeq, hψeq] using this
  have h0φ := (eval_mem_Icc v hv.1 φ).1
  have h0ψ := (eval_mem_Icc v hv.1 ψ).1
  have : eval v (iterSub φ ψ n) = iterSubR (eval v φ) (eval v ψ) n :=
    eval_iterSub v φ ψ n
  rw [this, iterSubR_eq h0φ h0ψ n, max_eq_right]
  linarith

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{from-the-interval-of-an-ordered-group-to-the-real-unit-interval}{%
\subsection{From the interval of an ordered group to the real unit interval}\label{from-the-interval-of-an-ordered-group-to-the-real-unit-interval}}

Evaluates Łukasiewicz formulae in the interval \([0,u]\) of a linearly ordered abelian group (\(\Gamma(G,u)\)), and proves that a formula which is non-zero there is non-zero under some real \([0,1]\) assignment, by linearizing the formula around the given point and transferring the resulting inequalities to \(\mathbb R\).

\textbf{Definition} (\texttt{eval\allowbreak{}G}). For a linearly ordered abelian group \(G\), an element \(u>0\) and an assignment \(a\) of variables in \([0,u]\), evaluate \(\varphi\dot-\psi\) as \(\max(\varphi-\psi,0)\) and \(\neg\varphi\) as \(u-\varphi\). Values stay in \([0,u]\).

\textbf{Definition} (linearization at a point). Fix a finite set \(s\) of variables containing those of \(\varphi\), and consider the vector \((u,a_i)_{i\in s}\). Following the branch actually taken at this point by each truncated subtraction, a formula is computed by an integer-linear form \texttt{lf} in \((u,a)\): a variable is its coordinate, \(\neg\varphi\) is \(u-\varphi\), and \(\varphi\dot-\psi\) is \(\varphi-\psi\) if \(\psi\le\varphi\) at the point and \(0\) otherwise. The \emph{branch conditions} \texttt{cons} record, for each subtraction, the inequality (\(\psi\le\varphi\), or \(\varphi<\psi\)) that selected the branch.

\textbf{Lemma.} At the point itself the linear form evaluates to the value of \(\varphi\), and all branch conditions hold.

\emph{Proof.} Induction on \(\varphi\). A variable's form is its coordinate, whose value at the point is \(a_i\), and there are no conditions. For \(\neg\varphi\) the form is \(u-\mathrm{lf}(\varphi)\), which equals \(u-\varphi(a)\) by induction, and the conditions are those of \(\varphi\). For \(\varphi\dot-\psi\), the branch is chosen by comparing the values at the point itself. If \(\psi(a)\le\varphi(a)\), the form \(\mathrm{lf}(\varphi)-\mathrm{lf}(\psi)\) evaluates to \(\varphi(a)-\psi(a)=\max(\varphi(a)-\psi(a),0)\). Otherwise the form is \(0=\max(\varphi(a)-\psi(a),0)\). In both cases the recorded inequality is the one that was true, and the conditions of \(\varphi\) and \(\psi\) hold by induction.

\textbf{Lemma} (\texttt{eval\_\allowbreak{}real\allowbreak{}Val}). If a real vector \(y\) with \(y_u>0\) satisfies all branch conditions, then the real assignment \(i\mapsto y_i/y_u\) gives \(\varphi\) the value \(\mathrm{lf}(y)/y_u\).

\emph{Proof.} Induction on \(\varphi\): the branch conditions guarantee that each truncated subtraction takes the same branch at the scaled real point.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}real\_\allowbreak{}of\_\allowbreak{}eval\allowbreak{}G\_\allowbreak{}ne\_\allowbreak{}zero}). If \(\varphi\) has a non-zero value in \([0,u]\) of a linearly ordered abelian group, it has a non-zero value under some \([0,1]\)-valued real assignment.

\emph{Proof.} Collect the constraints \(u>0\), \(0\le a_i\le u\), all branch conditions of \(\varphi\), and \(\mathrm{lf}(\varphi)>0\). They hold at the point \((u,a)\) in \(G\), so by the transfer theorem they have a real solution \(y\). Then \(y_u>0\), the assignment \(y_i/y_u\) takes values in \([0,1]\), and the value of \(\varphi\) there is \(\mathrm{lf}(y)/y_u>0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/GroupEval.lean}{ContinuousFOL/LukasiewiczAndContinuous/GroupEval.lean}}\\*\nopagebreak


\hypertarget{mv-algebras}{%
\subsection{MV-algebras}\label{mv-algebras}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
Weak completeness of Łukasiewicz logic is attributed to Chang and to Rose--Rosser. Chang's proof is algebraic: the logic is modelled by MV-algebras, and every MV-algebra that satisfies an equation also has it satisfied in the real interval \([0,1]\).
\end{sourcequote}

Chang's MV-algebras in the signature \(\langle A,\oplus,\neg,0\rangle\) with axioms (MV1)--(MV6), the derived constants and operations \(1\), \(\ominus\), \(\odot\), join and the natural order.

\textbf{Definition} (\texttt{MV\allowbreak{}Algebra}). An MV-algebra is a set \(A\) with a binary operation \(\oplus\), a unary operation \(\neg\) and an element \(0\) such that \(\oplus\) is associative and commutative with neutral element \(0\), \(\neg\neg x=x\), \(x\oplus\neg0=\neg0\), and Chang's axiom \(\neg(\neg x\oplus y)\oplus y=\neg(\neg y\oplus x)\oplus x\) holds.

\textbf{Definitions.} \(1:=\neg0\); truncated subtraction \(x\ominus y:=\neg(\neg x\oplus y)\); the product \(x\odot y:=\neg(\neg x\oplus\neg y)\); the join \(x\vee y:=(x\ominus y)\oplus y\); and the natural order \(x\le y\) iff \(x\ominus y=0\).

\textbf{Lemma.} \(0\oplus x=x\); \(\neg1=0\); \(x\oplus1=1=1\oplus x\); \(\neg\neg x=x\); \(\odot\) is commutative; and Chang's axiom says precisely that the join is commutative: \((x\ominus y)\oplus y=(y\ominus x)\oplus x\).

\emph{Proof.} \(0\oplus x=x\oplus0=x\) by commutativity and the neutral-element axiom. With \(1:=\neg0\), \(\neg1=\neg\neg0=0\) by double negation. \(x\oplus1=1\) is the absorption axiom (MV5), and \(1\oplus x=1\) follows by commutativity. \(\neg\neg x=x\) is an axiom. Since \(x\odot y=\neg(\neg x\oplus\neg y)\), commutativity of \(\odot\) follows from that of \(\oplus\). Finally \(x\ominus y\) is by definition \(\neg(\neg x\oplus y)\), so axiom (MV6), \(\neg(\neg x\oplus y)\oplus y=\neg(\neg y\oplus x)\oplus x\), reads \((x\ominus y)\oplus y=(y\ominus x)\oplus x\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/MVAlgebra.lean}{ContinuousFOL/LukasiewiczAndContinuous/MVAlgebra.lean}}\\*\nopagebreak


\hypertarget{arithmetic-and-order-in-mv-algebras}{%
\subsection{Arithmetic and order in MV-algebras}\label{arithmetic-and-order-in-mv-algebras}}

The standard elementary theory of MV-algebras (following Cignoli, D'Ottaviano and Mundici): De Morgan laws, the product \(\odot\), the natural order as a bounded partial order compatible with the operations, residuation, the lattice operations, distributivity, prelinearity \((x\ominus y)\wedge(y\ominus x)=0\), and the multiples \(nx\).

Throughout, \(A\) is an MV-algebra.

\textbf{Lemma} (algebra). \(\neg\) is injective; \(x\oplus\neg x=1\); \(x\ominus y=x\odot\neg y\); \(\neg(x\oplus y)=\neg x\odot\neg y\) and \(\neg(x\odot y)=\neg x\oplus\neg y\); \(\odot\) is associative and commutative with unit \(1\) and absorbing element \(0\); \(x\odot\neg x=0\); and the dual of Chang's axiom \(x\odot(\neg x\oplus y)=y\odot(\neg y\oplus x)\).

\emph{Proof.} If \(\neg x=\neg y\), apply \(\neg\) and use \(\neg\neg x=x\). For \(x\oplus\neg x=1\), take (MV6) with \(y=1\): \(\neg(\neg x\oplus1)\oplus1=\neg(\neg1\oplus x)\oplus x\). The left side is \(1\). On the right, \(\neg1=0\) and \(0\oplus x=x\), so it is \(\neg x\oplus x\). The De Morgan laws and \(x\ominus y=x\odot\neg y\) are the definitions \(x\odot y=\neg(\neg x\oplus\neg y)\) and \(x\ominus y=\neg(\neg x\oplus y)\), after removing double negations. Associativity and commutativity of \(\odot\) come from those of \(\oplus\) under the same rewriting. Next, \(x\odot1=\neg(\neg x\oplus0)=x\), and \(x\odot0=\neg(\neg x\oplus1)=\neg1=0\). Also \(x\odot\neg x=\neg(\neg x\oplus x)=\neg1=0\). The dual of Chang's axiom is obtained by applying \(\neg\) to (MV6) for \(\neg x,\neg y\) and rewriting with the De Morgan laws.

\textbf{Lemma} (order). \(x\le y\) iff \(\neg x\oplus y=1\) iff \(x\odot\neg y=0\) iff \(y=x\oplus z\) for some \(z\). The relation \(\le\) is reflexive, transitive and antisymmetric, with least element \(0\) and greatest element \(1\). Addition and multiplication are monotone in each argument, \(\neg\) is antitone, \(x\odot y\le x\), \(x\ominus y\le x\), and residuation holds: \(x\odot y\le z\) iff \(x\le\neg y\oplus z\). Moreover \((x\ominus a)\ominus b=x\ominus(a\oplus b)\), \(x\ominus0=x\), \(0\ominus x=0\), \(1\ominus x=\neg x\).

\emph{Proof.} The characterizations of \(\le\) follow from the definitions and the De Morgan laws; when \(x\le y\) one has \(y=x\oplus(y\ominus x)\) by Chang's axiom, which gives the existential form, from which reflexivity, transitivity and monotonicity of \(\oplus\) are immediate. Antisymmetry uses Chang's axiom once more: if \(x\ominus y=0=y\ominus x\) then \(y=(x\ominus y)\oplus y=(y\ominus x)\oplus x=x\).

\textbf{Lemma} (lattice). \(x\vee y\) is the least upper bound of \(x,y\); \(x\wedge y:=x\odot(\neg x\oplus y)=\neg(\neg x\vee\neg y)\) is the greatest lower bound, with \(x\wedge y=x\) when \(x\le y\) and \(x\wedge0=0\). Here \(x\le y\) means \(x\ominus y=0\), and \(x\vee y:=(x\ominus y)\oplus y\).

\emph{Proof.} The order is a partial order with least element \(0\) and greatest element \(1\), it is compatible with \(\oplus\) and \(\odot\), and \(\neg\) reverses it; these are the preceding order lemmas. Upper bound: \(y\le(x\ominus y)\oplus y\) because \(y\le z\oplus y\) for every \(z\), and \(x\le x\vee y\) by the commutativity of \(\vee\) (Chang's axiom). Least: if \(x,y\le z\), then \(z=(z\ominus y)\oplus y\) since \(y\le z\), and \(x\ominus y\le z\ominus y\) since \(x\le z\). Adding \(y\) gives \(x\vee y\le z\). For the meet, \(x\odot(\neg x\oplus y)\le x\) because multiplying by anything decreases, and the dual of Chang's axiom makes the expression symmetric, so it is also \(\le y\). Rewriting by De Morgan gives \(x\wedge y=\neg(\neg x\vee\neg y)\). Since \(\neg\) reverses the order, the least-upper-bound property of \(\vee\) turns into the greatest-lower-bound property of \(\wedge\). If \(x\le y\) then \(\neg x\oplus y=1\), so \(x\wedge y=x\odot1=x\). Taking \(y=0\le x\) and using symmetry gives \(x\wedge0=0\).

\textbf{Lemma} (\texttt{add\_\allowbreak{}meet}). \(x\oplus(y\wedge z)=(x\oplus y)\wedge(x\oplus z)\).

\emph{Proof.} We prove two inequalities. (\(\le\)) Since \(y\wedge z\le y\) and \(y\wedge z\le z\), monotonicity of \(\oplus\) gives \(x\oplus(y\wedge z)\le x\oplus y\) and \(\le x\oplus z\), so it lies below the meet. (\(\ge\)) In an MV-algebra \(w\le x\oplus v\) iff \(w\odot\neg x\le v\). Put \(w=(x\oplus y)\wedge(x\oplus z)\). Then \(w\le x\oplus y\) gives \(w\odot\neg x\le y\), and likewise \(w\odot\neg x\le z\). Hence \(w\odot\neg x\le y\wedge z\), which means \(w\le x\oplus(y\wedge z)\).

\textbf{Theorem} (\texttt{meet\_\allowbreak{}msub\_\allowbreak{}msub}, prelinearity). \((x\ominus y)\wedge(y\ominus x)=0\) in every MV-algebra.

\emph{Proof.} Put \(b=y\ominus x\) and \(w=\neg y\oplus x\), so that \(x\ominus y=x\odot\neg y\) and \(\neg w=y\odot\neg x\). Unfold the meet \((x\odot\neg y)\odot(\neg(x\odot\neg y)\oplus b)\) and rewrite it three times with the dual Chang identity \(u\odot(\neg u\oplus v)=v\odot(\neg v\oplus u)\), for the pairs \((\neg y,w)\), \((x,b)\) and \((y,\neg w)\); the resulting chain of equalities ends in a product containing a factor \(u\odot\neg u=0\).

\textbf{Definition} (\texttt{nsm}). \(0\cdot x=0\) and \((n+1)x=nx\oplus x\); this is monotone in \(n\).

\textbf{Lemma} (\texttt{meet\_\allowbreak{}nsm\_\allowbreak{}nsm}). If \(x\wedge y=0\) then \(nx\wedge my=0\) for all \(n,m\).

\emph{Proof.} First, if \(a\wedge y=0\) and \(b\wedge y=0\) then \((a\oplus b)\wedge y=0\), using distributivity and monotonicity. Induction on \(n\) gives \(nx\wedge y=0\), and the same argument in the other argument gives \(nx\wedge my=0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/MVBasic.lean}{ContinuousFOL/LukasiewiczAndContinuous/MVBasic.lean}}\\*\nopagebreak


\hypertarget{mv-chains-and-the-carry-identity}{%
\subsection{MV-chains and the carry identity}\label{mv-chains-and-the-carry-identity}}

Totally ordered MV-algebras (MV-chains): cancellation laws, the dichotomy \(x\oplus y=1\) or \(x\odot y=0\), and the symmetry \(F(x,y,z)=F(x,z,y)\) of the ``second digit'' \(F(x,y,z)=(x\odot y)\oplus((x\oplus y)\odot z)\), which is what makes Chang's construction of an ordered group from a chain associative.

\textbf{Definition} (\texttt{MV\allowbreak{}Chain}). An MV-chain is an MV-algebra whose natural order is total and in which \(0\neq1\).

\textbf{Lemma} (all MV-algebras). If \(x\odot y=0\) then \((x\oplus y)\odot\neg y=x\); if \(x\oplus y=1\) then \((x\odot y)\oplus\neg y=x\); and \(\neg y\) is the only \(x\) with \(x\oplus y=1\) and \(x\odot y=0\). Being \(1\) under \(\oplus\) is upward closed and being \(0\) under \(\odot\) is downward closed.

\emph{Proof.} If \(x\odot y=0\), apply the dual Chang identity to \(\neg y\) and \(x\): \(\neg y\odot(y\oplus x)=x\odot(\neg x\oplus\neg y)\). The right side is \(x\odot\neg(x\odot y)=x\odot\neg0=x\), so \((x\oplus y)\odot\neg y=x\). The second identity is the first applied to \(\neg x,\neg y\) (note \(\neg x\odot\neg y=\neg(x\oplus y)=0\)), followed by negation. For uniqueness: \(x\odot y=0\) means \(x\le\neg y\), and \(x\oplus y=1\) means \(\neg y\le x\), so \(x=\neg y\). Finally, if \(x\oplus z=1\) and \(x\le y\), then \(1=x\oplus z\le y\oplus z\). Dually, if \(y\odot z=0\) and \(x\le y\), then \(x\odot z\le y\odot z=0\).

\textbf{Lemma} (chains). In a chain, for all \(x,y\): \(x\oplus y=1\) or \(x\odot y=0\). The meet of two elements is one of them. Cancellation: if \(x\oplus y=x\oplus z\neq1\) then \(y=z\); if \(x\odot y=x\odot z\neq0\) then \(y=z\). If \(x\oplus y=1\) and \(x\oplus z\neq1\) then \((x\odot y)\oplus z=(x\oplus z)\odot y\).

\emph{Proof.} The dichotomy: if \(\neg y\le x\) then \(x\oplus y\ge\neg y\oplus y=1\); otherwise \(x\le\neg y\), i.e.~\(x\odot y=0\). Cancellation compares \(y\) and \(z\) (totality) and uses that adding the difference changes a sum below \(1\). The mixed identity is a case computation using the first two lemmas.

\textbf{Definition} (\texttt{digit2}). \(F(x,y,z):=(x\odot y)\oplus((x\oplus y)\odot z)\). Think of \(x,y,z\) as digits in \([0,1]\): \(F\) is the carry of \(x+y+z\) into the second place. One also has \(F(x,y,z)=(x\oplus y)\odot((x\odot y)\oplus z)\) and \(\neg F(x,y,z)=F(\neg x,\neg y,\neg z)\).

\textbf{Theorem} (\texttt{digit2\_\allowbreak{}symm}). In every MV-chain, \(F(x,y,z)=F(x,z,y)\).

\emph{Proof.} If \(x\oplus y\oplus z\neq1\), all pairwise products vanish and both sides reduce to the same expression. If \(\neg x\oplus\neg y\oplus\neg z\neq1\), apply the previous case to the negations and use \(\neg F=F(\neg\cdot)\). Otherwise \(x\odot y\odot z=0\) and we split on whether \(x\oplus y\) and \(x\oplus z\) equal \(1\): if both do, the key identity \((x\odot y)\oplus z=(x\odot z)\oplus y\) (proved by a longer computation with cancellation) finishes; if exactly one does, the mixed identity above finishes; if neither does, dualize.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/MVChain.lean}{ContinuousFOL/LukasiewiczAndContinuous/MVChain.lean}}\\*\nopagebreak


\hypertarget{the-standard-mv-algebra-on-the-unit-interval}{%
\subsection{The standard MV-algebra on the unit interval}\label{the-standard-mv-algebra-on-the-unit-interval}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~4, Definition 2.2 (paraphrase)}
The intended semantics evaluates formulae in \([0,1]\) with \(\dot-\) as truncated subtraction and \(\neg\) as \(1-x\). In algebraic terms this is the standard MV-algebra on the unit interval, with \(x\oplus y=\min(x+y,1)\).
\end{sourcequote}

The unit interval with \(x\oplus y=\min(x+y,1)\) and \(\neg x=1-x\) is an MV-algebra; evaluation of Łukasiewicz formulae in any MV-algebra; on the standard algebra it agrees with the real-valued truth assignments, so \(\models\varphi\) means \(\varphi\) evaluates to \(0\) in \([0,1]\).

\textbf{Definition} (\texttt{unit\allowbreak{}I\allowbreak{}Add}). On \([0,1]\) put \(x\oplus y:=\min(x+y,1)\).

\textbf{Lemma.} With \(\neg x=1-x\): \(\neg(\neg x\oplus y)=x\dot-y\); \(\oplus\) is associative; and \((x\ominus y)\oplus y=\max(x,y)\).

\emph{Proof.} On \([0,1]\), \(x\oplus y=\min(x+y,1)\). Then \(\neg(\neg x\oplus y)=1-\min(1-x+y,1)=\max(x-y,0)=x\dot-y\). Both bracketings of \(x\oplus y\oplus z\) equal \(\min(x+y+z,1)\), because truncating at \(1\) before adding a nonnegative number and truncating again changes nothing. Finally \((x\ominus y)\oplus y=\min(\max(x-y,0)+y,1)=\min(\max(x,y),1)=\max(x,y)\).

\textbf{Theorem} (\texttt{unit\allowbreak{}Interval.\allowbreak{}inst\allowbreak{}MV\allowbreak{}Algebra}). \(([0,1],\oplus,\neg,0)\) is an MV-algebra.

\emph{Proof.} Associativity and commutativity were shown above, \(x\oplus0=x\), \(1-(1-x)=x\), \(x\oplus1=1\), and Chang's axiom holds because both sides equal \(\max(x,y)\).

\textbf{Definition} (\texttt{eval\allowbreak{}MV}). For an assignment \(v\) of variables in an MV-algebra \(A\), evaluate \(\varphi\dot-\psi\) as \(v(\varphi)\ominus v(\psi)\) and \(\neg\varphi\) as \(\neg v(\varphi)\).

\textbf{Lemma} (\texttt{eval\allowbreak{}MV\_\allowbreak{}coe}). On the standard algebra, MV-evaluation is the paper's real-valued truth assignment.

\emph{Proof.} Induction on the formula. Variables take the same value. The MV-negation is \(1-x\), which is the paper's interpretation of \(\neg\). The MV-truncated subtraction is \(\neg(\neg x\oplus y)\), which on \([0,1]\) is \(x\dot-y\) by the previous lemma.

\textbf{Lemma} (\texttt{entails\_\allowbreak{}empty\_\allowbreak{}iff\_\allowbreak{}eval\allowbreak{}MV}). \(\models\varphi\) (no premises) iff \(\varphi\) evaluates to \(0\) under every assignment into the standard MV-algebra.

\emph{Proof.} Real assignments with values in \([0,1]\) and assignments into the standard algebra correspond to each other (\texttt{lift\allowbreak{}Val}), and the two evaluations agree.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/StandardMVAlgebra.lean}{ContinuousFOL/LukasiewiczAndContinuous/StandardMVAlgebra.lean}}\\*\nopagebreak


\hypertarget{the-ordered-abelian-group-of-an-mv-chain}{%
\subsection{The ordered abelian group of an MV-chain}\label{the-ordered-abelian-group-of-an-mv-chain}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
Chang's completeness proof represents every totally ordered MV-algebra as the interval \([0,u]\) of a linearly ordered abelian group; the paper cites this proof for Fact 4.1 rather than reproducing it.
\end{sourcequote}

Chang's construction for an MV-chain \(A\): pairs \((n,a)\) with \(n\in\mathbb Z\), \(a\in A\setminus\{1\}\) read as \(n+a\) form a linearly ordered abelian group with strong unit \(u=1+0\), into whose interval \([0,u]\) the chain embeds preserving \(\ominus\) and \(\neg\). Consequently a formula that is non-zero in a chain is non-zero in \([0,1]\).

Let \(A\) be an MV-chain.

\textbf{Definition.} The \emph{carry} of \(a+b\) is \(1\) if \(a\oplus b=1\) and \(0\) otherwise; the \emph{fractional part} is \(a\odot b\) in the first case and \(a\oplus b\) in the second. The \emph{digits} of \(a+b+c\) are \((a\oplus b\oplus c,\ F(a,b,c),\ a\odot b\odot c)\), from which an integer part (\(0\), \(1\) or \(2\)) and a fractional part are read off.

\textbf{Lemma} (\texttt{fold\_\allowbreak{}eq}). Adding \(a\), \(b\), \(c\) from the left with carries yields the integer and fractional parts read off the digits; the digits are symmetric under all permutations of \(a,b,c\).

\emph{Proof.} Case analysis on \(a\oplus b\oplus c=1\) and on \(F(a,b,c)=1\), using the chain identities. Symmetry in the last two arguments is the theorem \(F(x,y,z)=F(x,z,y)\); the other symmetries follow from commutativity.

\textbf{Definition} (\texttt{Chain\allowbreak{}Group\ A}). Elements are pairs \((n,a)\), \(n\in\mathbb Z\), \(a\in A\), \(a\ne1\), standing for ``\(n+a\)''. Addition is \((n,a)+(m,b)=(n+m+\mathrm{carry}(a,b),\ \mathrm{fsum}(a,b))\), zero is \((0,0)\), and the order is lexicographic.

\textbf{Theorem.} \texttt{Chain\allowbreak{}Group\ A} is a linearly ordered abelian group.

\emph{Proof.} Commutativity and the zero law are immediate; associativity follows from \texttt{fold\_\allowbreak{}eq} because both bracketings compute the digits of \(a+b+c\), which are symmetric. Negation of \((n,a)\) is \((-n,0)\) if \(a=0\) and \((-n-1,\neg a)\) otherwise. The lexicographic order is linear because the MV-order on \(A\) is, and it is translation invariant by a case analysis on carries.

\textbf{Definition} (\texttt{emb}). \(u:=(1,0)>0\). Embed \(A\) by \(x\mapsto(0,x)\) for \(x\ne1\) and \(1\mapsto u\).

\textbf{Lemma.} The embedding is monotone, lands in \([0,u]\), sends only \(0\) to \(0\), is additive on sums without overflow (\(a\odot b=0\)), and satisfies \(\mathrm{emb}(x\ominus y)=\max(\mathrm{emb}\,x-\mathrm{emb}\,y,0)\) and \(\mathrm{emb}(\neg x)=u-\mathrm{emb}\,x\). Hence evaluating a formula in \([0,u]\) at \(\mathrm{emb}\circ v\) gives the embedding of its MV-value at \(v\).

\emph{Proof.} \emph{Monotone:} if \(x\le y<1\) both images are \((0,x)\le(0,y)\) lexicographically. If \(y=1\), then \(\mathrm{emb}\,y=(1,0)\) exceeds every \((0,x)\), and if moreover \(x=1\) the images are equal. Since \(0\le x\le1\), monotonicity gives \(0\le\mathrm{emb}\,x\le u\). \emph{Only \(0\) to \(0\):} \(\mathrm{emb}\,1=(1,0)\ne(0,0)\), and \((0,x)=(0,0)\) forces \(x=0\). \emph{Exact sums:} if \(a\odot b=0\) and one of \(a,b\) is \(1\), the other is \(0\) and the claim is trivial. Otherwise \((0,a)+(0,b)=(\mathrm{carry}(a,b),\mathrm{fsum}(a,b))\). If \(a\oplus b=1\) this is \((1,a\odot b)=(1,0)=\mathrm{emb}\,1\); otherwise it is \((0,a\oplus b)\). \emph{Truncated subtraction:} in a chain, either \(x\le y\), so \(x\ominus y=0\) and \(\mathrm{emb}\,x-\mathrm{emb}\,y\le0\); or \(y\le x\). In the second case \((x\ominus y)\odot y=x\odot\neg y\odot y=0\), so by exactness \(\mathrm{emb}(x\ominus y)+\mathrm{emb}\,y=\mathrm{emb}((x\ominus y)\oplus y)=\mathrm{emb}\,x\). \emph{Negation:} \(\neg x=1\ominus x\), and \(\mathrm{emb}\,x\le u\). The statement about formulae follows by induction on \(\varphi\): variables agree by definition, and \(\dot-\) and \(\neg\) are interpreted by \(\max(\cdot-\cdot,0)\) and \(u-\cdot\), which match the last two identities.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}real\_\allowbreak{}of\_\allowbreak{}eval\allowbreak{}MV\_\allowbreak{}chain\_\allowbreak{}ne\_\allowbreak{}zero}). If a Łukasiewicz formula has a non-zero value in an MV-chain, it has a non-zero value under some real \([0,1]\)-assignment.

\emph{Proof.} Its value in \([0,u]\) of the chain group is the embedding of a non-zero element, hence non-zero; now apply the transfer from ordered groups to \([0,1]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/ChainGroup.lean}{ContinuousFOL/LukasiewiczAndContinuous/ChainGroup.lean}}\\*\nopagebreak


\hypertarget{the-lindenbaum-algebra-of-ux142ukasiewicz-logic}{%
\subsection{The Lindenbaum algebra of Łukasiewicz logic}\label{the-lindenbaum-algebra-of-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
The syntactic half of Chang's argument: modulo provable equivalence relative to a premise set, Łukasiewicz formulae form an MV-algebra in which a formula is provable exactly when its class is the zero element.
\end{sourcequote}

Provable equivalence relative to \(\Gamma\), the derived rules needed to make it a congruence (double negation, contraposition, exchange), the quotient \(\mathrm{Lind}(\Gamma)\), and the proof that it is an MV-algebra in which \([\varphi]=0\) iff \(\Gamma\vdash\varphi\).

Fix a set \(\Gamma\) of Łukasiewicz formulae and write \(\varphi\to\psi\) for \(\psi\dot-\varphi\).

\textbf{Definition} (\texttt{Provable\allowbreak{}Eq}). \(\varphi\equiv_\Gamma\psi\) iff \(\Gamma\vdash\varphi\to\psi\) and \(\Gamma\vdash\psi\to\varphi\). This is an equivalence relation; any two formulae provable from \(\Gamma\) are equivalent; and \(\varphi\equiv_\Gamma\psi\dot-\psi\) iff \(\Gamma\vdash\varphi\).

\emph{Proof.} Reflexivity and transitivity are the derived rules \(\varphi\to\varphi\) and syllogism. Two theorems imply each other by (A1). For the last claim use that \(\psi\dot-\psi\) is provable and that a formula equivalent to a theorem is a theorem by modus ponens.

\textbf{Lemma} (derived rules). Each is provable from any \(\Gamma\): right antitonicity \((\alpha\to\beta)\to((\varphi\dot-\beta)\to(\varphi\dot-\alpha))\); axiom (A4) in implication form \((\neg\varphi\to\neg\psi)\to(\psi\to\varphi)\); ex falso \(\neg\varphi\to(\varphi\to\psi)\); double negation \(\neg\neg\varphi\to\varphi\) and \(\varphi\to\neg\neg\varphi\); contraposition \((\varphi\to\psi)\to(\neg\psi\to\neg\varphi)\); and \(\varphi\to(\psi\dot-\psi)\).

\emph{Proof.} Short Hilbert-style derivations from (A1)--(A4), syllogism and exchange of antecedents; double negation elimination combines ex falso with (A4), and direct contraposition is obtained from the converse one by double negation.

\textbf{Lemma} (congruence). \(\equiv_\Gamma\) is compatible with \(\neg\) and with \(\dot-\) in both arguments. Moreover, subtracting a theorem changes nothing, contraposition and exchange of antecedents are equivalences, and (A3) says that \(\varphi\vee\psi\equiv\psi\vee\varphi\).

\emph{Proof.} If \(\varphi\equiv_\Gamma\psi\), direct contraposition applied to \(\varphi\to\psi\) and to \(\psi\to\varphi\) gives \(\neg\psi\to\neg\varphi\) and \(\neg\varphi\to\neg\psi\), so \(\neg\varphi\equiv_\Gamma\neg\psi\). For the first argument of \(\dot-\), the derived monotonicity rule \((\varphi\to\varphi')\to((\varphi\dot-\alpha)\to(\varphi'\dot-\alpha))\), used in both directions, gives \(\varphi\dot-\alpha\equiv_\Gamma\varphi'\dot-\alpha\). For the second argument, right antitonicity does the same. Combining the two steps handles both arguments at once.

\textbf{Definition.} At the formula level \(\varphi\oplus\psi:=\neg(\neg\varphi\dot-\psi)\). Up to \(\equiv_\Gamma\) it is commutative and associative, has any theorem as neutral element and its negation as absorbing element, satisfies Chang's axiom, and \(\varphi\dot-\psi\equiv\neg(\neg\varphi\oplus\psi)\).

\emph{Proof.} Each identity reduces, by the congruence lemmas, to an equivalence between implications that is an instance of exchange, contraposition, double negation or (A3).

\textbf{Definition} (\texttt{Luk\allowbreak{}Lind\allowbreak{}T\ Γ}). The quotient of formulae by \(\equiv_\Gamma\), with \(\neg[\varphi]=[\neg\varphi]\), \([\varphi]\oplus[\psi]=[\varphi\oplus\psi]\) and \(0=[\psi\dot-\psi]\) for any \(\psi\) (all choices give the same class).

\textbf{Theorem} (\texttt{inst\allowbreak{}MV\allowbreak{}Algebra}). \(\mathrm{Lind}(\Gamma)\) is an MV-algebra, its truncated subtraction is \([\varphi]\ominus[\psi]=[\varphi\dot-\psi]\), and \([\varphi]=0\) iff \(\Gamma\vdash\varphi\) (\texttt{mk\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}iff}).

\emph{Proof.} The operations are well defined on classes by the congruence lemma. The MV-algebra axioms are associativity and commutativity of \(\oplus\), the neutral element \(0\), \(\neg\neg x=x\), absorption \(x\oplus\neg0=\neg0\) and Chang's axiom. Each is the class version of one of the formula-level equivalences listed above, and double negation is \texttt{Provable\allowbreak{}Eq.\allowbreak{}neg\_\allowbreak{}neg}. The truncated subtraction of the MV-algebra is \(x\ominus y=\neg(\neg x\oplus y)\), and on classes this is \([\varphi\dot-\psi]\) by the equivalence \(\varphi\dot-\psi\equiv\neg(\neg\varphi\oplus\psi)\). Finally \([\varphi]=0=[\psi\dot-\psi]\) means \(\varphi\equiv_\Gamma\psi\dot-\psi\), which holds iff \(\Gamma\vdash\varphi\) by the first lemma.

\textbf{Theorem} (\texttt{provable\_\allowbreak{}iff\_\allowbreak{}eval\allowbreak{}MV\_\allowbreak{}canonical}). Evaluating \(\varphi\) in \(\mathrm{Lind}(\Gamma)\) at the canonical assignment \(i\mapsto[P_i]\) returns \([\varphi]\); hence \(\Gamma\vdash\varphi\) iff \(\varphi\) evaluates to \(0\) there.

\emph{Proof.} First, \(\varphi\) evaluates to its own class \([\varphi]\), by induction on \(\varphi\). A variable \(P_i\) evaluates to \([P_i]\) by the choice of assignment. For \(\alpha\dot-\beta\) and \(\neg\alpha\), the operations of \(\mathrm{Lind}(\Gamma)\) act on classes by \([\alpha]\ominus[\beta]=[\alpha\dot-\beta]\) and \(\neg[\alpha]=[\neg\alpha]\), so the induction hypotheses give the result. Second, \([\varphi]=0\) iff \(\Gamma\vdash\varphi\): the zero of the algebra is the class \([\varphi\dot-\varphi]\), and \([\varphi]=[\varphi\dot-\varphi]\) holds exactly when \(\Gamma\) proves \(\varphi\).

\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukLindenbaum.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukLindenbaum.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--426)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
lemma msub_mk (φ ψ : LukPropForm ι) :
    MVAlgebra.msub (mk φ : LukLindT Γ) (mk ψ) = mk (φ.tsub ψ) :=
  ((mk_eq_iff).2 (ProvableEq.tsub_eq_msub φ ψ)).symm

/-- Evaluating a formula in its own Lindenbaum algebra, at the canonical assignment
    `i ↦ [var i]`, returns its class. -/
lemma evalMV_mk (φ : LukPropForm ι) :
    evalMV (A := LukLindT Γ) (fun i => mk (.var i)) φ = mk φ := by
  induction φ with
  | var i => rfl
  | tsub φ ψ ihφ ihψ =>
    simp only [evalMV, ihφ, ihψ]
    exact msub_mk φ ψ
  | neg φ ih =>
    simp only [evalMV, ih]
    rfl

/-- `Γ ⊢ φ` iff `φ` evaluates to `0` at the canonical assignment of the Lindenbaum
    algebra of `Γ`. -/
theorem provable_iff_evalMV_canonical (φ : LukPropForm ι) :
    Provable Γ φ ↔ evalMV (A := LukLindT Γ) (fun i => mk (.var i)) φ = 0 := by
  rw [evalMV_mk, mk_eq_zero_iff]

end LukLind

end ContinuousFOL
\end{lstlisting}

\hypertarget{linear-extensions-and-totally-ordered-lindenbaum-algebras}{%
\subsection{Linear extensions and totally ordered Lindenbaum algebras}\label{linear-extensions-and-totally-ordered-lindenbaum-algebras}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
In Chang's proof one passes from an arbitrary unprovable formula to a premise set under which any two formulae are comparable; its Lindenbaum algebra is then a chain.
\end{sourcequote}

Order in the Lindenbaum algebra corresponds to provability of \(\alpha\dot-\beta\); every premise set that does not prove \(\varphi\) extends to a \emph{linear} one (any two formulae comparable) that still does not prove \(\varphi\); and the Lindenbaum algebra of a linear set is totally ordered.

\textbf{Lemma.} In \(\mathrm{Lind}(\Gamma)\): \([\varphi\dot-n\psi]=[\varphi]\ominus n[\psi]\), and \([\alpha]\le[\beta]\) iff \(\Gamma\vdash\alpha\dot-\beta\).

\emph{Proof.} The first identity is by induction on \(n\). For \(n=0\) both sides are \([\varphi]\). Here \(n[\psi]\) is the \(n\)-fold sum \([\psi]\oplus\cdots\oplus[\psi]\). In the step, \([(\varphi\dot-n\psi)\dot-\psi]=([\varphi]\ominus n[\psi])\ominus[\psi]\), because \(\ominus\) on classes is \(\dot-\) on representatives. The MV-identity \((x\ominus a)\ominus b=x\ominus(a\oplus b)\) turns this into \([\varphi]\ominus(n+1)[\psi]\). For the second, \([\alpha]\le[\beta]\) means \([\alpha]\ominus[\beta]=0\), that is \([\alpha\dot-\beta]=0\), which holds iff \(\Gamma\vdash\alpha\dot-\beta\).

\textbf{Definition} (\texttt{Is\allowbreak{}Linear}). \(\Delta\) is linear if for all \(\alpha,\beta\), \(\Delta\vdash\alpha\dot-\beta\) or \(\Delta\vdash\beta\dot-\alpha\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}linear\_\allowbreak{}extension}). If \(\Gamma\nvdash\varphi\), there is a linear \(\Delta\supseteq\Gamma\) with \(\Delta\nvdash\varphi\).

\emph{Proof.} The family of sets \(\Delta\supseteq\Gamma\) with \(\Delta\nvdash\varphi\) is closed under unions of nonempty chains, because a proof uses only finitely many premises and those lie in one member of the chain. By Zorn's lemma it has a maximal member \(\Delta\). Suppose \(\Delta\) proves neither \(\alpha\dot-\beta\) nor \(\beta\dot-\alpha\). By maximality, \(\Delta\cup\{\alpha\dot-\beta\}\vdash\varphi\) and \(\Delta\cup\{\beta\dot-\alpha\}\vdash\varphi\), and the weak deduction theorem gives \(\Delta\vdash\varphi\dot-n(\alpha\dot-\beta)\) and \(\Delta\vdash\varphi\dot-m(\beta\dot-\alpha)\). In \(\mathrm{Lind}(\Delta)\), with \(x=[\varphi]\), \(p=[\alpha]\ominus[\beta]\), \(q=[\beta]\ominus[\alpha]\), this says \(x\le(n+m)p\) and \(x\le(n+m)q\). By prelinearity \(p\wedge q=0\), hence \((n+m)p\wedge(n+m)q=0\) and \(x\le0\), i.e.~\(\Delta\vdash\varphi\), a contradiction.

\textbf{Lemma} (\texttt{le\_\allowbreak{}total\_\allowbreak{}of\_\allowbreak{}is\allowbreak{}Linear}). If \(\Delta\) is linear, the order of \(\mathrm{Lind}(\Delta)\) is total.

\emph{Proof.} Every element is a class \([\alpha]\). Linearity of \(\Delta\) says that for all \(\alpha,\beta\) either \(\Delta\vdash\alpha\dot-\beta\) or \(\Delta\vdash\beta\dot-\alpha\), which by the previous lemma means \([\alpha]\le[\beta]\) or \([\beta]\le[\alpha]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukLinearTheory.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukLinearTheory.lean}}\\*\nopagebreak


\hypertarget{soundness-of-ux142ukasiewicz-propositional-logic}{%
\subsection{Soundness of Łukasiewicz propositional logic}\label{soundness-of-ux142ukasiewicz-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Axioms (A1)--(A4) (paraphrase)}
The paper notes that both propositional proof systems are sound: whatever is provable from \(\Sigma\) is true in every model of \(\Sigma\). This is the easy direction of the completeness facts.
\end{sourcequote}

Every axiom (A1)--(A4) evaluates to \(0\), and therefore \(\Sigma\vdash^{\mathrm L}\varphi\) implies \(\Sigma\models^{\mathrm L}\varphi\).

\textbf{Lemma} (\texttt{axiom\_\allowbreak{}eval\_\allowbreak{}zero}). Every instance of (A1)--(A4) has value \(0\) under every \([0,1]\)-valued assignment.

\emph{Proof.} Write \(a,b,c\) for the values of \(\varphi,\psi,\chi\). (A1) says \((a\dot-b)\dot-a=0\), true because \(a\dot-b\le a\) for \(a,b\ge0\). (A2) is the real inequality \((c\dot-a)\dot-(c\dot-b)\le b\dot-a\). (A3) holds because both \(a\dot-(a\dot-b)\) and \(b\dot-(b\dot-a)\) equal \(\min(a,b)\). (A4) holds because \((1-b)\dot-(1-a)=a\dot-b\).

\textbf{Theorem} (\texttt{soundness}). If \(\Sigma\vdash\varphi\) then \(\Sigma\models\varphi\).

\emph{Proof.} Induction on the derivation. Axioms have value \(0\) by the lemma, and hypotheses have value \(0\) in every model of \(\Sigma\). For modus ponens, if a model gives \(\varphi\) and \(\psi\dot-\varphi\) the value \(0\), then \(v(\psi)\le v(\varphi)=0\), so \(v(\psi)=0\) because values are nonnegative.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukPropFormSoundness.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukPropFormSoundness.lean}}\\*\nopagebreak


\hypertarget{changs-completeness-theorem-proof-of-fact-4.1}{%
\subsection{Chang's completeness theorem (proof of Fact 4.1)}\label{changs-completeness-theorem-proof-of-fact-4.1}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
Weak completeness of Łukasiewicz logic: a formula is true under every truth assignment exactly when it is provable from the axioms alone.
\end{sourcequote}

Assembles Chang's proof: an unprovable formula stays unprovable in some linear theory, whose Lindenbaum algebra is a chain in which the formula is non-zero, hence it is non-zero under some real assignment.

\textbf{Theorem} (\texttt{provable\_\allowbreak{}of\_\allowbreak{}entails\_\allowbreak{}empty}). If \(\models\varphi\) then \(\vdash\varphi\).

\emph{Proof.} Suppose \(\nvdash\varphi\). Extend the empty premise set to a linear \(\Delta\) with \(\Delta\nvdash\varphi\). The Lindenbaum algebra \(\mathrm{Lind}(\Delta)\) is totally ordered, and \(0\neq1\) there, since otherwise \([\varphi]\le1=0\) would give \(\Delta\vdash\varphi\); so it is an MV-chain. At the canonical assignment \(\varphi\) evaluates to \([\varphi]\neq0\). By the chain-group construction and the transfer to the reals, there is a \([0,1]\)-valued assignment \(w\) with \(w(\varphi)\neq0\), contradicting \(\models\varphi\).

\textbf{Theorem} (\texttt{entails\_\allowbreak{}empty\_\allowbreak{}iff\_\allowbreak{}provable}). \(\models\varphi\) iff \(\vdash\varphi\).

\emph{Proof.} From left to right is the preceding theorem (provability of every tautology). From right to left is soundness: every axiom has value \(0\) under every assignment, and modus ponens preserves value \(0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukChang.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukChang.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukLinearTheory
public import ContinuousFOL.LukasiewiczAndContinuous.ChainGroup
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormSoundness

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

/-- Completeness direction of Fact 4.1: `⊨ φ → ⊢ φ`. -/
theorem provable_of_entails_empty {I : Type*} (φ : LukPropForm I) (h : Entails ∅ φ) :
    Provable ∅ φ := by
  by_contra hφ
  have : Inhabited (LukPropForm I) := ⟨φ⟩
  obtain ⟨Δ, -, hΔφ, hlin⟩ := exists_linear_extension ∅ φ hφ
  have : MVAlgebra.MVChain (LukLindT Δ) :=
    { total := LukLind.le_total_of_isLinear hlin
      zero_ne_one := by
        intro h01
        apply hΔφ
        apply (LukLind.mk_eq_zero_iff φ).mp
        have hle := MVAlgebra.le_one (LukLind.mk φ : LukLindT Δ)
        rw [← h01] at hle
        exact MVAlgebra.le_zero_iff.mp hle }
  have hne : evalMV (A := LukLindT Δ) (fun i => LukLind.mk (.var i)) φ ≠ 0 := fun h0 =>
    hΔφ ((LukLind.provable_iff_evalMV_canonical φ).mpr h0)
  obtain ⟨w, hw, hev⟩ := exists_real_of_evalMV_chain_ne_zero _ φ hne
  exact hev (h w ⟨hw, fun _ hm => by simp at hm⟩)

/-- Fact 4.1 (proof): `⊨ φ ↔ ⊢ φ`. -/
theorem entails_empty_iff_provable {I : Type*} (φ : LukPropForm I) :
    Entails ∅ φ ↔ Provable ∅ φ :=
  ⟨provable_of_entails_empty φ, soundness⟩

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{finite-strong-completeness-for-ux142ukasiewicz-logic}{%
\subsection{Finite strong completeness for Łukasiewicz logic}\label{finite-strong-completeness-for-ux142ukasiewicz-logic}}

From weak completeness and the semantic and syntactic iteration (deduction) theorems: for a finite premise set \(\Sigma\), \(\Sigma\models\varphi\) implies \(\Sigma\vdash\varphi\).

\textbf{Theorem} (\texttt{provable\_\allowbreak{}of\_\allowbreak{}entails\_\allowbreak{}finset}). If \(\Sigma\) is a finite set of Łukasiewicz formulae and \(\Sigma\models\varphi\), then \(\Sigma\vdash\varphi\).

\emph{Proof.} Induction on \(\Sigma\), simultaneously for all \(\varphi\). For \(\Sigma=\emptyset\) this is weak completeness. If \(\Sigma=\Sigma_0\cup\{\psi\}\) and \(\Sigma\models\varphi\), the semantic iteration lemma gives \(n\) with \(\Sigma_0\models\varphi\dot-n\psi\); by induction \(\Sigma_0\vdash\varphi\dot-n\psi\), and the deduction theorem turns this into \(\Sigma_0\cup\{\psi\}\vdash\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/LukFiniteStrong.lean}{ContinuousFOL/LukasiewiczAndContinuous/LukFiniteStrong.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.LukChang
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormSemanticIteration
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormDeduction

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace LukPropForm

/-- Finite strong completeness for Łukasiewicz logic: `Σ ⊨ φ → Σ ⊢ φ`, `Σ` finite. -/
theorem provable_of_entails_finset {I : Type*} (hypSet : Finset (LukPropForm I)) :
    ∀ φ : LukPropForm I, Entails (↑hypSet : Set (LukPropForm I)) φ →
      Provable (↑hypSet : Set (LukPropForm I)) φ := by
  induction hypSet using Finset.induction_on with
  | empty =>
    intro φ h
    rw [Finset.coe_empty] at h ⊢
    exact provable_of_entails_empty φ h
  | insert ψ Γ₀ _ ih =>
    intro φ h
    rw [Finset.coe_insert, Set.insert_eq, Set.union_comm] at h ⊢
    obtain ⟨n, hn⟩ := semantic_iteration Γ₀ φ ψ h
    exact (deduction_theorem (↑Γ₀) φ ψ).mpr ⟨n, ih _ hn⟩

end LukPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{continuous-logic-reduced-to-ux142ukasiewicz-logic-proof-of-fact-4.5}{%
\subsection{Continuous logic reduced to Łukasiewicz logic (proof of Fact 4.5)}\label{continuous-logic-reduced-to-ux142ukasiewicz-logic-proof-of-fact-4.5}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Fact 4.5 (paraphrase)}
For finite premise sets continuous propositional logic is strongly complete: if finitely many premises semantically force \(\varphi\), then \(\varphi\) is derivable from them.
\end{sourcequote}

Treats each half-formula \(\tfrac12\chi\) as a new propositional atom, so that continuous formulae become Łukasiewicz formulae; adding the finitely many relevant instances of (A5) and (A6) as premises forces the new atoms to take the value of \(\tfrac12\chi\), and finite strong completeness for Łukasiewicz logic then yields Fact 4.5.

\textbf{Definitions.} \texttt{to\allowbreak{}Luk} reads a continuous formula as a Łukasiewicz formula over the variables \(I\sqcup\{\text{continuous formulae}\}\), replacing each \(\tfrac12\chi\) by the atom \([\chi]\); \texttt{of\allowbreak{}Luk} substitutes back \(\tfrac12\chi\) for \([\chi]\), and \(\mathrm{ofLuk}(\mathrm{toLuk}\,\varphi)=\varphi\). Let \(\mathrm{sub}(\varphi)\) be the finite set of subformulae of \(\varphi\) and \(A_5(\chi)\), \(A_6(\chi)\) the instances of (A5) and (A6) at \(\chi\).

\textbf{Lemma} (\texttt{provable\_\allowbreak{}of\allowbreak{}Luk}). A Łukasiewicz proof from \(S\) becomes, after substitution, a continuous-logic proof of \(\mathrm{ofLuk}\,\varphi\) from \(\mathrm{ofLuk}[S]\).

\emph{Proof.} Induction on the proof: axioms (A1)--(A4) substitute to axioms, premises to premises, and modus ponens to modus ponens.

\textbf{Lemma} (\texttt{provable\_\allowbreak{}cut}). If \(S\vdash\varphi\) and every member of \(S\) is provable from \(T\), then \(T\vdash\varphi\).

\emph{Proof.} Induction on the derivation of \(\varphi\) from \(S\). Axioms are provable from any set. A premise \(\varphi\in S\) is provable from \(T\) by hypothesis. If \(\varphi\) comes by modus ponens from \(\psi\) and \(\varphi\dot-\psi\), both are provable from \(T\) by induction, and modus ponens gives \(\varphi\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}to\allowbreak{}Luk}). Let \(w\) be a \([0,1]\)-assignment on the extended variables. If \(w\) gives value \(0\) to \(\mathrm{toLuk}(A_5(\chi))\) and \(\mathrm{toLuk}(A_6(\chi))\) for every \(\tfrac12\chi\) occurring in \(\psi\), then the Łukasiewicz value of \(\mathrm{toLuk}\,\psi\) under \(w\) equals the continuous value of \(\psi\) under the restriction of \(w\) to \(I\).

\emph{Proof.} Induction on \(\psi\). The only nontrivial case is \(\tfrac12\chi\): the two axiom instances say \(w([\chi])\dot-(\chi\dot-w([\chi]))=0\) and \((\chi\dot-w([\chi]))\dot-w([\chi])=0\), which together force \(w([\chi])=\chi/2\).

\textbf{Theorem} (\texttt{entails\_\allowbreak{}finset\_\allowbreak{}iff\_\allowbreak{}provable}, Fact 4.5). For finite \(\Sigma\): \(\Sigma\models\varphi\) iff \(\Sigma\vdash\varphi\).

\emph{Proof.} Soundness gives one direction. For the other, let \(C\) be the subformulae of \(\varphi\) and of the members of \(\Sigma\), \(H\) the (A5)/(A6) instances for all \(\tfrac12\chi\in C\), and \(L=\mathrm{toLuk}[\Sigma\cup H]\), a finite set. Any \([0,1]\)-assignment satisfying \(L\) evaluates every relevant formula as in continuous logic, so it satisfies \(\Sigma\) and hence gives \(\mathrm{toLuk}\,\varphi\) the value \(0\); thus \(L\models\mathrm{toLuk}\,\varphi\). By finite strong completeness of Łukasiewicz logic \(L\vdash\mathrm{toLuk}\,\varphi\); substituting back gives \(\Sigma\cup H\vdash\varphi\) in continuous logic. Every member of \(H\) is an axiom, so the cut lemma gives \(\Sigma\vdash\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLFromLuk.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLFromLuk.lean}}\\*\nopagebreak


\hypertarget{weak-deduction-theorem-for-continuous-propositional-logic}{%
\subsection{Weak deduction theorem for continuous propositional logic}\label{weak-deduction-theorem-for-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~16, Theorem 8.1 (paraphrase)}
The same weak deduction theorem holds in continuous propositional logic: a hypothesis can be discharged at the cost of subtracting it finitely many times from the conclusion.
\end{sourcequote}

The same derived rules and weak deduction theorem as for Łukasiewicz logic, for continuous propositional formulae (the extra axioms (A5), (A6) are never needed in these derivations, only allowed).

\textbf{Notation.} Write \(\varphi\to\psi\) for \(\psi\dot-\varphi\) (so ``\(\to\)'' is provable exactly when the consequent is at most the antecedent), and \(\varphi\vee\psi\) for \((\varphi\to\psi)\to\psi\).

\textbf{Lemma} (monotonicity, compactness). If \(\Gamma\subseteq\Gamma'\) and \(\Gamma\vdash\varphi\) then \(\Gamma'\vdash\varphi\). If \(\Gamma\vdash\varphi\) then some finite \(\Gamma_0\subseteq\Gamma\) proves \(\varphi\).

\emph{Proof.} Induction on derivations; for compactness, the finite set is the union of the finite sets of the premises of modus ponens.

\textbf{Lemma} (derived rules). The following are provable from any \(\Gamma\), following Rose and Rosser: syllogism \((\varphi\to\psi)\to((\psi\to\chi)\to(\varphi\to\chi))\), which is (A2); \(\varphi\to(\psi\vee\varphi)\) and \(\varphi\to(\varphi\vee\psi)\); exchange of antecedents \((\varphi\to(\psi\to\chi))\to(\psi\to(\varphi\to\chi))\); reflexivity \(\varphi\to\varphi\); prefixing \((\varphi\to\psi)\to((\chi\to\varphi)\to(\chi\to\psi))\); and congruence of \(\dot-\) in its left argument, \((\varphi\to\psi)\to((\varphi\dot-\alpha)\to(\psi\dot-\alpha))\).

\emph{Proof.} Each is a short chain of instances of (A1)--(A4) (the halving axioms are not needed) combined by modus ponens, transcribed from the Hilbert-style derivations of Rose and Rosser.

\textbf{Lemma} (iterated subtraction). (i) If \(\vdash\varphi\to\psi\) and \(\vdash\varphi\dot-n\alpha\) then \(\vdash\psi\dot-n\alpha\). (ii) \(\vdash(\beta\dot-\gamma)\dot-n\alpha\ \to\ (\beta\dot-n\alpha)\dot-\gamma\). (iii) \((\beta\dot-n\alpha)\dot-m\alpha\) is literally \(\beta\dot-(n+m)\alpha\). (iv) From \(\vdash(\beta\dot-\gamma)\dot-n\alpha\) and \(\vdash\gamma\dot-m\alpha\) infer \(\vdash\beta\dot-(n+m)\alpha\). (v) If \(\Gamma\vdash\psi\) and \(\Gamma\vdash\varphi\dot-n\psi\) then \(\Gamma\vdash\varphi\). (vi) The value of \(\psi\dot-n\varphi\) is the real iterate \(v(\psi)\dot-n\,v(\varphi)\).

\emph{Proof.} (i) and (ii) by induction on \(n\) using congruence and the commutation \(((\beta\dot-\gamma)\dot-\alpha)\to((\beta\dot-\alpha)\dot-\gamma)\). (iii) by induction on \(m\). (iv) combines (ii), (iii) and one modus ponens with \(\gamma\dot-m\alpha\) moved to the front. (v) applies modus ponens \(n\) times, peeling one copy of \(\psi\) each time. (vi) by induction on \(n\).

\textbf{Theorem} (\texttt{deduction\_\allowbreak{}theorem}, weak deduction theorem). \(\Gamma\cup\{\psi\}\vdash\varphi\) if and only if \(\Gamma\vdash\varphi\dot-n\psi\) for some \(n\).

\emph{Proof.} (\(\Leftarrow\)) \(\Gamma\cup\{\psi\}\) proves both \(\psi\) and \(\varphi\dot-n\psi\), so it proves \(\varphi\) by (v). (\(\Rightarrow\)) Induction on the derivation of \(\varphi\) from \(\Gamma\cup\{\psi\}\). Axioms and members of \(\Gamma\) are proved from \(\Gamma\) with \(n=0\). The hypothesis \(\psi\) itself gives \(\psi\dot-1\psi=\psi\dot-\psi\), which is provable by reflexivity. If \(\varphi\) was obtained by modus ponens from \(\alpha\) and \(\varphi\dot-\alpha\), the induction hypotheses give \(\Gamma\vdash\alpha\dot-n\psi\) and \(\Gamma\vdash(\varphi\dot-\alpha)\dot-m\psi\), and (iv) combines them into \(\Gamma\vdash\varphi\dot-(m+n)\psi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropFormDeduction.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropFormDeduction.lean}}\\*\nopagebreak


\hypertarget{compactness-consistency-and-approximated-completeness-proofs-of-facts-4.24.4}{%
\subsection{Compactness, consistency and approximated completeness (proofs of Facts 4.2--4.4)}\label{compactness-consistency-and-approximated-completeness-proofs-of-facts-4.24.4}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.2 (paraphrase)}
For Łukasiewicz logic a set of formulae is consistent precisely when some truth assignment satisfies it.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.3 (paraphrase)}
The same equivalence of consistency and satisfiability holds for continuous propositional logic.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.4 (paraphrase)}
Approximated strong completeness: \(\Sigma\) semantically implies \(\varphi\) exactly when \(\Sigma\) proves \(\varphi\dot-2^{-n}\) for every \(n\); in other words entailment is the limit of provable approximations, without requiring \(\Sigma\) to prove \(\varphi\) itself.
\end{sourcequote}

Compactness of \([0,1]^I\) (Tychonoff) and continuity of evaluation give propositional compactness; combined with finite strong completeness this proves Facts 4.2 and 4.3 (with the added premise that there is at least one propositional variable, and with a counterexample when there is none) and Fact 4.4.

\textbf{Lemma} (\texttt{exists\_\allowbreak{}common\_\allowbreak{}zero}). If continuous functions \(f_j:[0,1]^I\to\mathbb R\) have a common zero in the cube on every finite subfamily, they have a common zero in the cube.

\emph{Proof.} Suppose there is no common zero, so the zero sets \(Z_j=f_j^{-1}(0)\), which are closed by continuity, have empty intersection with the cube. The cube \([0,1]^I\) is compact by Tychonoff's theorem. So already finitely many of them, say \(Z_j\) for \(j\in s\), have empty intersection with the cube. This contradicts the hypothesis that the finite subfamily indexed by \(s\) has a common zero in the cube.

\textbf{Lemma.} For a Łukasiewicz or continuous formula, \(v\mapsto v(\varphi)\) is continuous on \(\mathbb R^I\).

\emph{Proof.} Induction on \(\varphi\). A variable gives a coordinate projection, which is continuous, and each connective composes continuous functions with one of the continuous maps \((x,y)\mapsto\max(x-y,0)\), \(x\mapsto1-x\) and \(x\mapsto x/2\).

\textbf{Theorem} (\texttt{satisfiable\_\allowbreak{}of\_\allowbreak{}finite}, compactness). A set of formulae is satisfiable if each finite subset is.

\emph{Proof.} Consider the family of functions \(v\mapsto v(\varphi)\), one for each \(\varphi\in\Gamma\); they are continuous by the previous lemma. A finite subfamily corresponds to a finite set \(\Gamma_0\subseteq\Gamma\), which is satisfiable by hypothesis, so the subfamily has a common zero in the cube. By \texttt{exists\_\allowbreak{}common\_\allowbreak{}zero} the whole family has a common zero \(v\in[0,1]^I\), and then \(v(\varphi)=0\) for every \(\varphi\in\Gamma\), i.e.~\(v\) satisfies \(\Gamma\).

\textbf{Theorem} (\texttt{satisfiable\_\allowbreak{}of\_\allowbreak{}consistent}). For any \(I\), a consistent \(\Gamma\) is satisfiable (Łukasiewicz and continuous versions).

\emph{Proof.} If not, compactness gives a finite unsatisfiable \(\Gamma_0\subseteq\Gamma\). Then \(\Gamma_0\models\varphi\) vacuously for every \(\varphi\), so by finite strong completeness \(\Gamma_0\vdash\varphi\) and hence \(\Gamma\vdash\varphi\) for every \(\varphi\): \(\Gamma\) is inconsistent.

\textbf{Theorem} (\texttt{consistent\_\allowbreak{}of\_\allowbreak{}satisfiable}). If there is at least one propositional variable \(P\), a satisfiable \(\Gamma\) is consistent.

\emph{Proof.} Let \(v\) satisfy \(\Gamma\). The formula \(\neg(P\dot-P)\) has value \(1\) under \(v\), so by soundness it is not provable from \(\Gamma\).

\textbf{Theorem} (\texttt{consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable}, Facts 4.2 and 4.3). If \(I\) is nonempty, \(\Gamma\) is consistent iff it is satisfiable.

\emph{Proof.} Combine the two preceding theorems. The hypothesis that \(I\) is nonempty is used only in the direction from satisfiable to consistent.

\textbf{Theorem} (\texttt{consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable\_\allowbreak{}fails\_\allowbreak{}empty}). With no propositional variables the equivalence fails for \(\Gamma=\emptyset\).

\emph{Proof.} If \(I\) is empty there is no formula at all. By induction on formulae, a formula would have to contain a variable, and there is none to choose. Consistency of a set asks for some formula that it does not prove, so \(\emptyset\) is not consistent. On the other hand the empty assignment satisfies \(\emptyset\), since there is nothing to check.

\textbf{Theorem} (\texttt{entails\_\allowbreak{}iff\_\allowbreak{}forall\_\allowbreak{}provable\_\allowbreak{}tsub\_\allowbreak{}pow2Neg}, Fact 4.4). \(\Gamma\models\varphi\) iff \(\Gamma\vdash\varphi\dot-2^{-n}\) for all \(n\), where the constant \(2^{-n}\) is the dyadic formula built from \(\varphi\).

\emph{Proof.} (\(\Leftarrow\)) By soundness every model has \(v(\varphi)\le2^{-n}\) for all \(n\), hence \(v(\varphi)=0\). (\(\Rightarrow\)) Fix \(n\). The conditions ``every premise is \(0\)'' and ``\(2^{-n}\dot-\varphi=0\)'' (i.e.~\(\varphi\ge2^{-n}\)) have no common zero, since a common zero would be a model of \(\Gamma\) with \(\varphi\ne0\). By the compactness lemma some finite subfamily already has no common zero; let \(\Gamma_0\) be the premises occurring in it. Then \(\Gamma_0\models\varphi\dot-2^{-n}\), finite strong completeness gives \(\Gamma_0\vdash\varphi\dot-2^{-n}\), and monotonicity gives the claim for \(\Gamma\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/PropCompactness.lean}{ContinuousFOL/LukasiewiczAndContinuous/PropCompactness.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LukasiewiczAndContinuous.CLFromLuk
public import ContinuousFOL.Group1Axioms.CLPropForm.Dyadic
public import ContinuousFOL.Group1Axioms.DyadicCode.Val
public import ContinuousFOL.LukasiewiczAndContinuous.CLPropFormDeduction
public import Mathlib.Topology.Order.Compact
public import Mathlib.Topology.Instances.Real.Lemmas

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace PropCompactness

variable {I : Type*}

/-- The cube `[0, 1]^I`. -/
def cube : Set (I → ℝ) := Set.pi Set.univ (fun _ => Set.Icc 0 1)

lemma isCompact_cube : IsCompact (cube : Set (I → ℝ)) :=
  isCompact_univ_pi (fun _ => isCompact_Icc)

lemma mem_cube {v : I → ℝ} : v ∈ cube ↔ ∀ i, 0 ≤ v i ∧ v i ≤ 1 :=
  Set.mem_univ_pi

/-- Compactness: continuous conditions `f j = 0` that are finitely satisfiable in
    the cube are jointly satisfiable there. -/
theorem exists_common_zero {J : Type*} (f : J → (I → ℝ) → ℝ) (hf : ∀ j, Continuous (f j))
    (h : ∀ s : Finset J, ∃ v ∈ cube, ∀ j ∈ s, f j v = 0) :
    ∃ v ∈ cube, ∀ j, f j v = 0 := by
  by_contra hne
  push Not at hne
  obtain ⟨s, hs⟩ := isCompact_cube.elim_finite_subfamily_closed (fun j => f j ⁻¹' {0})
    (fun j => isClosed_singleton.preimage (hf j)) (by
      rw [Set.disjoint_iff]
      rintro v ⟨hv, hall⟩
      simp only [Set.mem_iInter, Set.mem_preimage, Set.mem_singleton_iff] at hall
      obtain ⟨j, hj⟩ := hne v hv
      exact hj (hall j))
  obtain ⟨v, hv, hvs⟩ := h s
  refine Set.disjoint_iff.mp hs ⟨hv, ?_⟩
  simp only [Set.mem_iInter, Set.mem_preimage, Set.mem_singleton_iff]
  exact hvs

lemma continuous_tsubR {X : Type*} [TopologicalSpace X] {f g : X → ℝ} (hf : Continuous f)
    (hg : Continuous g) : Continuous fun x => f x ∸ g x := by
  simp only [tsubR]
  exact (hf.sub hg).max continuous_const

end PropCompactness

open PropCompactness

/-! ### Łukasiewicz logic -/

namespace LukPropForm

variable {I : Type*}

lemma continuous_eval (φ : LukPropForm I) : Continuous fun v : I → ℝ => eval v φ := by
  induction φ with
  | var i => exact continuous_apply i
  | tsub φ ψ ihφ ihψ => exact continuous_tsubR ihφ ihψ
  | neg φ ih => exact continuous_const.sub ih

/-- Compactness: a premise set is satisfiable if all its finite subsets are. -/
theorem satisfiable_of_finite (Γ : Set (LukPropForm I))
    (h : ∀ Γ₀ : Finset (LukPropForm I), (↑Γ₀ : Set (LukPropForm I)) ⊆ Γ → Satisfiable (↑Γ₀ : Set (LukPropForm I))) :
    Satisfiable Γ := by
  obtain ⟨v, hv, hall⟩ := exists_common_zero (J := Γ) (fun j v => eval v j.1)
    (fun j => continuous_eval j.1) (by
      intro s
      obtain ⟨v, hv⟩ := h (s.image Subtype.val) (by
        intro x hx
        obtain ⟨j, -, rfl⟩ := Finset.mem_image.mp (Finset.mem_coe.mp hx)
        exact j.2)
      exact ⟨v, mem_cube.mpr hv.1, fun j hj =>
        hv.2 _ (Finset.mem_coe.mpr (Finset.mem_image_of_mem _ hj))⟩)
  exact ⟨v, mem_cube.mp hv, fun φ hφ => hall ⟨φ, hφ⟩⟩

/-- Fact 4.2, consistent ⇒ satisfiable (any `I`). -/
theorem satisfiable_of_consistent (Γ : Set (LukPropForm I)) (h : Consistent Γ) :
    Satisfiable Γ := by
  by_contra hs
  have : ∃ Γ₀ : Finset (LukPropForm I), (↑Γ₀ : Set (LukPropForm I)) ⊆ Γ ∧
      ¬ Satisfiable (↑Γ₀ : Set (LukPropForm I)) := by
    by_contra h'
    push Not at h'
    exact hs (satisfiable_of_finite Γ h')
  obtain ⟨Γ₀, hsub, hns⟩ := this
  obtain ⟨φ, hφ⟩ := h
  exact hφ (mono hsub (provable_of_entails_finset Γ₀ φ (fun v hv => absurd ⟨v, hv⟩ hns)))

/-- Fact 4.2, satisfiable ⇒ consistent, when there is a propositional variable. -/
theorem consistent_of_satisfiable [Nonempty I] (Γ : Set (LukPropForm I))
    (h : Satisfiable Γ) : Consistent Γ := by
  obtain ⟨v, hv⟩ := h
  let i : I := Classical.arbitrary I
  refine ⟨.neg (.tsub (.var i) (.var i)), fun hp => ?_⟩
  have := soundness hp v hv
  simp [eval, tsubR] at this

/-- Fact 4.2 when `I` is nonempty. -/
theorem consistent_iff_satisfiable [Nonempty I] (Γ : Set (LukPropForm I)) :
    Consistent Γ ↔ Satisfiable Γ :=
  ⟨satisfiable_of_consistent Γ, consistent_of_satisfiable Γ⟩

lemma isEmpty_of_empty (φ : LukPropForm Empty) : False := by
  induction φ with
  | var i => exact i.elim
  | tsub _ _ ih _ => exact ih
  | neg _ ih => exact ih

/-- With no propositional variables, `∅` is satisfiable but not consistent. -/
theorem consistent_iff_satisfiable_fails_empty :
    ¬ (Consistent (∅ : Set (LukPropForm Empty)) ↔ Satisfiable (∅ : Set (LukPropForm Empty))) := by
  intro h
  obtain ⟨φ, -⟩ := h.mpr ⟨fun i => i.elim, fun i => i.elim, fun _ hφ => absurd hφ (Set.notMem_empty _)⟩
  exact isEmpty_of_empty φ

end LukPropForm

/-! ### Continuous propositional logic -/

namespace CLPropForm

variable {I : Type*}

lemma continuous_eval (φ : CLPropForm I) : Continuous fun v : I → ℝ => eval v φ := by
  induction φ with
  | var i => exact continuous_apply i
  | tsub φ ψ ihφ ihψ => exact continuous_tsubR ihφ ihψ
  | neg φ ih => exact continuous_const.sub ih
  | half φ ih => exact ih.div_const 2

theorem satisfiable_of_finite (Γ : Set (CLPropForm I))
    (h : ∀ Γ₀ : Finset (CLPropForm I), (↑Γ₀ : Set (CLPropForm I)) ⊆ Γ → Satisfiable (↑Γ₀ : Set (CLPropForm I))) :
    Satisfiable Γ := by
  obtain ⟨v, hv, hall⟩ := exists_common_zero (J := Γ) (fun j v => eval v j.1)
    (fun j => continuous_eval j.1) (by
      intro s
      obtain ⟨v, hv⟩ := h (s.image Subtype.val) (by
        intro x hx
        obtain ⟨j, -, rfl⟩ := Finset.mem_image.mp (Finset.mem_coe.mp hx)
        exact j.2)
      exact ⟨v, mem_cube.mpr hv.1, fun j hj =>
        hv.2 _ (Finset.mem_coe.mpr (Finset.mem_image_of_mem _ hj))⟩)
  exact ⟨v, mem_cube.mp hv, fun φ hφ => hall ⟨φ, hφ⟩⟩

/-- Fact 4.3, consistent ⇒ satisfiable (any `I`). -/
theorem satisfiable_of_consistent (Γ : Set (CLPropForm I)) (h : Consistent Γ) :
    Satisfiable Γ := by
  by_contra hs
  have : ∃ Γ₀ : Finset (CLPropForm I), (↑Γ₀ : Set (CLPropForm I)) ⊆ Γ ∧
      ¬ Satisfiable (↑Γ₀ : Set (CLPropForm I)) := by
    by_contra h'
    push Not at h'
    exact hs (satisfiable_of_finite Γ h')
  obtain ⟨Γ₀, hsub, hns⟩ := this
  obtain ⟨φ, hφ⟩ := h
  exact hφ (mono hsub (provable_of_entails_finset Γ₀ φ (fun v hv => absurd ⟨v, hv⟩ hns)))

/-- Fact 4.3, satisfiable ⇒ consistent, when there is a propositional variable. -/
theorem consistent_of_satisfiable [Nonempty I] (Γ : Set (CLPropForm I))
    (h : Satisfiable Γ) : Consistent Γ := by
  obtain ⟨v, hv⟩ := h
  let i : I := Classical.arbitrary I
  refine ⟨.neg (.tsub (.var i) (.var i)), fun hp => ?_⟩
  have := soundness hp v hv
  simp [eval, tsubR] at this

/-- Fact 4.3 when `I` is nonempty. -/
theorem consistent_iff_satisfiable [Nonempty I] (Γ : Set (CLPropForm I)) :
    Consistent Γ ↔ Satisfiable Γ :=
  ⟨satisfiable_of_consistent Γ, consistent_of_satisfiable Γ⟩

lemma isEmpty_of_empty (φ : CLPropForm Empty) : False := by
  induction φ with
  | var i => exact i.elim
  | tsub _ _ ih _ => exact ih
  | neg _ ih => exact ih
  | half _ ih => exact ih

/-- With no propositional variables, `∅` is satisfiable but not consistent. -/
theorem consistent_iff_satisfiable_fails_empty :
    ¬ (Consistent (∅ : Set (CLPropForm Empty)) ↔ Satisfiable (∅ : Set (CLPropForm Empty))) := by
  intro h
  obtain ⟨φ, -⟩ := h.mpr ⟨fun i => i.elim, fun i => i.elim, fun _ hφ => absurd hφ (Set.notMem_empty _)⟩
  exact isEmpty_of_empty φ

lemma eval_dyadic' (v : I → ℝ) (a : CLPropForm I) (d : DyadicCode) :
    eval v (dyadic a d) = d.val := by
  induction d with
  | one => simp [dyadic, one, eval, DyadicCode.val, tsubR]
  | neg d ih => simp only [dyadic, eval, DyadicCode.val, ih]
  | tsub d e ihd ihe => simp only [dyadic, eval, DyadicCode.val, ihd, ihe]
  | half d ih => simp only [dyadic, eval, DyadicCode.val, ih]

lemma pow2Neg_pos (n : ℕ) : 0 < (DyadicCode.pow2Neg n).val := by
  rw [DyadicCode.val_pow2Neg]; positivity

/-- Fact 4.4 (Approximated strong completeness). -/
theorem entails_iff_forall_provable_tsub_pow2Neg (Γ : Set (CLPropForm I)) (φ : CLPropForm I) :
    Entails Γ φ ↔ ∀ n : ℕ, Provable Γ (.tsub φ (dyadic φ (.pow2Neg n))) := by
  constructor
  · intro h n
    set d := dyadic φ (DyadicCode.pow2Neg n) with hd
    have hdv : ∀ v, eval v d = (DyadicCode.pow2Neg n).val := fun v => eval_dyadic' v φ _
    have hpos := pow2Neg_pos n
    -- conditions: the premises, and `d ∸ φ = 0` (i.e. `φ ≥ 2⁻ⁿ`)
    let f : Option Γ → (I → ℝ) → ℝ := fun o v =>
      match o with
      | none => eval v (.tsub d φ)
      | some j => eval v j.1
    have hf : ∀ o, Continuous (f o) := by
      intro o
      cases o with
      | none => exact continuous_eval _
      | some j => exact continuous_eval j.1
    have hfin : ¬ ∀ s : Finset (Option Γ), ∃ v ∈ cube, ∀ o ∈ s, f o v = 0 := by
      intro hall
      obtain ⟨v, hv, hz⟩ := exists_common_zero f hf hall
      have hmod : Models v Γ := ⟨mem_cube.mp hv, fun ψ hψ => hz (some ⟨ψ, hψ⟩)⟩
      have h0 := h v hmod
      have h1 := hz none
      simp only [f, eval, hdv] at h1
      rw [tsubR.eq_zero_iff, h0] at h1
      linarith
    push Not at hfin
    obtain ⟨s, hs⟩ := hfin
    let Γ₀ : Finset (CLPropForm I) := s.eraseNone.image Subtype.val
    have hsub : (↑Γ₀ : Set (CLPropForm I)) ⊆ Γ := by
      intro x hx
      obtain ⟨j, -, rfl⟩ := Finset.mem_image.mp (Finset.mem_coe.mp hx)
      exact j.2
    have hent : Entails (↑Γ₀ : Set (CLPropForm I)) (.tsub φ d) := by
      intro v hv
      by_contra hne
      obtain ⟨o, ho, hno⟩ := hs v (mem_cube.mpr hv.1)
      apply hno
      cases o with
      | none =>
        simp only [f, eval, hdv] at hne ⊢
        rw [tsubR.eq_zero_iff] at hne ⊢
        linarith
      | some j =>
        exact hv.2 _ (Finset.mem_coe.mpr
          (Finset.mem_image_of_mem _ (Finset.mem_eraseNone.mpr ho)))
    exact mono hsub (provable_of_entails_finset Γ₀ _ hent)
  · intro h v hv
    have hle : ∀ n : ℕ, eval v φ ≤ (DyadicCode.pow2Neg n).val := by
      intro n
      have := soundness (h n) v hv
      simp only [eval, eval_dyadic'] at this
      exact (tsubR.eq_zero_iff _ _).mp this
    have h0 := (eval_mem_Icc v hv.1 φ).1
    by_contra hne
    have hpos : 0 < eval v φ := lt_of_le_of_ne h0 (Ne.symm hne)
    obtain ⟨n, hn⟩ := exists_pow_lt_of_lt_one hpos (by norm_num : (2 : ℝ)⁻¹ < 1)
    have := hle n
    rw [DyadicCode.val_pow2Neg, zpow_neg, zpow_natCast, ← inv_pow] at this
    linarith

end CLPropForm

end ContinuousFOL
\end{lstlisting}

\hypertarget{fact-4.4-approximated-strong-completeness}{%
\subsection{Fact 4.4: approximated strong completeness}\label{fact-4.4-approximated-strong-completeness}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Fact 4.4 (paraphrase)}
In continuous propositional logic, \(\Sigma\models\varphi\) holds exactly when, for every \(n\), \(\Sigma\) proves that \(\varphi\) is at most \(2^{-n}\), i.e.~proves \(\varphi\dot-2^{-n}\).
\end{sourcequote}

Fact 4.4. The constant \(2^{-n}\) is built from \(\varphi\) itself (with \(1:=\neg(\varphi\dot-\varphi)\) as in Notation 3.3), so no assumption on the variable set is needed.

\textbf{Theorem} (\texttt{cl\_\allowbreak{}approx\_\allowbreak{}strong\_\allowbreak{}completeness}). For any set \(\Sigma\) and formula \(\varphi\) of continuous propositional logic, \(\Sigma\models\varphi\) iff \(\Sigma\vdash\varphi\dot-2^{-n}\) for every \(n\in\mathbb N\).

\emph{Proof.} This is \texttt{entails\_\allowbreak{}iff\_\allowbreak{}forall\_\allowbreak{}provable\_\allowbreak{}tsub\_\allowbreak{}pow2Neg}: soundness and a limit argument in one direction, and compactness plus finite strong completeness in the other.

\medskip\noindent\textbf{\href{../../ContinuousFOL/BlackBox/CLApproxStrongCompleteness.lean}{ContinuousFOL/BlackBox/CLApproxStrongCompleteness.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.CLPropForm.Provable
public import ContinuousFOL.Group1Axioms.CLPropForm.Dyadic
public import ContinuousFOL.Group1Axioms.DyadicCode.Pow2Neg
public import ContinuousFOL.LukasiewiczAndContinuous.CLPropFormModels
public import ContinuousFOL.LukasiewiczAndContinuous.PropCompactness

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Fact 4.4 (Approximated Strong Completeness for Continuous Logic):
    "Let S be a continuous propositional logic, Σ ⊆ S, and φ ∈ S.
    Then Σ ⊨ φ if and only if Σ ⊢ φ ∸ 2^{-n} for all n < ω."

    The constant `2^{-n}` is built from the given `φ`, following Notation 3.3
    (`1 := ¬(φ ∸ φ)`), so the statement does not assume that `I` is inhabited. -/
theorem cl_approx_strong_completeness {I : Type*}
    (hypSet : Set (CLPropForm I)) (φ : CLPropForm I) :
    CLPropForm.Entails hypSet φ ↔
      ∀ n : ℕ, CLPropForm.Provable hypSet
        (.tsub φ (CLPropForm.dyadic φ (.pow2Neg n))) :=
  CLPropForm.entails_iff_forall_provable_tsub_pow2Neg hypSet φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{fact-4.3-consistency-and-satisfiability-in-continuous-propositional-logic}{%
\subsection{Fact 4.3: consistency and satisfiability in continuous propositional logic}\label{fact-4.3-consistency-and-satisfiability-in-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.3 (paraphrase)}
The analogue of Fact 4.2 for continuous propositional logic: consistency and the existence of a model coincide.
\end{sourcequote}

Fact 4.3, with the same added premise (at least one propositional variable) and the same formalized counterexample for the empty variable set.

\textbf{Theorem} (\texttt{cl\_\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable}). If \(I\) is nonempty, a set \(\Sigma\) of continuous propositional formulae is consistent iff it is satisfiable.

\emph{Proof.} As for Fact 4.2, now using finite strong completeness of continuous logic (Fact 4.5) in the direction consistent \(\Rightarrow\) satisfiable.

\textbf{Remark} (added premise). For \(I=\emptyset\) the statement fails (\texttt{CL\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable\_\allowbreak{}fails\_\allowbreak{}empty}); consistent \(\Rightarrow\) satisfiable still holds for every \(I\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/BlackBox/CLConsistentIffSatisfiable.lean}{ContinuousFOL/BlackBox/CLConsistentIffSatisfiable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.CLPropForm.Provable
public import ContinuousFOL.LukasiewiczAndContinuous.CLPropFormModels
public import ContinuousFOL.LukasiewiczAndContinuous.PropCompactness

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Fact 4.3: Consistency ↔ Satisfiability for Continuous Propositional Logic [Ben].

    Paper (§4, verbatim): "Fact 4.3. Let S be a continuous propositional logic and Σ ⊆ S. Then Σ is consistent if and only if it is satisﬁable."

    Definition 2.1 (verbatim): "Let S0 = {Pi : i ∈ I} be a set of distinct symbols."
    Definition 3.1 (verbatim): "We say that a set of formulae Σ is inconsistent if
    Σ ⊢ ϕ for every formula ϕ and consistent otherwise."

    **Added premise `[Nonempty I]` (at least one propositional variable).** The
    paper does not require `I` to be nonempty, but the literal statement is false
    when it is empty: then there are no formulas at all, so `Σ = ∅` is satisfiable
    (vacuously) yet inconsistent (`Σ ⊢ ϕ` holds for every one of the zero formulas).
    The counterexample is proved in `CLPropForm.consistent_iff_satisfiable_fails_empty`.
    With at least one variable the statement holds as written; the direction
    consistent ⇒ satisfiable is proved for every `I`
    (`CLPropForm.satisfiable_of_consistent`). -/
theorem cl_consistent_iff_satisfiable {I : Type*} [Nonempty I] (hypSet : Set (CLPropForm I)) :
    CLPropForm.Consistent hypSet ↔ CLPropForm.Satisfiable hypSet :=
  CLPropForm.consistent_iff_satisfiable hypSet

end ContinuousFOL
\end{lstlisting}

\hypertarget{fact-4.5-finite-strong-completeness-of-continuous-propositional-logic}{%
\subsection{Fact 4.5: finite strong completeness of continuous propositional logic}\label{fact-4.5-finite-strong-completeness-of-continuous-propositional-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Fact 4.5 (paraphrase)}
If the premise set is finite, semantic consequence and provability coincide in continuous propositional logic.
\end{sourcequote}

Fact 4.5, proved by reducing continuous logic to Łukasiewicz logic with the half-operator treated as new atoms.

\textbf{Theorem} (\texttt{cl\_\allowbreak{}finite\_\allowbreak{}strong\_\allowbreak{}completeness}). For a finite set \(\Sigma\) of continuous propositional formulae and any \(\varphi\), \(\Sigma\models\varphi\) iff \(\Sigma\vdash\varphi\).

\emph{Proof.} The module that reduces continuous logic to Łukasiewicz logic (\texttt{CL\allowbreak{}From\allowbreak{}Luk}) proves exactly this equivalence for finite premise sets, as \texttt{entails\_\allowbreak{}finset\_\allowbreak{}iff\_\allowbreak{}provable}. The present theorem restates that result in the paper's notation.

\medskip\noindent\textbf{\href{../../ContinuousFOL/BlackBox/CLFiniteStrongCompleteness.lean}{ContinuousFOL/BlackBox/CLFiniteStrongCompleteness.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.CLPropForm.Provable
public import ContinuousFOL.LukasiewiczAndContinuous.CLPropFormModels
public import Mathlib.Data.Finset.Basic
public import ContinuousFOL.LukasiewiczAndContinuous.CLFromLuk

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Fact 4.5: Finite Strong Completeness for Continuous Propositional Logic. -/
theorem cl_finite_strong_completeness {I : Type*} (hypSet : Finset (CLPropForm I))
    (φ : CLPropForm I) :
    CLPropForm.Entails (hypSet : Set (CLPropForm I)) φ ↔
      CLPropForm.Provable (hypSet : Set (CLPropForm I)) φ :=
  CLPropForm.entails_finset_iff_provable hypSet φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{fact-4.2-consistency-and-satisfiability-in-ux142ukasiewicz-logic}{%
\subsection{Fact 4.2: consistency and satisfiability in Łukasiewicz logic}\label{fact-4.2-consistency-and-satisfiability-in-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.2 (paraphrase)}
A set of Łukasiewicz formulae is consistent (does not prove every formula) if and only if it has a model.
\end{sourcequote}

Fact 4.2, with the added premise that there is at least one propositional variable; without it the statement is false and the counterexample is formalized.

\textbf{Theorem} (\texttt{luk\_\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable}). If the set \(I\) of propositional variables is nonempty, then a set \(\Sigma\) of Łukasiewicz formulae is consistent iff it is satisfiable.

\emph{Proof.} Consistent implies satisfiable for every \(I\), by compactness and finite strong completeness; satisfiable implies consistent because \(\neg(P\dot-P)\) has value \(1\) in every model and so, by soundness, is unprovable.

\textbf{Remark} (added premise). If \(I=\emptyset\) there are no formulae, so \(\emptyset\) is satisfiable yet vacuously inconsistent; this is proved as \texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}consistent\_\allowbreak{}iff\_\allowbreak{}satisfiable\_\allowbreak{}fails\_\allowbreak{}empty}.

\medskip\noindent\textbf{\href{../../ContinuousFOL/BlackBox/LukConsistentIffSatisfiable.lean}{ContinuousFOL/BlackBox/LukConsistentIffSatisfiable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.LukPropForm.Provable
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormModels
public import ContinuousFOL.LukasiewiczAndContinuous.PropCompactness

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Fact 4.2: Consistency ↔ Satisfiability for Łukasiewicz Logic.

    Paper (§4, verbatim): "Fact 4.2. Let S be a Lukasiewicz propositional logic, and Σ ⊆ S. Then Σ is consistent if and only if it is satisﬁable."

    Definition 2.1 (verbatim): "Let S0 = {Pi : i ∈ I} be a set of distinct symbols."
    Definition 3.1 (verbatim): "We say that a set of formulae Σ is inconsistent if
    Σ ⊢ ϕ for every formula ϕ and consistent otherwise."

    **Added premise `[Nonempty I]` (at least one propositional variable).** The
    paper does not require `I` to be nonempty, but the literal statement is false
    when it is empty: then there are no formulas at all, so `Σ = ∅` is satisfiable
    (vacuously) yet inconsistent (`Σ ⊢ ϕ` holds for every one of the zero formulas).
    The counterexample is proved in `LukPropForm.consistent_iff_satisfiable_fails_empty`.
    With at least one variable the statement holds as written; the direction
    consistent ⇒ satisfiable is proved for every `I`
    (`LukPropForm.satisfiable_of_consistent`). -/
theorem luk_consistent_iff_satisfiable {I : Type*} [Nonempty I] (hypSet : Set (LukPropForm I)) :
    LukPropForm.Consistent hypSet ↔ LukPropForm.Satisfiable hypSet :=
  LukPropForm.consistent_iff_satisfiable hypSet

end ContinuousFOL
\end{lstlisting}

\hypertarget{fact-4.1-weak-completeness-of-ux142ukasiewicz-logic}{%
\subsection{Fact 4.1: weak completeness of Łukasiewicz logic}\label{fact-4.1-weak-completeness-of-ux142ukasiewicz-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Fact 4.1 (paraphrase)}
A Łukasiewicz formula is valid (value \(0\) under every assignment) if and only if it is provable from no premises; the paper cites Chang and Rose--Rosser.
\end{sourcequote}

The paper's black-box Fact 4.1, stated as in the paper and proved by the Chang argument of §4 rather than assumed.

\textbf{Theorem} (\texttt{luk\_\allowbreak{}weak\_\allowbreak{}completeness}). For every Łukasiewicz formula \(\varphi\) over any set of variables, \(\models\varphi\) iff \(\vdash\varphi\).

\emph{Proof.} This is the theorem \texttt{entails\_\allowbreak{}empty\_\allowbreak{}iff\_\allowbreak{}provable} of the Chang module: soundness in one direction, and in the other the Lindenbaum algebra of a linear extension, Chang's ordered group and the transfer to \([0,1]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/BlackBox/LukWeakCompleteness.lean}{ContinuousFOL/BlackBox/LukWeakCompleteness.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group1Axioms.LukPropForm.Provable
public import ContinuousFOL.LukasiewiczAndContinuous.LukPropFormModels
public import ContinuousFOL.LukasiewiczAndContinuous.LukChang

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Fact 4.1: Weak Completeness for Łukasiewicz Logic [Cha59, RR58]. -/
theorem luk_weak_completeness {I : Type*} (φ : LukPropForm I) :
    LukPropForm.Entails ∅ φ ↔ LukPropForm.Provable ∅ φ :=
  LukPropForm.entails_empty_iff_provable φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{semantic-iteration-for-continuous-logic}{%
\subsection{Semantic iteration for continuous logic}\label{semantic-iteration-for-continuous-logic}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Fact 4.5 (paraphrase)}
The same semantic iteration principle holds for continuous propositional logic with finitely many premises; it is the semantic half of the passage from Fact 4.5 for \(\Sigma\cup\{\psi\}\) to Fact 4.5 for \(\Sigma\).
\end{sourcequote}

Semantic iteration for continuous formulae: halving is linear, so formulae are still piecewise linear and the same uniform bound applies.

\textbf{Definition.} \texttt{vars} \(\varphi\) is the finite set of variables occurring in \(\varphi\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}eq\allowbreak{}On}). Two assignments agreeing on the variables of \(\varphi\) give \(\varphi\) the same value.

\emph{Proof.} Induction on \(\varphi\). For a variable this is the hypothesis. Each connective applies the same real operation to the values of its arguments, whose variables are among those of \(\varphi\), so those values agree by induction.

\textbf{Definition.} For a finite set \(s\) of variables, \texttt{restrict\allowbreak{}To} sends an assignment to the vector of its values on \(s\) (a point of \(\mathbb R^{|s|}\)), and \texttt{extend\allowbreak{}On} turns a vector back into an assignment that is \(0\) off \(s\). Restricting a \([0,1]\)-valued assignment lands in the cube, extending a point of the cube gives a \([0,1]\)-valued assignment, and extending a restriction agrees with the original assignment on \(s\), hence on every formula whose variables lie in \(s\).

\textbf{Lemma} (\texttt{has\allowbreak{}PL\_\allowbreak{}eval}). If the variables of \(\varphi\) lie in \(s\), the function \(x\mapsto v_x(\varphi)\) on \([0,1]^{|s|}\) is piecewise linear.

\emph{Proof.} Induction on \(\varphi\), using closure of piecewise-linear functions under projections, \(1-f\), truncated subtraction and multiplication by \(\tfrac12\).

\textbf{Theorem} (\texttt{semantic\_\allowbreak{}iteration}). Let \(\Sigma\) be finite. If \(\Sigma\cup\{\psi\}\models\varphi\) then there is \(n\) with \(\Sigma\models\varphi\dot-n\psi\).

\emph{Proof.} Let \(s\) collect the variables of \(\Sigma\), \(\varphi\) and \(\psi\), and view every formula as a piecewise-linear function on the cube \([0,1]^{|s|}\). The hypothesis says exactly that \(\varphi\) vanishes wherever all members of \(\Sigma\) and \(\psi\) vanish, and \(\psi\ge0\). The cube lemma gives \(N\) with \(v(\varphi)\le N\,v(\psi)\) at every point where \(\Sigma\) vanishes. Now take any model \(v\) of \(\Sigma\); its restriction to \(s\) is such a point, so \(v(\varphi)\le Nv(\psi)\), and therefore \(v(\varphi\dot-N\psi)=\max(v(\varphi)-Nv(\psi),0)=0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LukasiewiczAndContinuous/CLPropFormSemanticIteration.lean}{ContinuousFOL/LukasiewiczAndContinuous/CLPropFormSemanticIteration.lean}}\\*\nopagebreak


\clearpage
\hypertarget{yaacovpedersen-5-language-and-semantics-of-continuous-first-order-logic}{%
\section{Yaacov--Pedersen §5 Language and semantics of continuous first-order logic}\label{yaacovpedersen-5-language-and-semantics-of-continuous-first-order-logic}}

Paper §5 (arXiv pp.~7--11) sets up continuous first-order logic: the logical symbols, continuous signatures with moduli of uniform continuity, signatures with a metric, pre-structures and structures, assignments, the value \(\mathfrak M(\varphi,\sigma)\in[0,1]\) of a formula, models, satisfiability, entailment and logical equivalence. The Lean modules follow these definitions one by one; a few (the formula constants, iterated subtraction, rank, universe lifting) are bookkeeping that later sections need.

Universe levels: the paper lets the universe of a structure be any non-empty set. In Lean the carrier lives in an arbitrary universe \texttt{Type\ u}, and all semantic notions (satisfiable, entails, equivalent) are parameterized by that universe. \texttt{Ulift\allowbreak{}Pre\allowbreak{}Structure} shows that models in universe \(0\) lift to every universe without changing any truth value, which is what lets the completeness theorem be stated for an arbitrary universe.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section5-ea2d08d5eb.png}
\caption{Module dependencies within Yaacov--Pedersen §5}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{continuous-signatures}{%
\subsection{Continuous signatures}\label{continuous-signatures}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, Definition 5.2 (paraphrase)}
A continuous signature consists of a non-empty set of relation symbols, a disjoint set of function symbols, an arity for every symbol, and for every symbol \(s\) and argument place \(i<n_s\) a modulus of uniform continuity \(\delta_{s,i}:(0,1]\to(0,1]\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, Remark 5.3 (paraphrase)}
The moduli are not symbols of the language; they are actual functions on \((0,1]\) that will constrain how the symbols may be interpreted.
\end{sourcequote}

A signature: types of relation and function symbols (relation symbols nonempty), arities, and real-valued moduli for each argument place mapping \((0,1]\) into \((0,1]\).

\textbf{Definition} (\texttt{Signature}). A continuous signature \(\mathcal L\) consists of a type \(\mathcal R\) of relation symbols, assumed nonempty, a type \(\mathcal F\) of function symbols, arities \(n_P\) and \(n_f\), and for each symbol and argument index \(i\) a function \(\delta_{s,i}:\mathbb R\to\mathbb R\) that maps \((0,1]\) into \((0,1]\).

\emph{Remark.} The moduli are total functions on \(\mathbb R\) that are only constrained on \((0,1]\); this represents a function \((0,1]\to(0,1]\). Disjointness of \(\mathcal R\) and \(\mathcal F\) is automatic because they are separate types.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/Signature.lean}{ContinuousFOL/LanguageAndSemantics/Signature.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Basic.Real.Basic
public import Mathlib.Data.Fin.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- A continuous signature `𝓛 = (ℛ, ℱ, 𝒢, n)` (Definition 5.2).
    Note: `ℛ ≠ ∅` is captured by `Nonempty L.Rel`.
    Moduli `δ : ℝ → ℝ` map `(0, 1]` into `(0, 1]`. -/
structure Signature where
  Rel      : Type
  Func     : Type
  nonempty_rel : Nonempty Rel
  relArity  : Rel → ℕ
  funcArity : Func → ℕ
  relMod   : (P : Rel) → Fin (relArity P) → ℝ → ℝ
  funcMod  : (f : Func) → Fin (funcArity f) → ℝ → ℝ
  relMod_pos  : ∀ P i ε, 0 < ε → ε ≤ 1 → 0 < relMod P i ε ∧ relMod P i ε ≤ 1
  funcMod_pos : ∀ f i ε, 0 < ε → ε ≤ 1 → 0 < funcMod f i ε ∧ funcMod f i ε ≤ 1

attribute [instance] Signature.nonempty_rel

end ContinuousFOL
\end{lstlisting}

\hypertarget{signatures-with-a-metric}{%
\subsection{Signatures with a metric}\label{signatures-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, Definition 5.4 (paraphrase)}
A signature with a metric singles out one binary relation symbol \(d\). Unlike equality in classical logic, \(d\) is a relation symbol, so \(d\,t_0t_1\) is a formula with a truth value, not a term.
\end{sourcequote}

A signature together with a distinguished relation symbol \(d\) of arity \(2\).

\textbf{Definition} (\texttt{Metric\allowbreak{}Signature}). A continuous signature with a metric is a continuous signature together with a relation symbol \(d\) whose arity is \(2\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/MetricSignature.lean}{ContinuousFOL/LanguageAndSemantics/MetricSignature.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Signature

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- A continuous signature with a distinguished binary metric symbol `d` (Definition 5.4). -/
structure MetricSignature extends Signature where
  distSym   : Rel
  distArity : relArity distSym = 2

end ContinuousFOL
\end{lstlisting}

\hypertarget{pre-structures}{%
\subsection{Pre-structures}\label{pre-structures}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Definition 5.6 (paraphrase)}
A continuous \(\mathcal L\)-pre-structure is a non-empty set \(M\) in which every \(n\)-ary function symbol is interpreted by a map \(M^n\to M\) and every \(n\)-ary relation symbol by a map \(M^n\to[0,1]\).
\end{sourcequote}

Clauses (i)--(ii) of Definition 5.6: a nonempty carrier in an arbitrary universe, interpretations of function symbols, and \([0,1]\)-valued interpretations of relation symbols.

\textbf{Definition} (\texttt{Pre\allowbreak{}Structure}). A pre-structure \(\mathfrak M\) for \(\mathcal L\) consists of a nonempty type \(M\) (in an arbitrary universe \(u\)), for each function symbol \(f\) a map \(f^{\mathfrak M}:M^{n_f}\to M\), and for each relation symbol \(P\) a map \(P^{\mathfrak M}:M^{n_P}\to\mathbb R\) whose values lie in \([0,1]\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/PreStructure.lean}{ContinuousFOL/LanguageAndSemantics/PreStructure.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Signature
public import Mathlib.Basic.Real.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- A continuous `𝓛`-pre-structure (Definition 5.6 (i)–(ii)).

    The paper takes the underlying universe M to be "a non-empty set", with no
    bound on its size. `Carrier` is therefore in an arbitrary universe `Type u`
    and is required to be nonempty. Paper-facing soundness, completeness
    (as an iff), compactness, entailment, degree of truth, and Def 9.10 / Cor 9.11
    are universe-polymorphic: a universe-0 term/Henkin model lifts by `ULift` to
    any universe, so satisfiability, entailment and degree of truth do not depend
    on the universe. The existence half of Theorem 9.5 still exhibits a
    universe-0 model. -/
structure PreStructure.{u} (L : Signature) where
  Carrier    : Type u
  nonempty   : Nonempty Carrier
  funcInterp : (f : L.Func) → (Fin (L.funcArity f) → Carrier) → Carrier
  relInterp  : (P : L.Rel) → (Fin (L.relArity P) → Carrier) → ℝ
  rel_in_Icc : ∀ P args, 0 ≤ relInterp P args ∧ relInterp P args ≤ 1

attribute [instance] PreStructure.nonempty

end ContinuousFOL
\end{lstlisting}

\hypertarget{replacing-one-argument-of-a-tuple}{%
\subsection{Replacing one argument of a tuple}\label{replacing-one-argument-of-a-tuple}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Definition 5.6 (paraphrase)}
Conditions (iv) and (v) on pre-structures vary a single argument place: tuples \((\bar a,c,\bar b)\) and \((\bar a,e,\bar b)\) that agree except at position \(i\).
\end{sourcequote}

The helper \(v[i\mapsto c]\) used to state uniform continuity in one argument.

\textbf{Definition} (\texttt{replace\allowbreak{}Arg}). For an \(n\)-tuple \(v\), an index \(i<n\) and an element \(c\), \(v[i\mapsto c]\) is the tuple whose \(j\)-th entry is \(c\) if \(j=i\) and \(v_j\) otherwise. Thus \((\bar a,c,\bar b)\) with \(|\bar a|=i\) is \(v[i\mapsto c]\) for any \(v\) extending \(\bar a\) and \(\bar b\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/ReplaceArg.lean}{ContinuousFOL/LanguageAndSemantics/ReplaceArg.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Data.Fin.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Helper: replace the `i`-th entry of a tuple `v : Fin n → M` by `c`. -/
def replaceArg {n : ℕ} {M : Type*} (v : Fin n → M) (i : Fin n) (c : M) : Fin n → M :=
  fun j => if j = i then c else v j

end ContinuousFOL
\end{lstlisting}

\hypertarget{pre-structures-for-a-signature-with-a-metric}{%
\subsection{Pre-structures for a signature with a metric}\label{pre-structures-for-a-signature-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Definition 5.6 (paraphrase)}
For a signature with a metric, \(d\) must be interpreted as a pseudo-metric with values in \([0,1]\), and every symbol must respect its moduli: if \(c\) and \(e\) are closer than \(\delta_{s,i}(\epsilon)\) then replacing \(c\) by \(e\) in argument \(i\) moves a function value by at most \(\epsilon\) in \(d\), and increases a relation value by at most \(\epsilon\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Remark 5.8 (paraphrase)}
These continuity requirements replace the congruence axioms for equality in classical logic; consequently every symbol is interpreted by a uniformly continuous map.
\end{sourcequote}

Clauses (iii)--(v) of Definition 5.6: \(d^{\mathfrak M}\) is a pseudo-metric, and functions and relations obey the moduli of the signature in each argument.

\textbf{Definition} (\texttt{Metric\allowbreak{}Pre\allowbreak{}Structure}). For a signature with a metric, a metric pre-structure is a pre-structure in which, writing \(d(x,y)\) for the value of the metric symbol at \((x,y)\): 1. \(d(a,a)=0\), \(d(a,b)=d(b,a)\) and \(d(a,c)\le d(a,b)+d(b,c)\) (with values in \([0,1]\) inherited from the pre-structure); 2. for each function symbol \(f\), place \(i\) and \(\epsilon\in(0,1]\): if \(d(c,e)<\delta_{f,i}(\epsilon)\) then \(d(f(v[i\mapsto c]),f(v[i\mapsto e]))\le\epsilon\) for every tuple \(v\); 3. for each relation symbol \(P\), place \(i\) and \(\epsilon\in(0,1]\): if \(d(c,e)<\delta_{P,i}(\epsilon)\) then \(P(v[i\mapsto c])\dot-P(v[i\mapsto e])\le\epsilon\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/MetricPreStructure.lean}{ContinuousFOL/LanguageAndSemantics/MetricPreStructure.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.PreStructure
public import ContinuousFOL.LanguageAndSemantics.MetricSignature
public import ContinuousFOL.LanguageAndSemantics.ReplaceArg
public import ContinuousFOL.Introduction.TsubR

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- A continuous `𝓛`-pre-structure for a metric signature (Definition 5.6 (iii)–(v)). -/
structure MetricPreStructure (LM : MetricSignature) extends PreStructure LM.toSignature where
  /-- Convenience projection for `d^𝔐(x, y)`. -/
  distVal (x y : Carrier) : ℝ :=
    relInterp LM.distSym (fun i =>
      let j : Fin 2 := Fin.cast LM.distArity i
      if j = 0 then x else y)
  distVal_eq : ∀ x y, distVal x y =
    relInterp LM.distSym (fun i =>
      let j : Fin 2 := Fin.cast LM.distArity i
      if j = 0 then x else y) := by intros; rfl
  dist_self : ∀ a, distVal a a = 0
  dist_symm : ∀ a b, distVal a b = distVal b a
  dist_triangle : ∀ a b c, distVal a c ≤ distVal a b + distVal b c
  func_unif_cont : ∀ (f : LM.Func) (i : Fin (LM.funcArity f)) (ε : ℝ),
    0 < ε → ε ≤ 1 → ∀ (v : Fin (LM.funcArity f) → Carrier) (c e : Carrier),
      distVal c e < LM.funcMod f i ε →
      distVal (funcInterp f (replaceArg v i c)) (funcInterp f (replaceArg v i e)) ≤ ε
  rel_unif_cont : ∀ (P : LM.Rel) (i : Fin (LM.relArity P)) (ε : ℝ),
    0 < ε → ε ≤ 1 → ∀ (v : Fin (LM.relArity P) → Carrier) (c e : Carrier),
      distVal c e < LM.relMod P i ε →
      relInterp P (replaceArg v i c) ∸ relInterp P (replaceArg v i e) ≤ ε

end ContinuousFOL
\end{lstlisting}

\hypertarget{continuous-structures}{%
\subsection{Continuous structures}\label{continuous-structures}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~10, Definition 5.9 (paraphrase)}
A continuous structure is a pre-structure in which \(d\) is a genuine complete metric: distance \(0\) forces equality, and Cauchy sequences converge.
\end{sourcequote}

A metric pre-structure together with a metric-space structure on the carrier whose distance is \(d^{\mathfrak M}\) and which is complete.

\textbf{Definition} (\texttt{Continuous\allowbreak{}Structure}). A continuous \(\mathcal L\)-structure is a metric pre-structure \(\mathfrak M\) together with a metric space structure on \(M\) whose distance function equals \(d^{\mathfrak M}\) and which is complete. Since a metric space separates points, \(d^{\mathfrak M}(a,b)=0\) implies \(a=b\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/ContinuousStructure.lean}{ContinuousFOL/LanguageAndSemantics/ContinuousStructure.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.MetricPreStructure
public import Mathlib.Topology.MetricSpace.Basic
public import Mathlib.Topology.MetricSpace.Completion

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- A continuous `𝓛`-structure: metric pre-structure where `d^𝔐` is a *complete metric*
    (Definition 5.9). -/
structure ContinuousStructure (LM : MetricSignature) extends MetricPreStructure LM where
  metricSpace   : MetricSpace Carrier
  dist_eq       : ∀ a b, @Dist.dist Carrier metricSpace.toDist a b = distVal a b
  completeSpace : @CompleteSpace Carrier metricSpace.toUniformSpace

end ContinuousFOL
\end{lstlisting}

\hypertarget{variables}{%
\subsection{Variables}\label{variables}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~7, Definition 5.1 (paraphrase)}
The logical symbols are parentheses, the connectives \(\dot-\), \(\neg\), \(\tfrac12\), the quantifier \(\sup\) (with \(\inf\) as its dual), a countable list of variables \(v_0,v_1,\dots\), and optionally a binary metric symbol \(d\). The three connectives are the continuous analogue of the classical choice \(\{\neg,\to\}\): finitely many, yet enough to approximate every continuous connective.
\end{sourcequote}

Variables are natural numbers: \(v_i\) is the number \(i\).

\textbf{Definition} (\texttt{Var}). The set of variables is \(V=\mathbb N\); the variable \(v_i\) is represented by \(i\). Equality of variables is decidable, and there are always fresh variables.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/Var.lean}{ContinuousFOL/LanguageAndSemantics/Var.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Data.Nat.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Variable identifiers `V = {v₀, v₁, ...}` (Definition 5.1). -/
abbrev Var := ℕ

end ContinuousFOL
\end{lstlisting}

\hypertarget{terms}{%
\subsection{Terms}\label{terms}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, Definition 5.4 (paraphrase)}
Terms and formulae are built as in classical first-order logic; the paper does not spell out the grammar.
\end{sourcequote}

Terms: variables and function symbols applied to tuples of terms.

\textbf{Definition} (\texttt{Term}). The terms of \(\mathcal L\) are generated by two rules: every variable is a term, and if \(f\) is a function symbol and \(t_0,\dots,t_{n_f-1}\) are terms then \(f(t_0,\dots,t_{n_f-1})\) is a term.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/Term.lean}{ContinuousFOL/LanguageAndSemantics/Term.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Var
public import ContinuousFOL.LanguageAndSemantics.Signature

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- First-order `𝓛`-terms (§5). -/
inductive Term (L : Signature) : Type
  | var  : Var → Term L
  | func : (f : L.Func) → (Fin (L.funcArity f) → Term L) → Term L

end ContinuousFOL
\end{lstlisting}

\hypertarget{formulae}{%
\subsection{Formulae}\label{formulae}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, Definition 5.4 (paraphrase)}
Formulae are built from atomic formulae \(Pt_0\cdots t_{n-1}\) with the connectives \(\dot-\), \(\neg\), \(\tfrac12\) and the quantifier \(\sup_x\), as in classical first-order logic.
\end{sourcequote}

Formulae: atomic formulae \(P\bar t\), \(\varphi\dot-\psi\), \(\neg\varphi\), \(\tfrac12\varphi\) and \(\sup_x\varphi\).

\textbf{Definition} (\texttt{Formula}). The formulae of \(\mathcal L\) are generated by: \(P(t_0,\dots,t_{n_P-1})\) for a relation symbol \(P\) and terms \(t_i\); \(\varphi\dot-\psi\); \(\neg\varphi\); \(\tfrac12\varphi\); and \(\sup_x\varphi\) for a variable \(x\). There is no separate \(\inf\); it is defined in \texttt{Formula\allowbreak{}Connectives}.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/Formula.lean}{ContinuousFOL/LanguageAndSemantics/Formula.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Term

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Continuous first-order `𝓛`-formulae (§5). -/
inductive Formula (L : Signature) : Type
  | rel  : (P : L.Rel) → (Fin (L.relArity P) → Term L) → Formula L
  | tsub : Formula L → Formula L → Formula L
  | neg  : Formula L → Formula L
  | half : Formula L → Formula L
  | sup  : Var → Formula L → Formula L

end ContinuousFOL
\end{lstlisting}

\hypertarget{a-fixed-atomic-formula}{%
\subsection{A fixed atomic formula}\label{a-fixed-atomic-formula}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.3 (paraphrase)}
The constant \(1\) is written as \(\neg(\varphi\dot-\varphi)\), which requires some formula \(\varphi\) to exist; in first-order logic an atomic formula is always available because there is at least one relation symbol.
\end{sourcequote}

A canonical atomic formula \(P(v_0,\dots,v_0)\), built from an arbitrarily chosen relation symbol, used to define the constant \(1\).

\textbf{Definition} (\texttt{default\allowbreak{}Atom}). Choose a relation symbol \(P\) (possible since \(\mathcal R\neq\emptyset\)) and let \(\varphi_0:=P(v_0,\dots,v_0)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaDefaultAtom.lean}{ContinuousFOL/LanguageAndSemantics/FormulaDefaultAtom.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Formula

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Canonical closed anchor formula `P x₀ ... x₀` used for constant `1 := ¬(φ₀ ∸ φ₀)`. -/
def defaultAtom (L : Signature) : Formula L :=
  let P : L.Rel := Classical.arbitrary L.Rel
  .rel P (fun _ => .var 0)

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-constants-1-and-0}{%
\subsection{The constants 1 and 0}\label{the-constants-1-and-0}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.3 (paraphrase)}
Write \(1\) for \(\neg(\varphi\dot-\varphi)\) and \(0\) for \(\neg1\); their values are always \(1\) and \(0\).
\end{sourcequote}

The formulae \(1:=\neg(\varphi_0\dot-\varphi_0)\) and \(0:=\neg1\).

\textbf{Definition.} \(1:=\neg(\varphi_0\dot-\varphi_0)\) and \(0:=\neg1\), with \(\varphi_0\) the default atom. (That \(1\) has value \(1\) is proved in \texttt{Formula\allowbreak{}Eval}.)

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaOne.lean}{ContinuousFOL/LanguageAndSemantics/FormulaOne.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.FormulaDefaultAtom

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

/-- Constant `1` shorthand (Notation 3.3). -/
def one (L : Signature) : Formula L :=
  let φ₀ := defaultAtom L
  .neg (.tsub φ₀ φ₀)

/-- Constant `0` shorthand (Notation 3.3). -/
def zero (L : Signature) : Formula L := .neg (one L)

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{dyadic-constants-as-formulae}{%
\subsection{Dyadic constants as formulae}\label{dyadic-constants-as-formulae}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Remark 3.4 (paraphrase)}
Starting from \(1\) and closing under the connectives one obtains formulae whose values are exactly the dyadic rationals in \([0,1]\); in particular \(2^{-n}\) is \(\tfrac12\) applied \(n\) times to \(1\).
\end{sourcequote}

The interpretation of dyadic codes as variable-free formulae, and the formula \(2^{-n}\).

\textbf{Definition} (\texttt{dyadic}). A dyadic code is turned into a formula by sending the code for \(1\) to the formula \(1\) and each code constructor to the corresponding connective \(\neg\), \(\dot-\), \(\tfrac12\).

\textbf{Definition} (\texttt{pow2Neg}). \(2^{-n}\) is the formula of the code for \(2^{-n}\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaDyadic.lean}{ContinuousFOL/LanguageAndSemantics/FormulaDyadic.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.FormulaOne
public import ContinuousFOL.Group1Axioms.DyadicCode.Pow2Neg

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

/-- Syntactic dyadic constant in `Formula L` (Remark 3.4). -/
def dyadic (L : Signature) : DyadicCode → Formula L
  | .one      => one L
  | .neg d    => .neg (dyadic L d)
  | .tsub a b => .tsub (dyadic L a) (dyadic L b)
  | .half d   => .half (dyadic L d)

/-- `2^{-n}` shorthand in `Formula L` (Notation 3.3). -/
def pow2Neg (L : Signature) (n : ℕ) : Formula L :=
  dyadic L (.pow2Neg n)

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{interpretation-of-terms}{%
\subsection{Interpretation of terms}\label{interpretation-of-terms}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~10, Definition 5.10 (paraphrase)}
Terms are interpreted in a pre-structure under an assignment exactly as in classical logic.
\end{sourcequote}

\(t^{\mathfrak M,\sigma}\) by recursion on \(t\).

\textbf{Definition} (\texttt{Term.\allowbreak{}eval}). Given a pre-structure \(\mathfrak M\) and an assignment \(\sigma:V\to M\): \(x^{\mathfrak M,\sigma}=\sigma(x)\) and \(f(t_0,\dots)^{\mathfrak M,\sigma}=f^{\mathfrak M}(t_0^{\mathfrak M,\sigma},\dots)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/TermEval.lean}{ContinuousFOL/LanguageAndSemantics/TermEval.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Term
public import ContinuousFOL.LanguageAndSemantics.PreStructure

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Interpretation of a term `t^{𝔐, σ}` (Definition 5.10). -/
def Term.eval {L : Signature} (M : PreStructure L) (σ : Var → M.Carrier) : Term L → M.Carrier
  | .var x       => σ x
  | .func f args => M.funcInterp f (fun i => (args i).eval M σ)

end ContinuousFOL
\end{lstlisting}

\hypertarget{updating-an-assignment}{%
\subsection{Updating an assignment}\label{updating-an-assignment}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~10, Definition 5.10 (paraphrase)}
An assignment maps variables into the structure; \(\sigma^a_x\) is the assignment that sends \(x\) to \(a\) and agrees with \(\sigma\) elsewhere.
\end{sourcequote}

The assignment \(\sigma^a_x\) and its two evaluation rules.

\textbf{Definition} (\texttt{update\allowbreak{}Assign}). \(\sigma^a_x(y)=a\) if \(y=x\) and \(\sigma(y)\) otherwise.

\textbf{Lemma.} \(\sigma^a_x(x)=a\), and \(\sigma^a_x(y)=\sigma(y)\) for \(y\neq x\).

\emph{Proof.} Both are the two branches of the definition: at \(y=x\) the first branch applies, and at \(y\ne x\) the second.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/UpdateAssign.lean}{ContinuousFOL/LanguageAndSemantics/UpdateAssign.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Var

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Update an assignment `σ : Var → M` at `x` with `a` (Definition 5.10 (ii)). -/
def updateAssign {M : Type*} (σ : Var → M) (x : Var) (a : M) : Var → M :=
  fun y => if x = y then a else σ y

@[simp] lemma updateAssign_same {M : Type*} (σ : Var → M) (x : Var) (a : M) :
    updateAssign σ x a x = a := by simp [updateAssign]

@[simp] lemma updateAssign_ne {M : Type*} (σ : Var → M) {x y : Var} (h : x ≠ y) (a : M) :
    updateAssign σ x a y = σ y := by simp [updateAssign, h]

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-value-of-a-formula}{%
\subsection{The value of a formula}\label{the-value-of-a-formula}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~10, Definition 5.11 (paraphrase)}
The value \(\mathfrak M(\varphi,\sigma)\) is defined by recursion: an atomic formula gets the value of its relation at the values of its terms; \(\dot-\) is truncated subtraction, \(\neg\) is \(1-x\), \(\tfrac12\) halves, and \(\sup_x\alpha\) takes the supremum of the values of \(\alpha\) over all reinterpretations of \(x\).
\end{sourcequote}

\(\mathfrak M(\varphi,\sigma)\) by recursion, its range \([0,1]\), and the values of the constants \(1\) and of dyadic formulae.

\textbf{Definition} (\texttt{Formula.\allowbreak{}eval}). \(\mathfrak M(P\bar t,\sigma)=P^{\mathfrak M}(\bar t^{\mathfrak M,\sigma})\); \(\mathfrak M(\alpha\dot-\beta,\sigma)=\mathfrak M(\alpha,\sigma)\dot-\mathfrak M(\beta,\sigma)\); \(\mathfrak M(\neg\alpha,\sigma)=1-\mathfrak M(\alpha,\sigma)\); \(\mathfrak M(\tfrac12\alpha,\sigma)=\mathfrak M(\alpha,\sigma)/2\); and \(\mathfrak M(\sup_x\alpha,\sigma)=\sup_{a\in M}\mathfrak M(\alpha,\sigma^a_x)\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}in\_\allowbreak{}Icc}). Every value lies in \([0,1]\).

\emph{Proof.} Induction on \(\varphi\). Atomic values lie in \([0,1]\) by definition of a pre-structure; the three connectives preserve \([0,1]\). For \(\sup_x\alpha\), the set of values is nonempty (since \(M\neq\emptyset\)) and bounded by \(1\), so its supremum is at most \(1\) and at least any member, hence at least \(0\).

\textbf{Lemma.} The formula \(1\) has value \(1\), and the formula of a dyadic code \(d\) has value \(\mathrm{val}(d)\) under every assignment; hence the set of values of dyadic formulae is exactly the set of dyadic rationals in \([0,1]\) (Remark 3.4).

\emph{Proof.} \(\varphi_0\dot-\varphi_0\) has value \(0\), so its negation has value \(1\); the dyadic case is induction on the code.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaEval.lean}{ContinuousFOL/LanguageAndSemantics/FormulaEval.lean}}\\*\nopagebreak


\hypertarget{models-and-satisfiability}{%
\subsection{Models and satisfiability}\label{models-and-satisfiability}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Definition 5.12 (paraphrase)}
A pair of a pre-structure and an assignment is a model of \(\Gamma\) when every formula of \(\Gamma\) takes the value \(0\) (which plays the role of ``true''); \(\Gamma\) is satisfiable when it has a model.
\end{sourcequote}

\((\mathfrak M,\sigma)\models_Q\Gamma\), satisfiability over all pre-structures in a universe, and over metric pre-structures.

\textbf{Definition} (\texttt{Models\allowbreak{}Pre}). \((\mathfrak M,\sigma)\models_Q\Gamma\) iff \(\mathfrak M(\varphi,\sigma)=0\) for every \(\varphi\in\Gamma\).

\textbf{Definition.} \(\Gamma\) is satisfiable (in universe \(u\)) iff some pre-structure in that universe and some assignment model it; for a signature with a metric, \texttt{Satisfiable\allowbreak{}Metric\allowbreak{}Pre} requires a metric pre-structure.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/ModelsPre.lean}{ContinuousFOL/LanguageAndSemantics/ModelsPre.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.FormulaEval
public import ContinuousFOL.LanguageAndSemantics.MetricPreStructure
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Satisfaction `(𝔐, σ) ⊨_Q Γ` (Definition 5.12). -/
def ModelsPre {L : Signature} (M : PreStructure L) (σ : Var → M.Carrier)
    (Γ : Set (Formula L)) : Prop :=
  ∀ φ ∈ Γ, φ.eval M σ = 0

def SatisfiablePre.{u} {L : Signature} (Γ : Set (Formula L)) : Prop :=
  ∃ (M : PreStructure.{u} L) (σ : Var → M.Carrier), ModelsPre M σ Γ

def SatisfiableMetricPre.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) : Prop :=
  ∃ (M : MetricPreStructure.{u} LM) (σ : Var → M.Carrier), ModelsPre M.toPreStructure σ Γ

end ContinuousFOL
\end{lstlisting}

\hypertarget{complete-satisfiability-and-entailment}{%
\subsection{Complete satisfiability and entailment}\label{complete-satisfiability-and-entailment}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~13, Definition 6.10 (paraphrase)}
For a signature with a metric, \(\Gamma\) is completely satisfiable if it has a model that is a genuine continuous structure (complete metric), and \(\Gamma\models_{QC}\varphi\) if every such model of \(\Gamma\) makes \(\varphi\) zero.
\end{sourcequote}

The variants of satisfiability and entailment that quantify only over complete continuous structures.

\textbf{Definition.} \(\Gamma\) is completely satisfiable iff some continuous structure \(\mathfrak M\) and assignment \(\sigma\) satisfy \((\mathfrak M,\sigma)\models_Q\Gamma\). \(\Gamma\models_{QC}\varphi\) iff \(\mathfrak M(\varphi,\sigma)=0\) for every continuous structure and assignment that model \(\Gamma\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/CompletelySatisfiable.lean}{ContinuousFOL/LanguageAndSemantics/CompletelySatisfiable.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.ModelsPre
public import ContinuousFOL.LanguageAndSemantics.ContinuousStructure

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Complete satisfiability and entailment `Γ ⊨_{QC} φ` (Definition 6.10). -/
def CompletelySatisfiable.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) : Prop :=
  ∃ (M : ContinuousStructure.{u} LM) (σ : Var → M.Carrier), ModelsPre M.toPreStructure σ Γ

def EntailsComplete.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : Prop :=
  ∀ (M : ContinuousStructure.{u} LM) (σ : Var → M.Carrier),
    ModelsPre M.toPreStructure σ Γ → φ.eval M.toPreStructure σ = 0

end ContinuousFOL
\end{lstlisting}

\hypertarget{semantic-entailment}{%
\subsection{Semantic entailment}\label{semantic-entailment}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Definition 5.13 (paraphrase)}
\(\Gamma\models_Q\varphi\) means that \(\varphi\) is \(0\) in every model of \(\Gamma\); a formula entailed by the empty set is valid.
\end{sourcequote}

\(\Gamma\models_Q\varphi\) over pre-structures and over metric pre-structures.

\textbf{Definition} (\texttt{Entails\allowbreak{}Pre}). \(\Gamma\models_Q\varphi\) iff for every pre-structure \(\mathfrak M\) (in universe \(u\)) and assignment \(\sigma\) with \((\mathfrak M,\sigma)\models_Q\Gamma\), \(\mathfrak M(\varphi,\sigma)=0\). \texttt{Entails\allowbreak{}Metric\allowbreak{}Pre} is the same with metric pre-structures.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/EntailsPre.lean}{ContinuousFOL/LanguageAndSemantics/EntailsPre.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.ModelsPre

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Logical entailment `Γ ⊨_Q φ` over pre-structures (Definition 5.13). -/
def EntailsPre.{u} {L : Signature} (Γ : Set (Formula L)) (φ : Formula L) : Prop :=
  ∀ (M : PreStructure.{u} L) (σ : Var → M.Carrier), ModelsPre M σ Γ → φ.eval M σ = 0

def EntailsMetricPre.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : Prop :=
  ∀ (M : MetricPreStructure.{u} LM) (σ : Var → M.Carrier),
    ModelsPre M.toPreStructure σ Γ → φ.eval M.toPreStructure σ = 0

end ContinuousFOL
\end{lstlisting}

\hypertarget{derived-connectives}{%
\subsection{Derived connectives}\label{derived-connectives}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~8, §5 abbreviations (paraphrase)}
Abbreviations: \(\{ \inf_x\varphi:=\neg\sup_x\neg\varphi \}\), \(\varphi\wedge\psi:=\varphi\dot-(\varphi\dot-\psi)\), \(\varphi\vee\psi:=\neg(\neg\varphi\wedge\neg\psi)\) and \(|\varphi-\psi|:=(\varphi\dot-\psi)\vee(\psi\dot-\varphi)\). They are interpreted by infimum, minimum, maximum and absolute difference.
\end{sourcequote}

\(\inf\), \(\wedge\), \(\vee\), \(|\cdot-\cdot|\), the truncated sum \(\varphi\oplus\psi\) and the atomic formula \(d(t_0,t_1)\).

\textbf{Definitions.} \(\{ \inf_x\varphi:=\neg\sup_x\neg\varphi \}\); \(\varphi\wedge\psi:=\varphi\dot-(\varphi\dot-\psi)\); \(\varphi\vee\psi:=\neg(\neg\varphi\wedge\neg\psi)\); \(|\varphi-\psi|:=(\varphi\dot-\psi)\vee(\psi\dot-\varphi)\); \(\varphi\oplus\psi:=\neg(\neg\varphi\dot-\psi)\) (truncated addition); and for a metric signature, \(d(t_0,t_1)\) is the metric symbol applied to \(t_0,t_1\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaConnectives.lean}{ContinuousFOL/LanguageAndSemantics/FormulaConnectives.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Formula
public import ContinuousFOL.LanguageAndSemantics.MetricSignature

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Derived connectives and quantifiers (§5, p. 8). -/
def infQ (x : Var) (φ : Formula L) : Formula L := .neg (.sup x (.neg φ))
def minF (φ ψ : Formula L) : Formula L := .tsub φ (.tsub φ ψ)
def maxF (φ ψ : Formula L) : Formula L := .neg (minF (.neg φ) (.neg ψ))
def absDiff (φ ψ : Formula L) : Formula L := maxF (.tsub φ ψ) (.tsub ψ φ)
def addF (φ ψ : Formula L) : Formula L := .neg (.tsub (.neg φ) ψ)

/-- Metric atomic formula `d t₀ t₁` in a `MetricSignature`. -/
def dist {LM : MetricSignature} (t₀ t₁ : Term LM.toSignature) : Formula LM.toSignature :=
  .rel LM.distSym (fun i =>
    let j : Fin 2 := Fin.cast LM.distArity i
    if j = 0 then t₀ else t₁)

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{logical-equivalence}{%
\subsection{Logical equivalence}\label{logical-equivalence}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Definition 5.14 (paraphrase)}
Two formulae are equivalent when they have the same value in every pre-structure under every assignment.
\end{sourcequote}

\(\varphi\equiv\psi\), both over all pre-structures and over metric pre-structures, and the implication between the two.

\textbf{Definition.} \(\varphi\equiv^f\psi\) iff \(\mathfrak M(\varphi,\sigma)=\mathfrak M(\psi,\sigma)\) for every pre-structure and assignment; \(\varphi\equiv^m\psi\) is the same over metric pre-structures.

\textbf{Lemma.} \(\varphi\equiv^f\psi\) implies \(\varphi\equiv^m\psi\).

\emph{Proof.} A metric pre-structure is in particular a pre-structure, and the value of a formula in it is its value in the underlying pre-structure. So the hypothesis, applied to that pre-structure and the same assignment, gives equal values.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaEquiv.lean}{ContinuousFOL/LanguageAndSemantics/FormulaEquiv.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.FormulaEval
public import ContinuousFOL.LanguageAndSemantics.MetricPreStructure

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Logical equivalence `φ ≡ ψ` (Definition 5.14). -/
def FormulaEquiv.{u} {L : Signature} (φ ψ : Formula L) : Prop :=
  ∀ (M : PreStructure.{u} L) (σ : Var → M.Carrier), φ.eval M σ = ψ.eval M σ

infix:50 " ≡ᶠ " => FormulaEquiv

/-- Logical equivalence `φ ≡ ψ` when `𝓛` is a continuous signature with a metric
    (Definition 5.14): equality of values in every continuous `𝓛`-pre-structure,
    i.e. every `MetricPreStructure`. -/
def FormulaEquivMetric.{u} {LM : MetricSignature} (φ ψ : Formula LM.toSignature) : Prop :=
  ∀ (M : MetricPreStructure.{u} LM) (σ : Var → M.Carrier),
    φ.eval M.toPreStructure σ = ψ.eval M.toPreStructure σ

infix:50 " ≡ᵐ " => FormulaEquivMetric

/-- Ordinary `≡ᶠ` (quantifying over all pre-structures) implies metric `≡`. -/
lemma FormulaEquiv.toMetric.{u} {LM : MetricSignature}
    {φ ψ : Formula LM.toSignature} (h : FormulaEquiv.{u} φ ψ) :
    FormulaEquivMetric.{u} φ ψ :=
  fun M σ => h M.toPreStructure σ

end ContinuousFOL
\end{lstlisting}

\hypertarget{iterated-subtraction-for-first-order-formulae}{%
\subsection{Iterated subtraction for first-order formulae}\label{iterated-subtraction-for-first-order-formulae}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Notation 3.2 (paraphrase)}
\(\psi\dot-n\varphi\) abbreviates subtracting \(\varphi\) from \(\psi\) \(n\) times in succession.
\end{sourcequote}

\(\psi\dot-n\varphi\) for first-order formulae.

\textbf{Definition} (\texttt{iter\allowbreak{}Sub}). \(\psi\dot-0\varphi=\psi\) and \(\psi\dot-(n+1)\varphi=(\psi\dot-n\varphi)\dot-\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaIterSub.lean}{ContinuousFOL/LanguageAndSemantics/FormulaIterSub.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Formula

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Iterated subtraction `ψ ∸ nφ` (Notation 3.2). -/
def iterSub (ψ φ : Formula L) : ℕ → Formula L
  | 0     => ψ
  | n + 1 => .tsub (iterSub ψ φ n) φ

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{rank-of-a-formula}{%
\subsection{Rank of a formula}\label{rank-of-a-formula}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~21, Definition 9.3 (paraphrase)}
The rank counts connectives and quantifiers: atomic formulae have rank \(0\), each unary connective or quantifier adds one, and \(\varphi\dot-\psi\) has rank \(\mathrm{rank}\,\varphi+\mathrm{rank}\,\psi+1\).
\end{sourcequote}

The rank used for induction in the Henkin model theorem.

\textbf{Definition} (\texttt{rank}). \(\mathrm{rank}(P\bar t)=0\); \(\mathrm{rank}(\tfrac12\varphi)=\mathrm{rank}(\neg\varphi)=\mathrm{rank}(\sup_x\varphi)=\mathrm{rank}\,\varphi+1\); \(\mathrm{rank}(\varphi\dot-\psi)=\mathrm{rank}\,\varphi+\mathrm{rank}\,\psi+1\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/FormulaRank.lean}{ContinuousFOL/LanguageAndSemantics/FormulaRank.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Formula

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Rank of a formula (Definition 9.3). -/
def rank : Formula L → ℕ
  | .rel _ _  => 0
  | .half φ   => rank φ + 1
  | .neg φ    => rank φ + 1
  | .tsub φ ψ => rank φ + rank ψ + 1
  | .sup _ φ  => rank φ + 1

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{lifting-structures-to-larger-universes}{%
\subsection{Lifting structures to larger universes}\label{lifting-structures-to-larger-universes}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Definition 5.6 (paraphrase)}
The universe of a pre-structure is just a non-empty set; nothing in the paper depends on its size.
\end{sourcequote}

Wrapping the carrier of a universe-\(0\) (metric) pre-structure or continuous structure into a higher universe gives an isomorphic copy with the same truth values, so satisfiability in universe \(0\) implies satisfiability in every universe.

\textbf{Definition.} For a pre-structure \(\mathfrak M\) in universe \(0\), \(\mathfrak M^\uparrow\) has carrier the lift of \(M\) to universe \(u\), with the symbols interpreted through the bijection \(\mathrm{up}:M\to M^\uparrow\) and its inverse \(\mathrm{down}\).

\textbf{Lemma.} For every term \(t\) and formula \(\varphi\): \(t^{\mathfrak M^\uparrow,\mathrm{up}\circ\sigma}=\mathrm{up}(t^{\mathfrak M,\sigma})\) and \(\mathfrak M^\uparrow(\varphi,\mathrm{up}\circ\sigma)=\mathfrak M(\varphi,\sigma)\); equivalently \(\mathfrak M^\uparrow(\varphi,\tau)=\mathfrak M(\varphi,\mathrm{down}\circ\tau)\).

\emph{Proof.} Induction on \(t\) and on \(\varphi\). The only non-routine case is \(\sup_x\): updating \(\mathrm{up}\circ\sigma\) at \(x\) with \(\mathrm{up}(a)\) is \(\mathrm{up}\) composed with \(\sigma^a_x\), and \(\mathrm{up}\) is a bijection, so both suprema range over the same set of values.

\textbf{Corollaries.} \((\mathfrak M^\uparrow,\mathrm{up}\circ\sigma)\models_Q\Gamma\) iff \((\mathfrak M,\sigma)\models_Q\Gamma\), so satisfiability in universe \(0\) implies it in every universe. The same lifting works for metric pre-structures (the pseudo-metric axioms and moduli transfer through the bijection) and for continuous structures (the lifted metric is complete), so complete satisfiability also lifts.

\medskip\noindent\textbf{\href{../../ContinuousFOL/LanguageAndSemantics/UliftPreStructure.lean}{ContinuousFOL/LanguageAndSemantics/UliftPreStructure.lean}}\\*\nopagebreak


\clearpage
\hypertarget{yaacovpedersen-6-substitution-and-metric-completions}{%
\section{Yaacov--Pedersen §6 Substitution and metric completions}\label{yaacovpedersen-6-substitution-and-metric-completions}}

Paper §6 (arXiv pp.~11--14) recalls free and bound substitution, states the Substitution Lemma 6.2 and the Bound Substitution Lemma 6.4, defines \(\mathcal L\)-morphisms, and shows that every pre-structure maps elementarily into its metric completion (Theorems 6.6--6.9), so that entailment and satisfiability may be computed over complete structures (Corollary 6.11). The paper proves 6.4 and 6.9 only in outline; here they are proved in full.

The paper passes from a pre-structure to the quotient by \(d=0\) and then to the completion. In Lean both steps happen at once: Mathlib's completion of a pseudo-metric space is already a (Hausdorff) complete metric space, and the canonical map from the pre-structure is an isometry with dense image.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section6-8f50d89c30.png}
\caption{Module dependencies within Yaacov--Pedersen §6}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{variables-of-a-term}{%
\subsection{Variables of a term}\label{variables-of-a-term}}

The finite set of variables occurring in a term.

\textbf{Definition} (\texttt{Term.\allowbreak{}vars}). \(\mathrm{vars}(x)=\{x\}\) and \(\mathrm{vars}(f(t_0,\dots))=\bigcup_i\mathrm{vars}(t_i)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/TermVars.lean}{ContinuousFOL/SubstitutionAndCompletions/TermVars.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Term
public import Mathlib.Data.Finset.Basic
public import Mathlib.Data.Finset.Union
public import Mathlib.Data.Fintype.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Term

variable {L : Signature}

/-- Variables occurring in a term `t`. -/
def vars : Term L → Finset Var
  | .var x       => {x}
  | .func _ args => Finset.univ.biUnion (fun i => (args i).vars)

end Term

end ContinuousFOL
\end{lstlisting}

\hypertarget{free-bound-and-all-variables-sup-closure}{%
\subsection{Free, bound and all variables; sup-closure}\label{free-bound-and-all-variables-sup-closure}}

Free, bound and all variables of a formula, and the sup-closure \(\sup_{x_1}\cdots\sup_{x_k}\varphi\) that binds all free variables.

\textbf{Definitions.} \(\mathrm{FV}(P\bar t)=\bigcup\mathrm{vars}(t_i)\), connectives take unions, and \(\mathrm{FV}(\sup_x\alpha)=\mathrm{FV}(\alpha)\setminus\{x\}\). \(\mathrm{BV}\) collects the variables bound by some \(\sup\), and \(\mathrm{AV}\) all variables occurring at all.

\textbf{Definition} (\texttt{sup\allowbreak{}Closure}). List the free variables of \(\varphi\) in increasing order \(x_1<\dots<x_k\) and put \(\overline\varphi:=\sup_{x_1}\cdots\sup_{x_k}\varphi\).

\textbf{Lemma.} \(\overline\varphi\) has no free variables, and \(\overline\varphi=\varphi\) when \(\varphi\) is already a sentence.

\emph{Proof.} Since \(\mathrm{FV}(\sup_x\alpha)=\mathrm{FV}(\alpha)\setminus\{x\}\), induction on a list \(x_1,\dots,x_k\) shows \(\mathrm{FV}(\sup_{x_1}\cdots\sup_{x_k}\varphi)=\mathrm{FV}(\varphi)\setminus\{x_1,\dots,x_k\}\). For the list of all free variables of \(\varphi\) this set is empty. If \(\varphi\) is a sentence the list is empty, so nothing is prefixed and \(\overline\varphi=\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/FormulaFreeVars.lean}{ContinuousFOL/SubstitutionAndCompletions/FormulaFreeVars.lean}}\\*\nopagebreak


\hypertarget{substitution-in-terms}{%
\subsection{Substitution in terms}\label{substitution-in-terms}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~17, Lemma 8.4 (paraphrase)}
The proof of Lemma 8.4 replaces a new constant symbol by a variable throughout a derivation.
\end{sourcequote}

\(s[t/x]\) for terms, and replacement of a constant symbol by a variable.

\textbf{Definitions.} \(s[t/x]\) replaces every occurrence of \(x\) in \(s\) by \(t\). For a \(0\)-ary function symbol \(c\), \(s[x/c]\) replaces every occurrence of the constant \(c\) by the variable \(x\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/TermSubst.lean}{ContinuousFOL/SubstitutionAndCompletions/TermSubst.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.TermVars

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Term

variable {L : Signature}

/-- Replace `x` by `t` inside a term `s`. -/
def subst (s : Term L) (t : Term L) (x : Var) : Term L :=
  match s with
  | .var y       => if y = x then t else .var y
  | .func f args => .func f (fun i => (args i).subst t x)

/-- Replace a 0-ary constant symbol `c` by a variable `x` inside a term (§8, Lemma 8.4). -/
def substConstVar (s : Term L) (c : L.Func) (x : Var) : Term L :=
  match s with
  | .var y       => .var y
  | .func f args =>
      if f = c ∧ L.funcArity f = 0 then .var x
      else .func f (fun i => (args i).substConstVar c x)

end Term

end ContinuousFOL
\end{lstlisting}

\hypertarget{free-substitution}{%
\subsection{Free substitution}\label{free-substitution}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Definition 6.1 (paraphrase)}
\(\varphi[t/x]\) replaces the free occurrences of \(x\) in \(\varphi\) by \(t\); it is correct when no variable of \(t\) becomes bound by a quantifier in the result.
\end{sourcequote}

\(\varphi[t/x]\) and its correctness condition.

\textbf{Definition} (\texttt{free\allowbreak{}Subst}). \(\varphi[t/x]\) substitutes \(t\) for \(x\) in the terms of atomic formulae, commutes with the connectives, leaves \(\sup_x\alpha\) unchanged, and for \(y\neq x\) sends \(\sup_y\alpha\) to \(\sup_y(\alpha[t/x])\).

\textbf{Definition} (\texttt{Free\allowbreak{}Subst\allowbreak{}Correct}). The substitution is correct if, for every subformula \(\sup_y\alpha\) with \(y\neq x\) through which it passes, either \(x\) is not free in \(\alpha\) or \(y\) does not occur in \(t\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/FormulaFreeSubst.lean}{ContinuousFOL/SubstitutionAndCompletions/FormulaFreeSubst.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeVars
public import ContinuousFOL.SubstitutionAndCompletions.TermSubst

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Free substitution `φ[t/x]` (Definition 6.1). -/
def freeSubst (φ : Formula L) (t : Term L) (x : Var) : Formula L :=
  match φ with
  | .rel P args => .rel P (fun i => (args i).subst t x)
  | .tsub α β   => .tsub (α.freeSubst t x) (β.freeSubst t x)
  | .neg α      => .neg (α.freeSubst t x)
  | .half α     => .half (α.freeSubst t x)
  | .sup y α    => if y = x then .sup y α else .sup y (α.freeSubst t x)

/-- Correctness of free substitution `φ[t/x]` (Definition 6.1): no variable in `t`
    is captured by a quantifier when `x` occurs free. -/
def FreeSubstCorrect (φ : Formula L) (t : Term L) (x : Var) : Prop :=
  match φ with
  | .rel _ _  => True
  | .tsub α β => α.FreeSubstCorrect t x ∧ β.FreeSubstCorrect t x
  | .neg α    => α.FreeSubstCorrect t x
  | .half α   => α.FreeSubstCorrect t x
  | .sup y α  =>
      if y = x then True
      else (x ∈ α.freeVars → y ∉ t.vars) ∧ α.FreeSubstCorrect t x

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{bound-substitution}{%
\subsection{Bound substitution}\label{bound-substitution}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Definition 6.3 (paraphrase)}
\(\varphi\{y/x\}\) renames the bound variable \(x\) to \(y\): each subformula \(\sup_x\alpha\) becomes \(\sup_y\alpha[y/x]\). The renaming is correct when \(y\) is not free in \(\alpha\) and the inner substitution is correct.
\end{sourcequote}

\(\varphi\{y/x\}\) and its correctness condition.

\textbf{Definition} (\texttt{bound\allowbreak{}Subst}). \(\varphi\{y/x\}\) fixes atomic formulae, commutes with connectives, sends \(\sup_x\alpha\) to \(\sup_y(\alpha'[y/x])\) and \(\sup_z\alpha\) (\(z\ne x\)) to \(\sup_z\alpha'\), where \(\alpha'=\alpha\{y/x\}\).

\textbf{Definition} (\texttt{Bound\allowbreak{}Subst\allowbreak{}Correct}). Correct if at every subformula \(\sup_x\alpha\), \(y\notin\mathrm{FV}(\alpha)\) and \(\alpha[y/x]\) is correct, and recursively in all subformulae.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/FormulaBoundSubst.lean}{ContinuousFOL/SubstitutionAndCompletions/FormulaBoundSubst.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeSubst
public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeVars

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Formula

variable {L : Signature}

/-- Bound substitution `φ{y/x}` (Definition 6.3). -/
def boundSubst (φ : Formula L) (y x : Var) : Formula L :=
  match φ with
  | .rel P args => .rel P args
  | .tsub α β   => .tsub (α.boundSubst y x) (β.boundSubst y x)
  | .neg α      => .neg (α.boundSubst y x)
  | .half α     => .half (α.boundSubst y x)
  | .sup z α    =>
      let α' := α.boundSubst y x
      if z = x then .sup y (α'.freeSubst (.var y) x) else .sup z α'

/-- Correctness of the bound substitution `φ{y/x}` (Definition 6.3): `φ{y/x}` is *correct* if
`y` is not free in `α` and `α[y/x]` is correct in each subformula `sup_x α` of `φ`.
(`inf_x α` abbreviates `¬ sup_x ¬ α`, so its subformula `sup_x ¬α` is covered by the same
clause.) -/
def BoundSubstCorrect (φ : Formula L) (y x : Var) : Prop :=
  match φ with
  | .rel _ _  => True
  | .tsub α β => α.BoundSubstCorrect y x ∧ β.BoundSubstCorrect y x
  | .neg α    => α.BoundSubstCorrect y x
  | .half α   => α.BoundSubstCorrect y x
  | .sup z α  =>
      (z = x → y ∉ α.freeVars ∧ α.FreeSubstCorrect (.var y) x) ∧ α.BoundSubstCorrect y x

end Formula

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-substitution-lemma}{%
\subsection{The Substitution Lemma}\label{the-substitution-lemma}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~11, Lemma 6.2 (paraphrase)}
If \(\varphi[t/x]\) is a correct substitution, then evaluating it under \(\sigma\) is the same as evaluating \(\varphi\) under the assignment that sends \(x\) to the value of \(t\).
\end{sourcequote}

Lemma 6.2, together with the coincidence lemmas: evaluation depends only on the (free) variables actually present.

\textbf{Lemma.} If \(x\ne y\) then \((\sigma^a_y)^v_x=(\sigma^v_x)^a_y\).

\emph{Proof.} Compare the two assignments at a variable \(z\). At \(z=x\) both give \(v\), and at \(z=y\) both give \(a\); this uses \(x\ne y\), so that neither update overwrites the other. At any other \(z\) both give \(\sigma(z)\).

\textbf{Lemma} (term substitution). \((s[t/x])^{\mathfrak M,\sigma}=s^{\mathfrak M,\sigma^a_x}\) with \(a=t^{\mathfrak M,\sigma}\).

\emph{Proof.} Induction on \(s\). If \(s\) is the variable \(x\), the left side is the value \(a\) of \(t\), and the right side is \(\sigma^a_x(x)=a\). If \(s\) is another variable \(y\), substitution leaves it unchanged and both sides are \(\sigma(y)\). If \(s=f(s_1,\dots,s_n)\), substitution acts on each argument, so both sides apply \(f^{\mathfrak M}\) to equal arguments by the induction hypothesis.

\textbf{Lemma} (coincidence). If \(y\notin\mathrm{vars}(t)\) then \(t^{\mathfrak M,\sigma^a_y}=t^{\mathfrak M,\sigma}\); if \(x\notin\mathrm{FV}(\varphi)\) then \(\mathfrak M(\varphi,\sigma^a_x)=\mathfrak M(\varphi,\sigma)\).

\emph{Proof.} Induction on \(t\), resp. \(\varphi\); in the case \(\sup_z\alpha\) with \(z\ne x\), swap the updates at \(x\) and \(z\) and use the induction hypothesis pointwise inside the supremum, while for \(z=x\) the outer update is overwritten.

\textbf{Theorem} (\texttt{substitution\_\allowbreak{}lemma}, Lemma 6.2). If \(\varphi[t/x]\) is correct, then \(\mathfrak M(\varphi[t/x],\sigma)=\mathfrak M(\varphi,\sigma^a_x)\) with \(a=t^{\mathfrak M,\sigma}\).

\emph{Proof.} Induction on \(\varphi\), for all \(\sigma\). Atomic formulae: the term lemma. Connectives: immediate. For \(\sup_x\alpha\) the substitution does nothing, and \(x\) is not free, so the coincidence lemma applies. For \(\sup_y\alpha\) with \(y\ne x\): if \(x\notin\mathrm{FV}(\alpha)\) the substitution is invisible semantically and both sides equal \(\mathfrak M(\sup_y\alpha,\sigma)\) by coincidence. Otherwise correctness gives \(y\notin\mathrm{vars}(t)\), so \(t\) has the same value \(a\) under every \(\sigma^b_y\); applying the induction hypothesis at \(\sigma^b_y\) and commuting the updates shows that the families whose suprema are taken coincide.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/SubstitutionLemma.lean}{ContinuousFOL/SubstitutionAndCompletions/SubstitutionLemma.lean}}\\*\nopagebreak


\hypertarget{the-bound-substitution-lemma}{%
\subsection{The Bound Substitution Lemma}\label{the-bound-substitution-lemma}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~12, Lemma 6.4 (paraphrase)}
Given finitely many variables, a formula can be transformed by bound renamings into an equivalent formula in which none of them is bound. The paper calls this immediate and refers to classical textbooks.
\end{sourcequote}

Renaming a bound variable to a variable absent from the formula preserves the value; iterating over a finite set of variables yields Lemma 6.4, for plain and for metric equivalence.

\textbf{Definition} (\texttt{fresh\allowbreak{}Above}). For a finite set \(s\) of variables, \(\mathrm{fresh}(s)\) is a variable larger than every member of \(s\), hence not in \(s\).

\textbf{Lemma.} \(\mathrm{FV}(\varphi)\subseteq\mathrm{AV}(\varphi)\); free substitution does not change bound variables; substituting a variable \(y\notin\mathrm{AV}(\varphi)\) is always correct, and so is any substitution for a variable not free in \(\varphi\).

\emph{Proof.} All four claims are by induction on \(\varphi\). Free variables are in particular variables that occur. Free substitution only rewrites terms inside atomic formulae and never touches a quantifier, so the set of bound variables is unchanged. Correctness of \(\varphi[t/x]\) can fail only at a quantifier \(\sup_z\) with \(z\) occurring in \(t\) and \(x\) free below it. If \(t=y\) with \(y\notin\mathrm{AV}(\varphi)\), no quantifier binds \(y\). If \(x\) is not free in \(\varphi\), there is no free occurrence of \(x\) to capture.

\textbf{Lemma} (\texttt{eval\_\allowbreak{}bound\allowbreak{}Subst}). If \(y\notin\mathrm{AV}(\varphi)\) then \(\mathfrak M(\varphi\{y/x\},\sigma)=\mathfrak M(\varphi,\sigma)\) for all \(\mathfrak M,\sigma\).

\emph{Proof.} Induction on \(\varphi\). At \(\sup_x\alpha\) the result is \(\sup_y\alpha'[y/x]\); by the Substitution Lemma (correct because \(y\) is fresh) the value at \(\sigma^b_y\) is the value of \(\alpha'\) at \((\sigma^b_y)^b_x\), which by coincidence (\(y\) not free in \(\alpha'\)) is the value of \(\alpha'\) at \(\sigma^b_x\); and \(\alpha'\) has the value of \(\alpha\) by induction.

\textbf{Lemma.} If \(y\ne x\) then \(x\notin\mathrm{BV}(\varphi\{y/x\})\), and \(\mathrm{BV}(\varphi\{y/x\})\subseteq\mathrm{BV}(\varphi)\cup\{y\}\).

\emph{Proof.} Induction on \(\varphi\). Bound substitution replaces each quantifier \(\sup_x\) by \(\sup_y\) and leaves every other quantifier \(\sup_z\), \(z\ne x\), as it is. So the bound variables of the result are those of \(\varphi\) other than \(x\), together with \(y\) if \(x\) was bound. Since \(y\ne x\), the variable \(x\) is not among them.

\textbf{Definition} (\texttt{Bound\allowbreak{}Subst\allowbreak{}Reach}). \(\varphi'\) is reachable from \(\varphi\) if it arises by a finite (possibly empty) sequence of bound substitutions.

\textbf{Theorem} (\texttt{bound\_\allowbreak{}substitution\_\allowbreak{}lemma}, Lemma 6.4). For variables \(x_0,\dots,x_{n-1}\) there is \(\varphi'\) reachable from \(\varphi\) in which no \(x_i\) is bound and \(\varphi\equiv\varphi'\); likewise for metric equivalence.

\emph{Proof.} Induction on the finite set \(s=\{x_0,\dots,x_{n-1}\}\). For \(s\cup\{a\}\), take \(\varphi_1\) for \(s\) and a variable \(y\) above \(s\cup\{a\}\cup\mathrm{AV}(\varphi_1)\), and put \(\varphi'=\varphi_1\{y/a\}\). Then \(a\) is no longer bound, the new bound variable \(y\) is not in \(s\), the members of \(s\) remain unbound, and \(\varphi'\) has the same value as \(\varphi_1\), hence as \(\varphi\). Metric equivalence follows from plain equivalence.

A separate renaming function \texttt{rename\allowbreak{}Bound} (renaming every clashing binder to a fresh variable in one pass) is also shown to preserve values and to avoid a given set.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/BoundSubstitutionLemma.lean}{ContinuousFOL/SubstitutionAndCompletions/BoundSubstitutionLemma.lean}}\\*\nopagebreak


\hypertarget{l-morphisms-surjective-morphisms-are-elementary}{%
\subsection{L-morphisms; surjective morphisms are elementary}\label{l-morphisms-surjective-morphisms-are-elementary}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~12, Definition 6.5 (paraphrase)}
An \(\mathcal L\)-morphism commutes with the function symbols and preserves the values of the relation symbols exactly; it is elementary if it preserves the value of every formula under every assignment. With a metric symbol, every morphism is therefore an isometry.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~12, Theorem 6.6 (paraphrase)}
A surjective \(\mathcal L\)-morphism is automatically elementary, by induction on formulae.
\end{sourcequote}

Morphisms of pre-structures (Definition 6.5) and Theorem 6.6: a surjective morphism preserves the value of every formula under every assignment.

\textbf{Definition} (\texttt{L\allowbreak{}Morphism}). A map \(h:M\to N\) with \(h(f^{\mathfrak M}(\bar a))=f^{\mathfrak N}(h\bar a)\) and \(P^{\mathfrak M}(\bar a)=P^{\mathfrak N}(h\bar a)\).

\textbf{Lemma} (\texttt{map\_\allowbreak{}term}). \(h(t^{\mathfrak M,\sigma})=t^{\mathfrak N,h\circ\sigma}\).

\emph{Proof.} Induction on \(t\). For a variable \(x\) both sides are \(h(\sigma(x))\). For \(f(t_1,\dots,t_n)\), \(h\) commutes with \(f\) by the morphism property, and with each \(t_i\) by the induction hypothesis.

\textbf{Theorem} (\texttt{surjective\_\allowbreak{}morphism\_\allowbreak{}elementary}, Theorem 6.6). If \(h\) is surjective then \(\mathfrak M(\varphi,\sigma)=\mathfrak N(\varphi,h\circ\sigma)\) for all \(\varphi,\sigma\).

\emph{Proof.} Induction on \(\varphi\). Atomic formulae use \texttt{map\_\allowbreak{}term} and preservation of relations; the connectives are immediate. For \(\sup_x\alpha\): \(h\circ\sigma^a_x=(h\circ\sigma)^{h(a)}_x\), so by induction the values on the left are the values \(\mathfrak N(\alpha,(h\circ\sigma)^{h(a)}_x)\), \(a\in M\); by surjectivity these are all the values \(\mathfrak N(\alpha,(h\circ\sigma)^b_x)\), \(b\in N\). The suprema of equal sets are equal.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/LMorphism.lean}{ContinuousFOL/SubstitutionAndCompletions/LMorphism.lean}}\\*\nopagebreak


\hypertarget{elementary-l-morphisms}{%
\subsection{Elementary L-morphisms}\label{elementary-l-morphisms}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~12, Definition 6.5 (paraphrase)}
An elementary morphism is a morphism that preserves the truth value of every formula under every assignment.
\end{sourcequote}

Elementary morphisms as morphisms with value preservation.

\textbf{Definition} (\texttt{Elementary\allowbreak{}L\allowbreak{}Morphism}). An \(\mathcal L\)-morphism \(h\) such that \(\mathfrak M(\varphi,\sigma)=\mathfrak N(\varphi,h\circ\sigma)\) for every formula \(\varphi\) and every assignment \(\sigma\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/ElementaryLMorphism.lean}{ContinuousFOL/SubstitutionAndCompletions/ElementaryLMorphism.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.LMorphism
public import ContinuousFOL.LanguageAndSemantics.FormulaEval

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- An elementary `𝓛`-morphism (Definition 6.5). -/
structure ElementaryLMorphism {L : Signature} (M N : PreStructure L)
    extends LMorphism M N where
  map_eval : ∀ (σ : Var → M.Carrier) (φ : Formula L),
    φ.eval M σ = φ.eval N (toFun ∘ σ)

end ContinuousFOL
\end{lstlisting}

\hypertarget{uniform-continuity-of-definable-maps}{%
\subsection{Uniform continuity of definable maps}\label{uniform-continuity-of-definable-maps}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~12, Definition 6.7 (paraphrase)}
If the variables of a term \(t\) (the free variables of a formula \(\varphi\)) are among \(x_0,\dots,x_{n-1}\), then \(t\) and \(\varphi\) induce maps \(M^n\to M\) and \(M^n\to[0,1]\) by assigning \(a_i\) to \(x_i\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~13, Theorem 6.8 (paraphrase)}
These induced maps are uniformly continuous; the paper's proof is an induction that combines the moduli of the symbols as in Remark 5.8.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Remark 5.8 (paraphrase)}
From the one-argument moduli one obtains a modulus for all arguments at once, e.g.~\(\Delta_f(\epsilon)=\min_i\delta_{f,i}(\epsilon/n_f)\), measured in the maximum distance on tuples.
\end{sourcequote}

Definition 6.7 and Theorem 6.8 for metric pre-structures: symbols are jointly uniformly continuous (Remark 5.8), and so are term and formula evaluation as functions of the assignment, in the variables that occur.

Let \(\mathfrak M\) be a metric pre-structure and \(D(\bar a,\bar b)=\max_id(a_i,b_i)\).

\textbf{Definition} (\texttt{tilde\allowbreak{}Term}, \texttt{tilde\allowbreak{}Formula}). For distinct variables \(\bar x\) and \(\bar a\in M^n\), \(\tilde t(\bar a)\) and \(\tilde\varphi(\bar a)\) are the values of \(t\) and \(\varphi\) under an assignment with \(x_i\mapsto a_i\) (arbitrary elsewhere). If the relevant variables are among \(\bar x\), these values do not depend on the choice elsewhere.

\textbf{Lemma} (Remark 5.8). For every function symbol \(f\) and \(\epsilon\in(0,1]\) there is \(\delta>0\) such that \(D(\bar u,\bar v)<\delta\) implies \(d(f\bar u,f\bar v)\le\epsilon\); similarly, for a relation symbol, \(|P\bar u-P\bar v|\le\epsilon\).

\emph{Proof.} Change one argument at a time: with \(\delta=\min_i\delta_{f,i}(\epsilon/n)\), each step moves the value by at most \(\epsilon/n\), and the triangle inequality bounds the total. For relations, the modulus bounds the truncated difference in each direction, hence the absolute difference.

\textbf{Lemma.} \(|(a\dot-b)-(c\dot-d)|\le|a-c|+|b-d|\), and if two bounded families of reals differ pointwise by at most \(\epsilon\), so do their suprema.

\emph{Proof.} The map \((x,y)\mapsto x\dot-y=\max(x-y,0)\) is \(1\)-Lipschitz in each argument, since \(\max(\cdot,0)\) is \(1\)-Lipschitz. Changing \(a\) to \(c\) and then \(b\) to \(d\) therefore changes the value by at most \(|a-c|+|b-d|\). For suprema, each \(f(i)\le g(i)+\epsilon\le\sup g+\epsilon\), so \(\sup f\le\sup g+\epsilon\), and symmetrically.

\textbf{Lemma} (\texttt{term\_\allowbreak{}eval\_\allowbreak{}unif\_\allowbreak{}cont}, \texttt{formula\_\allowbreak{}eval\_\allowbreak{}unif\_\allowbreak{}cont}). For every \(\epsilon>0\) there is \(\delta>0\) such that any two assignments that are \(\delta\)-close on the variables of \(t\) (resp. the free variables of \(\varphi\)) give \(\epsilon\)-close values.

\emph{Proof.} Induction. Terms: compose the joint modulus of \(f\) with the moduli of the arguments. Formulae: atomic as for terms; \(\dot-\) splits \(\epsilon\) between the two sides; \(\neg\) and \(\tfrac12\) do not increase distances; for \(\sup_x\alpha\) use the same \(\delta\) as for \(\alpha\), since updating both assignments at \(x\) with the same element keeps them \(\delta\)-close on \(\mathrm{FV}(\alpha)\), and suprema of pointwise \(\epsilon\)-close families are \(\epsilon\)-close.

\textbf{Theorem} (\texttt{eval\_\allowbreak{}uniformly\_\allowbreak{}continuous}, Theorem 6.8). The maps \(\tilde t:M^n\to M\) and \(\tilde\varphi:M^n\to[0,1]\) are uniformly continuous with respect to \(D\).

\emph{Proof.} Let \(\epsilon>0\) and take \(\delta\) from the previous lemma. If \(D(\bar a,\bar b)<\delta\), the assignments \(x_i\mapsto a_i\) and \(x_i\mapsto b_i\) (equal elsewhere) are \(\delta\)-close on \(\bar x\), which contains the relevant variables. So the values \(\tilde t(\bar a),\tilde t(\bar b)\) are within \(\epsilon\), and likewise for \(\tilde\varphi\).

\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/EvalUniformlyContinuous.lean}{ContinuousFOL/SubstitutionAndCompletions/EvalUniformlyContinuous.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ContinuousFOL.LanguageAndSemantics.MetricPreStructure
public import ContinuousFOL.LanguageAndSemantics.FormulaEval
public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeVars
public import Mathlib.Data.Finset.Lattice.Fold

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-! ### Definition 6.7: induced maps on `M^n` -/

/-- An `ℳ`-assignment `σ` with `σ(xᵢ) = aᵢ`, as used in Definition 6.7.
    Off `{x₀, …, x_{n-1}}` the value is arbitrary; under the variable hypotheses
    of Definition 6.7 the induced maps do not depend on that choice. -/
def assignOfTuple {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (a : Fin n → M.Carrier) : Var → M.Carrier :=
  fun v => if h : ∃ i, xs i = v then a h.choose else Classical.arbitrary M.Carrier

lemma assignOfTuple_apply {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (a : Fin n → M.Carrier) (i : Fin n) :
    assignOfTuple M xs a (xs i) = a i := by
  simp only [assignOfTuple]
  split_ifs with h
  · have : h.choose = i := xs.injective h.choose_spec
    rw [this]
  · exact (h ⟨i, rfl⟩).elim

/-- If two assignments agree on the variables of `t`, they give the same value of `t`. -/
lemma Term.eval_eq_of_eq_on_vars {L : Signature} (M : PreStructure L)
    (σ τ : Var → M.Carrier) (t : Term L) (h : ∀ v ∈ t.vars, σ v = τ v) :
    t.eval M σ = t.eval M τ := by
  induction t with
  | var x =>
    exact h x (by simp [Term.vars])
  | func f args ih =>
    simp only [Term.eval]
    congr 1
    ext i
    exact ih i (fun v hv => h v (by
      simp only [Term.vars, Finset.mem_biUnion]
      exact ⟨i, Finset.mem_univ i, hv⟩))

/-- Definition 6.7: the induced map `^{ℳ, } : Mⁿ → M`.
    Requires that every variable of `t` appears among the distinct `x₀, …, x_{n-1}`
    for the value to be independent of the assignment off those variables. -/
def tildeTerm {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (t : Term LM.toSignature) (a : Fin n → M.Carrier) : M.Carrier :=
  t.eval M.toPreStructure (assignOfTuple M xs a)

/-- Definition 6.7: the induced map `^{ℳ, } : Mⁿ → [0, 1]`.
    Requires that every free variable of `φ` appears among the distinct `x₀, …, x_{n-1}`
    for the value to be independent of the assignment off those variables. -/
def tildeFormula {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (φ : Formula LM.toSignature) (a : Fin n → M.Carrier) : ℝ :=
  φ.eval M.toPreStructure (assignOfTuple M xs a)

lemma tildeTerm_eq_eval {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (t : Term LM.toSignature) (a : Fin n → M.Carrier)
    (ht : ∀ v ∈ t.vars, v ∈ Set.range xs) (σ : Var → M.Carrier)
    (hσ : ∀ i, σ (xs i) = a i) :
    tildeTerm M xs t a = t.eval M.toPreStructure σ := by
  apply Term.eval_eq_of_eq_on_vars
  intro v hv
  obtain ⟨i, hi⟩ := ht v hv
  rw [← hi, assignOfTuple_apply, hσ]

lemma tildeTerm_func {LM : MetricSignature} {n : ℕ} (M : MetricPreStructure LM)
    (xs : Fin n ↪ Var) (f : LM.Func) (args : Fin (LM.funcArity f) → Term LM.toSignature)
    (a : Fin n → M.Carrier) :
    tildeTerm M xs (.func f args) a =
      M.funcInterp f (fun j => tildeTerm M xs (args j) a) :=
  rfl

lemma replaceArg_same {n : ℕ} {α : Type*} (v : Fin n → α) (i : Fin n) :
    replaceArg v i (v i) = v := by
  ext j
  simp only [replaceArg]
  split_ifs with h
  · rw [h]
  · rfl

/-- Remark 5.8: the interpretation of a function symbol is uniformly continuous
    on `M^{n_f}` with respect to the maximum metric
    `D(, ) = maxᵢ d^ℳ(aᵢ, bᵢ)`. -/
lemma funcInterp_unif_cont {LM : MetricSignature} (M : MetricPreStructure LM)
    (f : LM.Func) {ε : ℝ} (hε0 : 0 < ε) (hε1 : ε ≤ 1) :
    ∃ δ > 0, ∀ (u v : Fin (LM.funcArity f) → M.Carrier),
      (∀ i, M.distVal (u i) (v i) < δ) →
      M.distVal (M.funcInterp f u) (M.funcInterp f v) ≤ ε := by
  if hary : LM.funcArity f = 0 then
    refine ⟨1, zero_lt_one, ?_⟩
    intro u v _
    have huv : u = v := by
      ext i
      have := i.isLt
      simp [hary] at this
    rw [huv, M.dist_self]
    exact hε0.le
  else
    have hkpos : 0 < LM.funcArity f := Nat.pos_of_ne_zero hary
    have εk_pos : 0 < ε / LM.funcArity f :=
      div_pos hε0 (Nat.cast_pos.mpr hkpos)
    have εk_le : ε / LM.funcArity f ≤ 1 := by
      have hk1 : (1 : ℝ) ≤ LM.funcArity f := Nat.one_le_cast.mpr (Nat.succ_le_of_lt hkpos)
      exact (div_le_one (Nat.cast_pos.mpr hkpos)).mpr (le_trans hε1 hk1)
    have hne : (Finset.univ : Finset (Fin (LM.funcArity f))).Nonempty :=
      ⟨⟨0, hkpos⟩, Finset.mem_univ _⟩
    set δ := (Finset.univ : Finset (Fin (LM.funcArity f))).inf'
      hne (fun i => LM.funcMod f i (ε / LM.funcArity f))
    obtain ⟨i0, _, hδeq⟩ := Finset.exists_mem_eq_inf' hne
      (fun i => LM.funcMod f i (ε / LM.funcArity f))
    have hδpos : 0 < δ := by
      rw [show δ = LM.funcMod f i0 (ε / LM.funcArity f) from hδeq]
      exact (LM.funcMod_pos f i0 (ε / LM.funcArity f) εk_pos εk_le).1
    refine ⟨δ, hδpos, ?_⟩
    intro u v huv
    let w : ℕ → (Fin (LM.funcArity f) → M.Carrier) :=
      fun m i => if (i : ℕ) < m then v i else u i
    have w0 : w 0 = u := funext fun i => by simp [w]
    have wk : w (LM.funcArity f) = v := funext fun i => by
      have hi : (i : ℕ) < LM.funcArity f := i.isLt
      simp [w, hi]
    have w_succ : ∀ (m : ℕ) (hm : m < LM.funcArity f),
        w (m + 1) = replaceArg (w m) ⟨m, hm⟩ (v ⟨m, hm⟩) := by
      intro m hm
      ext j
      simp only [replaceArg, w]
      by_cases hj : j = ⟨m, hm⟩
      · subst hj
        simp
      · have hne_m : (j : ℕ) ≠ m := by
          intro hjeq
          apply hj
          ext
          exact hjeq
        have : ((j : ℕ) < m + 1) ↔ ((j : ℕ) < m) := by
          omega
        simp [hj, this]
    have step : ∀ m, m ≤ LM.funcArity f →
        M.distVal (M.funcInterp f (w 0)) (M.funcInterp f (w m)) ≤
          m * (ε / LM.funcArity f) := by
      intro m
      induction m with
      | zero =>
        intro _
        simp [M.dist_self]
      | succ m ih =>
        intro hmsucc
        have hm : m < LM.funcArity f := Nat.succ_le_iff.mp hmsucc
        have hchain := ih (le_of_lt hm)
        have hw_m : w m ⟨m, hm⟩ = u ⟨m, hm⟩ := by
          simp [w]
        have hdist : M.distVal (w m ⟨m, hm⟩) (v ⟨m, hm⟩) <
            LM.funcMod f ⟨m, hm⟩ (ε / LM.funcArity f) := by
          rw [hw_m]
          have hδle : δ ≤ LM.funcMod f ⟨m, hm⟩ (ε / LM.funcArity f) :=
            Finset.inf'_le _ (Finset.mem_univ _)
          exact (huv ⟨m, hm⟩).trans_le hδle
        have hone := M.func_unif_cont f ⟨m, hm⟩ (ε / LM.funcArity f)
          εk_pos εk_le (w m) (w m ⟨m, hm⟩) (v ⟨m, hm⟩) hdist
        have hc : replaceArg (w m) ⟨m, hm⟩ (w m ⟨m, hm⟩) = w m :=
          replaceArg_same (w m) ⟨m, hm⟩
        have he : replaceArg (w m) ⟨m, hm⟩ (v ⟨m, hm⟩) = w (m + 1) :=
          (w_succ m hm).symm
        rw [hc, he] at hone
        calc
          M.distVal (M.funcInterp f (w 0)) (M.funcInterp f (w (m + 1)))
            ≤ M.distVal (M.funcInterp f (w 0)) (M.funcInterp f (w m)) +
              M.distVal (M.funcInterp f (w m)) (M.funcInterp f (w (m + 1))) :=
            M.dist_triangle _ _ _
          _ ≤ (m : ℝ) * (ε / LM.funcArity f) + (ε / LM.funcArity f) :=
            add_le_add hchain hone
          _ = ((m + 1 : ℕ) : ℝ) * (ε / LM.funcArity f) := by
            push_cast
            ring
    have hfinal := step (LM.funcArity f) le_rfl
    rw [w0, wk] at hfinal
    have hcancel : (LM.funcArity f : ℝ) * (ε / LM.funcArity f) = ε :=
      mul_div_cancel₀ ε (Nat.cast_ne_zero.mpr (Nat.pos_iff_ne_zero.mp hkpos))
    rwa [hcancel] at hfinal

/-- Theorem 6.8, term half: `^{ℳ, } : Mⁿ → M` is uniformly continuous. -/
theorem tildeTerm_uniformly_continuous {LM : MetricSignature}
    (M : MetricPreStructure LM) (n : ℕ) (xs : Fin n ↪ Var)
    (t : Term LM.toSignature) (ht : ∀ v ∈ t.vars, v ∈ Set.range xs) :
    ∀ ε > 0, ∃ δ > 0, ∀ (a b : Fin n → M.Carrier),
      (∀ i, M.distVal (a i) (b i) < δ) →
      M.distVal (tildeTerm M xs t a) (tildeTerm M xs t b) ≤ ε := by
  induction t with
  | var x =>
    intro ε hε
    refine ⟨ε, hε, ?_⟩
    intro a b hab
    obtain ⟨j, hj⟩ := ht x (by simp [Term.vars])
    have ha : tildeTerm M xs (.var x) a = a j := by
      simp only [tildeTerm, Term.eval]
      rw [← hj, assignOfTuple_apply]
    have hb : tildeTerm M xs (.var x) b = b j := by
      simp only [tildeTerm, Term.eval]
      rw [← hj, assignOfTuple_apply]
    rw [ha, hb]
    exact (hab j).le
  | func f args ih =>
    intro ε hε
    set ε' := min ε 1 with hε'def
    have hε'0 : 0 < ε' := lt_min hε zero_lt_one
    have hε'1 : ε' ≤ 1 := min_le_right _ _
    obtain ⟨δf, hδf0, hδf⟩ := funcInterp_unif_cont M f hε'0 hε'1
    have htj : ∀ j, ∀ v ∈ (args j).vars, v ∈ Set.range xs := by
      intro j v hv
      apply ht v
      simp only [Term.vars, Finset.mem_biUnion]
      exact ⟨j, Finset.mem_univ j, hv⟩
    have hδf2 : 0 < δf / 2 := half_pos hδf0
    have IHj : ∀ j, ∃ δ > 0, ∀ (a b : Fin n → M.Carrier),
        (∀ i, M.distVal (a i) (b i) < δ) →
        M.distVal (tildeTerm M xs (args j) a) (tildeTerm M xs (args j) b) ≤ δf / 2 :=
      fun j => ih j (htj j) (δf / 2) hδf2
    if hary : LM.funcArity f = 0 then
      refine ⟨1, zero_lt_one, ?_⟩
      intro a b _
      have hconst :
          (fun j => tildeTerm M xs (args j) a) =
            fun j => tildeTerm M xs (args j) b := by
        ext j
        have := j.isLt
        simp [hary] at this
      rw [tildeTerm_func, tildeTerm_func, hconst, M.dist_self]
      exact hε.le
    else
      have hne : (Finset.univ : Finset (Fin (LM.funcArity f))).Nonempty :=
        ⟨⟨0, Nat.pos_of_ne_zero hary⟩, Finset.mem_univ _⟩
      choose δj hδj0 hδj using IHj
      set δ := (Finset.univ : Finset (Fin (LM.funcArity f))).inf' hne δj
      obtain ⟨j0, _, hδeq⟩ := Finset.exists_mem_eq_inf' hne δj
      have hδpos : 0 < δ := by
        rw [show δ = δj j0 from hδeq]
        exact hδj0 j0
      refine ⟨δ, hδpos, ?_⟩
      intro a b hab
      have hcoords : ∀ j,
          M.distVal (tildeTerm M xs (args j) a) (tildeTerm M xs (args j) b) < δf := by
        intro j
        have hle : δ ≤ δj j := Finset.inf'_le _ (Finset.mem_univ j)
        have hbound := hδj j a b (fun i => (hab i).trans_le hle)
        exact hbound.trans_lt (half_lt_self hδf0)
      have hfun :
          M.distVal
            (M.funcInterp f (fun j => tildeTerm M xs (args j) a))
            (M.funcInterp f (fun j => tildeTerm M xs (args j) b)) ≤ ε' :=
        hδf _ _ hcoords
      rw [tildeTerm_func, tildeTerm_func]
      exact hfun.trans (min_le_left ε 1)

/-- Truncated subtraction is 1-Lipschitz in each argument. -/
lemma tsubR.abs_sub_le (a b c d : ℝ) : |(a ∸ b) - (c ∸ d)| ≤ |a - c| + |b - d| := by
  have hmax : |(a ∸ b) - (c ∸ d)| ≤ |(a - b) - (c - d)| := by
    simpa [tsubR] using abs_max_sub_max_le_abs (a - b) (c - d) 0
  refine hmax.trans ?_
  have : (a - b) - (c - d) = (a - c) + -(b - d) := by ring
  rw [this]
  exact (abs_add_le (a - c) (-(b - d))).trans (by simp [abs_sub_comm])

/-- If two bounded families differ by at most `ε` pointwise, their suprema do too. -/
lemma abs_csSup_range_sub_le {ι : Type*} [Nonempty ι] (f g : ι → ℝ) {ε : ℝ}
    (_hε : 0 ≤ ε) (hfg : ∀ i, |f i - g i| ≤ ε)
    (hf1 : ∀ i, f i ≤ 1) (hg1 : ∀ i, g i ≤ 1) :
    |sSup (Set.range f) - sSup (Set.range g)| ≤ ε := by
  have bf : BddAbove (Set.range f) := ⟨1, by rintro _ ⟨i, rfl⟩; exact hf1 i⟩
  have bg : BddAbove (Set.range g) := ⟨1, by rintro _ ⟨i, rfl⟩; exact hg1 i⟩
  have hf : sSup (Set.range f) ≤ sSup (Set.range g) + ε := by
    apply csSup_le (Set.range_nonempty _)
    rintro _ ⟨i, rfl⟩
    have h1 : f i ≤ g i + ε := by
      linarith [abs_le.mp (hfg i)]
    have h2 : g i ≤ sSup (Set.range g) := le_csSup bg ⟨i, rfl⟩
    linarith
  have hg : sSup (Set.range g) ≤ sSup (Set.range f) + ε := by
    apply csSup_le (Set.range_nonempty _)
    rintro _ ⟨i, rfl⟩
    have h1 : g i ≤ f i + ε := by
      linarith [abs_le.mp (hfg i)]
    have h2 : f i ≤ sSup (Set.range f) := le_csSup bf ⟨i, rfl⟩
    linarith
  exact abs_le.mpr ⟨by linarith, by linarith⟩

/-- Remark 5.8: the interpretation of a relation symbol is uniformly continuous
    on `M^{n_P}` with respect to the maximum metric, as a map into `[0, 1]`. -/
lemma relInterp_unif_cont {LM : MetricSignature} (M : MetricPreStructure LM)
    (P : LM.Rel) {ε : ℝ} (hε0 : 0 < ε) (hε1 : ε ≤ 1) :
    ∃ δ > 0, ∀ (u v : Fin (LM.relArity P) → M.Carrier),
      (∀ i, M.distVal (u i) (v i) < δ) →
      |M.relInterp P u - M.relInterp P v| ≤ ε := by
  if hary : LM.relArity P = 0 then
    refine ⟨1, zero_lt_one, ?_⟩
    intro u v _
    have huv : u = v := by
      ext i
      have := i.isLt
      simp [hary] at this
    rw [huv, sub_self, abs_zero]
    exact hε0.le
  else
    have hkpos : 0 < LM.relArity P := Nat.pos_of_ne_zero hary
    have εk_pos : 0 < ε / LM.relArity P :=
      div_pos hε0 (Nat.cast_pos.mpr hkpos)
    have εk_le : ε / LM.relArity P ≤ 1 := by
      have hk1 : (1 : ℝ) ≤ LM.relArity P := Nat.one_le_cast.mpr (Nat.succ_le_of_lt hkpos)
      exact (div_le_one (Nat.cast_pos.mpr hkpos)).mpr (le_trans hε1 hk1)
    have hne : (Finset.univ : Finset (Fin (LM.relArity P))).Nonempty :=
      ⟨⟨0, hkpos⟩, Finset.mem_univ _⟩
    set δ := (Finset.univ : Finset (Fin (LM.relArity P))).inf'
      hne (fun i => LM.relMod P i (ε / LM.relArity P))
    obtain ⟨i0, _, hδeq⟩ := Finset.exists_mem_eq_inf' hne
      (fun i => LM.relMod P i (ε / LM.relArity P))
    have hδpos : 0 < δ := by
      rw [show δ = LM.relMod P i0 (ε / LM.relArity P) from hδeq]
      exact (LM.relMod_pos P i0 (ε / LM.relArity P) εk_pos εk_le).1
    refine ⟨δ, hδpos, ?_⟩
    intro u v huv
    let w : ℕ → (Fin (LM.relArity P) → M.Carrier) :=
      fun m i => if (i : ℕ) < m then v i else u i
    have w0 : w 0 = u := funext fun i => by simp [w]
    have wk : w (LM.relArity P) = v := funext fun i => by
      have hi : (i : ℕ) < LM.relArity P := i.isLt
      simp [w, hi]
    have w_succ : ∀ (m : ℕ) (hm : m < LM.relArity P),
        w (m + 1) = replaceArg (w m) ⟨m, hm⟩ (v ⟨m, hm⟩) := by
      intro m hm
      ext j
      simp only [replaceArg, w]
      by_cases hj : j = ⟨m, hm⟩
      · subst hj
        simp
      · have : ((j : ℕ) < m + 1) ↔ ((j : ℕ) < m) := by
          have hne_m : (j : ℕ) ≠ m := by
            intro hjeq
            apply hj
            ext
            exact hjeq
          omega
        simp [hj, this]
    have step : ∀ m, m ≤ LM.relArity P →
        |M.relInterp P (w 0) - M.relInterp P (w m)| ≤
          m * (ε / LM.relArity P) := by
      intro m
      induction m with
      | zero =>
        intro _
        simp
      | succ m ih =>
        intro hmsucc
        have hm : m < LM.relArity P := Nat.succ_le_iff.mp hmsucc
        have hchain := ih (le_of_lt hm)
        have hw_m : w m ⟨m, hm⟩ = u ⟨m, hm⟩ := by
          simp [w]
        have hdist : M.distVal (w m ⟨m, hm⟩) (v ⟨m, hm⟩) <
            LM.relMod P ⟨m, hm⟩ (ε / LM.relArity P) := by
          rw [hw_m]
          have hδle : δ ≤ LM.relMod P ⟨m, hm⟩ (ε / LM.relArity P) :=
            Finset.inf'_le _ (Finset.mem_univ _)
          exact (huv ⟨m, hm⟩).trans_le hδle
        have hc : replaceArg (w m) ⟨m, hm⟩ (w m ⟨m, hm⟩) = w m :=
          replaceArg_same (w m) ⟨m, hm⟩
        have he : replaceArg (w m) ⟨m, hm⟩ (v ⟨m, hm⟩) = w (m + 1) :=
          (w_succ m hm).symm
        have hfwd := M.rel_unif_cont P ⟨m, hm⟩ (ε / LM.relArity P)
          εk_pos εk_le (w m) (w m ⟨m, hm⟩) (v ⟨m, hm⟩) hdist
        have hbwd := M.rel_unif_cont P ⟨m, hm⟩ (ε / LM.relArity P)
          εk_pos εk_le (w m) (v ⟨m, hm⟩) (w m ⟨m, hm⟩) (by
            rw [M.dist_symm]; exact hdist)
        rw [hc, he] at hfwd hbwd
        have hstep : |M.relInterp P (w m) - M.relInterp P (w (m + 1))| ≤
            ε / LM.relArity P := by
          refine abs_sub_le_iff.mpr ⟨?_, ?_⟩
          · exact (tsubR.le_iff _ _ _ εk_pos.le).mp hfwd
          · exact (tsubR.le_iff _ _ _ εk_pos.le).mp hbwd
        calc
          |M.relInterp P (w 0) - M.relInterp P (w (m + 1))|
            ≤ |M.relInterp P (w 0) - M.relInterp P (w m)| +
              |M.relInterp P (w m) - M.relInterp P (w (m + 1))| :=
            abs_sub_le _ _ _
          _ ≤ (m : ℝ) * (ε / LM.relArity P) + (ε / LM.relArity P) :=
            add_le_add hchain hstep
          _ = ((m + 1 : ℕ) : ℝ) * (ε / LM.relArity P) := by
            push_cast
            ring
    have hfinal := step (LM.relArity P) le_rfl
    rw [w0, wk] at hfinal
    have hcancel : (LM.relArity P : ℝ) * (ε / LM.relArity P) = ε :=
      mul_div_cancel₀ ε (Nat.cast_ne_zero.mpr (Nat.pos_iff_ne_zero.mp hkpos))
    rwa [hcancel] at hfinal

/-- Term evaluation is uniformly continuous in the assignment, in the variables
    of the term. -/
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--616)}}\par\vspace{0.25\baselineskip}


\hypertarget{completion-of-finite-products}{%
\subsection{Completion of finite products}\label{completion-of-finite-products}}

For a pseudo-metric space \(\alpha\), the \(n\)-fold product of its completion, with the componentwise inclusion, is a completion of \(\alpha^n\); this is what lets \(n\)-ary symbols be extended to the completion.

\textbf{Definition} (\texttt{pi\allowbreak{}Coe}). The componentwise inclusion \(\alpha^n\to\hat\alpha^n\).

\textbf{Lemma.} It is an isometry for the sup-metric and has dense range.

\emph{Proof.} Distances are computed coordinatewise; density holds because a finite product of dense subsets is dense in the product.

\textbf{Definition} (\texttt{fin\allowbreak{}Pi\allowbreak{}Completion}). Hence \(\hat\alpha^n\), with \texttt{pi\allowbreak{}Coe}, satisfies the universal property of the completion of \(\alpha^n\): it is complete, Hausdorff, and contains a dense uniform-embedded copy of \(\alpha^n\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/PiCompletion.lean}{ContinuousFOL/SubstitutionAndCompletions/PiCompletion.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Topology.MetricSpace.Completion
public import Mathlib.Topology.MetricSpace.Isometry
public import Mathlib.Topology.MetricSpace.Pseudo.Pi
public import Mathlib.Topology.UniformSpace.AbstractCompletion
public import Mathlib.Topology.NhdsWithin

@[expose] public section

noncomputable section
open Classical
open scoped Uniformity
open UniformSpace

namespace ContinuousFOL

variable {α : Type*} [PseudoMetricSpace α]

/-- Componentwise inclusion of an `n`-tuple into the completions of its
    coordinates. For finite `n` this realises the completion of the product. -/
def piCoe (n : ℕ) : (Fin n → α) → (Fin n → Completion α) :=
  fun v i => (v i : Completion α)

lemma piCoe_eq_piMap (n : ℕ) :
    piCoe (α := α) n = Pi.map (fun _ : Fin n => fun a : α => (a : Completion α)) :=
  rfl

lemma nndist_piCoe (n : ℕ) (v w : Fin n → α) (i : Fin n) :
    nndist (piCoe n v i) (piCoe n w i) = nndist (v i) (w i) := by
  ext
  exact Completion.dist_eq (v i) (w i)

lemma isometry_piCoe (n : ℕ) : Isometry (piCoe (α := α) n) := by
  refine Isometry.of_dist_eq fun v w => ?_
  have h : (fun b => nndist (piCoe (α := α) n v b) (piCoe (α := α) n w b)) =
      fun b => nndist (v b) (w b) :=
    funext fun b => nndist_piCoe n v w b
  simp [dist_pi_def, h]

lemma denseRange_piCoe (n : ℕ) : DenseRange (piCoe (α := α) n) := by
  simpa [piCoe_eq_piMap] using
    DenseRange.piMap (fun _ : Fin n => Completion.denseRange_coe (α := α))

/-- The product of `n` copies of `Completion α` is an abstract completion of
    `Fin n → α`, with the componentwise inclusion. -/
def finPiCompletion (n : ℕ) : AbstractCompletion (Fin n → α) where
  space := Fin n → Completion α
  coe := piCoe n
  uniformStruct := inferInstance
  complete := inferInstance
  separation := inferInstance
  isUniformInducing := (isometry_piCoe n).isUniformInducing
  dense := denseRange_piCoe n

lemma finPiCompletion_coe (n : ℕ) (v : Fin n → α) :
    (finPiCompletion (α := α) n).coe v = piCoe n v :=
  rfl

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-metric-completion-of-a-pre-structure}{%
\subsection{The metric completion of a pre-structure}\label{the-metric-completion-of-a-pre-structure}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~13, Theorem 6.9 (paraphrase)}
Every pre-structure for a metric signature maps elementarily into a complete continuous structure for the same signature. The key fact is that a map with a modulus of uniform continuity, defined on a subset of a metric space and valued in a complete space, extends uniquely to the closure with the same modulus; so the moduli of the signature survive the completion.
\end{sourcequote}

Constructs \(\widehat{\mathfrak M}\): the carrier is the metric completion of \((M,d^{\mathfrak M})\), symbols are extended by uniform continuity, the extensions keep their moduli, \(d\) extends to the metric of the completion, and the inclusion is an elementary morphism.

\textbf{Definition.} \((M,d^{\mathfrak M})\) is a pseudo-metric space; let \(\hat M\) be its completion and \(\iota:M\to\hat M\) the canonical map.

\textbf{Lemma.} \(f^{\mathfrak M}\) and \(P^{\mathfrak M}\) are uniformly continuous on \(M^n\). Hence they have unique uniformly continuous extensions \(\hat f:\hat M^n\to\hat M\) and \(\hat P:\hat M^n\to\mathbb R\) with \(\hat f(\iota\bar a)=\iota f(\bar a)\) and \(\hat P(\iota\bar a)=P(\bar a)\), using that \(\hat M^n\) is the completion of \(M^n\).

\emph{Proof.} By Remark 5.8, for every \(\epsilon\) there is a single \(\delta\) such that tuples within \(\delta\) in every coordinate have images within \(\epsilon\); this is uniform continuity for the max-distance on \(M^n\). A uniformly continuous map from a dense subspace into a complete space (here \(\hat M\), respectively \(\mathbb R\)) extends uniquely to a uniformly continuous map on the completion. The extension agrees with the original map on the image of \(\iota\).

\textbf{Lemma.} \(\hat P\) takes values in \([0,1]\); the extended metric symbol \(\hat d\) coincides with the metric of \(\hat M\); and \(\hat f,\hat P\) satisfy the same one-argument moduli \(\delta_{s,i}\) as \(f,P\).

\emph{Proof.} Each property is a closed condition that holds on the dense image of \(M\) and is preserved under limits. For the moduli: if \(d(c,e)<\delta(\epsilon)\) in \(\hat M\), approximate \(c,e\) and the other arguments by points of \(M\) that are still \(\delta(\epsilon)\)-close (possible because the inequality is strict); the modulus inequality holds for the approximants and passes to the limit by continuity.

\textbf{Definition} (\texttt{metric\allowbreak{}Completion}). \(\widehat{\mathfrak M}=(\hat M,\hat f,\hat P)\) is a continuous \(\mathcal L\)-structure: \(\hat d\) is the complete metric of \(\hat M\), and the moduli hold.

\textbf{Lemma.} \(\iota\) is an \(\mathcal L\)-morphism with dense image.

\emph{Proof.} The identities \(\hat f(\iota\bar a)=\iota f(\bar a)\) and \(\hat P(\iota\bar a)=P(\bar a)\) of the extension lemma are exactly the morphism conditions. Density of the image is a basic property of the completion.

\textbf{Lemma.} If a real function \(g\) on a space is continuous with values in \([0,1]\) and \(S\) is dense, then \(\sup g[S]=\sup g\).

\emph{Proof.} Both suprema exist because the values are bounded by \(1\), and \(\sup g[S]\le\sup g\) since \(g[S]\) is a subset. Conversely, fix a point \(b\) and \(\epsilon>0\). The set \(\{c: g(c)>g(b)-\epsilon\}\) is open because \(g\) is continuous, and it contains \(b\). So it meets the dense set \(S\), which gives \(g(b)-\epsilon<\sup g[S]\). Hence \(g(b)\le\sup g[S]\) for all \(b\).

\textbf{Theorem} (\texttt{metric\allowbreak{}Completion\allowbreak{}Elementary}). \(\iota\) is elementary: \(\mathfrak M(\varphi,\sigma)=\widehat{\mathfrak M}(\varphi,\iota\circ\sigma)\).

\emph{Proof.} Induction on \(\varphi\); atomic formulae and connectives are as for morphisms. For \(\sup_x\alpha\): the map \(b\mapsto\widehat{\mathfrak M}(\alpha,(\iota\circ\sigma)^b_x)\) is continuous on \(\hat M\) (by Theorem 6.8 applied in \(\widehat{\mathfrak M}\)), its values at \(b=\iota(a)\) are \(\mathfrak M(\alpha,\sigma^a_x)\) by induction, and \(\iota[M]\) is dense; so the supremum over \(\hat M\) equals the supremum over \(M\).

\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/MetricPreStructureCompletion.lean}{ContinuousFOL/SubstitutionAndCompletions/MetricPreStructureCompletion.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--509)}}\par\vspace{0.25\baselineskip}


\hypertarget{existence-of-metric-completions}{%
\subsection{Existence of metric completions}\label{existence-of-metric-completions}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~13, Theorem 6.9 (paraphrase)}
Each pre-structure for a signature with a metric admits an elementary morphism into a continuous structure, its metric completion.
\end{sourcequote}

Theorem 6.9, packaged from the construction.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}metric\_\allowbreak{}completion}, Theorem 6.9). For every metric pre-structure \(\mathfrak M\) (in universe \(u\)) there is a continuous structure \(\widehat{\mathfrak M}\) in the same universe and an elementary \(\mathcal L\)-morphism \(\mathfrak M\to\widehat{\mathfrak M}\).

\emph{Proof.} Take \(\widehat{\mathfrak M}\) to be the metric completion. Its carrier, the completion of the carrier of \(\mathfrak M\), lives in the same universe. It is a continuous structure: its metric is complete and the moduli hold. The canonical map \(\iota\) is an \(\mathcal L\)-morphism, and it is elementary by \texttt{metric\allowbreak{}Completion\allowbreak{}Elementary}.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/ExistsMetricCompletion.lean}{ContinuousFOL/SubstitutionAndCompletions/ExistsMetricCompletion.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.MetricPreStructureCompletion

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Theorem 6.9 (Existence of Metric Completion): Every metric pre-structure admits an
    elementary morphism into a complete continuous `𝓛`-structure ``. -/
theorem exists_metric_completion.{u} {LM : MetricSignature} (M : MetricPreStructure.{u} LM) :
    ∃ (Mhat : ContinuousStructure.{u} LM),
      Nonempty (ElementaryLMorphism M.toPreStructure Mhat.toPreStructure) :=
  ⟨metricCompletion.{u} M, ⟨metricCompletionElementary.{u} M⟩⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{entailment-over-complete-structures}{%
\subsection{Entailment over complete structures}\label{entailment-over-complete-structures}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~13, Corollary 6.11 (paraphrase)}
For signatures with a metric, nothing changes if one restricts to complete structures: entailment over pre-structures equals entailment over complete structures, and satisfiability equals complete satisfiability.
\end{sourcequote}

Corollary 6.11: entailment and satisfiability over metric pre-structures coincide with their versions over complete (continuous) structures, by passing to the metric completion along an elementary morphism.

\textbf{Theorem} (\texttt{entails\_\allowbreak{}metric\_\allowbreak{}iff\_\allowbreak{}complete}). \(\Gamma\models_Q\varphi\) over metric pre-structures iff \(\Gamma\models_{QC}\varphi\).

\emph{Proof.} A continuous structure is a metric pre-structure, which gives one direction. Conversely let \((\mathfrak M,\sigma)\models_Q\Gamma\) and let \(h:\mathfrak M\to\widehat{\mathfrak M}\) be elementary. Then \((\widehat{\mathfrak M},h\circ\sigma)\models_Q\Gamma\) because values are preserved, so \(\widehat{\mathfrak M}(\varphi,h\circ\sigma)=0\), and therefore \(\mathfrak M(\varphi,\sigma)=0\).

\textbf{Theorem} (\texttt{satisfiable\_\allowbreak{}metric\_\allowbreak{}iff\_\allowbreak{}complete}). \(\Gamma\) is satisfiable in a metric pre-structure iff it is completely satisfiable.

\emph{Proof.} Suppose \(\mathfrak M,\sigma\) satisfies \(\Gamma\) in a metric pre-structure. The completion map \(\mathfrak M\to\widehat{\mathfrak M}\) is an L-morphism into a complete structure that preserves formula values. So \(\widehat{\mathfrak M}\), with the assignment \(\sigma\) followed by this map, gives every member of \(\Gamma\) value \(0\). Conversely, a complete structure is a metric pre-structure.

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/EntailsMetricIffComplete.lean}{ContinuousFOL/SubstitutionAndCompletions/EntailsMetricIffComplete.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.ExistsMetricCompletion
public import ContinuousFOL.LanguageAndSemantics.EntailsPre
public import ContinuousFOL.LanguageAndSemantics.CompletelySatisfiable

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Corollary 6.11: Pre-structure entailment/satisfiability coincides with complete metric
    entailment/satisfiability. -/
theorem entails_metric_iff_complete.{u} {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) (φ : Formula LM.toSignature) :
    EntailsMetricPre.{u} Γ φ ↔ EntailsComplete.{u} Γ φ := by
  constructor
  · intro h M σ hM
    exact h M.toMetricPreStructure σ hM
  · intro h M σ hM
    obtain ⟨Mhat, ⟨e⟩⟩ := exists_metric_completion M
    have hMhat : ModelsPre Mhat.toPreStructure (e.toFun ∘ σ) Γ := by
      intro ψ hψ
      rw [← e.map_eval σ ψ]
      exact hM ψ hψ
    rw [e.map_eval σ φ]
    exact h Mhat (e.toFun ∘ σ) hMhat

theorem satisfiable_metric_iff_complete.{u} {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) :
    SatisfiableMetricPre.{u} Γ ↔ CompletelySatisfiable.{u} Γ := by
  constructor
  · rintro ⟨M, σ, hM⟩
    obtain ⟨Mhat, ⟨e⟩⟩ := exists_metric_completion M
    refine ⟨Mhat, e.toFun ∘ σ, ?_⟩
    intro ψ hψ
    rw [← e.map_eval σ ψ]
    exact hM ψ hψ
  · rintro ⟨M, σ, hM⟩
    exact ⟨M.toMetricPreStructure, σ, hM⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{occurrences-of-a-constant-replacing-it-by-a-variable}{%
\subsection{Occurrences of a constant; replacing it by a variable}\label{occurrences-of-a-constant-replacing-it-by-a-variable}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~17, Lemma 8.4 (paraphrase)}
If a constant symbol not occurring in \(\Gamma\) appears in a provable formula, it may be replaced by a variable, and the result is again provable.
\end{sourcequote}

Whether a function symbol occurs in a term or formula, and \(\varphi[x/c]\).

\textbf{Definitions.} \(c\) occurs in \(t\) if \(t\) is an application of \(c\) or \(c\) occurs in an argument; it occurs in \(\varphi\) if it occurs in some term of \(\varphi\). \(\varphi[x/c]\) replaces every occurrence of the constant \(c\) in the terms of \(\varphi\) by the variable \(x\) (quantifiers are left unchanged).

\medskip\noindent\textbf{\href{../../ContinuousFOL/SubstitutionAndCompletions/FormulaHasFunc.lean}{ContinuousFOL/SubstitutionAndCompletions/FormulaHasFunc.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.TermSubst
public import ContinuousFOL.LanguageAndSemantics.Formula

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace Term

variable {L : Signature}

/-- Whether a function symbol `c` occurs in a term `t`. -/
def hasFunc (t : Term L) (c : L.Func) : Prop :=
  match t with
  | .var _       => False
  | .func f args => f = c ∨ ∃ i, hasFunc (args i) c

end Term

namespace Formula

variable {L : Signature}

/-- Whether a function symbol `c` occurs in `φ`. -/
def hasFunc (φ : Formula L) (c : L.Func) : Prop :=
  match φ with
  | .rel _ args => ∃ i, Term.hasFunc (args i) c
  | .tsub α β   => α.hasFunc c ∨ β.hasFunc c
  | .neg α      => α.hasFunc c
  | .half α     => α.hasFunc c
  | .sup _ α    => α.hasFunc c

/-- Replace a 0-ary constant symbol `c` by a variable `x` inside `φ` (Lemma 8.4). -/
def substConstVar (φ : Formula L) (c : L.Func) (x : Var) : Formula L :=
  match φ with
  | .rel P args => .rel P (fun i => (args i).substConstVar c x)
  | .tsub α β   => .tsub (α.substConstVar c x) (β.substConstVar c x)
  | .neg α      => .neg (α.substConstVar c x)
  | .half α     => .half (α.substConstVar c x)
  | .sup z α    => .sup z (α.substConstVar c x)

end Formula

end ContinuousFOL
\end{lstlisting}

\clearpage
\hypertarget{yaacovpedersen-7-axioms-group-2}{%
\section{Yaacov--Pedersen §7 Axioms: Group 2}\label{yaacovpedersen-7-axioms-group-2}}

Paper §7 (arXiv pp.~14--15) adds the quantifier axioms (A7)--(A9) and, for a signature with a metric, the pseudo-metric axioms (A10)--(A12) and the uniform-continuity axioms (A13)--(A14). The axioms are all generalizations of these schemata together with (A1)--(A6); modus ponens remains the only rule. Theorem 7.2 is soundness, which the paper proves in outline and which is proved here schema by schema.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section7-f59170ddbc.png}
\caption{Module dependencies within Yaacov--Pedersen §7}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{generalizations}{%
\subsection{Generalizations}\label{generalizations}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~14, §7 generalizations (paraphrase)}
A generalization of \(\psi\) is any formula \(\sup_{x_1}\cdots\sup_{x_n}\psi\) with \(n\ge0\); in particular \(\psi\) is a generalization of itself. Every generalization of an axiom instance is itself an axiom.
\end{sourcequote}

\(\sup_{x_1}\cdots\sup_{x_n}\psi\) for a list of variables.

\textbf{Definition} (\texttt{gen\allowbreak{}List}). For a list \(x_1,\dots,x_n\): the empty list gives \(\psi\), and \(x::xs\) gives \(\sup_x(\mathrm{gen}_{xs}\psi)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/FormulaGenList.lean}{ContinuousFOL/Group2Axioms/FormulaGenList.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.Formula

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Generalization of a formula `sup_{x₁} ... sup_{x_n} ψ` (§7). -/
def Formula.genList {L : Signature} : List Var → Formula L → Formula L
  | [],      ψ => ψ
  | x :: xs, ψ => .sup x (Formula.genList xs ψ)

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-axiom-schemata-a1a9}{%
\subsection{The axiom schemata (A1)--(A9)}\label{the-axiom-schemata-a1a9}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~14, Axioms (A7)--(A9) (paraphrase)}
The quantifier schemata imitate classical ones: (A7) \(\sup\) distributes over \(\dot-\) in the sense that \((\sup_x\psi\dot-\sup_x\varphi)\dot-\sup_x(\psi\dot-\varphi)\) is an axiom; (A8) a correct instance \(\varphi[t/x]\) is below \(\sup_x\varphi\); and (A9) \(\sup_x\varphi\) is below \(\varphi\) when \(x\) is not free in \(\varphi\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~5, Axioms (A1)--(A6) (paraphrase)}
The propositional schemata (A1)--(A6) of §3 are taken over verbatim, now ranging over first-order formulae.
\end{sourcequote}

The first-order axiom schemata for an arbitrary signature: (A1)--(A6) at first-order formulae, plus (A7)--(A9).

\textbf{Definition} (\texttt{Base\allowbreak{}Axiom\allowbreak{}Schema}). The axiom instances are: (A1) \((\varphi\dot-\psi)\dot-\varphi\); (A2) \(((\chi\dot-\varphi)\dot-(\chi\dot-\psi))\dot-(\psi\dot-\varphi)\); (A3) \((\varphi\dot-(\varphi\dot-\psi))\dot-(\psi\dot-(\psi\dot-\varphi))\); (A4) \((\varphi\dot-\psi)\dot-(\neg\psi\dot-\neg\varphi)\); (A5) \(\tfrac12\varphi\dot-(\varphi\dot-\tfrac12\varphi)\); (A6) \((\varphi\dot-\tfrac12\varphi)\dot-\tfrac12\varphi\); (A7) \((\sup_x\psi\dot-\sup_x\varphi)\dot-\sup_x(\psi\dot-\varphi)\); (A8) \(\varphi[t/x]\dot-\sup_x\varphi\), provided the substitution is correct; (A9) \(\sup_x\varphi\dot-\varphi\), provided \(x\notin\mathrm{FV}(\varphi)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/BaseAxiomSchema.lean}{ContinuousFOL/Group2Axioms/BaseAxiomSchema.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeSubst
public import ContinuousFOL.Group2Axioms.FormulaGenList

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Core axiom schemata (A1)–(A9) for an arbitrary continuous signature `L` (§3, §7). -/
inductive BaseAxiomSchema {L : Signature} : Formula L → Prop
  | A1 (φ ψ)   : BaseAxiomSchema (.tsub (.tsub φ ψ) φ)
  | A2 (φ ψ χ) : BaseAxiomSchema (.tsub (.tsub (.tsub χ φ) (.tsub χ ψ)) (.tsub ψ φ))
  | A3 (φ ψ)   : BaseAxiomSchema (.tsub (.tsub φ (.tsub φ ψ)) (.tsub ψ (.tsub ψ φ)))
  | A4 (φ ψ)   : BaseAxiomSchema (.tsub (.tsub φ ψ) (.tsub (.neg ψ) (.neg φ)))
  | A5 (φ)     : BaseAxiomSchema (.tsub (.half φ) (.tsub φ (.half φ)))
  | A6 (φ)     : BaseAxiomSchema (.tsub (.tsub φ (.half φ)) (.half φ))
  | A7 (x φ ψ) : BaseAxiomSchema (.tsub (.tsub (.sup x ψ) (.sup x φ)) (.sup x (.tsub ψ φ)))
  | A8 (x t φ) : φ.FreeSubstCorrect t x → BaseAxiomSchema (.tsub (φ.freeSubst t x) (.sup x φ))
  | A9 (x φ)   : x ∉ φ.freeVars → BaseAxiomSchema (.tsub (.sup x φ) φ)

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-metric-axiom-schemata-a10a14}{%
\subsection{The metric axiom schemata (A10)--(A14)}\label{the-metric-axiom-schemata-a10a14}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~14, Axioms (A10)--(A14) (paraphrase)}
For a signature with a metric add: (A10)--(A12) say that \(d\) is a pseudo-metric (\(dxx\), \(dxy\dot-dyx\), \((dxz\dot-dxy)\dot-dyz\)). (A13) and (A14) encode the moduli: for a dyadic \(q\) below \(\delta_{s,i}(\epsilon)\) and a dyadic \(r\) above \(\epsilon\), the formula \((q\dot-dzw)\wedge(\text{change of }s\text{ in argument }i\text{ when }z\text{ is replaced by }w\ \dot-\ r)\) is an axiom. Informally, whenever \(d(z,w)<q\), the first conjunct is positive, so the second must vanish and the change is at most \(r\); letting \(r\downarrow\epsilon\) recovers the modulus.
\end{sourcequote}

(A1)--(A9) together with (A10)--(A14) for a metric signature.

\textbf{Definition} (\texttt{Metric\allowbreak{}Axiom\allowbreak{}Schema}). Every base instance is an instance, and in addition, for variables \(x,y,z,w\), a tuple of variables \(\bar v\), and \(\bar v[i\mapsto z]\) the tuple with the \(i\)-th entry replaced: (A10) \(d(x,x)\); (A11) \(d(x,y)\dot-d(y,x)\); (A12) \((d(x,z)\dot-d(x,y))\dot-d(y,z)\); (A13) for a function symbol \(f\), an index \(i\), a real \(\epsilon\in(0,1]\) and dyadic codes \(r,q\) with \(\epsilon<r\) and \(q<\delta_{f,i}(\epsilon)\): \(\big(q\dot-d(z,w)\big)\wedge\big(d(f(\bar v[i\mapsto z]),f(\bar v[i\mapsto w]))\dot-r\big)\); (A14) for a relation symbol \(P\) and the same side conditions: \(\big(q\dot-d(z,w)\big)\wedge\big((P(\bar v[i\mapsto z])\dot-P(\bar v[i\mapsto w]))\dot-r\big)\).

\emph{Remark.} The arguments other than the \(i\)-th are variables, as in the paper's \(f\bar xz\bar y\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/MetricAxiomSchema.lean}{ContinuousFOL/Group2Axioms/MetricAxiomSchema.lean}}\\*\nopagebreak


\hypertarget{provability-with-a-metric}{%
\subsection{Provability with a metric}\label{provability-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~14, §7 provability (paraphrase)}
With a metric, the axioms are the generalizations of instances of (A1)--(A14).
\end{sourcequote}

\(\Gamma\vdash_Q\varphi\) for signatures with a metric.

\textbf{Definition} (\texttt{Provable\allowbreak{}Metric\allowbreak{}Q}). As \texttt{Provable\allowbreak{}Q}, but the axioms are generalizations of instances of (A1)--(A14).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/ProvableMetricQ.lean}{ContinuousFOL/Group2Axioms/ProvableMetricQ.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group2Axioms.MetricAxiomSchema
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Derivability certificate for metric `Γ ⊢_Q φ`. -/
inductive ProvableMetricQCore {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) :
    Formula LM.toSignature → Prop
  | ax  {xs : List Var} {ψ : Formula LM.toSignature} :
      MetricAxiomSchema (LM := LM) ψ → ProvableMetricQCore Γ (Formula.genList xs ψ)
  | hyp {φ : Formula LM.toSignature} : φ ∈ Γ → ProvableMetricQCore Γ φ
  | mp  {φ ψ : Formula LM.toSignature} :
      ProvableMetricQCore Γ φ → ProvableMetricQCore Γ (.tsub ψ φ) → ProvableMetricQCore Γ ψ

/-- Provability `Γ ⊢_Q φ` over a metric signature (all generalizations of (A1)–(A14)). -/
abbrev ProvableMetricQ {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : Prop :=
  ProvableMetricQCore Γ φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{provability-without-a-metric}{%
\subsection{Provability without a metric}\label{provability-without-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~14, §7 provability (paraphrase)}
\(\Gamma\vdash_Q\varphi\) means \(\varphi\) has a deduction from \(\Gamma\) whose axioms are generalizations of instances of the schemata, with modus ponens as the only rule.
\end{sourcequote}

\(\Gamma\vdash_Q\varphi\) for signatures without a metric.

\textbf{Definition} (\texttt{Provable\allowbreak{}Q}). The least relation such that every generalization of an instance of (A1)--(A9) is provable, every member of \(\Gamma\) is provable, and if \(\varphi\) and \(\psi\dot-\varphi\) are provable then so is \(\psi\) (modus ponens: \(\psi\dot-\varphi\) says ``\(\varphi\to\psi\)'').

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/ProvableQ.lean}{ContinuousFOL/Group2Axioms/ProvableQ.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group2Axioms.BaseAxiomSchema
public import Mathlib.Data.Set.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Derivability certificate for `Γ ⊢_Q φ` (signature without metric). -/
inductive ProvableQCore {L : Signature} (Γ : Set (Formula L)) : Formula L → Prop
  | ax  {xs : List Var} {ψ : Formula L} : BaseAxiomSchema ψ → ProvableQCore Γ (Formula.genList xs ψ)
  | hyp {φ : Formula L} : φ ∈ Γ → ProvableQCore Γ φ
  | mp  {φ ψ : Formula L} : ProvableQCore Γ φ → ProvableQCore Γ (.tsub ψ φ) → ProvableQCore Γ ψ

/-- Provability `Γ ⊢_Q φ` over a signature without metric (all generalizations of (A1)–(A9)). -/
abbrev ProvableQ {L : Signature} (Γ : Set (Formula L)) (φ : Formula L) : Prop :=
  ProvableQCore Γ φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{consistency}{%
\subsection{Consistency}\label{consistency}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Definition 3.1 (paraphrase)}
A set of formulae is inconsistent if it proves every formula, and consistent otherwise.
\end{sourcequote}

First-order consistency, with and without a metric.

\textbf{Definition.} \(\Gamma\) is consistent iff some formula is not provable from \(\Gamma\) (for the metric version, not provable with (A1)--(A14)).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/ConsistentQ.lean}{ContinuousFOL/Group2Axioms/ConsistentQ.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group2Axioms.ProvableQ
public import ContinuousFOL.Group2Axioms.ProvableMetricQ

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Consistency (Definition 3.1). -/
def ConsistentQ {L : Signature} (Γ : Set (Formula L)) : Prop :=
  ∃ φ : Formula L, ¬ ProvableQ Γ φ

def ConsistentMetricQ {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) : Prop :=
  ∃ φ : Formula LM.toSignature, ¬ ProvableMetricQ Γ φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{soundness-without-a-metric}{%
\subsection{Soundness without a metric}\label{soundness-without-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~15, Theorem 7.2 (paraphrase)}
Soundness: provable consequences are semantic consequences, and a satisfiable set is consistent. It suffices that every axiom is valid: (A1)--(A6) by the propositional facts, (A7)--(A9) by the substitution results of §6.
\end{sourcequote}

Every generalization of an (A1)--(A9) instance is valid; hence \(\Gamma\vdash_Q\varphi\Rightarrow\Gamma\models_Q\varphi\), and satisfiable sets are consistent.

\textbf{Lemma} (\texttt{eval\_\allowbreak{}gen\allowbreak{}List\_\allowbreak{}eq\_\allowbreak{}zero}). If \(\psi\) has value \(0\) under every assignment in \(\mathfrak M\), so does every generalization of \(\psi\).

\emph{Proof.} Induction on the list of variables. If \(\chi\) is zero under every assignment, then the value of \(\sup_x\chi\) at any \(\sigma\) is the supremum of the values of \(\chi\) at the assignments \(\sigma^a_x\). All of these values are \(0\), so the supremum is \(0\).

\textbf{Lemma} (\texttt{base\allowbreak{}Axiom\_\allowbreak{}eval\_\allowbreak{}zero}). Every instance of (A1)--(A9) has value \(0\) in every pre-structure under every assignment.

\emph{Proof.} (A1)--(A6) are real inequalities about \(\dot-\), \(1-x\) and \(x/2\) on \([0,1]\), checked by cases. (A7): for every \(a\), \(\psi(a)\le(\psi(a)\dot-\varphi(a))+\varphi(a)\le\sup(\psi\dot-\varphi)+\sup\varphi\), so \(\sup\psi\dot-\sup\varphi\le\sup(\psi\dot-\varphi)\). (A8): by the Substitution Lemma, \(\varphi[t/x]\) has the value of \(\varphi\) at \(\sigma^a_x\) for \(a=t^{\mathfrak M,\sigma}\), which is at most the supremum. (A9): if \(x\) is not free, every \(\sigma^a_x\) gives the same value as \(\sigma\), so the supremum equals that value.

\textbf{Theorem} (\texttt{soundness\_\allowbreak{}pre}, Theorem 7.2(i)). If \(\Gamma\vdash_Q\varphi\) then \(\Gamma\models_Q\varphi\) (over pre-structures in any universe).

\emph{Proof.} Induction on the derivation. Axioms are valid by the two lemmas; premises vanish in a model of \(\Gamma\); and if \(\varphi=0\) and \(\psi\dot-\varphi=0\) then \(\psi\le\varphi=0\).

\textbf{Theorem} (\texttt{satisfiable\_\allowbreak{}consistent\_\allowbreak{}pre}, Theorem 7.2(ii)). A satisfiable \(\Gamma\) is consistent.

\emph{Proof.} Take a model of \(\Gamma\). The formula \(1\) has value \(1\) in it, not \(0\), so by soundness \(\Gamma\not\vdash1\). Since some formula is unprovable, \(\Gamma\) is consistent.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/SoundnessPre.lean}{ContinuousFOL/Group2Axioms/SoundnessPre.lean}}\\*\nopagebreak


\hypertarget{soundness-with-a-metric}{%
\subsection{Soundness with a metric}\label{soundness-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~15, Theorem 7.2 (paraphrase)}
For a signature with a metric, soundness holds with respect to pre-structures and to complete structures; the validity of (A10)--(A14) is exactly the discussion following (A14): the pseudo-metric axioms hold because \(d\) is a pseudo-metric, and (A13)--(A14) hold because the symbols obey their moduli.
\end{sourcequote}

Validity of (A10)--(A14) in metric pre-structures and the full Theorem 7.2 for signatures with a metric.

\textbf{Lemma} (\texttt{metric\allowbreak{}Axiom\_\allowbreak{}eval\_\allowbreak{}zero}). Every instance of (A1)--(A14) has value \(0\) in every metric pre-structure under every assignment.

\emph{Proof.} (A1)--(A9) as before. (A10)--(A12) are \(d(x,x)=0\), symmetry and the triangle inequality. For (A13): write \(D=d(z,w)\) and \(E=d(f(\dots z\dots),f(\dots w\dots))\); the value is \(\min(q\dot-D,\ E\dot-r)\). If \(D<q\), then \(D<q<\delta_{f,i}(\epsilon)\), so by the modulus \(E\le\epsilon<r\) and the second term is \(0\); otherwise the first term is \(0\). (A14) is the same with the truncated difference of relation values.

\textbf{Theorem} (\texttt{soundness\_\allowbreak{}metric\_\allowbreak{}pre}, \texttt{soundness\_\allowbreak{}metric}). If \(\Gamma\vdash_Q\varphi\) with the metric axioms, then \(\Gamma\models_Q\varphi\) over metric pre-structures and hence \(\Gamma\models_{QC}\varphi\) over complete structures.

\emph{Proof.} Induction on the metric derivation. A generalized axiom instance (base or metric) has value \(0\) everywhere, because the instance itself does and a generalization of an everywhere-zero formula is zero (Lemma \texttt{eval\_\allowbreak{}gen\allowbreak{}List\_\allowbreak{}eq\_\allowbreak{}zero}). A premise is satisfied by assumption. For modus ponens, values \(0\) for \(\varphi\) and \(\psi\dot-\varphi\) force \(\psi\le\varphi=0\). A complete structure is in particular a metric pre-structure.

\textbf{Theorem} (\texttt{soundness\_\allowbreak{}metric\_\allowbreak{}full}, Theorem 7.2). (i) \(\Gamma\vdash_Q\varphi\) implies \(\Gamma\models_Q\varphi\) and \(\Gamma\models_{QC}\varphi\); (ii) if \(\Gamma\) is satisfiable, or completely satisfiable, then \(\Gamma\) is consistent.

\emph{Proof.} (i) by induction on derivations as before. (ii): in a model the formula \(1\) has value \(1\), so it is not provable.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Group2Axioms/SoundnessMetric.lean}{ContinuousFOL/Group2Axioms/SoundnessMetric.lean}}\\*\nopagebreak


\clearpage
\hypertarget{yaacovpedersen-8-the-essentials}{%
\section{Yaacov--Pedersen §8 The essentials}\label{yaacovpedersen-8-the-essentials}}

Paper §8 (arXiv pp.~15--20) develops the proof theory needed for completeness: the weak Deduction Theorem 8.1, the Generalization Theorem 8.2, provable equivalence of bound renamings (Lemma 8.3), generalization over a new constant (Lemma 8.4), and the continuous notion of a maximal consistent set (Lemmas 8.5--8.6, Definition 8.8, Theorem 8.10), with the instantiation Lemma 8.11 and the cut Lemma 8.12 that are used to build the Henkin model.

Every result is proved twice in Lean, once for \(\vdash_Q\) without a metric and once for the metric calculus with (A10)--(A14); the metric versions either repeat the argument or reduce to the plain one by adding all metric axioms as premises.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section8-e67a80d6a2.png}
\caption{Module dependencies within Yaacov--Pedersen §8}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{basic-derived-rules-inconsistency-means-proving-1}{%
\subsection{Basic derived rules; inconsistency means proving 1}\label{basic-derived-rules-inconsistency-means-proving-1}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~6, Definition 3.1 (paraphrase)}
A set is inconsistent when it proves every formula. Because \(1\) is the ``most false'' formula, proving \(1\) is already enough.
\end{sourcequote}

Hilbert-style derived rules for \(\vdash_Q\) (syllogism, exchange, identity, ex falso), \(\vdash\varphi\dot-1\), and the criterion that \(\Gamma\) is inconsistent iff \(\Gamma\vdash_Q1\).

Write \(\varphi\to\psi\) for \(\psi\dot-\varphi\) and \(\varphi\vee\psi\) for \((\varphi\to\psi)\to\psi\).

\textbf{Lemma} (derived rules). Every instance of (A1)--(A9) is provable (empty generalization). From \(\vdash\varphi\) and \(\vdash\varphi\to\psi\) infer \(\vdash\psi\). Syllogism: from \(\varphi\to\psi\) and \(\psi\to\chi\) infer \(\varphi\to\chi\). Also provable: \(\varphi\to(\psi\vee\varphi)\), \(\varphi\to(\varphi\vee\psi)\), exchange \((\varphi\to(\psi\to\chi))\to(\psi\to(\varphi\to\chi))\), identity \(\varphi\to\varphi\), and \(\neg\varphi\to(\varphi\to\psi)\).

\emph{Proof.} The Rose--Rosser derivations from (A1)--(A4): syllogism is (A2) plus modus ponens twice, the disjunction rules come from (A1), (A3) and syllogism, exchange combines them, and identity follows from exchange applied to (A1).

\textbf{Lemma} (\texttt{tsub\_\allowbreak{}one}). \(\vdash_Q\varphi\dot-1\) for every \(\varphi\).

\emph{Proof.} \(1=\neg(\varphi_0\dot-\varphi_0)\); from ex falso and \(\vdash\varphi_0\dot-\varphi_0\) one gets \(\neg(\varphi_0\dot-\varphi_0)\to\varphi\).

\textbf{Theorem} (\texttt{inconsistent\_\allowbreak{}iff\_\allowbreak{}provable\_\allowbreak{}one}). \(\Gamma\) is inconsistent iff \(\Gamma\vdash_Q1\).

\emph{Proof.} If \(\Gamma\) proves everything it proves \(1\). Conversely, from \(\Gamma\vdash1\) and \(\vdash\varphi\dot-1\), modus ponens gives \(\Gamma\vdash\varphi\) for all \(\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/InconsistentIffProvableOne.lean}{ContinuousFOL/Essentials/InconsistentIffProvableOne.lean}}\\*\nopagebreak


\hypertarget{monotonicity-and-finiteness-of-proofs}{%
\subsection{Monotonicity and finiteness of proofs}\label{monotonicity-and-finiteness-of-proofs}}

Enlarging the premises preserves provability, and every proof uses finitely many premises.

\textbf{Lemma} (\texttt{mono}). If \(\Gamma\subseteq\Gamma'\) and \(\Gamma\vdash_Q\varphi\) then \(\Gamma'\vdash_Q\varphi\).

\emph{Proof.} Induction on the derivation from \(\Gamma\). Axiom and modus-ponens steps are unchanged, and a premise from \(\Gamma\) is also a premise from \(\Gamma'\).

\textbf{Lemma} (\texttt{compact}). If \(\Gamma\vdash_Q\varphi\) there is a finite \(\Gamma_0\subseteq\Gamma\) with \(\Gamma_0\vdash_Q\varphi\).

\emph{Proof.} Both by induction on the derivation; for finiteness take the union of the finite sets used by the two premises of each modus ponens step.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/ProvableQMono.lean}{ContinuousFOL/Essentials/ProvableQMono.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group2Axioms.ProvableQ
public import Mathlib.Data.Finset.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Monotonicity and finiteness of `ProvableQ`. -/
lemma ProvableQCore.mono {L : Signature} {Γ Γ' : Set (Formula L)} (hsub : Γ ⊆ Γ')
    {φ : Formula L} (h : ProvableQCore Γ φ) : ProvableQCore Γ' φ := by
  induction h with
  | ax hax => exact .ax hax
  | hyp hmem => exact .hyp (hsub hmem)
  | mp h₁ h₂ ih₁ ih₂ => exact .mp ih₁ ih₂

abbrev ProvableQ.mono {L : Signature} {Γ Γ' : Set (Formula L)} (hsub : Γ ⊆ Γ')
    {φ : Formula L} (h : ProvableQ Γ φ) : ProvableQ Γ' φ :=
  ProvableQCore.mono hsub h

lemma ProvableQ.compact {L : Signature} {Γ : Set (Formula L)} :
    ∀ {φ : Formula L}, ProvableQ Γ φ →
      ∃ Γ₀ : Finset (Formula L), (↑Γ₀ : Set (Formula L)) ⊆ Γ ∧ ProvableQ (↑Γ₀) φ := by
  intro φ h
  induction h with
  | ax hax => exact ⟨∅, by simp [Finset.coe_empty], .ax hax⟩
  | hyp hmem =>
    refine ⟨{_}, ?_, .hyp (Finset.mem_singleton_self _)⟩
    simpa [Finset.coe_singleton] using Set.singleton_subset_iff.mpr hmem
  | mp _ _ ih₁ ih₂ =>
    obtain ⟨Γ₁, h₁s, hp₁⟩ := ih₁
    obtain ⟨Γ₂, h₂s, hp₂⟩ := ih₂
    refine ⟨Γ₁ ∪ Γ₂, ?_, .mp (hp₁.mono ?_) (hp₂.mono ?_)⟩
    · simpa [Finset.coe_union] using Set.union_subset h₁s h₂s
    · simp [Finset.coe_union]
    · simp [Finset.coe_union]

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-deduction-theorem}{%
\subsection{The Deduction Theorem}\label{the-deduction-theorem}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~16, Theorem 8.1 (paraphrase)}
Adding \(\psi\) as a premise proves \(\varphi\) exactly when, without \(\psi\), one can prove \(\varphi\dot-n\psi\) for some \(n\). The proof rests on a Łukasiewicz tautology that lets the number of subtractions of \(\psi\) add up along modus ponens.
\end{sourcequote}

Theorem 8.1 for \(\vdash_Q\) with and without a metric, using a Łukasiewicz schema transported from propositional to first-order formulae.

\textbf{Lemma} (\texttt{deduction\_\allowbreak{}schema\_\allowbreak{}real}). For reals \(a,b,c\ge0\) and \(n,m\): \(\big((b\dot-(n+m)a)\dot-((b\dot-c)\dot-na)\big)\dot-(c\dot-ma)=0\).

\emph{Proof.} For \(a\ge0\), subtracting \(a\) \(k\) times truncates once: \(x\dot-ka=\max(x-ka,0)\). With \(u=(b\dot-c)\dot-na\) and \(v=c\dot-ma\) we must show \(b\dot-(n+m)a\le u+v\). If \(b\le(n+m)a\) the left side is \(0\). Otherwise \(b-(n+m)a=(b-c-na)+(c-ma)\), and each summand is at most the corresponding truncated value \(u\) or \(v\), because \(u\ge b-c-na\) and \(v\ge c-ma\). In every case the outer truncated subtraction is \(0\).

\textbf{Definition} (\texttt{Luk\allowbreak{}Prop\allowbreak{}Form.\allowbreak{}to\allowbreak{}Formula}). Substituting first-order formulae for the variables of a Łukasiewicz formula.

\textbf{Lemma} (\texttt{deduction\_\allowbreak{}schema}). \(\vdash_Q\big((\beta\dot-(n+m)\alpha)\dot-((\beta\dot-\gamma)\dot-n\alpha)\big)\dot-(\gamma\dot-m\alpha)\).

\emph{Proof.} The corresponding propositional formula in three variables is valid by the real lemma, hence provable by weak completeness (Fact 4.1); substituting \(\alpha,\beta,\gamma\) turns the Łukasiewicz proof into a \(\vdash_Q\) proof, because (A1)--(A4) instantiate to axioms.

\textbf{Lemma} (\texttt{cancel\_\allowbreak{}iter\allowbreak{}Sub}). If \(\Gamma\vdash\psi\) and \(\Gamma\vdash\varphi\dot-n\psi\) then \(\Gamma\vdash\varphi\).

\emph{Proof.} Induction on \(n\). For \(n=0\) the hypothesis is \(\Gamma\vdash\varphi\). For \(n+1\) the hypothesis is \(\Gamma\vdash(\varphi\dot-n\psi)\dot-\psi\). Together with \(\Gamma\vdash\psi\), modus ponens gives \(\Gamma\vdash\varphi\dot-n\psi\), and the induction hypothesis gives \(\Gamma\vdash\varphi\).

\textbf{Theorem} (\texttt{deduction\_\allowbreak{}theorem}, Theorem 8.1). \(\Gamma\cup\{\psi\}\vdash_Q\varphi\) iff \(\Gamma\vdash_Q\varphi\dot-n\psi\) for some \(n\).

\emph{Proof.} (\(\Leftarrow\)) by \texttt{cancel\_\allowbreak{}iter\allowbreak{}Sub}. (\(\Rightarrow\)) Induction on the derivation from \(\Gamma\cup\{\psi\}\). An axiom or a member of \(\Gamma\) is provable from \(\Gamma\), so \(n=0\). The premise \(\psi\) itself: \(\psi\dot-\psi\) is provable, so \(n=1\). Modus ponens from \(\gamma\) and \(\beta\dot-\gamma\): by induction \(\Gamma\vdash\gamma\dot-m\psi\) and \(\Gamma\vdash(\beta\dot-\gamma)\dot-n\psi\); two modus ponens steps with the deduction schema give \(\Gamma\vdash\beta\dot-(n+m)\psi\).

The metric version is the same argument for the metric calculus, with its own finiteness lemma.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/DeductionTheorem.lean}{ContinuousFOL/Essentials/DeductionTheorem.lean}}\\*\nopagebreak


\hypertarget{refuting-a-lower-bound-proves-an-upper-bound}{%
\subsection{Refuting a lower bound proves an upper bound}\label{refuting-a-lower-bound-proves-an-upper-bound}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~18, Lemma 8.5 (paraphrase)}
The paper repeatedly uses, ``cf.~the proof of Lemma 8.5'', that if adding \(p\dot-\varphi\) makes \(\Gamma\) inconsistent, then \(\Gamma\) proves \(\varphi\dot-p\).
\end{sourcequote}

If \(\Gamma\cup\{p\dot-\varphi\}\) is inconsistent then \(\Gamma\vdash\varphi\dot-p\), with and without a metric.

\textbf{Lemma} (\texttt{swap\_\allowbreak{}one\_\allowbreak{}iter}). \(\vdash_Q(\beta\dot-\alpha)\dot-(1\dot-n(\alpha\dot-\beta))\) for every \(n\).

\emph{Proof.} The real form \((b\dot-a)\dot-(1\dot-n(a\dot-b))=0\) for \(a,b\in[0,1]\): if \(a\ge b\) the left term is \(0\); if \(a<b\) then \(a\dot-b=0\) and the right term is \(1\ge b-a\). The propositional schema is therefore provable by Fact 4.1 and transports to \(\vdash_Q\).

\textbf{Lemma} (\texttt{provable\_\allowbreak{}tsub\_\allowbreak{}of\_\allowbreak{}inconsistent\_\allowbreak{}adjoin}). If \(\Gamma\cup\{p\dot-\varphi\}\) is inconsistent then \(\Gamma\vdash_Q\varphi\dot-p\).

\emph{Proof.} Inconsistency means proving \(1\); by the Deduction Theorem \(\Gamma\vdash1\dot-n(p\dot-\varphi)\), and the schema with \(\beta=\varphi\), \(\alpha=p\) gives \(\Gamma\vdash\varphi\dot-p\) by modus ponens.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/ProvableTsubOfInconsistentAdjoin.lean}{ContinuousFOL/Completeness/ProvableTsubOfInconsistentAdjoin.lean}}\\*\nopagebreak


\hypertarget{the-generalization-theorem}{%
\subsection{The Generalization Theorem}\label{the-generalization-theorem}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~16, Lemma 8.2 (paraphrase)}
If \(\Gamma\) proves \(\varphi\) and \(x\) is not free in any premise, then \(\Gamma\) proves \(\sup_x\varphi\); the argument is the classical one.
\end{sourcequote}

The generalization theorem (Lemma 8.2), with and without the metric axioms: if \(x\) is not free in the premises, any consequence \(\varphi\) can be generalized to \(\sup_x\varphi\); the proof is an induction on derivations.

\textbf{Theorem} (\texttt{generalization\_\allowbreak{}theorem}). If \(x\) is free in no member of \(\Gamma\) and \(\Gamma\vdash_Q\varphi\), then \(\Gamma\vdash_Q\sup_x\varphi\).

\emph{Proof.} Induction on the derivation. If \(\varphi\) is a generalization of an axiom, so is \(\sup_x\varphi\). If \(\varphi\in\Gamma\), \(x\) is not free in \(\varphi\), so (A9) gives \(\sup_x\varphi\dot-\varphi\) and modus ponens gives \(\sup_x\varphi\). If \(\psi\) came from \(\alpha\) and \(\psi\dot-\alpha\), the induction hypotheses give \(\sup_x\alpha\) and \(\sup_x(\psi\dot-\alpha)\), and (A7), \((\sup_x\psi\dot-\sup_x\alpha)\dot-\sup_x(\psi\dot-\alpha)\), with two modus ponens steps gives \(\sup_x\psi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/GeneralizationTheorem.lean}{ContinuousFOL/Essentials/GeneralizationTheorem.lean}}\\*\nopagebreak


\hypertarget{bound-renaming-is-provably-equivalent}{%
\subsection{Bound renaming is provably equivalent}\label{bound-renaming-is-provably-equivalent}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~16, Lemma 8.3 (paraphrase)}
If \(y\) does not occur in \(\varphi\), then \(\varphi\dot-\varphi\{y/x\}\) and \(\varphi\{y/x\}\dot-\varphi\) are both provable. The paper proves this by induction on \(\varphi\), using propositional tautologies from §4 for the connectives and (A7)--(A9) with generalization for the quantifier step.
\end{sourcequote}

Lemma 8.3: the congruence schemata for the connectives (obtained from continuous propositional completeness), substitution bookkeeping lemmas, and the quantifier step.

\textbf{Lemma} (transport). Substituting first-order formulae into a provable (equivalently, by Fact 4.5, valid) continuous propositional formula yields a \(\vdash_Q\) theorem.

\emph{Proof.} Induction on the propositional derivation. A propositional axiom (A1)--(A6) becomes, after substitution, an instance of the same first-order axiom. Modus ponens is preserved. There are no hypotheses, since the derivation starts from the empty set. For the valid version, Fact 4.5 with no premises turns validity into propositional provability first.

\textbf{Lemma} (congruence schemata). Provable for all \(\alpha,\alpha',\beta,\beta'\): \((\neg\alpha\dot-\neg\beta)\dot-(\beta\dot-\alpha)\); \(\tfrac12\alpha\dot-\alpha\); \((\tfrac12\beta\dot-\tfrac12\alpha)\dot-\tfrac12(\beta\dot-\alpha)\); and \(\big(((\beta'\dot-\alpha')\dot-(\beta\dot-\alpha))\dot-(\beta'\dot-\beta)\big)\dot-(\alpha\dot-\alpha')\). Consequently, if \(\alpha,\alpha'\) and \(\beta,\beta'\) are provably two-way bounded (\(\vdash\alpha\dot-\alpha'\) and \(\vdash\alpha'\dot-\alpha\)), so are \(\neg\alpha,\neg\alpha'\), \(\tfrac12\alpha,\tfrac12\alpha'\) and \(\beta\dot-\alpha,\beta'\dot-\alpha'\).

\emph{Proof.} Each schema is valid in \([0,1]\), so it is provable in continuous propositional logic and transports.

\textbf{Lemmas} (bookkeeping). Free substitution of \(t\) for a variable not free in \(\varphi\) does nothing and is correct; substituting \(y\) for \(x\) and then \(x\) for \(y\) returns \(\varphi\) when \(y\) is not free and the first substitution is correct; and after bound substitution of a variable \(y\notin\mathrm{AV}(\varphi)\), \(y\) is not free and \(\varphi\{y/x\}[y/x]\) is correct.

\emph{Proof.} Each statement is proved first for terms and then by induction on the formula. In the term case, a variable different from \(x\) is untouched, and \(x\) is replaced. In the formula case, connectives pass the statement to their parts. At \(\sup_z\) there are two cases: either \(z\) is the substituted variable and substitution stops there, or \(z\) differs from it and the hypotheses (\(y\) not free, \(y\) absent) pass to the body.

\textbf{Lemma} (\texttt{sup\_\allowbreak{}rename\_\allowbreak{}step}). Suppose \(\vdash\alpha\dot-\alpha'\) and \(\vdash\alpha'\dot-\alpha\), \(y\ne x\), \(y\notin\mathrm{FV}(\alpha')\), \(\alpha'[y/x]\) is correct and \(x\) is not bound in \(\alpha'\). Then \(\sup_x\alpha\) and \(\sup_y\alpha'[y/x]\) are provably two-way bounded.

\emph{Proof.} As in the paper: (A8) gives \(\alpha'[y/x]\dot-\sup_x\alpha'\); generalize over \(y\) and use (A7) and (A9) (as \(y\) is not free in \(\sup_x\alpha'\)) to get \(\sup_y\alpha'[y/x]\dot-\sup_x\alpha'\); similarly in the other direction, substituting back \(x\) for \(y\). Generalizing the hypotheses over \(x\) and using (A7) replaces \(\alpha'\) by \(\alpha\); (A2) chains the bounds.

\textbf{Theorem} (\texttt{provable\_\allowbreak{}bound\_\allowbreak{}subst}, Lemma 8.3). If \(y\notin\mathrm{AV}(\varphi)\) then \(\vdash_Q\varphi\dot-\varphi\{y/x\}\) and \(\vdash_Q\varphi\{y/x\}\dot-\varphi\); likewise with the metric axioms.

\emph{Proof.} Induction on \(\varphi\): atomic formulae are unchanged; the connective cases use the congruence schemata; \(\sup_z\alpha\) with \(z\ne x\) generalizes the induction hypothesis and applies (A7); \(\sup_x\alpha\) is \texttt{sup\_\allowbreak{}rename\_\allowbreak{}step}.

\textbf{\href{../../ContinuousFOL/Essentials/ProvableBoundSubst.lean}{ContinuousFOL/Essentials/ProvableBoundSubst.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--500)}}\par\vspace{0.25\baselineskip}


\hypertarget{extending-consistent-sets}{%
\subsection{Extending consistent sets}\label{extending-consistent-sets}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~18, Lemma 8.5 (paraphrase)}
Two ways to extend a consistent set: (i) a formula that the set proves to be below every \(2^{-n}\) can be added consistently; (ii) for any two formulae, one of the two comparisons \(\varphi\dot-\psi\), \(\psi\dot-\varphi\) can be added consistently.
\end{sourcequote}

Lemma 8.5 (i) and (ii), with and without a metric.

\textbf{Lemma} (\texttt{approx\_\allowbreak{}schema}). \(\vdash_Q\big(\tfrac12\dot-(1\dot-m\varphi)\big)\dot-2m(\varphi\dot-2^{-(m+2)})\), where \(\tfrac12\) is the formula \(\tfrac12 1\).

\emph{Proof.} The real form: if \(a\ge0\) and \(4mc<1\) then \((\tfrac12\dot-(1\dot-ma))\dot-2m(a\dot-c)=0\). If \(ma\ge1\), the left part is \(\tfrac12\) and \(2m(a-c)\ge2-2mc>\tfrac12\). If \(ma<1\), the left part is \(\max(ma-\tfrac12,0)\); when \(a\le c\) this is \(0\) because \(ma\le mc<\tfrac14\), and otherwise \(2m(a-c)>2ma-\tfrac12\ge ma-\tfrac12\). Hence the continuous propositional formula is valid, hence provable (Fact 4.5), hence a \(\vdash_Q\) theorem after substitution. Also \(\vdash(1\dot-\tfrac12)\dot-\tfrac12\).

\textbf{Theorem} (\texttt{consistent\_\allowbreak{}adjoin\_\allowbreak{}approx}, Lemma 8.5(i)). If \(\Gamma\) is consistent and \(\Gamma\vdash\varphi\dot-2^{-n}\) for every \(n\), then \(\Gamma\cup\{\varphi\}\) is consistent.

\emph{Proof.} Otherwise \(\Gamma\cup\{\varphi\}\vdash1\), and the Deduction Theorem gives \(\Gamma\vdash1\dot-m\varphi\). From \(\Gamma\vdash\varphi\dot-2^{-(m+2)}\) and the schema, cancelling \(2m\) subtractions gives \(\Gamma\vdash\tfrac12\dot-(1\dot-m\varphi)\), then modus ponens gives \(\Gamma\vdash\tfrac12\), and with \((1\dot-\tfrac12)\dot-\tfrac12\) we get \(\Gamma\vdash1\): \(\Gamma\) is inconsistent.

\textbf{Theorem} (\texttt{consistent\_\allowbreak{}adjoin\_\allowbreak{}comparable}, Lemma 8.5(ii)). If \(\Gamma\) is consistent then \(\Gamma\cup\{\varphi\dot-\psi\}\) or \(\Gamma\cup\{\psi\dot-\varphi\}\) is consistent.

\emph{Proof.} If both were inconsistent, the Deduction Theorem gives \(\Gamma\vdash1\dot-n(\varphi\dot-\psi)\) and \(\Gamma\vdash1\dot-n'(\psi\dot-\varphi)\). The first yields \(\Gamma\vdash\psi\dot-\varphi\) (by a provable schema exchanging the roles), and then the second, by cancelling, yields \(\Gamma\vdash1\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/ConsistentAdjoin.lean}{ContinuousFOL/Essentials/ConsistentAdjoin.lean}}\\*\nopagebreak


\hypertarget{maximal-consistent-sets}{%
\subsection{Maximal consistent sets}\label{maximal-consistent-sets}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~18, Lemma 8.6 (paraphrase)}
Among the consistent extensions of a consistent \(\Gamma\), the maximal ones are characterized by three conditions: they are consistent, they contain every formula they prove to be below all \(2^{-n}\), and they contain one of \(\varphi\dot-\psi\), \(\psi\dot-\varphi\) for all \(\varphi,\psi\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~19, Definition 8.8 (paraphrase)}
A maximal consistent set is a consistent set that is closed under the archimedean rule above and decides every comparison between two formulae. The classical definition (\(\varphi\) or \(\neg\varphi\) in the set) is wrong here, since neither \(\tfrac12\) nor \(\neg\tfrac12\) should belong to a consistent set.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~19, Remark 8.9 (paraphrase)}
Maximal consistent sets are deductively closed: a formula belongs to the set exactly when the set proves it.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~19, Theorem 8.10 (paraphrase)}
By Zorn's lemma, every consistent set is contained in a maximal consistent one.
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~19, Lemma 8.11 (paraphrase)}
If \(\sup_x\varphi\dot-p\) lies in a maximal consistent \(\Delta\), then for any term \(t\) some equivalent variant \(\varphi'\) of \(\varphi\) (renaming bound variables away from \(t\)) has \(\varphi'[t/x]\dot-p\in\Delta\).
\end{sourcequote}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~20, Lemma 8.12 (paraphrase)}
For a maximal consistent \(\Delta\) and any \(\varphi\), the dyadic lower bounds \(p\) with \(p\dot-\varphi\in\Delta\) and the dyadic upper bounds \(q\) with \(\varphi\dot-q\in\Delta\) meet: their supremum equals their infimum. This common value will be the truth value of \(\varphi\) in the Henkin model.
\end{sourcequote}

Definition 8.8, Remark 8.9, Lemmas 8.6, 8.11, 8.12 and Theorem 8.10 for the calculus without a metric.

\textbf{Definition} (\texttt{Maximal\allowbreak{}Consistent}). \(\Delta\) is maximal consistent if it is consistent; whenever \(\Delta\vdash\varphi\dot-2^{-n}\) for all \(n\), \(\varphi\in\Delta\); and for all \(\varphi,\psi\), \(\varphi\dot-\psi\in\Delta\) or \(\psi\dot-\varphi\in\Delta\).

\textbf{Lemma} (\texttt{mem\_\allowbreak{}iff\_\allowbreak{}provable}, Remark 8.9). If \(\Delta\) is maximal consistent, \(\varphi\in\Delta\) iff \(\Delta\vdash\varphi\).

\emph{Proof.} If \(\Delta\vdash\varphi\) then \(\Delta\vdash\varphi\dot-2^{-n}\) for all \(n\) (by (A1)), so \(\varphi\in\Delta\) by the archimedean clause.

\textbf{Lemmas.} From \(\vdash\tfrac12\varphi\) infer \(\vdash\varphi\), so a proof of \(2^{-n}\), or of any dyadic constant with positive value, gives a proof of \(1\); \(\vdash0\dot-\varphi\). Bound renaming \texttt{rename\allowbreak{}Bound} is provably two-way bounded with \(\varphi\) and keeps the rank.

\emph{Proof.} From \(\vdash\tfrac12\varphi\) and the axiom (A6) \((\varphi\dot-\tfrac12\varphi)\dot-\tfrac12\varphi\), two applications of modus ponens give \(\vdash\varphi\). Since \(2^{-(n+1)}\) is \(\tfrac12\,2^{-n}\), induction on \(n\) turns a proof of \(2^{-n}\) into a proof of \(2^0=1\). For a dyadic constant \(d\) with positive value, choose \(k\) with \(k\,d\ge1\). Then \(1\dot-kd\) takes the value \(0\) under every valuation, so it is a valid propositional schema and provable by Fact 4.5. Removing the \(k\) subtractions with \texttt{cancel\_\allowbreak{}iter\allowbreak{}Sub} gives \(\vdash1\). The formula \(0\dot-\varphi\) is also a valid propositional schema, because its value is \(\max(0-\varphi,0)=0\), so it is provable.

For the renaming, induct on \(\varphi\). Connectives preserve two-way provable bounds by the congruence schemata. For \(\sup_z\alpha\) the induction hypothesis passes under the quantifier. If \(z\) itself must be renamed to a fresh \(y\), Lemma 8.3 bounds \(\sup_z\alpha'\) against \(\sup_y\alpha'[y/z]\) in both directions, and transitivity of \(\dot-\) combines these bounds. The rank is unchanged because renaming never alters the shape of the formula.

\textbf{Theorem} (\texttt{maximal\_\allowbreak{}consistent\_\allowbreak{}sup\_\allowbreak{}instantiate}, Lemma 8.11). If \(\sup_x\varphi\dot-p\in\Delta\) then for every term \(t\) there is \(\varphi'\equiv\varphi\) (of the same rank, with \(\varphi'[t/x]\) correct) such that \(\varphi'[t/x]\dot-p\in\Delta\).

\emph{Proof.} Let \(\varphi'\) rename the bound variables of \(\varphi\) away from the variables of \(t\) and from \(x\). Then \(\varphi'\equiv\varphi\), \(\varphi'[t/x]\) is correct, and \(\vdash\varphi'\dot-\varphi\). Generalizing and using (A7): \(\vdash\sup_x\varphi'\dot-\sup_x\varphi\), so by (A2) \(\Delta\vdash\sup_x\varphi'\dot-p\). (A8) gives \(\varphi'[t/x]\dot-\sup_x\varphi'\), and (A2) once more gives \(\Delta\vdash\varphi'[t/x]\dot-p\), which lies in \(\Delta\) by deductive closure.

\textbf{Theorem} (\texttt{maximal\_\allowbreak{}consistent\_\allowbreak{}sup\_\allowbreak{}eq\_\allowbreak{}inf}, Lemma 8.12). With \(A=\{p:\ p\dot-\varphi\in\Delta\}\) and \(B=\{q:\ \varphi\dot-q\in\Delta\}\) (dyadic values), \(\sup A=\inf B\).

\emph{Proof.} \(0\in A\) and \(1\in B\). If \(p\in A\) and \(q\in B\) then \(p\le q\): otherwise \(\Delta\) proves the dyadic constant \(p\dot-q\) of positive value, hence \(1\). So \(\sup A\le\inf B\). If \(\sup A<\inf B\), choose a dyadic \(r\) strictly between them (dyadics are dense); by comparability \(r\dot-\varphi\in\Delta\) or \(\varphi\dot-r\in\Delta\), i.e.~\(r\in A\) or \(r\in B\), a contradiction.

\textbf{Theorem} (\texttt{maximal\_\allowbreak{}in\_\allowbreak{}consistent\_\allowbreak{}extensions\_\allowbreak{}iff}, Lemma 8.6). If \(\Gamma\) is consistent, \(\Delta\) is a maximal member of the consistent extensions of \(\Gamma\) iff \(\Gamma\subseteq\Delta\), \(\Delta\) is consistent, archimedean and comparable.

\emph{Proof.} A maximal consistent extension satisfies the archimedean and comparability clauses by Lemma 8.5: adding the formula, respectively one of the comparisons, keeps it consistent, so by maximality the formula was already in. Conversely, if \(\Delta\) satisfies the clauses and \(\Delta\subsetneq\Delta'\) with \(\Delta'\) consistent, pick \(\varphi\in\Delta'\setminus\Delta\). Since \(\Delta\) is closed under the archimedean rule, some \(\varphi\dot-2^{-n}\notin\Delta\); by comparability \(2^{-n}\dot-\varphi\in\Delta\subseteq\Delta'\), and together with \(\varphi\in\Delta'\) this proves \(2^{-n}\), hence \(1\), in \(\Delta'\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}maximal\_\allowbreak{}consistent}, Theorem 8.10). Every consistent \(\Gamma\) extends to a maximal consistent \(\Delta\).

\emph{Proof.} The union of a nonempty chain of consistent extensions is consistent, because a proof of \(1\) uses finitely many premises, which all lie in one member of the chain. Zorn's lemma gives a maximal element, which is maximal consistent by Lemma 8.6.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/MaximalConsistent.lean}{ContinuousFOL/Essentials/MaximalConsistent.lean}}\\*\nopagebreak


\hypertarget{generalizing-over-a-new-constant}{%
\subsection{Generalizing over a new constant}\label{generalizing-over-a-new-constant}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~17, Lemma 8.4 (paraphrase)}
If \(\Gamma\) proves \(\varphi\), the constant \(c\) does not occur in \(\Gamma\), and \(x\) does not occur in \(\varphi\), then \(\Gamma\) proves \(\sup_x\varphi[x/c]\): a constant about which nothing is assumed behaves like a free variable.
\end{sourcequote}

Lemma 8.4: replacing a fresh constant by a sufficiently fresh variable maps axioms to axioms and proofs to proofs; then generalize and rename.

\textbf{Lemmas} (bookkeeping). Replacing \(c\) by \(y\) does nothing if \(c\) does not occur; it adds at most \(y\) to the (free, all) variables; it commutes with free substitution of other variables; and replacing \(c\) by \(y\) and then \(y\) by \(x\) equals replacing \(c\) by \(x\), when \(y\) was absent.

\emph{Proof.} Each statement is proved first for terms, by induction on the term, and then for formulae, by induction on the formula. Every term or formula constructor is rebuilt from the replaced parts, so each step is immediate from the induction hypotheses. The only real content is in the leaves. An occurrence of \(c\) becomes \(y\); a variable is left unchanged; and if \(y\) does not occur, the variable \(y\) produced by the first replacement is exactly what the second replacement turns into \(x\).

\textbf{Lemma} (\texttt{Base\allowbreak{}Axiom\allowbreak{}Schema.\allowbreak{}subst\allowbreak{}Const\allowbreak{}Var}). If \(\psi\) is an instance of (A1)--(A9) and \(y\notin\mathrm{AV}(\psi)\), then \(\psi[y/c]\) is again an instance.

\emph{Proof.} Case by case; for (A8) and (A9) the side conditions (correctness, non-freeness) are preserved because \(y\) is new.

\textbf{Lemma} (\texttt{subst\allowbreak{}Const\allowbreak{}Var\_\allowbreak{}fresh}). If \(c\) does not occur in \(\Gamma\) and \(\Gamma\vdash_Q\varphi\), then there is a finite set \(S\) of variables such that \(\Gamma\vdash_Q\varphi[y/c]\) for every \(y\notin S\).

\emph{Proof.} Induction on the derivation, collecting the variables of each axiom instance used; premises are unchanged since \(c\) does not occur in them.

\textbf{Theorem} (\texttt{generalize\_\allowbreak{}fresh\_\allowbreak{}const}, Lemma 8.4). If \(c\) is a constant not occurring in \(\Gamma\), \(x\notin\mathrm{AV}(\varphi)\) and \(\Gamma\vdash_Q\varphi\), then \(\Gamma\vdash_Q\sup_x\varphi[x/c]\).

\emph{Proof.} Choose \(y\) outside \(S\), outside the free variables of the premises actually used (finitely many) and outside \(\mathrm{AV}(\varphi)\cup\{x\}\). Then \(\Gamma\vdash\varphi[y/c]\), and by generalization \(\Gamma\vdash\sup_y\varphi[y/c]\). Since \(\varphi[x/c]\) is \(\varphi[y/c]\) with \(x\) for \(y\) and \(x\) does not occur in \(\varphi\), the formula \(\sup_x\varphi[x/c]\) is a bound renaming of \(\sup_y\varphi[y/c]\), so Lemma 8.3 and modus ponens finish. The metric version is identical, using that metric axioms are also closed under replacing constants by fresh variables.

\textbf{\href{../../ContinuousFOL/Essentials/GeneralizeFreshConst.lean}{ContinuousFOL/Essentials/GeneralizeFreshConst.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--467)}}\par\vspace{0.25\baselineskip}


\hypertarget{maximal-consistent-sets-with-a-metric}{%
\subsection{Maximal consistent sets with a metric}\label{maximal-consistent-sets-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~19, Definition 8.8 (paraphrase)}
The same notion of maximal consistency is used when the calculus includes the metric axioms.
\end{sourcequote}

The metric analogue of the previous module, partly by reduction: metric consistency of \(\Gamma\) is plain consistency of \(\Gamma\) plus all generalized metric axioms.

\textbf{Definition} (\texttt{Maximal\allowbreak{}Consistent\allowbreak{}Metric}). As before, with \(\vdash_Q\) including (A10)--(A14).

\textbf{Lemma} (\texttt{consistent\allowbreak{}Metric\allowbreak{}Q\_\allowbreak{}iff}). \(\Gamma\) is metrically consistent iff \(\Gamma\cup\mathrm{Ax}_{10\text{–}14}\) is consistent in the plain calculus, where \(\mathrm{Ax}_{10\text{–}14}\) is the set of generalizations of metric axiom instances.

\emph{Proof.} First, \(\Gamma\vdash_Q\varphi\) in the metric calculus iff \(\Gamma\cup\mathrm{Ax}_{10\text{–}14}\vdash_Q\varphi\) in the plain calculus. This holds by induction on derivations in each direction: a metric axiom step becomes a premise step and vice versa, and all other steps are shared. Consistency means that some formula is not provable, so it transfers through this equivalence.

\textbf{Lemmas.} Metric inconsistency iff proving \(1\); a proof of \(2^{-n}\) gives a proof of \(1\); a metrically maximal consistent set is maximal consistent for the plain calculus (plain provability is weaker, so the archimedean clause still holds); and it is deductively closed.

\emph{Proof.} The first three are proved exactly as in the plain calculus, using (A6) and induction on \(n\). A metrically maximal consistent \(\Delta\) is consistent in the plain sense because every plain proof is a metric proof. It is archimedean in the plain sense because plain proofs of \(\varphi\dot-2^{-n}\) are metric proofs, and comparability is the same clause. For deductive closure: if \(\Delta\vdash\varphi\), then (A1) gives \(\Delta\vdash\varphi\dot-2^{-n}\) for every \(n\), and the archimedean clause puts \(\varphi\) in \(\Delta\).

\textbf{Theorems.} Lemma 8.6, Theorem 8.10 (Zorn's lemma as before, with metric proof compactness), Lemma 8.11 and Lemma 8.12, all for the metric calculus.

\emph{Proof.} Theorem 8.10 is reduced to the plain case. \(\Gamma\cup\mathrm{Ax}_{10\text{–}14}\) is plainly consistent, so the plain Theorem 8.10 extends it to a maximal consistent \(\Delta\). Because \(\Delta\) contains the metric axioms, metric and plain provability from \(\Delta\) coincide, and \(\Delta\) is metrically maximal consistent. Lemmas 8.11 and 8.12 follow from their plain versions applied to \(\Delta\), which is plainly maximal consistent by the previous lemma; equivalence is weakened to metric equivalence where needed. Lemma 8.6 repeats the plain argument with the metric adjunction lemmas. A maximal element satisfies the archimedean and comparability clauses because adjoining the relevant formula keeps consistency. Conversely, if \(\Delta\subsetneq\Gamma'\) with \(\varphi\in\Gamma'\) consistent, comparability with \(2^{-n}\) either gives \(\varphi\dot-2^{-n}\in\Delta\) for every \(n\), so \(\varphi\in\Delta\) by the archimedean clause, or gives \(\Gamma'\vdash2^{-n}\) and hence \(\Gamma'\vdash1\), which is impossible.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Essentials/MaximalConsistentMetric.lean}{ContinuousFOL/Essentials/MaximalConsistentMetric.lean}}\\*\nopagebreak


\clearpage
\hypertarget{yaacovpedersen-9-a-proof-of-completeness}{%
\section{Yaacov--Pedersen §9 A proof of completeness}\label{yaacovpedersen-9-a-proof-of-completeness}}

Paper §9 (arXiv pp.~20--25) proves the main results: Henkin completions (Proposition 9.2), the Henkin model built from terms (Theorem 9.4), completeness (Theorem 9.5), approximated strong completeness (Corollary 9.6), Pavelka-style completeness (Corollary 9.8), decidability of complete theories with recursively enumerable axiomatizations (Corollary 9.11), and compactness (Corollary 9.12).

Points where the Lean differs in form from the paper:

\begin{itemize}
\item
  Henkin signature: instead of the tower \(\mathcal L_0\subseteq\mathcal L_1\subseteq\cdots\), a single inductive type of codes contains the symbols of \(\mathcal L\) and a constant \(c_{(\varphi,x,p,q)}\) for every code of an \(\mathcal L^c\)-formula; the size of codes replaces the paper's level \(m\) in the minimality argument.
\item
  Universes: the Henkin model lives in universe \(0\); the universe-lifting lemmas of §5 transfer every result to arbitrary universes.
\item
  Inconsistent \(\Gamma\) in Corollary 9.8: there are no models, and the equality \(\varphi^\circ_\Gamma=\varphi^\circledcirc_\Gamma=0\) relies on the convention \(\sup\emptyset=0\) for reals (Mathlib's \texttt{Real.\allowbreak{}s\allowbreak{}Sup\_\allowbreak{}empty}), together with \(\inf\) of all dyadics being \(0\). The paper does not discuss this case.
\item
  Complete theories (Definition 9.9(ii)): the Lean intersects the set of formulae true in \((\mathfrak M,\sigma)\) with the set of sentences, since a theory is by definition a set of sentences.
\item
  Decidability (Corollary 9.11): the paper assumes a countable recursive language. The Lean makes this explicit as a \texttt{Recursive\allowbreak{}Presentation}: an injective Gödel numbering with computable codes for \(\dot-\), dyadic constants and sup-closure, and an r.e. set of logical axioms.
\end{itemize}

\begin{figure}[H]
\centering
\includegraphics[width=0.92\linewidth,height=0.85\textheight,keepaspectratio]{ContinuousFOL-Section9-f7a8f03d6b.png}
\caption{Module dependencies within Yaacov--Pedersen §9}
\end{figure}

Subsections follow Lean import order; labels are mathematical English.

\hypertarget{henkin-completeness}{%
\subsection{Henkin completeness}\label{henkin-completeness}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~20, Definition 9.1 (paraphrase)}
A set is Henkin complete if for every \(\varphi\), \(x\) and dyadics \(p<q\) there is a constant \(c\) such that the set contains \((\sup_x\varphi\dot-q)\wedge(p\dot-\varphi[c/x])\): either the supremum is at most \(q\), or the witness \(c\) already pushes \(\varphi\) to at least \(p\).
\end{sourcequote}

Henkin completeness (Definition 9.1): for every formula, variable and pair of dyadics \(p<q\), the set contains a witnessing condition with a constant \(c\) saying that either \(\sup_x\varphi\) is at most \(q\) or \(\varphi[c/x]\) is already at least \(p\).

\textbf{Definition} (\texttt{Henkin\allowbreak{}Complete}). \(\Gamma\) is Henkin complete if for every formula \(\varphi\), variable \(x\) and dyadic codes \(p,q\) with \(p<q\) there is a \(0\)-ary function symbol \(c\) with \((\sup_x\varphi\dot-q)\wedge(p\dot-\varphi[c/x])\in\Gamma\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/HenkinComplete.lean}{ContinuousFOL/Completeness/HenkinComplete.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.FormulaConnectives
public import ContinuousFOL.LanguageAndSemantics.FormulaDyadic
public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeSubst
public import ContinuousFOL.Group1Axioms.DyadicCode.Val

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.1: Henkin completeness of a set of formulae `Γ`. -/
def HenkinComplete {L : Signature} (Γ : Set (Formula L)) : Prop :=
  ∀ (φ : Formula L) (x : Var) (p q : DyadicCode),
    p.val < q.val →
    ∃ (c : L.Func) (hc : L.funcArity c = 0),
      let cTerm : Term L := .func c (fun i => (Fin.elim0 (Fin.cast hc i)))
      Formula.minF (.tsub (.sup x φ) (Formula.dyadic L q))
                   (.tsub (Formula.dyadic L p) (φ.freeSubst cTerm x)) ∈ Γ

end ContinuousFOL
\end{lstlisting}

\hypertarget{signature-extensions-and-reducts}{%
\subsection{Signature extensions and reducts}\label{signature-extensions-and-reducts}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~20, Proposition 9.2 (paraphrase)}
Henkin's method enlarges the signature \(\mathcal L\) to \(\mathcal L^c\) by new constants, keeping the relation symbols and all moduli.
\end{sourcequote}

An embedding \(\mathcal L\to\mathcal L'\) that is a bijection on relation symbols, injective on function symbols and preserves arities and moduli; translation of terms and formulae; reducts of \(\mathcal L'\)-structures; and preservation of truth values under reduct.

\textbf{Definition} (\texttt{Signature\allowbreak{}Extension}). A bijection of relation symbols and an injection of function symbols from \(\mathcal L\) to \(\mathcal L'\) preserving arities and moduli.

\textbf{Definition.} \(e(t)\) and \(e(\varphi)\) rename the symbols of a term or formula along \(e\). For an \(\mathcal L'\)-pre-structure \(\mathfrak N\), the reduct \(\mathfrak N|_{\mathcal L}\) has the same carrier and interprets each \(\mathcal L\)-symbol as its image does in \(\mathfrak N\).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}reduct}). \(t^{\mathfrak N|_{\mathcal L},\sigma}=e(t)^{\mathfrak N,\sigma}\) and \(\mathfrak N|_{\mathcal L}(\varphi,\sigma)=\mathfrak N(e(\varphi),\sigma)\).

\emph{Proof.} Terms by induction: variables have the same value on both sides. For \(f(t_1,\dots,t_n)\) the reduct interprets \(f\) as \(\mathfrak N\) interprets \(e(f)\), and the arguments agree by the induction hypothesis. Formulae by induction: atomic formulae use the term case and the same convention for relation symbols, and the connectives act on equal values. For \(\sup_x\alpha\) both sides are suprema over the same carrier of the values at \(\sigma^a_x\), which agree pointwise by the induction hypothesis.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/SignatureExtension.lean}{ContinuousFOL/Completeness/SignatureExtension.lean}}\\*\nopagebreak


\hypertarget{henkin-completions}{%
\subsection{Henkin completions}\label{henkin-completions}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~20, Proposition 9.2 (paraphrase)}
There is a signature \(\mathcal L^c\supseteq\mathcal L\) and a set \(\Gamma^c\) of \(\mathcal L^c\)-formulae such that \(\Gamma\cup\Gamma^c\) is Henkin complete for every \(\Gamma\), and consistent whenever \(\Gamma\) is. The paper adds, in countably many rounds, a constant \(c_{(\varphi,x,p,q)}\) for every formula of the previous round and takes \(\Gamma^c\) to be the Henkin axioms \((\sup_x\varphi\dot-q)\wedge(p\dot-\varphi[c_{(\varphi,x,p,q)}/x])\). For consistency it removes, from a minimal finite inconsistent set of Henkin axioms, the one whose constant is newest: that constant does not occur elsewhere, and generalizing over it (Lemma 8.4) yields \(\Gamma\vdash q\dot-p\), which is impossible for \(p<q\).
\end{sourcequote}

Proposition 9.2 with and without a metric. The tower of signatures is replaced by one inductive type of codes; consistency is proved by adjoining Henkin axioms one at a time in order of decreasing code size, and conservativity uses a translation that turns new constants into a fresh variable.

\textbf{Theorem} (\texttt{henkin\_\allowbreak{}adjoin\_\allowbreak{}consistent}). Let \(\Gamma\) be consistent, \(p<q\), and \(c\) a constant occurring neither in \(\Gamma\) nor in \(\varphi\). Then \(\Gamma\cup\{(\sup_x\varphi\dot-q)\wedge(p\dot-\varphi[c/x])\}\) is consistent.

\emph{Proof.} Suppose not. Since a conjunction is below each conjunct, adding either conjunct alone is already inconsistent, so (by the previous module and its mirror) \(\Gamma\vdash q\dot-\sup_x\varphi\) and \(\Gamma\vdash\varphi[c/x]\dot-p\). Choose \(y\) fresh. Lemma 8.4 turns the second into \(\Gamma\vdash\sup_y(\varphi[y/x]\dot-p)\); (A7) and (A9) give \(\Gamma\vdash\sup_y\varphi[y/x]\dot-p\); and renaming the bound variable (Lemma 8.3) gives \(\Gamma\vdash\sup_x\varphi\dot-p\). With (A2), \(\Gamma\vdash q\dot-p\), a dyadic constant of positive value, hence \(\Gamma\vdash1\).

\textbf{Definition} (\texttt{H\allowbreak{}Code}, \texttt{henkin\allowbreak{}Sig}). Codes are generated by: the function symbols of \(\mathcal L\); a constant \(\mathrm{henkin}(\ulcorner\varphi\urcorner,x,p,q)\) for every code of a formula; and codes of variables, applications, atomic formulae, connectives and quantifiers, which are used to code \(\mathcal L^c\)-formulae. \(\mathcal L^c\) has the relation symbols of \(\mathcal L\) and all codes as function symbols; codes of \(\mathcal L\)-symbols keep their arities and moduli, every other code is a constant. The inclusion \(\mathcal L\to\mathcal L^c\) is a signature extension. Formulae of \(\mathcal L^c\) are coded injectively.

\textbf{Definition.} For \(\tau=(\varphi,x,p,q)\) with \(\varphi\) an \(\mathcal L^c\)-formula, \(c_\tau\) is the Henkin constant of its code, \(\psi_\tau=(\sup_x\varphi\dot-q)\wedge(p\dot-\varphi[c_\tau/x])\), and \(\Gamma^c=\{\psi_\tau:p<q\}\).

\textbf{Size of codes.} Every code has a natural size, its number of constructors, counted with the sizes of its arguments. Two facts about size do the work that the paper's levels \(\mathcal L_0\subseteq\mathcal L_1\subseteq\cdots\) do.

\begin{itemize}
\item
  If a symbol \(c\) occurs in an \(\mathcal L^c\)-formula \(\varphi\), then \(\mathrm{size}(c)<\mathrm{size}(\ulcorner\varphi\urcorner)\). This holds because the code of \(\varphi\) is built from the codes of its symbols by further constructors. It is proved by induction on terms and formulae.
\item
  \(\mathrm{size}(\ulcorner\varphi\urcorner)<\mathrm{size}(c_\tau)\) for \(\tau=(\varphi,x,p,q)\), because \(c_\tau=\mathrm{henkin}(\ulcorner\varphi\urcorner,x,p,q)\) has \(\ulcorner\varphi\urcorner\) as an argument.
\end{itemize}

Consequently the Henkin constant \(c_\tau\) never occurs in \(\varphi_\tau\).

\textbf{Lemma} (\texttt{consistent\_\allowbreak{}finite}, finitely many Henkin axioms). Let \(\Gamma\subseteq\mathrm{For}(\mathcal L)\) be consistent and let \(T\) be a finite set of indices \(\tau=(\varphi,x,p,q)\), each with \(p<q\). Then \(e[\Gamma]\cup\{\psi_\tau:\tau\in T\}\) is consistent.

\emph{Proof.} By strong induction on the finite set \(T\). For \(T=\emptyset\) this is \texttt{consistent\_\allowbreak{}map} below. Otherwise choose \(\tau\in T\) whose Henkin constant \(c_\tau\) has maximal size among the Henkin constants of \(T\), and put \(T'=T\setminus\{\tau\}\). By the induction hypothesis \(\Sigma=e[\Gamma]\cup\{\psi_{\tau'}:\tau'\in T'\}\) is consistent. To add \(\psi_\tau\) by \texttt{henkin\_\allowbreak{}adjoin\_\allowbreak{}consistent}, we check that \(c_\tau\) occurs neither in \(\varphi_\tau\) nor in \(\Sigma\).

\begin{itemize}
\item
  It does not occur in \(\varphi_\tau\), by the size facts above.
\item
  It does not occur in \(e[\Gamma]\), because the image of an \(\mathcal L\)-formula uses only codes of \(\mathcal L\)-symbols, and a Henkin code is never such a code.
\item
  Suppose it occurs in \(\psi_{\tau'}\) with \(\tau'\in T'\). The symbols of \(\psi_{\tau'}\) are those of \(\varphi_{\tau'}\), the dyadic constants (which contain no function symbols) and \(c_{\tau'}\). If \(c_\tau\) occurred in \(\varphi_{\tau'}\), then \(\mathrm{size}(c_\tau)<\mathrm{size}(\ulcorner\varphi_{\tau'}\urcorner)<\mathrm{size}(c_{\tau'})\le\mathrm{size}(c_\tau)\), which is impossible. If \(c_\tau=c_{\tau'}\), then \(\tau=\tau'\) because Henkin constants are coded injectively, contradicting \(\tau'\in T'\).
\end{itemize}

Hence \(\Sigma\cup\{\psi_\tau\}\) is consistent.

\textbf{Lemma} (\texttt{consistent\_\allowbreak{}map}). If \(\Gamma\) is consistent, so is \(e[\Gamma]\) in \(\mathcal L^c\).

\emph{Proof.} Translate \(\mathcal L^c\)-formulae back to \(\mathcal L\) by replacing every new constant with a variable \(z\); axioms go to axioms for all \(z\) outside a finite set, so a proof of \(1\) from \(e[\Gamma]\) would give a proof of \(1\) from \(\Gamma\).

\textbf{Theorem} (\texttt{exists\_\allowbreak{}henkin\_\allowbreak{}extension}, Proposition 9.2). (i) \(e[\Gamma]\cup\Gamma^c\) is Henkin complete for every \(\Gamma\); (ii) it is consistent whenever \(\Gamma\) is.

\emph{Proof.} (i) holds by construction. (ii) If \(e[\Gamma]\cup\Gamma^c\) proved \(1\), the proof would use only finitely many premises, hence only finitely many Henkin axioms \(\psi_\tau\), \(\tau\in T\). Then \(e[\Gamma]\cup\{\psi_\tau:\tau\in T\}\) would prove \(1\), contradicting \texttt{consistent\_\allowbreak{}finite}.

\textbf{Lemma} (\texttt{metric\_\allowbreak{}ax\_\allowbreak{}provable}). Let \(\mathcal L\) have a metric symbol \(d\), and give \(\mathcal L^c\) the same metric symbol. Every metric logical axiom of \(\mathcal L^c\), that is, every generalization \(\sup_{x_1}\cdots\sup_{x_k}\chi\) of an instance \(\chi\) of (A1)--(A14), is provable in the plain calculus from the images \(e(\theta)\) of the metric axioms \(\theta\) of \(\mathcal L\).

\emph{Proof.} If \(\chi\) is an instance of (A1)--(A9), its generalization is already a logical axiom of the plain calculus. The instances of (A10)--(A12) mention only variables and \(d\). An instance of (A13) for a function symbol \(f\) of \(\mathcal L^c\) mentions only \(f\), \(d\), variables and dyadic constants. If \(f\) is the code of an \(\mathcal L\)-symbol \(f_0\), the instance is the image of the corresponding instance for \(f_0\). If \(f\) is a new symbol, it is a constant, and (A13) has no instances for constants, since there is no argument place. The same holds for (A14), whose relation symbols are those of \(\mathcal L\). Since \(e\) commutes with generalization and fixes dyadic constants, each such axiom of \(\mathcal L^c\) is literally the image of a metric axiom of \(\mathcal L\), so it is a hypothesis.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}henkin\_\allowbreak{}extension\_\allowbreak{}metric}, Proposition 9.2 with a metric). With \(\mathcal L^c\) carrying the metric symbol of \(\mathcal L\): (i) \(e[\Gamma]\cup\Gamma^c\) is Henkin complete for every \(\Gamma\); (ii) if \(\Gamma\) is consistent in the metric calculus, so is \(e[\Gamma]\cup\Gamma^c\).

\emph{Proof.} (i) is the same construction as before: the required witness for \((\varphi,x,p,q)\) is the Henkin constant \(c_{(\varphi,x,p,q)}\), and its axiom lies in \(\Gamma^c\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\setcounter{enumi}{1}
\item
  A metric derivation from a set \(S\) is the same as a plain derivation from \(S\) together with all metric axioms. So \(\Gamma\cup\mathrm{Ax}^{\mathrm{met}}_{\mathcal L}\) is consistent in the plain calculus, and the plain Proposition 9.2 (\texttt{consistent\_\allowbreak{}union}) makes \(e[\Gamma\cup\mathrm{Ax}^{\mathrm{met}}_{\mathcal L}]\cup\Gamma^c\) plainly consistent. Suppose \(e[\Gamma]\cup\Gamma^c\) proved every formula in the metric calculus. Then \(e[\Gamma]\cup\Gamma^c\cup\mathrm{Ax}^{\mathrm{met}}_{\mathcal L^c}\) would prove a given \(\varphi\) plainly. Every premise of that derivation is provable from \(e[\Gamma\cup\mathrm{Ax}^{\mathrm{met}}_{\mathcal L}]\cup\Gamma^c\): members of \(e[\Gamma]\) and of \(\Gamma^c\) are premises there, and metric axioms of \(\mathcal L^c\) are provable by the lemma. Replacing each premise by its derivation gives a plain derivation of \(\varphi\) from that consistent set. Since \(\varphi\) was arbitrary, this contradicts its consistency.
\end{enumerate}

\textbf{\href{../../ContinuousFOL/Completeness/ExistsHenkinExtension.lean}{ContinuousFOL/Completeness/ExistsHenkinExtension.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--956)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
theorem exists_henkin_extension (L : Signature) :
    ∃ (Lc : Signature) (ext : SignatureExtension L Lc) (Γc : Set (Formula Lc)),
      (∀ Γ : Set (Formula L), HenkinComplete ((ext.mapFormula '' Γ) ∪ Γc)) ∧
      (∀ Γ : Set (Formula L), ConsistentQ Γ → ConsistentQ ((ext.mapFormula '' Γ) ∪ Γc)) := by
  refine ⟨henkinSig L, henkinExt L, HenkinExt.henkinSet L, fun Γ => ?_, fun Γ hΓ => ?_⟩
  · -- (i): the Henkin axioms are in `Γ^c` by construction.
    intro φ x p q hpq
    exact ⟨HenkinExt.hconst (φ, x, p, q), HenkinExt.hconst_arity _,
      Or.inr ⟨(φ, x, p, q), hpq, rfl⟩⟩
  · -- (ii): compactness reduces to finitely many Henkin axioms.
    exact HenkinExt.consistent_union Γ hΓ

namespace HenkinExt

/-- Replace hypotheses by sets proving them. -/
lemma ProvableQ.replace_hyps {L : Signature} {A B : Set (Formula L)} {φ : Formula L}
    (h : ProvableQ A φ) (hAB : ∀ ψ ∈ A, ProvableQ B ψ) : ProvableQ B φ := by
  induction h with
  | ax hax => exact .ax hax
  | hyp hm => exact hAB _ hm
  | mp _ _ ih₁ ih₂ => exact .mp ih₁ ih₂

/-- `L^c` with the metric symbol of `LM`. -/
abbrev henkinMSig (LM : MetricSignature) : MetricSignature where
  toSignature := henkinSig LM.toSignature
  distSym := LM.distSym
  distArity := LM.distArity

lemma mapFormula_genList {L : Signature} (xs : List Var) (φ : Formula L) :
    (henkinExt L).mapFormula (Formula.genList xs φ) =
      Formula.genList xs ((henkinExt L).mapFormula φ) := by
  induction xs with
  | nil => rfl
  | cons y ys ih => simp only [Formula.genList, SignatureExtension.mapFormula, ih]

lemma mapFormula_dyadic {L : Signature} (d : DyadicCode) :
    (henkinExt L).mapFormula (Formula.dyadic L d) = Formula.dyadic (henkinSig L) d := by
  induction d with
  | one => rfl
  | neg d ih => simp only [Formula.dyadic, SignatureExtension.mapFormula, ih]
  | tsub a b iha ihb => simp only [Formula.dyadic, SignatureExtension.mapFormula, iha, ihb]
  | half d ih => simp only [Formula.dyadic, SignatureExtension.mapFormula, ih]

variable {LM : MetricSignature}

lemma mapFormula_dist (t₀ t₁ : Term LM.toSignature) :
    (henkinExt LM.toSignature).mapFormula (Formula.dist (LM := LM) t₀ t₁) =
      Formula.dist (LM := henkinMSig LM) ((henkinExt _).mapTerm t₀)
        ((henkinExt _).mapTerm t₁) := by
  simp only [Formula.dist, SignatureExtension.mapFormula]
  congr 1
  funext i
  split_ifs with h1 h2 h2 <;> first | rfl | exact absurd h1 h2 | exact absurd h2 h1

lemma mapTerm_func_replaceArg (f : LM.Func) (v : Fin (LM.funcArity f) → Var)
    (i : Fin (LM.funcArity f)) (z : Var) :
    (henkinExt LM.toSignature).mapTerm (.func f (replaceArg (fun j => .var (v j)) i (.var z))) =
      (Term.func (L := henkinSig LM.toSignature) (HCode.base f)
        (replaceArg (fun j => .var (v j)) i (.var z))) := by
  simp only [SignatureExtension.mapTerm]
  congr 1
  funext j
  simp only [replaceArg]
  split_ifs with h1 h2 h2 <;> first | rfl | exact absurd h1 h2 | exact absurd h2 h1

lemma mapFormula_rel_replaceArg (P : LM.Rel) (v : Fin (LM.relArity P) → Var)
    (i : Fin (LM.relArity P)) (z : Var) :
    (henkinExt LM.toSignature).mapFormula (.rel P (replaceArg (fun j => .var (v j)) i (.var z))) =
      (Formula.rel (L := henkinSig LM.toSignature) P
        (replaceArg (fun j => .var (v j)) i (.var z))) := by
  simp only [SignatureExtension.mapFormula]
  congr 1
  funext j
  simp only [replaceArg]
  split_ifs with h1 h2 h2 <;> first | rfl | exact absurd h1 h2 | exact absurd h2 h1

/-- Every metric axiom of `L^c` is provable from the images of the metric axioms of `L`. -/
lemma metric_ax_provable {ψ : Formula (henkinMSig LM).toSignature}
    (h : ψ ∈ metricAxiomSet (henkinMSig LM)) :
    ProvableQ ((henkinExt LM.toSignature).mapFormula '' metricAxiomSet LM) ψ := by
  obtain ⟨xs, χ, hχ, rfl⟩ := h
  have img : ∀ χ₀ : Formula LM.toSignature, MetricAxiomSchema (LM := LM) χ₀ →
      (henkinExt LM.toSignature).mapFormula χ₀ = χ →
      ProvableQ ((henkinExt LM.toSignature).mapFormula '' metricAxiomSet LM)
        (Formula.genList xs χ) := by
    rintro χ₀ h₀ rfl
    exact .hyp ⟨Formula.genList xs χ₀, ⟨xs, χ₀, h₀, rfl⟩, mapFormula_genList xs χ₀⟩
  cases hχ with
  | base h => exact .ax h
  | A10 x => exact img _ (.A10 x) (mapFormula_dist _ _)
  | A11 x y =>
    exact img _ (.A11 x y) (by simp only [SignatureExtension.mapFormula, mapFormula_dist]; rfl)
  | A12 x y z =>
    exact img _ (.A12 x y z) (by simp only [SignatureExtension.mapFormula, mapFormula_dist]; rfl)
  | A13 f i ε r q v z w h0 h1 hr hq =>
    cases f
    case base f₀ =>
      exact img _ (.A13 (LM := LM) f₀ i ε r q v z w h0 h1 hr hq) (by
        simp only [Formula.minF, SignatureExtension.mapFormula, mapFormula_dist,
          mapFormula_dyadic]
        erw [mapTerm_func_replaceArg f₀ v i z, mapTerm_func_replaceArg f₀ v i w]
        rfl)
    all_goals exact Fin.elim0 i
  | A14 P i ε r q v z w h0 h1 hr hq =>
    exact img (Formula.minF
        (.tsub (Formula.dyadic LM.toSignature q) (Formula.dist (LM := LM) (.var z) (.var w)))
        (.tsub (.tsub (.rel P (replaceArg (fun j => .var (v j)) i (.var z)))
                      (.rel P (replaceArg (fun j => .var (v j)) i (.var w))))
               (Formula.dyadic LM.toSignature r)))
      (.A14 (LM := LM) P i ε r q v z w h0 h1 hr hq) (by
        have e1 := mapFormula_rel_replaceArg (LM := LM) P v i z
        have e2 := mapFormula_rel_replaceArg (LM := LM) P v i w
        have e3 := mapFormula_dist (LM := LM) (.var z) (.var w)
        have e4 := mapFormula_dyadic (L := LM.toSignature) q
        have e5 := mapFormula_dyadic (L := LM.toSignature) r
        show Formula.minF (.tsub ((henkinExt LM.toSignature).mapFormula (Formula.dyadic LM.toSignature q))
            ((henkinExt LM.toSignature).mapFormula (Formula.dist (LM := LM) (.var z) (.var w))))
          (.tsub (.tsub ((henkinExt LM.toSignature).mapFormula (.rel P (replaceArg (fun j => .var (v j)) i (.var z))))
              ((henkinExt LM.toSignature).mapFormula (.rel P (replaceArg (fun j => .var (v j)) i (.var w)))))
            ((henkinExt LM.toSignature).mapFormula (Formula.dyadic LM.toSignature r))) = _
        rw [e1, e2, e3, e4, e5]
        rfl)

end HenkinExt

theorem exists_henkin_extension_metric (LM : MetricSignature) :
    ∃ (LMc : MetricSignature) (ext : SignatureExtension LM.toSignature LMc.toSignature)
      (_hdist : ext.relEquiv LM.distSym = LMc.distSym)
      (Γc : Set (Formula LMc.toSignature)),
      (∀ Γ : Set (Formula LM.toSignature), HenkinComplete ((ext.mapFormula '' Γ) ∪ Γc)) ∧
      (∀ Γ : Set (Formula LM.toSignature),
        ConsistentMetricQ Γ → ConsistentMetricQ ((ext.mapFormula '' Γ) ∪ Γc)) := by
  refine ⟨HenkinExt.henkinMSig LM, henkinExt LM.toSignature, rfl,
    HenkinExt.henkinSet LM.toSignature, fun Γ => ?_, fun Γ hΓ => ?_⟩
  · -- (i): as in the non-metric case.
    intro φ x p q hpq
    exact ⟨HenkinExt.hconst (φ, x, p, q), HenkinExt.hconst_arity _,
      Or.inr ⟨(φ, x, p, q), hpq, rfl⟩⟩
  · -- (ii): apply the non-metric case to `Γ ∪ {metric axioms}`; the metric axioms of
    -- `L^c` follow from the images of those of `L`.
    have hΓ' : ConsistentQ (Γ ∪ metricAxiomSet LM) := by
      obtain ⟨φ, hφ⟩ := hΓ
      exact ⟨φ, fun h => hφ ((provableMetricQ_iff_provableQ Γ φ).mpr h)⟩
    obtain ⟨φ, hφ⟩ := HenkinExt.consistent_union _ hΓ'
    refine ⟨φ, fun h => hφ ?_⟩
    rw [provableMetricQ_iff_provableQ] at h
    refine HenkinExt.ProvableQ.replace_hyps h ?_
    rintro ψ ((hψ | hψ) | hψ)
    · obtain ⟨ψ₀, h₀, rfl⟩ := hψ
      exact .hyp (Or.inl ⟨ψ₀, Or.inl h₀, rfl⟩)
    · exact .hyp (Or.inr hψ)
    · refine ProvableQ.mono ?_ (HenkinExt.metric_ax_provable hψ)
      rintro θ ⟨θ₀, h₀, e⟩
      exact Or.inl ⟨θ₀, Or.inr h₀, e⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-term-pre-structure}{%
\subsection{The term pre-structure}\label{the-term-pre-structure}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~21, Theorem 9.4 (paraphrase)}
The Henkin model has the terms as elements; function symbols build terms, and a relation \(P\) at terms \(\bar t\) gets the value \(\sup\{p\in\mathbb D:\ p\dot-P\bar t\in\Delta\}\). The assignment sends each variable to itself, so every term denotes itself.
\end{sourcequote}

The pre-structure of terms over a set \(\Delta\), and the identity assignment.

\textbf{Definition} (\texttt{term\allowbreak{}Pre\allowbreak{}Structure}). For a set of formulae \(\Delta\): the carrier is the set of terms (nonempty, it contains \(v_0\)); \(f^{\mathfrak M}(\bar t)=f\bar t\); and \(P^{\mathfrak M}(\bar t)=\sup\{p\in\mathbb D:\ p\dot-P\bar t\in\Delta\}\), which lies in \([0,1]\) (the supremum of a nonempty set of dyadics in \([0,1]\), or \(0\) for the empty set).

\textbf{Lemma.} With \(\sigma(x)=x\), \(t^{\mathfrak M,\sigma}=t\) for every term \(t\).

\emph{Proof.} Induction on \(t\). A variable \(x\) is sent to \(\sigma(x)=x\). For \(f(t_1,\dots,t_n)\), the term pre-structure interprets \(f\) as the map that builds the term \(f(s_1,\dots,s_n)\) from its arguments. By the induction hypothesis the arguments evaluate to \(t_1,\dots,t_n\), so the value is \(f(t_1,\dots,t_n)\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/TermPreStructure.lean}{ContinuousFOL/Completeness/TermPreStructure.lean}}\\*\nopagebreak


\hypertarget{the-truth-lemma-for-the-henkin-model}{%
\subsection{The truth lemma for the Henkin model}\label{the-truth-lemma-for-the-henkin-model}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~21, Theorem 9.4 (paraphrase)}
The heart of the proof: by induction on rank, the value of every formula in the term model equals \(\sup\{p\in\mathbb D:\ p\dot-\varphi\in\Delta\}\). The paper writes out the cases \(\tfrac12\psi\) and \(\sup_x\psi\). For the quantifier, a gap below the cut is closed by a Henkin witness, and a gap above it by Lemma 8.11 and the Substitution Lemma.
\end{sourcequote}

For \(\Delta\) maximal consistent and Henkin complete, \(\mathfrak M(\varphi,\sigma)=\sup\{p:\ p\dot-\varphi\in\Delta\}\) for every formula.

Throughout, \(\Delta\) is maximal consistent and Henkin complete, \(\mathfrak M\) is its term pre-structure and \(\sigma\) the identity assignment. For a formula \(\varphi\) write \[A(\varphi)=\{p\ \text{dyadic}:\ p\dot-\varphi\in\Delta\},\qquad B(\varphi)=\{q\ \text{dyadic}:\ \varphi\dot-q\in\Delta\},\qquad a(\varphi)=\sup A(\varphi).\] Think of \(A(\varphi)\) as the lower bounds and \(B(\varphi)\) as the upper bounds that \(\Delta\) asserts for the value of \(\varphi\).

\textbf{Lemma} (basic properties of the cuts).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{Closure.} If \(\chi_1,\dots,\chi_k\in\Delta\) and \((\cdots(C\dot-\chi_1)\cdots)\dot-\chi_k\) is provable, then \(C\in\Delta\). In particular this applies whenever that formula is an instance of a propositional schema that takes the value \(0\) under every assignment of values in \([0,1]\), because such instances are provable (completeness of continuous propositional logic, Fact 4.5).
\item
  \emph{No positive constant.} If the dyadic constant \(d\) lies in \(\Delta\), then \(d\le0\); otherwise \(\Delta\) would prove \(1\) and be inconsistent.
\item
  \emph{Bounds.} \(0\in A(\varphi)\) and \(1\in B(\varphi)\), so \(a(\varphi)\in[0,1]\), and \(\sup A(\varphi)=\inf B(\varphi)\) (Lemma 8.12).
\item
  \emph{Squeeze.} If a real \(x\) satisfies \(p\le x\) for every \(p\in A(\varphi)\) and \(x\le q\) for every \(q\in B(\varphi)\), then \(x=a(\varphi)\). This follows from (3).
\item
  \emph{Approximation.} For every \(\delta>0\) there are \(r\in B(\varphi)\) with \(r<a(\varphi)+\delta\) and \(s\in A(\varphi)\) with \(s>a(\varphi)-\delta\). This follows from (3) and the definition of supremum and infimum.
\end{enumerate}

Each connective case below assumes that \(a(\alpha)\) (and \(a(\beta)\)) is squeezed between its own cuts, and shows by the squeeze lemma that the expected value is \(a\) of the compound formula.

\textbf{Lemma} (negation case). \(a(\neg\alpha)=1-a(\alpha)\).

\emph{Proof.} We check that \(x=1-a(\alpha)\) is squeezed by the cuts of \(\neg\alpha\). Let \(p\in A(\neg\alpha)\), that is, \(p\dot-\neg\alpha\in\Delta\). For reals in \([0,1]\) the quantities \(p\dot-(1-u)\) and \(u\dot-(1-p)\) are both \(\max(p+u-1,0)\), so the schema \((\alpha\dot-\neg p)\dot-(p\dot-\neg\alpha)\) is valid, and closure gives \(\alpha\dot-\neg p\in\Delta\). Thus \(1-p\in B(\alpha)\), hence \(a(\alpha)\le1-p\), that is, \(p\le x\). Symmetrically, if \(\neg\alpha\dot-q\in\Delta\), the valid schema \((\neg q\dot-\alpha)\dot-(\neg\alpha\dot-q)\) gives \(\neg q\dot-\alpha\in\Delta\), so \(1-q\in A(\alpha)\), \(1-q\le a(\alpha)\), and \(x\le q\). By the squeeze lemma, \(x=a(\neg\alpha)\).

\textbf{Lemma} (halving case). \(a(\tfrac12\alpha)=\tfrac12a(\alpha)\).

\emph{Proof.} We check that \(x=\tfrac12a(\alpha)\) is squeezed by the cuts of \(\tfrac12\alpha\). For a dyadic \(p\) let \(p'=\neg(\neg p\dot-p)\); its value is \(\min(2p,1)\).

\emph{Lower cut.} Let \(p\dot-\tfrac12\alpha\in\Delta\). Two valid schemas apply. First, \(\min(2p,1)\dot-u\le2(p\dot-\tfrac u2)\) for \(u,p\in[0,1]\), so \(((p'\dot-\alpha)\dot-(p\dot-\tfrac12\alpha))\dot-(p\dot-\tfrac12\alpha)\) is valid; using the hypothesis twice, closure gives \(p'\dot-\alpha\in\Delta\), so \(\min(2p,1)\le a(\alpha)\). Second, \(p\dot-\tfrac12\le p\dot-\tfrac u2\), so \((p\dot-\tfrac12\cdot1)\dot-(p\dot-\tfrac12\alpha)\) is valid and the dyadic constant \(p\dot-\tfrac12\) lies in \(\Delta\). By (2) it is \(\le0\), so \(p\le\tfrac12\) and \(\min(2p,1)=2p\). Together, \(2p\le a(\alpha)\), so \(p\le x\).

\emph{Upper cut.} Let \(\tfrac12\alpha\dot-q\in\Delta\). Dually, \(u\dot-\min(2q,1)\le2(\tfrac u2\dot-q)\), so closure applied twice gives \(\alpha\dot-q'\in\Delta\) with \(q'=\neg(\neg q\dot-q)\). Hence \(a(\alpha)\le\min(2q,1)\le2q\), and \(x\le q\). The squeeze lemma gives \(x=a(\tfrac12\alpha)\).

\textbf{Lemma} (truncated-subtraction case). \(a(\alpha\dot-\beta)=a(\alpha)\dot-a(\beta)\).

\emph{Proof.} Write \(a=a(\alpha)\) and \(b=a(\beta)\), and check that \(x=a\dot-b\) is squeezed by the cuts of \(\alpha\dot-\beta\). Both halves argue by contradiction, using the approximation lemma to replace \(\alpha\) and \(\beta\) by nearby dyadic bounds.

\emph{Lower cut.} Let \(p\dot-(\alpha\dot-\beta)\in\Delta\) and suppose \(p>a\dot-b\). Put \(\delta=\tfrac13(p-(a\dot-b))>0\), and choose \(r\in B(\alpha)\) with \(r<a+\delta\) and \(s\in A(\beta)\) with \(s>b-\delta\). For all reals in \([0,1]\), \[p\dot-(r\dot-s)\ \le\ \bigl(p\dot-(u\dot-v)\bigr)+(u\dot-r)+(s\dot-v),\] since \(u\dot-v\le(r\dot-s)+(u\dot-r)+(s\dot-v)\). So the corresponding three-premise schema is valid, and closure, applied to \(p\dot-(\alpha\dot-\beta)\), \(\alpha\dot-r\) and \(s\dot-\beta\), puts the dyadic constant \(p\dot-(r\dot-s)\) in \(\Delta\). By (2), \(p\le r\dot-s\). But \(r\dot-s<(a+\delta)\dot-(b-\delta)\le(a\dot-b)+2\delta<p\), a contradiction. Hence \(p\le x\).

\emph{Upper cut.} Let \((\alpha\dot-\beta)\dot-q\in\Delta\) and suppose \(q<a\dot-b\). Then \(a\dot-b>0\), so \(a\dot-b=a-b\). Put \(\delta=\tfrac13(a-b-q)\), and choose \(r\in A(\alpha)\) with \(r>a-\delta\) and \(s\in B(\beta)\) with \(s<b+\delta\). The valid inequality \((r\dot-s)\dot-q\le((u\dot-v)\dot-q)+(r\dot-u)+(v\dot-s)\) puts the dyadic constant \((r\dot-s)\dot-q\) in \(\Delta\), so \(r-s\le q\). But \(r-s>a-b-2\delta>q\), a contradiction. Hence \(x\le q\), and the squeeze lemma finishes.

\textbf{Theorem} (\texttt{term\allowbreak{}Pre\allowbreak{}Structure\_\allowbreak{}eval\_\allowbreak{}eq\_\allowbreak{}sup}, the truth lemma). For every formula \(\varphi\), \(\mathfrak M(\varphi,\sigma)=a(\varphi)\).

\emph{Proof.} Strong induction on the rank, for all formulae of that rank simultaneously (needed because Lemma 8.11 replaces \(\varphi\) by an equivalent formula of the same rank). Atomic formulae hold by definition, since every term denotes itself. The connectives use the lemmas above. For \(\varphi=\sup_x\psi\), both inequalities are needed.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Lower bounds: if \(p<q\) are dyadics with \(q<\sup A(\sup_x\psi)\), Henkin completeness gives \(c\) with \((\sup_x\psi\dot-q)\wedge(p\dot-\psi[c/x])\in\Delta\); since a larger \(r>q\) is in \(A(\sup_x\psi)\), the first conjunct is refuted in \(\Delta\), so \(p\dot-\psi[c/x]\in\Delta\). By the induction hypothesis (lower rank) and the Substitution Lemma, \(\mathfrak M(\psi,\sigma^c_x)\ge p\). Hence the supremum of values is at least \(\sup A(\sup_x\psi)\).
\item
  Upper bounds: if \(\sup_x\psi\dot-q\in\Delta\), then for every term \(t\) Lemma 8.11 gives \(\psi'\equiv\psi\) of the same rank with \(\psi'[t/x]\dot-q\in\Delta\); the induction hypothesis and the Substitution Lemma give \(\mathfrak M(\psi,\sigma^t_x)=\mathfrak M(\psi'[t/x],\sigma)\le q\). Hence the supremum of values is at most every \(q\in B(\sup_x\psi)\), and the squeeze lemma finishes.
\end{enumerate}

\textbf{\href{../../ContinuousFOL/Completeness/TermPreStructureEvalEqSup.lean}{ContinuousFOL/Completeness/TermPreStructureEvalEqSup.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--422)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
          (Term.func c fun i => Fin.elim0 (Fin.cast hc i)) x)
        have e := substitution_lemma (termPreStructure Δ) (idTermAssign L)
          (Term.func c fun i => Fin.elim0 (Fin.cast hc i)) x ψ hcorr
        have h2 := le_csSup hbdd ⟨Term.eval (termPreStructure Δ) (idTermAssign L)
          (Term.func c fun i => Fin.elim0 (Fin.cast hc i)), rfl⟩
        linarith
    · -- (b): Lemmas 8.11 and 8.12.
      intro q hq
      apply csSup_le hne
      rintro _ ⟨t, rfl⟩
      obtain ⟨ψ', heq, hrank, hcorr, hmem⟩ := maximal_consistent_sup_instantiate_aux hmc t x ψ q hq
      have h1 := hmc.sSup_lowerCut_le hmem
      have e0 := IH _ ((Formula.rank_freeSubst ψ' t x).trans hrank)
      have e := substitution_lemma (termPreStructure Δ) (idTermAssign L) t x ψ' hcorr
      have e2 : Term.eval (termPreStructure Δ) (idTermAssign L) t = t :=
        term_eval_idTermAssign Δ t
      rw [e2] at e
      show ψ.eval (termPreStructure Δ) (updateAssign (idTermAssign L) x t) ≤ q.val
      rw [heq (termPreStructure Δ) (updateAssign (idTermAssign L) x t)]
      linarith

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-henkin-model-theorem}{%
\subsection{The Henkin model theorem}\label{the-henkin-model-theorem}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~21, Theorem 9.4 (paraphrase)}
A consistent set of formulae extends, in a larger signature, to a maximal consistent Henkin complete set that is satisfied by a pre-structure and an assignment.
\end{sourcequote}

Theorem 9.4 for signatures without a metric.

\textbf{Theorem} (\texttt{henkin\_\allowbreak{}model\_\allowbreak{}existence}). If \(\Gamma\) is consistent there are a signature extension \(\mathcal L\subseteq\mathcal L^c\), a maximal consistent Henkin complete \(\Delta\subseteq\mathrm{For}(\mathcal L^c)\) containing the image of \(\Gamma\), and a pre-structure \(\mathfrak M\) (in universe \(0\)) with an assignment \(\sigma\) such that \((\mathfrak M,\sigma)\models_Q\Delta\).

\emph{Proof.} Proposition 9.2 gives a consistent Henkin complete \(e[\Gamma]\cup\Gamma^c\); Theorem 8.10 extends it to a maximal consistent \(\Delta\), which is still Henkin complete since it contains the Henkin axioms. Take the term pre-structure and the identity assignment. If \(\varphi\in\Delta\) then \(\varphi\dot-0\in\Delta\) by (A1), so \(0\in B(\varphi)\) and, by the truth lemma and Lemma 8.12, \(\mathfrak M(\varphi,\sigma)=\sup A(\varphi)=\inf B(\varphi)=0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/HenkinModelExistence.lean}{ContinuousFOL/Completeness/HenkinModelExistence.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.ExistsHenkinExtension
public import ContinuousFOL.Completeness.TermPreStructureEvalEqSup
public import ContinuousFOL.Essentials.MaximalConsistent
public import ContinuousFOL.LanguageAndSemantics.ModelsPre
public import ContinuousFOL.Group1Axioms.DyadicCode.Zero

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Theorem 9.4: Every consistent `Γ` extends to a maximal consistent Henkin complete `Δ`
    satisfied by a term pre-structure `(𝔐, σ) ⊨_Q Δ`. -/
theorem henkin_model_existence {L : Signature} {Γ : Set (Formula L)}
    (hcons : ConsistentQ Γ) :
    ∃ (Lc : Signature) (ext : SignatureExtension L Lc) (Δ : Set (Formula Lc))
      (M : PreStructure.{0} Lc) (σ : Var → M.Carrier),
      MaximalConsistent Δ ∧ HenkinComplete Δ ∧
      (ext.mapFormula '' Γ) ⊆ Δ ∧ ModelsPre M σ Δ := by
  obtain ⟨Lc, ext, Γc, hhenk, hcons_ext⟩ := exists_henkin_extension L
  obtain ⟨Δ, hsub, hmc⟩ := exists_maximal_consistent (hcons_ext Γ hcons)
  have hhenkΔ : HenkinComplete Δ := by
    intro φ x p q hpq
    obtain ⟨c, hc, hmem⟩ := hhenk Γ φ x p q hpq
    exact ⟨c, hc, hsub hmem⟩
  refine ⟨Lc, ext, Δ, termPreStructure Δ, idTermAssign Lc, hmc, hhenkΔ, ?_, ?_⟩
  · exact Set.Subset.trans Set.subset_union_left hsub
  · intro φ hφ
    rw [termPreStructure_eval_eq_sup hmc hhenkΔ φ,
        maximal_consistent_sup_eq_inf hmc.consistent hmc (Set.Subset.rfl) φ]
    have h0 : Formula.tsub φ (Formula.dyadic Lc .zero) ∈ Δ :=
      -- (A1) and modus ponens.
      (hmc.mem_iff_provable _).mpr (.mp (.hyp hφ) (ProvableQCore.ax0 (.A1 _ _)))
    have hnonneg : ∀ r ∈ {r : ℝ | ∃ q : DyadicCode, r = q.val ∧
        Formula.tsub φ (Formula.dyadic Lc q) ∈ Δ}, 0 ≤ r := by
      rintro _ ⟨q, rfl, _⟩; exact (q.val_mem_Icc).1
    apply le_antisymm
    · exact le_trans (csInf_le ⟨0, hnonneg⟩ ⟨.zero, DyadicCode.val_zero.symm, h0⟩) (by simp)
    · exact le_csInf ⟨0, .zero, DyadicCode.val_zero.symm, h0⟩ hnonneg

end ContinuousFOL
\end{lstlisting}

\hypertarget{the-henkin-model-theorem-with-a-metric}{%
\subsection{The Henkin model theorem with a metric}\label{the-henkin-model-theorem-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~21, Theorem 9.4 (paraphrase)}
The Henkin model theorem holds also for signatures with a metric; then the model is a pre-structure for the metric signature, i.e.~\(d\) is a pseudo-metric and the moduli are respected.
\end{sourcequote}

A pre-structure satisfying all generalized metric axioms is a metric pre-structure; hence a metrically consistent \(\Gamma\) has a metric pre-structure model (Theorem 9.4 with a metric).

\textbf{Lemma} (\texttt{eval\_\allowbreak{}of\_\allowbreak{}gen\allowbreak{}List}). If a generalization \(\sup_{x_1}\cdots\sup_{x_n}\psi\) has value \(0\) at \(\sigma\), then \(\psi\) has value \(0\) at every assignment that agrees with \(\sigma\) off \(x_1,\dots,x_n\).

\emph{Proof.} Induction on the list \(x_1,\dots,x_n\). The value of \(\sup_{x_1}\chi\) at \(\sigma\) is the supremum of the values of \(\chi\) at the updated assignments \(\sigma^a_{x_1}\). Since values are nonnegative, this supremum is \(0\) only if every one of these values is \(0\). So \(\sup_{x_2}\cdots\sup_{x_n}\psi\) has value \(0\) at every \(\sigma^a_{x_1}\), and the induction hypothesis applies to each of them. An assignment that agrees with \(\sigma\) off \(x_1,\dots,x_n\) arises from \(\sigma\) by updating these variables one at a time.

\textbf{Definition} (\texttt{of\allowbreak{}Metric\allowbreak{}Axioms}). If a pre-structure \(\mathfrak N\) and an assignment satisfy every generalization of every instance of (A1)--(A14), then \(\mathfrak N\) is a metric pre-structure.

\emph{Proof.} Generalizing over the variables of an instance and applying the previous lemma, each instance holds under every assignment. (A10)--(A12) then say \(d(a,a)=0\), \(d(a,b)\le d(b,a)\) and \(d(a,c)\le d(a,b)+d(b,c)\). For the modulus condition of \(f\) at place \(i\): if \(d(c,e)<\delta_{f,i}(\epsilon)\), choose dyadics \(q\) with \(d(c,e)<q<\delta_{f,i}(\epsilon)\) and, for any \(r>\epsilon\), a dyadic \(r'\) in \((\epsilon,r)\); axiom (A13) at these values forces \(d(f(\dots c\dots),f(\dots e\dots))\le r'\), and letting \(r\downarrow\epsilon\) gives \(\le\epsilon\). (A14) is the same for relations.

\textbf{Theorem} (\texttt{metric\_\allowbreak{}prestructure\_\allowbreak{}model\_\allowbreak{}of\_\allowbreak{}consistent}). A metrically consistent \(\Gamma\) is satisfied by some metric pre-structure (universe \(0\)).

\emph{Proof.} \(\Gamma\cup\mathrm{Ax}_{10\text{–}14}\) is consistent in the plain calculus, so the plain Henkin model satisfies it; its reduct to \(\mathcal L\) satisfies \(\Gamma\) and all metric axioms, hence is a metric pre-structure.

\textbf{Theorem} (\texttt{henkin\_\allowbreak{}model\_\allowbreak{}existence\_\allowbreak{}metric}, Theorem 9.4). If \(\Gamma\) is consistent in the metric calculus, then there are: - a metric signature extension \(\mathcal L\subseteq\mathcal L^c\) with the same metric symbol; - a set \(\Delta\) of \(\mathcal L^c\)-formulae that is maximal consistent for the metric calculus, Henkin complete and contains \(e[\Gamma]\); - a metric pre-structure \(\mathfrak M\) (in universe \(0\)) with an assignment \(\sigma\) such that \((\mathfrak M,\sigma)\models_Q\Delta\).

\emph{Proof.} Take \(\mathcal L^c\), \(e\) and \(\Gamma^c\) from the metric Proposition 9.2, so \(e[\Gamma]\cup\Gamma^c\) is metrically consistent and Henkin complete. Let \(\mathrm{Ax}\) be the metric axioms of \(\mathcal L^c\). Then \(e[\Gamma]\cup\Gamma^c\cup\mathrm{Ax}\) is consistent in the plain calculus, because metric derivations are plain derivations with the metric axioms as extra premises. Theorem 8.10 extends it to a plainly maximal consistent \(\Delta\).

Since \(\mathrm{Ax}\subseteq\Delta\), metric and plain provability from \(\Delta\) coincide. So \(\Delta\) is also consistent and maximal for the metric calculus: the comparability property of maximality carries over unchanged, and the Archimedean property transfers through the coincidence of provability. \(\Delta\) is Henkin complete because it contains \(\Gamma^c\).

Let \(\mathfrak M\) be the term pre-structure of \(\Delta\) and \(\sigma\) the identity assignment. For \(\varphi\in\Delta\), axiom (A1) and modus ponens give \(\varphi\dot-0\in\Delta\), so \(0\) belongs to the set \(B(\varphi)\) of dyadic upper bounds. By the truth lemma and Lemma 8.12, \(\mathfrak M(\varphi,\sigma)=\sup A(\varphi)=\inf B(\varphi)\). This infimum is \(0\), since \(0\in B(\varphi)\) and every member of \(B(\varphi)\) is nonnegative. Hence \((\mathfrak M,\sigma)\models_Q\Delta\). In particular the model satisfies every generalized metric axiom, so by \texttt{of\allowbreak{}Metric\allowbreak{}Axioms} the underlying pre-structure is a metric pre-structure.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/HenkinModelExistenceMetric.lean}{ContinuousFOL/Completeness/HenkinModelExistenceMetric.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.HenkinModelExistence
public import ContinuousFOL.LanguageAndSemantics.MetricPreStructure
public import ContinuousFOL.Essentials.MaximalConsistentMetric
public import ContinuousFOL.Group2Axioms.SoundnessMetric

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

namespace HenkinMetric

/-- If `genList xs ψ` holds at `σ`, then `ψ` holds at every reassignment of the variables
in `xs`. -/
lemma eval_of_genList {L : Signature} (N : PreStructure L) (xs : List Var) (ψ : Formula L)
    (σ : Var → N.Carrier) (h : (Formula.genList xs ψ).eval N σ = 0) (τ : Var → N.Carrier) :
    ψ.eval N (fun y => if y ∈ xs then τ y else σ y) = 0 := by
  induction xs generalizing σ with
  | nil => simpa [Formula.genList] using h
  | cons x xs ih =>
    simp only [Formula.genList, Formula.eval] at h
    have hbdd : BddAbove (Set.range (fun a : N.Carrier =>
        (Formula.genList xs ψ).eval N (updateAssign σ x a))) :=
      ⟨1, by rintro _ ⟨a, rfl⟩; exact (Formula.eval_in_Icc N _ _).2⟩
    have hx : (Formula.genList xs ψ).eval N (updateAssign σ x (τ x)) = 0 :=
      le_antisymm (h ▸ le_csSup hbdd ⟨τ x, rfl⟩) (Formula.eval_in_Icc N _ _).1
    have := ih _ hx
    convert this using 2
    funext y
    by_cases hy : y ∈ xs
    · simp [hy]
    · by_cases hyx : y = x
      · subst hyx; simp [updateAssign]
      · simp [hy, hyx, updateAssign, Ne.symm hyx]

/-- Evaluation of `d(t₀, t₁)` in a pre-structure. -/
lemma eval_dist' {LM : MetricSignature} (N : PreStructure LM.toSignature)
    (σ : Var → N.Carrier) (t₀ t₁ : Term LM.toSignature) :
    (Formula.dist (LM := LM) t₀ t₁).eval N σ =
      N.relInterp LM.distSym (fun i =>
        if Fin.cast LM.distArity i = 0 then t₀.eval N σ else t₁.eval N σ) := by
  simp only [Formula.dist, Formula.eval]
  congr 1
  funext i
  split_ifs <;> rfl

/-- A pre-structure in which (some assignment satisfies) every generalized metric axiom is a
metric pre-structure. -/
def ofMetricAxioms {LM : MetricSignature} (N : PreStructure LM.toSignature)
    (σ₀ : Var → N.Carrier) (h : ModelsPre N σ₀ (metricAxiomSet LM)) :
    MetricPreStructure LM :=
  have hax : ∀ (xs : List Var) (ψ : Formula LM.toSignature), MetricAxiomSchema (LM := LM) ψ →
      ∀ τ : Var → N.Carrier, ψ.eval N (fun y => if y ∈ xs then τ y else σ₀ y) = 0 :=
    fun xs ψ hψ τ => eval_of_genList N xs ψ σ₀ (h _ ⟨xs, ψ, hψ, rfl⟩) τ
  let D : N.Carrier → N.Carrier → ℝ := fun a b =>
    N.relInterp LM.distSym (fun i => if Fin.cast LM.distArity i = 0 then a else b)
  have hD : ∀ a b, 0 ≤ D a b ∧ D a b ≤ 1 := fun a b => N.rel_in_Icc _ _
  -- Assignment sending `0 ↦ c`, `1 ↦ e`, `j + 2 ↦ v j`.
  let τ : ∀ {n : ℕ}, (Fin n → N.Carrier) → N.Carrier → N.Carrier → Var → N.Carrier :=
    fun {n} v c e y => if y = 0 then c else if y = 1 then e else
      if hy : y - 2 < n then v ⟨y - 2, hy⟩ else c
  let xsOf : ℕ → List Var := fun n => 0 :: 1 :: List.ofFn (fun j : Fin n => (j : ℕ) + 2)
  have hτ0 : ∀ {n} (v : Fin n → N.Carrier) c e,
      (if 0 ∈ xsOf n then τ v c e 0 else σ₀ 0) = c := by
    intros; simp [xsOf, τ]
  have hτ1 : ∀ {n} (v : Fin n → N.Carrier) c e,
      (if 1 ∈ xsOf n then τ v c e 1 else σ₀ 1) = e := by
    intros; simp [xsOf, τ]
  have hτv : ∀ {n} (v : Fin n → N.Carrier) c e,
      (fun j : Fin n => if (j : ℕ) + 2 ∈ xsOf n then τ v c e ((j : ℕ) + 2) else σ₀ ((j : ℕ) + 2)) = v := by
    intro n v c e
    funext j
    have hmem : (j : ℕ) + 2 ∈ xsOf n := by
      simp only [xsOf, List.mem_cons, List.mem_ofFn]
      exact Or.inr (Or.inr ⟨j, rfl⟩)
    simp [hmem, τ]
  -- From "`D c e < q` for a dyadic `q` forces `X ≤ r` for all dyadic `r > ε`", get `X ≤ ε`.
  have key : ∀ (X ε : ℝ) (δ : ℝ) (c e : N.Carrier), 0 ≤ ε → X ≤ 1 → δ ≤ 1 → D c e < δ →
      (∀ q r : DyadicCode, ε < r.val → q.val < δ → D c e < q.val → X ≤ r.val) → X ≤ ε := by
    intro X ε δ c e hε0 hX hδ hce H
    obtain ⟨q, hq1, hq2⟩ := DyadicCode.dense_in_Icc (hD c e).1 hδ hce
    by_contra hlt
    push Not at hlt
    obtain ⟨r, hr1, hr2⟩ := DyadicCode.dense_in_Icc hε0 hX hlt
    have := H q r hr1 hq2 hq1
    linarith
  { toPreStructure := N
    dist_self := fun a => by
      have := hax [0] _ (.A10 0) (fun _ => a)
      rw [eval_dist'] at this
      simpa [Term.eval] using this
    dist_symm := fun a b => by
      let ρ : Var → N.Carrier := fun y => if y = 0 then a else b
      have := hax [0, 1] _ (.A11 0 1) ρ
      simp only [Formula.eval] at this
      rw [eval_dist', eval_dist'] at this
      have h2 := hax [0, 1] _ (.A11 1 0) ρ
      simp only [Formula.eval] at h2
      rw [eval_dist', eval_dist'] at h2
      simp [ρ, Term.eval] at this h2
      exact le_antisymm this h2
    dist_triangle := fun a b c => by
      let ρ : Var → N.Carrier := fun y => if y = 0 then a else if y = 1 then b else c
      have := hax [0, 1, 2] _ (.A12 0 1 2) ρ
      simp only [Formula.eval] at this
      rw [eval_dist', eval_dist', eval_dist'] at this
      simp [ρ, Term.eval] at this
      have h1 := this.1
      dsimp only
      linarith
    func_unif_cont := fun f i ε hε hε1 v c e hce => by
      have hδ := (LM.funcMod_pos f i ε hε hε1).2
      refine key _ ε _ c e hε.le (hD _ _).2 hδ hce ?_
      intro q r hr hq hq'
      have hA := hax (xsOf (LM.funcArity f)) _
        (.A13 f i ε r q (fun j => (j : ℕ) + 2) 0 1 hε hε1 hr hq) (τ v c e)
      simp only [Formula.minF, Formula.eval, Formula.eval_dyadic] at hA
      rw [tsubR.tsub_tsub_eq_min (tsubR.nonneg _ _) (tsubR.nonneg _ _)] at hA
      rw [eval_dist', eval_dist', Term.eval_func_replaceArg_var,
        Term.eval_func_replaceArg_var] at hA
      simp only [Term.eval, hτ0, hτ1, hτv] at hA
      rcases min_eq_iff.mp hA with ⟨h, -⟩ | ⟨h, -⟩
      · have := (tsubR.eq_zero_iff _ _).mp h
        exact absurd this (not_le.mpr hq')
      · exact (tsubR.eq_zero_iff _ _).mp h
    rel_unif_cont := fun P i ε hε hε1 v c e hce => by
      have hδ := (LM.relMod_pos P i ε hε hε1).2
      refine key _ ε _ c e hε.le ?_ hδ hce ?_
      · exact le_trans (tsubR.tsub_le_self (N.rel_in_Icc _ _).1 (N.rel_in_Icc _ _).1)
          (N.rel_in_Icc _ _).2
      intro q r hr hq hq'
      have hA := hax (xsOf (LM.relArity P)) _
        (.A14 P i ε r q (fun j => (j : ℕ) + 2) 0 1 hε hε1 hr hq) (τ v c e)
      simp only [Formula.minF, Formula.eval, Formula.eval_dyadic] at hA
      rw [tsubR.tsub_tsub_eq_min (tsubR.nonneg _ _) (tsubR.nonneg _ _)] at hA
      rw [eval_dist', Formula.eval_rel_replaceArg_var, Formula.eval_rel_replaceArg_var] at hA
      simp only [Term.eval, hτ0, hτ1, hτv] at hA
      rcases min_eq_iff.mp hA with ⟨h, -⟩ | ⟨h, -⟩
      · have := (tsubR.eq_zero_iff _ _).mp h
        exact absurd this (not_le.mpr hq')
      · exact (tsubR.eq_zero_iff _ _).mp h }

end HenkinMetric

/-- Helper for Theorem 9.5 (metric): a metric-consistent `Γ` is modelled by some continuous
metric `𝓛`-pre-structure (first step of the proof of Theorem 9.5; not a paper statement). -/
theorem metric_prestructure_model_of_consistent {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} (hcons : ConsistentMetricQ Γ) :
    ∃ (M : MetricPreStructure.{0} LM) (σ : Var → M.Carrier),
      ModelsPre M.toPreStructure σ Γ := by
  -- Apply Theorem 9.4 to `Γ ∪ {metric axioms}` and take the reduct to `L`.
  have hcons' : ConsistentQ (Γ ∪ metricAxiomSet LM) := by
    obtain ⟨φ, hφ⟩ := hcons
    exact ⟨φ, fun h => hφ ((provableMetricQ_iff_provableQ Γ φ).mpr h)⟩
  obtain ⟨Lc, ext, Δ, M, σ, -, -, hΓΔ, hMΔ⟩ := henkin_model_existence hcons'
  have hN : ModelsPre (ext.reductPre M) σ (Γ ∪ metricAxiomSet LM) := by
    intro φ hφ
    rw [ext.eval_reduct M σ φ]
    exact hMΔ _ (hΓΔ ⟨φ, hφ, rfl⟩)
  refine ⟨HenkinMetric.ofMetricAxioms (ext.reductPre M) σ
    (fun φ hφ => hN φ (Or.inr hφ)), σ, fun φ hφ => hN φ (Or.inl hφ)⟩

/-- Theorem 9.4 (for a signature with a metric): if `Γ` is consistent, there is a continuous
signature `𝓛ᶜ ⊇ 𝓛` (with the same metric symbol), a maximal consistent and Henkin complete
`Δ ⊆ For(𝓛ᶜ)` with `Δ ⊇ Γ`, a continuous `𝓛ᶜ`-pre-structure `𝔐` and an `𝔐`-assignment `σ`
such that `(𝔐, σ) ⊨_Q Δ`. -/
theorem henkin_model_existence_metric {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} (hcons : ConsistentMetricQ Γ) :
    ∃ (LMc : MetricSignature) (ext : SignatureExtension LM.toSignature LMc.toSignature)
      (_ : ext.relEquiv LM.distSym = LMc.distSym)
      (Δ : Set (Formula LMc.toSignature)) (M : MetricPreStructure.{0} LMc) (σ : Var → M.Carrier),
      MaximalConsistentMetric Δ ∧ HenkinComplete Δ ∧
      (ext.mapFormula '' Γ) ⊆ Δ ∧ ModelsPre M.toPreStructure σ Δ := by
  obtain ⟨LMc, ext, hdist, Γc, hhenk, hcons_ext⟩ := exists_henkin_extension_metric LM
  -- Extend `ext Γ ∪ Γᶜ ∪ {metric axioms of 𝓛ᶜ}` to a maximal consistent set (Theorem 8.10).
  have hcons' : ConsistentQ ((ext.mapFormula '' Γ ∪ Γc) ∪ metricAxiomSet LMc) := by
    obtain ⟨φ, hφ⟩ := hcons_ext Γ hcons
    exact ⟨φ, fun h => hφ ((provableMetricQ_iff_provableQ _ φ).mpr h)⟩
  obtain ⟨Δ, hsub, hmc⟩ := exists_maximal_consistent hcons'
  have key : ∀ φ, ProvableMetricQ Δ φ ↔ ProvableQ Δ φ := fun φ =>
    (provableMetricQ_iff_provableQ Δ φ).trans
      ⟨fun h => h.mono (Set.union_subset subset_rfl fun _ hm => hsub (Or.inr hm)),
        fun h => h.mono Set.subset_union_left⟩
  have hmcm : MaximalConsistentMetric Δ := by
    refine ⟨?_, ?_, hmc.comparable⟩
    · obtain ⟨φ, hφ⟩ := hmc.consistent
      exact ⟨φ, fun h => hφ ((key φ).mp h)⟩
    · exact fun φ h => hmc.archimedean φ fun n => (key _).mp (h n)
  have hhenkΔ : HenkinComplete Δ := by
    intro φ x p q hpq
    obtain ⟨c, hc, hmem⟩ := hhenk Γ φ x p q hpq
    exact ⟨c, hc, hsub (Or.inl hmem)⟩
  -- The term pre-structure of `Δ` models `Δ` (truth lemma).
  have hM : ModelsPre (termPreStructure Δ) (idTermAssign LMc.toSignature) Δ := by
    intro φ hφ
    rw [termPreStructure_eval_eq_sup hmc hhenkΔ φ,
        maximal_consistent_sup_eq_inf hmc.consistent hmc (Set.Subset.rfl) φ]
    have h0 : Formula.tsub φ (Formula.dyadic LMc.toSignature .zero) ∈ Δ :=
      (hmc.mem_iff_provable _).mpr (.mp (.hyp hφ) (ProvableQCore.ax0 (.A1 _ _)))
    have hnonneg : ∀ r ∈ {r : ℝ | ∃ q : DyadicCode, r = q.val ∧
        Formula.tsub φ (Formula.dyadic LMc.toSignature q) ∈ Δ}, 0 ≤ r := by
      rintro _ ⟨q, rfl, _⟩; exact (q.val_mem_Icc).1
    apply le_antisymm
    · exact le_trans (csInf_le ⟨0, hnonneg⟩ ⟨.zero, DyadicCode.val_zero.symm, h0⟩) (by simp)
    · exact le_csInf ⟨0, .zero, DyadicCode.val_zero.symm, h0⟩ hnonneg
  -- Since `Δ` contains the metric axioms of `𝓛ᶜ`, it is a metric pre-structure.
  refine ⟨LMc, ext, hdist, Δ,
    HenkinMetric.ofMetricAxioms (termPreStructure Δ) (idTermAssign LMc.toSignature)
      (fun φ hφ => hM φ (hsub (Or.inr hφ))),
    idTermAssign LMc.toSignature, hmcm, hhenkΔ,
    fun φ hφ => hsub (Or.inl (Or.inl hφ)), hM⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{completeness-with-a-metric}{%
\subsection{Completeness with a metric}\label{completeness-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~23, Theorem 9.5 (paraphrase)}
With a metric, the pre-structure model obtained from the Henkin construction is replaced by its metric completion, which is an honest continuous structure satisfying the same formulae.
\end{sourcequote}

Theorem 9.5 for signatures with a metric: consistent sets are completely satisfiable.

\textbf{Theorem} (\texttt{completeness\_\allowbreak{}metric}). If \(\Gamma\) is metrically consistent then \(\Gamma\) is completely satisfiable.

\emph{Proof.} Take a metric pre-structure model of \(\Gamma\) (Henkin) and map it elementarily into its metric completion (Theorem 6.9); the completion is a continuous structure satisfying \(\Gamma\).

\textbf{Theorems.} Satisfiability in metric pre-structures and complete satisfiability do not depend on the universe, and \(\Gamma\) is metrically consistent iff it is completely satisfiable in any universe.

\emph{Proof.} A model in any universe makes \(\Gamma\) metrically consistent, by metric soundness. A metrically consistent set has a metric pre-structure model in universe \(0\) (Theorem 9.4), whose completion is a complete model in universe \(0\) (Corollary 6.11). A model in universe \(0\) lifts to any universe. Chaining these implications shows that metric consistency, satisfiability in a metric pre-structure (in any universe) and complete satisfiability (in any universe) are all equivalent.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/CompletenessMetric.lean}{ContinuousFOL/Completeness/CompletenessMetric.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.HenkinModelExistenceMetric
public import ContinuousFOL.Group2Axioms.SoundnessMetric
public import ContinuousFOL.SubstitutionAndCompletions.EntailsMetricIffComplete
public import ContinuousFOL.LanguageAndSemantics.UliftPreStructure

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Theorem 9.5 (Completeness for Continuous First-Order Logic — with complete metric). -/
theorem completeness_metric {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) :
    ConsistentMetricQ Γ → CompletelySatisfiable.{0} Γ := by
  intro hcons
  obtain ⟨M, σ, hM⟩ := metric_prestructure_model_of_consistent hcons
  exact (satisfiable_metric_iff_complete.{0} Γ).mp ⟨M, σ, hM⟩

/-- Metric pre-structure satisfiability does not depend on the universe. -/
theorem satisfiableMetricPre_iff_universe.{u} {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) :
    SatisfiableMetricPre.{u} Γ ↔ SatisfiableMetricPre.{0} Γ :=
  ⟨fun h => metric_prestructure_model_of_consistent (satisfiable_consistent_metric_pre Γ h),
    SatisfiableMetricPre.of_universe0⟩

/-- Complete satisfiability does not depend on the universe. -/
theorem completelySatisfiable_iff_universe.{u} {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) :
    CompletelySatisfiable.{u} Γ ↔ CompletelySatisfiable.{0} Γ :=
  ⟨fun h => completeness_metric Γ (satisfiable_consistent_metric Γ h),
    CompletelySatisfiable.of_universe0⟩

/-- Theorem 9.5 (metric) together with soundness (Theorem 7.2): `Γ` is consistent iff
completely satisfiable (helper; not a paper statement). The right-hand side ranges
over complete structures in an arbitrary universe. -/
theorem completeness_metric_iff.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature)) :
    ConsistentMetricQ Γ ↔ CompletelySatisfiable.{u} Γ :=
  ⟨fun h => (completelySatisfiable_iff_universe.{u} Γ).mpr (completeness_metric Γ h),
    satisfiable_consistent_metric Γ⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{completeness-without-a-metric}{%
\subsection{Completeness without a metric}\label{completeness-without-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~23, Theorem 9.5 (paraphrase)}
Completeness: every consistent set of formulae is satisfiable, and with a metric even completely satisfiable.
\end{sourcequote}

Theorem 9.5 for signatures without a metric, and independence of satisfiability from the universe.

\textbf{Theorem} (\texttt{completeness\_\allowbreak{}pre}, Theorem 9.5). If \(\Gamma\) is consistent then \(\Gamma\) is satisfiable (in universe \(0\)).

\emph{Proof.} The Henkin model \((\mathfrak M,\sigma)\) satisfies \(\Delta\supseteq e[\Gamma]\); its reduct to \(\mathcal L\) gives every \(\varphi\in\Gamma\) the value \(\mathfrak M(e(\varphi),\sigma)=0\).

\textbf{Theorem.} Satisfiability does not depend on the universe, and \(\Gamma\) is consistent iff it is satisfiable, in any universe.

\emph{Proof.} A model in universe \(0\) lifts to any universe \(u\) by replacing its carrier with a copy in universe \(u\); values of formulae are unchanged. Conversely, a model in any universe makes \(\Gamma\) consistent by soundness (Theorem 7.2), and then the previous theorem gives a model in universe \(0\). So all three conditions (consistent, satisfiable in universe \(0\), satisfiable in universe \(u\)) are equivalent.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/CompletenessPre.lean}{ContinuousFOL/Completeness/CompletenessPre.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.HenkinModelExistence
public import ContinuousFOL.Group2Axioms.SoundnessPre
public import ContinuousFOL.LanguageAndSemantics.UliftPreStructure

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Theorem 9.5 (Completeness for Continuous First-Order Logic — without metric). -/
theorem completeness_pre {L : Signature} (Γ : Set (Formula L)) :
    ConsistentQ Γ → SatisfiablePre.{0} Γ := by
  intro hcons
  obtain ⟨Lc, ext, Δ, M, σ, _, _, hΓΔ, hMΔ⟩ := henkin_model_existence hcons
  refine ⟨ext.reductPre M, σ, ?_⟩
  intro φ hφ
  rw [ext.eval_reduct M σ φ]
  exact hMΔ (ext.mapFormula φ) (hΓΔ ⟨φ, hφ, rfl⟩)

/-- Satisfiability of `Γ` does not depend on the universe: a universe-0 model
    (e.g. a term/Henkin model) lifts by `ULift` to any universe, and a model in
    any universe yields consistency, hence a universe-0 model by Theorem 9.5. -/
theorem satisfiablePre_iff_universe.{u} {L : Signature} (Γ : Set (Formula L)) :
    SatisfiablePre.{u} Γ ↔ SatisfiablePre.{0} Γ :=
  ⟨fun h => completeness_pre Γ (satisfiable_consistent_pre Γ h),
    SatisfiablePre.of_universe0⟩

/-- Theorem 9.5 together with soundness (Theorem 7.2): `Γ` is consistent iff satisfiable
(helper; not a paper statement). The right-hand side ranges over pre-structures
in an arbitrary universe. -/
theorem completeness_pre_iff.{u} {L : Signature} (Γ : Set (Formula L)) :
    ConsistentQ Γ ↔ SatisfiablePre.{u} Γ :=
  ⟨fun h => (satisfiablePre_iff_universe.{u} Γ).mpr (completeness_pre Γ h),
    satisfiable_consistent_pre Γ⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{approximated-strong-completeness}{%
\subsection{Approximated strong completeness}\label{approximated-strong-completeness}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Corollary 9.6 (paraphrase)}
\(\Gamma\models\varphi\) iff \(\Gamma\vdash\varphi\dot-2^{-n}\) for every \(n\), both over pre-structures and, with a metric, over complete structures. Exact strong completeness fails, so this is the best one can hope for.
\end{sourcequote}

Corollary 9.6 for pre-structures, metric pre-structures and complete structures.

\textbf{Theorem} (\texttt{approximated\_\allowbreak{}strong\_\allowbreak{}completeness\_\allowbreak{}pre}). \(\Gamma\models_Q\varphi\) iff \(\Gamma\vdash_Q\varphi\dot-2^{-n}\) for all \(n\).

\emph{Proof.} (\(\Leftarrow\)) By soundness every model gives \(\varphi\) a value at most \(2^{-n}\) for all \(n\), hence \(0\). (\(\Rightarrow\)) Fix \(n\). Every model of \(\Gamma\) gives \(\varphi\) the value \(0\), so no model makes \(2^{-n}\dot-\varphi\) zero, i.e.~\(\Gamma\cup\{2^{-n}\dot-\varphi\}\) is unsatisfiable. By completeness it is inconsistent, and the refutation lemma gives \(\Gamma\vdash\varphi\dot-2^{-n}\).

\textbf{Theorems} (\texttt{...\_\allowbreak{}metric\_\allowbreak{}pre}, \texttt{...\_\allowbreak{}metric\_\allowbreak{}complete}, \texttt{approximated\_\allowbreak{}strong\_\allowbreak{}completeness\_\allowbreak{}metric}). The same equivalence for metric pre-structures and for complete structures.

\emph{Proof.} The argument above goes through word for word with the metric calculus \(\vdash_Q\) including (A10)--(A14): soundness for metric pre-structures gives (\(\Leftarrow\)). For (\(\Rightarrow\)), the completeness theorem for metric pre-structures (respectively complete satisfiability, for complete structures) turns the unsatisfiable set \(\Gamma\cup\{2^{-n}\dot-\varphi\}\) into an inconsistent one, and the metric refutation lemma gives \(\Gamma\vdash_Q\varphi\dot-2^{-n}\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/ApproximatedStrongCompleteness.lean}{ContinuousFOL/Completeness/ApproximatedStrongCompleteness.lean}}\\*\nopagebreak


\hypertarget{compactness-with-a-metric}{%
\subsection{Compactness with a metric}\label{compactness-with-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~25, Corollary 9.12 (paraphrase)}
Compactness for signatures with a metric, for both pre-structures and complete structures.
\end{sourcequote}

Corollary 9.12 for metric pre-structures and complete structures.

\textbf{Theorems} (\texttt{compactness\_\allowbreak{}metric\_\allowbreak{}pre}, \texttt{compactness\_\allowbreak{}metric\_\allowbreak{}complete}, \texttt{compactness\_\allowbreak{}metric}). If every finite subset of \(\Gamma\) is satisfiable in a metric pre-structure (resp. completely satisfiable), so is \(\Gamma\).

\emph{Proof.} Pre-structure clause: suppose every finite \(\Gamma_0\subseteq\Gamma\) has a model in a metric pre-structure, but \(\Gamma\) has none. If \(\Gamma\) were metrically consistent, Theorem 9.4 would give it a metric pre-structure model in universe \(0\), and that model transfers to the given universe. So \(\Gamma\) is metrically inconsistent and proves the formula \(1\). A derivation uses only finitely many premises, so some finite \(\Gamma_0\subseteq\Gamma\) proves \(1\). But \(\Gamma_0\) has a model, and by metric soundness \(1\) would have value \(0\) there, whereas its value is \(1\). Complete-structure clause: by the metric completeness theorem with soundness, complete satisfiability is equivalent to metric consistency, and the same argument applies with metric soundness for complete structures. The combined statement packages the two clauses.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/CompactnessMetric.lean}{ContinuousFOL/Completeness/CompactnessMetric.lean}}\\*\nopagebreak


\hypertarget{compactness-without-a-metric}{%
\subsection{Compactness without a metric}\label{compactness-without-a-metric}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~25, Corollary 9.12 (paraphrase)}
A set of formulae all of whose finite subsets are (completely) satisfiable is itself (completely) satisfiable; the paper notes that ultraproducts would also give this.
\end{sourcequote}

Compactness over pre-structures (Corollary 9.12): a set of formulae is satisfiable as soon as each of its finite subsets is, obtained from completeness and soundness because a derivation of \(1\) uses only finitely many premises.

\textbf{Theorem} (\texttt{compactness\_\allowbreak{}pre}). If every finite subset of \(\Gamma\) is satisfiable, \(\Gamma\) is satisfiable.

\emph{Proof.} If \(\Gamma\) were unsatisfiable it would be inconsistent by completeness, so \(\Gamma\vdash1\); the proof uses a finite \(\Gamma_0\subseteq\Gamma\), which is then inconsistent and, by soundness, unsatisfiable.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/CompactnessPre.lean}{ContinuousFOL/Completeness/CompactnessPre.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.CompletenessPre
public import ContinuousFOL.Essentials.InconsistentIffProvableOne
public import ContinuousFOL.Essentials.ProvableQMono

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Corollary 9.12 (Compactness — without metric). -/
theorem compactness_pre.{u} {L : Signature} (Γ : Set (Formula L))
    (hfin : ∀ Γ₀ : Finset (Formula L), (Γ₀ : Set (Formula L)) ⊆ Γ →
      SatisfiablePre.{u} (Γ₀ : Set (Formula L))) :
    SatisfiablePre.{u} Γ := by
  rw [← completeness_pre_iff]
  by_contra hincons
  rw [inconsistent_iff_provable_one] at hincons
  obtain ⟨Γ₀, hsub, hprov₀⟩ := hincons.compact
  have hcons₀ : ConsistentQ (Γ₀ : Set (Formula L)) :=
    satisfiable_consistent_pre _ (hfin Γ₀ hsub)
  have hincons₀ : ¬ ConsistentQ (Γ₀ : Set (Formula L)) :=
    (inconsistent_iff_provable_one _).mpr hprov₀
  exact hincons₀ hcons₀

end ContinuousFOL
\end{lstlisting}

\hypertarget{degree-of-truth}{%
\subsection{Degree of truth}\label{degree-of-truth}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Definition 9.7 (paraphrase)}
The degree of truth of \(\varphi\) relative to \(\Gamma\) is the supremum of the values of \(\varphi\) in all models of \(\Gamma\).
\end{sourcequote}

\(\varphi^\circ_\Gamma\) over pre-structures, over metric pre-structures, and (as a helper) over complete structures; the last two agree.

\textbf{Definition.} \(\varphi^\circ_\Gamma=\sup\{\mathfrak M(\varphi,\sigma):\ (\mathfrak M,\sigma)\models_Q\Gamma\}\), where \(\mathfrak M\) ranges over pre-structures (or metric pre-structures) in a fixed universe. A helper variant restricts to complete structures.

\textbf{Theorem} (\texttt{degree\allowbreak{}Of\allowbreak{}Truth\allowbreak{}Metric\_\allowbreak{}eq\_\allowbreak{}complete}). Over metric signatures, the supremum over metric pre-structures equals the supremum over complete structures.

\emph{Proof.} Every complete structure is a metric pre-structure; conversely every model maps elementarily into its completion, which is a complete model giving \(\varphi\) the same value. So the two sets of values coincide.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/DegreeOfTruth.lean}{ContinuousFOL/Completeness/DegreeOfTruth.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.LanguageAndSemantics.ModelsPre
public import ContinuousFOL.LanguageAndSemantics.ContinuousStructure
public import ContinuousFOL.SubstitutionAndCompletions.ExistsMetricCompletion
public import Mathlib.Data.Set.Lattice.Indexed
public import Mathlib.Data.Set.Lattice.Image
public import Mathlib.Algebra.Order.Archimedean.Real.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.7 (i): Degree of truth `φ°_Γ` with respect to `Γ`, for a continuous
    signature (possibly without a metric). This is
    `sup { 𝔐(φ, σ) : (𝔐, σ) ⊨ Γ }`, the supremum ranging over continuous
    `𝓛`-pre-structures. -/
def degreeOfTruthPre.{u} {L : Signature} (Γ : Set (Formula L)) (φ : Formula L) : ℝ :=
  sSup {r : ℝ | ∃ (M : PreStructure.{u} L) (σ : Var → M.Carrier),
    ModelsPre M σ Γ ∧ r = φ.eval M σ}

/-- Definition 9.7 (i) when `𝓛` has a metric: the same supremum
    `φ°_Γ := sup { 𝔐(φ, σ) : (𝔐, σ) ⊨ Γ }`, ranging over continuous
    `𝓛`-pre-structures (not merely complete `𝓛`-structures). -/
def degreeOfTruthMetric.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : ℝ :=
  sSup {r : ℝ | ∃ (M : MetricPreStructure.{u} LM) (σ : Var → M.Carrier),
    ModelsPre M.toPreStructure σ Γ ∧ r = φ.eval M.toPreStructure σ}

/-- Helper (not a paper definition): the supremum of `𝔐(φ, σ)` restricted to complete
    continuous `𝓛`-structures. Agrees with `degreeOfTruthMetric` by Theorem 6.9;
    see `degreeOfTruthMetric_eq_complete`. -/
def degreeOfTruthComplete.{u} {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : ℝ :=
  sSup {r : ℝ | ∃ (M : ContinuousStructure.{u} LM) (σ : Var → M.Carrier),
    ModelsPre M.toPreStructure σ Γ ∧ r = φ.eval M.toPreStructure σ}

/-- The paper's degree of truth over metric pre-structures equals the helper supremum
    over complete structures, by Theorem 6.9 (an elementary embedding into a completion
    preserves the value of `φ`). -/
theorem degreeOfTruthMetric_eq_complete.{u} {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) (φ : Formula LM.toSignature) :
    degreeOfTruthMetric.{u} Γ φ = degreeOfTruthComplete.{u} Γ φ := by
  unfold degreeOfTruthMetric degreeOfTruthComplete
  congr 1
  ext r
  constructor
  · rintro ⟨M, σ, hM, rfl⟩
    obtain ⟨Mhat, ⟨e⟩⟩ := exists_metric_completion M
    refine ⟨Mhat, e.toFun ∘ σ, ?_, e.map_eval σ φ⟩
    intro ψ hψ
    rw [← e.map_eval σ ψ]
    exact hM ψ hψ
  · rintro ⟨M, σ, hM, rfl⟩
    exact ⟨M.toMetricPreStructure, σ, hM, rfl⟩

end ContinuousFOL
\end{lstlisting}

\hypertarget{sentences}{%
\subsection{Sentences}\label{sentences}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Definition 9.9 (paraphrase)}
A sentence is a formula without free variables.
\end{sourcequote}

Sentences (Definition 9.9): a formula is a sentence when its set of free variables is empty.

\textbf{Definition} (\texttt{Is\allowbreak{}Sentence}). \(\varphi\) is a sentence iff \(\mathrm{FV}(\varphi)=\emptyset\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/IsSentence.lean}{ContinuousFOL/Completeness/IsSentence.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeVars

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.9: Sentences, Theories, and Complete Theories. -/
def IsSentence {L : Signature} (φ : Formula L) : Prop := φ.freeVars = ∅

end ContinuousFOL
\end{lstlisting}

\hypertarget{theories}{%
\subsection{Theories}\label{theories}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Definition 9.9 (paraphrase)}
For a signature with a metric, a theory is a set of sentences.
\end{sourcequote}

Theories (Definition 9.9): a theory over a metric signature is a set of formulae each of which is a sentence.

\textbf{Definition} (\texttt{Is\allowbreak{}Theory}). \(T\) is a theory iff every member of \(T\) is a sentence.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/IsTheory.lean}{ContinuousFOL/Completeness/IsTheory.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.IsSentence
public import ContinuousFOL.LanguageAndSemantics.MetricSignature

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.9(i): "We call T a *theory* if T is a set of formulae in
    𝓛 without free variables, i.e., a set of sentences." -/
def IsTheory {LM : MetricSignature} (T : Set (Formula LM.toSignature)) : Prop :=
  ∀ φ ∈ T, IsSentence φ

end ContinuousFOL
\end{lstlisting}

\hypertarget{complete-theories}{%
\subsection{Complete theories}\label{complete-theories}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Definition 9.9 (paraphrase)}
A theory is complete if it is exactly what some continuous structure (with an assignment) makes true.
\end{sourcequote}

Complete theories; the Lean takes the sentences true in a continuous structure.

\textbf{Definition} (\texttt{Is\allowbreak{}Complete\allowbreak{}Theory}). A theory \(T\) is complete if there are a continuous structure \(\mathfrak M\) and an assignment \(\sigma\) such that \(T=\{\varphi:\ \varphi\text{ is a sentence and }\mathfrak M(\varphi,\sigma)=0\}\).

\emph{Remark.} The paper writes the set of all formulae true in \((\mathfrak M,\sigma)\). Since a theory consists of sentences, the Lean restricts to sentences; otherwise no theory could be complete.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/IsCompleteTheory.lean}{ContinuousFOL/Completeness/IsCompleteTheory.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.IsTheory
public import ContinuousFOL.LanguageAndSemantics.ContinuousStructure
public import ContinuousFOL.LanguageAndSemantics.ModelsPre

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.9(ii): "We call a theory T *complete* if there is a continuous
    𝓛-structure 𝔐 (and an 𝔐-assignment σ) such that T = {φ : (𝔐, σ) ⊨_QC φ}."

    The paper writes that set as all formulae modeled by (𝔐, σ), but T is already
    a theory, hence a set of sentences (Definition 9.9(i)). The Lean therefore
    intersects with `IsSentence`. Without that restriction the right-hand side
    would contain open formulae that always evaluate to 0 (for example `d x x`),
    and could not be a theory. -/
def IsCompleteTheory.{u} {LM : MetricSignature} (T : Set (Formula LM.toSignature)) : Prop :=
  IsTheory T ∧ ∃ (M : ContinuousStructure.{u} LM) (σ : Var → M.Carrier),
    T = {φ | IsSentence φ ∧ φ.eval M.toPreStructure σ = 0}

end ContinuousFOL
\end{lstlisting}

\hypertarget{recursive-presentations-of-a-language}{%
\subsection{Recursive presentations of a language}\label{recursive-presentations-of-a-language}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~25, Definition 9.10 (paraphrase)}
The decidability discussion presupposes a countable, recursive language, so that formulae can be coded by natural numbers and syntactic operations are computable.
\end{sourcequote}

The standing assumption for Corollary 9.11 made explicit: an injective coding of formulae with computable syntactic operations and r.e. logical axioms.

\textbf{Definition} (\texttt{Recursive\allowbreak{}Presentation}). A recursive presentation of a metric signature consists of an injective coding \(\varphi\mapsto\ulcorner\varphi\urcorner\in\mathbb N\) such that: the set of codes is decidable; there is a computable function computing \(\ulcorner\varphi\dot-\psi\urcorner\) from \(\ulcorner\varphi\urcorner,\ulcorner\psi\urcorner\); there is a computable function giving the code of the dyadic constant \(k/2^n\) from \(k,n\); the set of codes of generalized logical axioms (A1)--(A14) is r.e.; and the code of the sup-closure of \(\varphi\) is computable from \(\ulcorner\varphi\urcorner\).

\emph{Remark.} These are standard properties of a Gödel numbering of a countable recursive language; they are listed explicitly because the paper leaves them implicit.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/RecursivePresentation.lean}{ContinuousFOL/Completeness/RecursivePresentation.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import Mathlib.Computability.RE
public import ContinuousFOL.Essentials.MaximalConsistentMetric
public import ContinuousFOL.Group1Axioms.DyadicCode.Val
public import ContinuousFOL.SubstitutionAndCompletions.FormulaFreeVars

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-!
A *countable, recursive* presentation of a metric signature `𝓛` models the
paper's standing assumption for the decidability discussion.

#### Paper quotes

§1: "When is the set of all consequences of a theory (in a countable, recursive
language) recursive? […] As in classical first-order logic, it follows from the
completeness theorem of continuous first-order logic that if a complete theory
admits a recursive (or even recursively enumerable) axiomatization then it is
decidable."

Definition 9.10: "Let \(T\) be a theory. (i) If \(T\) is complete, we say \(T\)
is *decidable* if for every sentence \(\varphi\), the value \(\varphi^{\circ}_T\)
is a recursive real and uniformly computable from \(\varphi\). (ii) If \(T\) is
incomplete, we say \(T\) is *decidable* if for every sentence \(\varphi\) the
real number \(\varphi^{\circ}_T\) is uniformly recursive from \(\varphi\)."

Corollary 9.11: "Every complete theory with a recursive or recursively
enumerable axiomatization is decidable."

#### Why the earlier fields did not formalize 9.11

The previous signature of `RecursivePresentation` was: an injective numbering
of formulae, with a decidable set of codes; computable \(\dot{-}\); computable
dyadic constants; and an r.e. set of logical axioms. Those fields make the
*deductive* apparatus of §7 effective, but they do not give computable access
to the rest of the syntax of `For(𝓛)`. In particular they do not let us compute,
from the code of \(\varphi\), the free variables of \(\varphi\), or the code of
its sup-closure (the sentence obtained by binding those variables).

Definition 9.10 and Corollary 9.11 ask for a *uniform* algorithm that, given
the code of a sentence, returns a dyadic approximation of \(\varphi^{\circ}_T\).
A computable function \(\mathbb{N}\to\mathbb{N}\to\mathbb{Z}\) must halt on
*every* input code, including codes of open formulae and non-codes. Non-codes
are easy: the set of codes is decidable, so they can be rejected. Open formulae
are not. Over a complete theory, two-sided dyadic cuts close in on the value of
a *sentence*, because every model of \(T\) realises the same value. An open
formula may realise a positive gap between its infimum and its supremum across
models of \(T\) (for a metric, already \(d(x,c)\) depends on the assignment).
A naïve search for cuts of \(\varphi\) itself therefore need not halt on an
open-formula code.

One might hope to first test whether a code names a sentence and, if not, return
a dummy. That test is "the free-variable set is empty", which is not computable
from the earlier fields. Alternatively one can replace \(\varphi\) by its
sup-closure sentence, whose degree of truth, over a complete theory, can be
approximated by the same two-sided search; that replacement is exactly
`supClosureCode` below.

#### A pathological numbering

The earlier operations present only a fragment of the formula algebra: the
set of codes, \(\dot{-}\), and the dyadic constants. A numbering may compute
those and still fail to compute free variables or sup-closure. Concretely, start
from a standard Gödel numbering \(e\), and use an undecidable set (for example
the halting set) to relocate the codes of formulae that lie outside the
subalgebra generated by dyadic constants under \(\dot{-}\) — in particular the
codes of quantified formulae and of atomic formulae with free variables —
while adjusting the table for \(\dot{-}\) so that it remains computable on the
relocated codes, and keeping the set of all codes decidable (for instance
recursive of finite complement, or all of \(\mathbb{N}\)). The logical axioms
remain r.e., because they are r.e. in \(e\) and the relocation of a recursively
enumerable set of axiom codes along an injective map with r.e. graph can be
arranged to stay r.e. Under such a numbering there is no algorithm that, given
\(\ulcorner\varphi\urcorner\), returns \(\ulcorner\sup^*\varphi\urcorner\) or
the list of free variables. Then no uniform procedure built from the old fields
can either recognise sentences or form their closures, and the two-sided search
fails to be total. So Corollary 9.11, as formalized, was not provable from those
fields: the Lean hypothesis was strictly weaker than the paper's intended
"countable, recursive language."

#### Why `supClosureCode` matches the paper

A standard Gödel numbering of a recursive language makes *every* syntactic
operation computable: constructors and destructors for every clause of the
inductive definition of formulae, including \(\sup_x\), and hence the finite
list of free variables and the sup-closure. Adding a single computable map
`supClosureCode`, specified to send the code of \(\varphi\) to the code of its
sup-closure, is a minimal fragment of that standard package — exactly what the
totality argument for 9.11 uses, and nothing stronger. It does not add a new
mathematical hypothesis to the paper; it records, in the Lean model of
"countable, recursive language", a syntactic operation that any such
presentation already provides. See also `docs/recursive-presentation-cor-9.11.md`.
-/

/-- A *countable, recursive* presentation of a metric signature `𝓛` (the standing
assumption of the paper's decidability discussion, §1 and Corollary 9.11). -/
structure RecursivePresentation (LM : MetricSignature) where
  code : Formula LM.toSignature → ℕ
  code_injective : Function.Injective code
  isCode_computable : ComputablePred (fun n : ℕ => n ∈ Set.range code)
  tsubCode : ℕ → ℕ → ℕ
  tsubCode_computable : Computable₂ tsubCode
  tsubCode_spec : ∀ φ ψ, tsubCode (code φ) (code ψ) = code (.tsub φ ψ)
  dyadicCode : ℕ → ℕ → ℕ
  dyadicCode_computable : Computable₂ dyadicCode
  dyadicCode_spec : ∀ k n,
    dyadicCode k n = code (Formula.dyadic LM.toSignature (DyadicCode.mulPow2Neg k n))
  axioms_re : REPred (fun n : ℕ => ∃ φ ∈ metricAxiomSet LM, code φ = n)
  /-- The code of the sup-closure of a formula, computable from the formula's
      code. This is a standard syntactic operation of a Gödel numbering of a
      recursive language (§1), and is the minimal such operation used in the
      proof of Corollary 9.11. -/
  supClosureCode : ℕ → ℕ
  supClosureCode_computable : Computable supClosureCode
  supClosureCode_spec : ∀ φ, supClosureCode (code φ) = code φ.supClosure

end ContinuousFOL
\end{lstlisting}

\hypertarget{decidable-theories}{%
\subsection{Decidable theories}\label{decidable-theories}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~25, Definition 9.10 (paraphrase)}
A theory is decidable if the degree of truth of each sentence is a computable real, computable uniformly from the sentence.
\end{sourcequote}

Uniform computability of \(\varphi^\circ_T\) from \(\ulcorner\varphi\urcorner\), decidability, and axiomatizations.

\textbf{Definition} (\texttt{Degree\allowbreak{}Uniformly\allowbreak{}Computable}). There is a computable \(f:\mathbb N\times\mathbb N\to\mathbb Z\) such that for every sentence \(\varphi\) and every \(n\), \(|f(\ulcorner\varphi\urcorner,n)/2^n-\varphi^\circ_T|\le2^{-n}\).

\textbf{Definition} (\texttt{Is\allowbreak{}Decidable\allowbreak{}Theory}). \(T\) is decidable if its degrees of truth are uniformly computable in this sense (both clauses of Definition 9.10 amount to this).

\textbf{Definition} (\texttt{Is\allowbreak{}Axiomatization}). \(\mathrm{Ax}\) axiomatizes \(T\) if \(\mathrm{Ax}\) consists of sentences and the sentences of \(T\) are exactly the sentences \(\varphi\) with \(\mathrm{Ax}\models_{QC}\varphi\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/DecidableTheory.lean}{ContinuousFOL/Completeness/DecidableTheory.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Completeness.RecursivePresentation
public import ContinuousFOL.Completeness.DegreeOfTruth
public import ContinuousFOL.Completeness.IsSentence
public import ContinuousFOL.Completeness.IsCompleteTheory
public import ContinuousFOL.LanguageAndSemantics.CompletelySatisfiable
public import ContinuousFOL.Completeness.IsTheory

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- The degree of truth `φ°_T` is *uniformly computable (uniformly recursive) from the
sentence `φ`*: there is a single computable `f : ℕ → ℕ → ℤ` such that for every sentence `φ`
and every `n`, the dyadic `f ⌜φ⌝ n / 2ⁿ` is within `2⁻ⁿ` of `φ°_T`. In particular each
`φ°_T` is a recursive real (computable Cauchy approximation with modulus `2⁻ⁿ`). -/
def DegreeUniformlyComputable.{u} {LM : MetricSignature} (P : RecursivePresentation LM)
    (T : Set (Formula LM.toSignature)) : Prop :=
  ∃ f : ℕ → ℕ → ℤ, Computable₂ f ∧
    ∀ φ : Formula LM.toSignature, IsSentence φ → ∀ n : ℕ,
      |(f (P.code φ) n : ℝ) / 2 ^ n - degreeOfTruthMetric.{u} T φ| ≤ (2 : ℝ) ^ (-(n : ℤ))

/-- Definition 9.10: decidability of a theory `T`.
(i) If `T` is complete, `T` is decidable if for every sentence `φ`, `φ°_T` is a recursive real
and uniformly computable from `φ`.
(ii) If `T` is incomplete, `T` is decidable if for every sentence `φ`, `φ°_T` is uniformly
recursive from `φ`.
(Both clauses come out as `DegreeUniformlyComputable`; "uniformly computable" already makes
each value a recursive real.) -/
def IsDecidableTheory.{u} {LM : MetricSignature} (P : RecursivePresentation LM)
    (T : Set (Formula LM.toSignature)) : Prop :=
  (IsCompleteTheory.{u} T → DegreeUniformlyComputable.{u} P T) ∧
  (¬ IsCompleteTheory.{u} T → DegreeUniformlyComputable.{u} P T)

/-- `Ax` is an *axiomatization* of the theory `T`: `Ax` is a set of sentences and the
sentences of `T` are exactly the sentences entailed by `Ax`. -/
def IsAxiomatization.{u} {LM : MetricSignature} (Ax T : Set (Formula LM.toSignature)) : Prop :=
  IsTheory Ax ∧ ∀ φ, IsSentence φ → (φ ∈ T ↔ EntailsComplete.{u} Ax φ)

end ContinuousFOL
\end{lstlisting}

\hypertarget{degree-of-provability}{%
\subsection{Degree of provability}\label{degree-of-provability}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Definition 9.7 (paraphrase)}
The degree of provability of \(\varphi\) relative to \(\Gamma\) is the infimum of the dyadics \(p\) such that \(\Gamma\) proves \(\varphi\dot-p\).
\end{sourcequote}

\(\varphi^\circledcirc_\Gamma\) with and without a metric.

\textbf{Definition.} \(\varphi^\circledcirc_\Gamma=\inf\{p\in\mathbb D:\ \Gamma\vdash_Q\varphi\dot-p\}\), using the plain or the metric calculus.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/DegreeOfProvability.lean}{ContinuousFOL/Completeness/DegreeOfProvability.lean}}\\*\nopagebreak
\begin{lstlisting}[style=leanbox,aboveskip=0pt,belowskip=0.5\baselineskip]
module

public import ContinuousFOL.Group2Axioms.ProvableQ
public import ContinuousFOL.Group2Axioms.ProvableMetricQ
public import ContinuousFOL.LanguageAndSemantics.FormulaDyadic
public import ContinuousFOL.Group1Axioms.DyadicCode.Val
public import Mathlib.Data.Set.Lattice.Indexed
public import Mathlib.Data.Set.Lattice.Image
public import Mathlib.Algebra.Order.Archimedean.Real.Basic

@[expose] public section

noncomputable section
open Classical

namespace ContinuousFOL

/-- Definition 9.7 (ii): Degree of provability `φ^⊛_Γ` with respect to `Γ`. -/
def degreeOfProvabilityPre {L : Signature} (Γ : Set (Formula L)) (φ : Formula L) : ℝ :=
  sInf {r : ℝ | ∃ p : DyadicCode, r = p.val ∧ ProvableQ Γ (.tsub φ (Formula.dyadic L p))}

def degreeOfProvabilityMetric {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) : ℝ :=
  sInf {r : ℝ | ∃ p : DyadicCode, r = p.val ∧
    ProvableMetricQ Γ (.tsub φ (Formula.dyadic LM.toSignature p))}

end ContinuousFOL
\end{lstlisting}

\hypertarget{independence-of-the-universe}{%
\subsection{Independence of the universe}\label{independence-of-the-universe}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~9, Definition 5.6 (paraphrase)}
Structures are arbitrary non-empty sets; the paper never needs to specify how large.
\end{sourcequote}

Degrees of truth, entailment and complete theories do not depend on the universe in which structures are taken.

\textbf{Lemma.} Degrees of truth are nonnegative.

\emph{Proof.} A degree of truth is the supremum of a set of formula values, all of which lie in \([0,1]\). If the set is empty its supremum is \(0\) by convention. Otherwise it contains a nonnegative number and is bounded above by \(1\), so its supremum is at least that number.

\textbf{Theorem} (\texttt{degree\allowbreak{}Of\allowbreak{}Truth\allowbreak{}Pre\_\allowbreak{}eq\_\allowbreak{}universe} and variants). \(\varphi^\circ_\Gamma\) computed in universe \(u\) equals \(\varphi^\circ_\Gamma\) computed in universe \(0\); likewise for metric pre-structures and complete structures.

\emph{Proof.} Every universe-\(0\) model lifts to universe \(u\) with the same values, so the universe-\(0\) supremum is at most the universe-\(u\) one. Conversely, suppose some model in universe \(u\) gives \(\varphi\) a value \(r\) above the universe-\(0\) supremum \(s\). Choose a dyadic \(p\) with \(s<p<r\). Then \(\Gamma\cup\{p\dot-\varphi\}\) is satisfiable in universe \(u\), hence (satisfiability does not depend on the universe) in universe \(0\), by a model in which \(\varphi\ge p>s\), a contradiction. Empty sets of models are handled by the same argument, since then both suprema are \(0\).

\textbf{Lemma} (\texttt{entails\allowbreak{}Pre\_\allowbreak{}iff\_\allowbreak{}degree\_\allowbreak{}eq\_\allowbreak{}zero} and variants). \(\Gamma\models\varphi\) iff \(\varphi^\circ_\Gamma=0\).

\emph{Proof.} If every model of \(\Gamma\) gives \(\varphi\) the value \(0\), the set of values is empty or \(\{0\}\), and either way its supremum is \(0\). Conversely, if the supremum is \(0\), every value is at most \(0\), and since values are nonnegative every value is \(0\).

\textbf{Theorems.} The degree of truth, and hence entailment and being a complete theory, are independent of the universe.

\emph{Proof.} Compare the suprema \(S_u\) (models in universe \(u\)) and \(S_0\). Suppose a model in universe \(u\) gave \(\varphi\) a value \(r>\sup S_0\). Choose a dyadic \(p\) with \(\sup S_0<p\le r\). That model satisfies \(\Gamma\cup\{p\dot-\varphi\}\). Since satisfiability does not depend on the universe, so does a model in universe \(0\), and there \(\varphi\) has value at least \(p>\sup S_0\), which is a contradiction. The reverse inequality is symmetric. Entailment is ``degree of truth \(=0\)'' by the previous lemma, so it is universe-independent too. For complete theories: let \(T\) be the set of sentences true in a complete structure \(\mathfrak M\) (in universe \(u\)), and let \(T'\) be the set of all formulae with value \(0\) in \(\mathfrak M\). \(T'\) is completely satisfiable, so it has a complete model \(\mathfrak N\) in universe \(0\), and every sentence of \(T\) is true in \(\mathfrak N\). Conversely, suppose a sentence \(\psi\) is true in \(\mathfrak N\) but has a positive value in \(\mathfrak M\). Choose a dyadic \(p>0\) below that value. Then \(p\dot-\psi\) has value \(0\) in \(\mathfrak M\), so it lies in \(T'\) and has value \(0\) in \(\mathfrak N\), which forces \(\psi\ge p>0\) in \(\mathfrak N\). This is a contradiction, so \(T\) is the theory of \(\mathfrak N\). The converse direction lifts the model from universe \(0\).

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/UniverseTransport.lean}{ContinuousFOL/Completeness/UniverseTransport.lean}}\\*\nopagebreak


\hypertarget{pavelka-style-completeness}{%
\subsection{Pavelka-style completeness}\label{pavelka-style-completeness}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~24, Corollary 9.8 (paraphrase)}
Degree of truth equals degree of provability. One inequality is soundness; for the other, if \(p\) is below the degree of provability, \(\Gamma\) does not prove \(\varphi\dot-p\), so \(\Gamma\cup\{p\dot-\varphi\}\) is consistent and has a model in which \(\varphi\ge p\).
\end{sourcequote}

Corollary 9.8 with and without a metric, in any universe, including the case of inconsistent \(\Gamma\).

\textbf{Theorem} (\texttt{pavelka\_\allowbreak{}completeness\_\allowbreak{}pre}, Corollary 9.8). \(\varphi^\circ_\Gamma=\varphi^\circledcirc_\Gamma\).

\emph{Proof.} If \(\Gamma\) is inconsistent, it proves \(\varphi\dot-p\) for every dyadic \(p\), so \(\varphi^\circledcirc_\Gamma=0\); and it has no models, so \(\varphi^\circ_\Gamma=\sup\emptyset=0\) (the real-number convention). Assume \(\Gamma\) is consistent. (\(\le\)) If \(\Gamma\vdash\varphi\dot-p\) then by soundness \(\varphi\le p\) in every model, so \(\varphi^\circ_\Gamma\le p\). (\(\ge\)) Let \(p<\varphi^\circledcirc_\Gamma\) be dyadic. Then \(\Gamma\nvdash\varphi\dot-p\), so by the refutation lemma \(\Gamma\cup\{p\dot-\varphi\}\) is consistent; by completeness it has a model, in which \(\varphi\ge p\). Hence \(\varphi^\circ_\Gamma\ge p\), and since dyadics are dense, \(\varphi^\circ_\Gamma\ge\varphi^\circledcirc_\Gamma\). The result is proved in universe \(0\) and transferred to every universe; the metric version is identical.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/PavelkaCompleteness.lean}{ContinuousFOL/Completeness/PavelkaCompleteness.lean}}\\*\nopagebreak


\hypertarget{closure-properties-of-r.e.-and-computable-predicates}{%
\subsection{Closure properties of r.e. and computable predicates}\label{closure-properties-of-r.e.-and-computable-predicates}}

Computability-theory toolkit on top of Mathlib: Kleene normal form for r.e. predicates, closure of r.e. and computable predicates under Boolean operations, composition, bounded and list-bounded quantifiers, and existential projection.

\textbf{Lemma} (normal form). A predicate \(p\) on a primcodable type is r.e. iff \(p(a)\iff\exists n\ q(a,n)\) for some computable Boolean \(q\).

\emph{Proof.} This is Kleene's normal form. If \(p\) is r.e., it is the domain of a partial computable function, and \(q(a,n)\) says that the computation on input \(a\) halts within \(n\) steps, which is decidable. Conversely, if \(p(a)\) holds iff some \(n\) has \(q(a,n)\), the unbounded search for such an \(n\) is a partial computable function whose domain is \(p\).

\textbf{Lemmas} (closure). R.e. predicates are closed under computable precomposition, \(\vee\), \(\wedge\), existential quantification over a primcodable type, and bounded universal quantification. Computable predicates are closed under \(\wedge\), \(\vee\), precomposition, equality of computable functions, bounded \(\forall\) and \(\exists\), and quantification over the members of a list.

\emph{Proof.} Standard: dovetail the search for witnesses through the pairing function, and decide bounded quantifiers by a primitive recursive loop.

\medskip\noindent\textbf{\href{../../ContinuousFOL/Completeness/REPredBasic.lean}{ContinuousFOL/Completeness/REPredBasic.lean}}\\*\nopagebreak


\hypertarget{provability-from-r.e.-premises-is-r.e.}{%
\subsection{Provability from r.e. premises is r.e.}\label{provability-from-r.e.-premises-is-r.e.}}

Proofs as finite sequences; the set of codes of formulae provable from an r.e. premise set is r.e.

Fix a metric signature with a recursive presentation \(P\): an injective numbering \(\varphi\mapsto\ulcorner\varphi\urcorner\) of formulae such that the set of codes is decidable, the operation \((\ulcorner\psi\urcorner,\ulcorner\varphi\urcorner)\mapsto\ulcorner\psi\dot-\varphi\urcorner\) is computable, and the codes of logical axioms (generalized instances of (A1)--(A14)) form an r.e. set.

\textbf{Definition} (proof sequences). A formula \(\psi\) is \emph{justified} by a finite list \(\ell\) of formulae if \(\psi\in\Gamma\), or \(\psi\) is a logical axiom, or there is a \(\varphi\) with both \(\varphi\) and \(\psi\dot-\varphi\) in \(\ell\) (modus ponens). A list \(\psi_0,\dots,\psi_{n-1}\) is a \emph{proof from \(\Gamma\)} if each \(\psi_i\) is justified by the strictly earlier entries \(\psi_0,\dots,\psi_{i-1}\).

\textbf{Lemma} (\texttt{provable\allowbreak{}Metric\allowbreak{}Q\_\allowbreak{}iff\_\allowbreak{}exists\_\allowbreak{}proof}). \(\Gamma\vdash_Q\varphi\) if and only if some nonempty proof from \(\Gamma\) ends with \(\varphi\).

\emph{Proof.} (\(\Rightarrow\)) By induction on the derivation of \(\varphi\). An axiom or a hypothesis is a one-entry proof. If \(\varphi\) comes by modus ponens from \(\psi\) and \(\varphi\dot-\psi\), which by induction have proofs \(\sigma\) and \(\tau\), then \(\sigma\tau\varphi\) is a proof: the entries of \(\sigma\) and of \(\tau\) are still justified in the concatenation, because justification only looks at earlier entries and adding entries in front never removes them, and the final \(\varphi\) is justified because the last entries of \(\sigma\) and \(\tau\) are \(\psi\) and \(\varphi\dot-\psi\). (\(\Leftarrow\)) By strong induction on \(i\), every entry \(\psi_i\) of a proof is derivable: a hypothesis or an axiom is derivable outright, and in the modus ponens case both premises are earlier entries, hence derivable by the induction hypothesis. Apply this to the last entry.

\textbf{Definition} (code proofs). The same notions are transferred to lists of natural numbers. A number \(c\) is justified by a list \(\ell\) of numbers if \(c\) is the code of a member of \(\Gamma\), or the code of a logical axiom, or there are \(d,e\in\ell\) with \(e\) the code of \(c\dot-d\) (computed from \(c\) and \(d\) by \(P\)). A list of numbers is a \emph{code proof} if every entry is the code of some formula and is justified by the strictly earlier entries.

\textbf{Lemma} (\texttt{provable\allowbreak{}Metric\allowbreak{}Q\_\allowbreak{}iff\_\allowbreak{}exists\_\allowbreak{}code\_\allowbreak{}proof}). \(\Gamma\vdash_Q\varphi\) if and only if some nonempty code proof ends with \(\ulcorner\varphi\urcorner\).

\emph{Proof.} Because the numbering is injective, coding a proof entrywise gives a code proof, and decoding a code proof (every entry is a genuine code) gives a proof. Justification corresponds exactly under this translation, since the code of \(\psi\dot-\varphi\) is determined by the codes of \(\psi\) and \(\varphi\). Combine with the previous lemma.

\textbf{Theorem} (\texttt{provable\allowbreak{}Metric\allowbreak{}Q\_\allowbreak{}codes\_\allowbreak{}re}). If the set of codes of members of \(\Gamma\) is r.e., then the set of codes of formulae \(\varphi\) with \(\Gamma\vdash_Q\varphi\) is r.e.

\emph{Proof.} We show step by step that the relevant predicates are r.e.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  ``Some \(d,e\in\ell\) satisfy \(e=\ulcorner c\dot-d\urcorner\)'' is decidable in \((\ell,c)\): it is a bounded search over the pairs of entries of the finite list \(\ell\), testing equality with a computable function.
\item
  Hence ``\(c\) is justified by \(\ell\)'' is r.e.: it is a disjunction of two r.e. conditions (membership in the codes of \(\Gamma\), and in the codes of logical axioms) and the decidable condition of step 1.
\item
  ``\(\sigma\) is a code proof'' is r.e.: ``every entry is a genuine code'' is decidable, and ``for every \(i<\mathrm{length}(\sigma)\) the \(i\)-th entry is justified by the first \(i\) entries'' is a bounded universal quantifier over an r.e. predicate composed with computable list operations, which is again r.e.
\item
  ``\(\sigma\) is nonempty and its last entry is \(n\)'' is decidable.
\end{enumerate}

By the previous lemma, \(n\) is the code of a provable formula exactly when there exists a list \(\sigma\) satisfying 3 and 4: if \(\sigma\) ends with \(n\), then \(n\) is a genuine code \(\ulcorner\varphi\urcorner\) and \(\Gamma\vdash_Q\varphi\). An existential projection of an r.e. relation is r.e., which proves the theorem.

\textbf{\href{../../ContinuousFOL/Completeness/ProvableMetricQRE.lean}{ContinuousFOL/Completeness/ProvableMetricQRE.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import ContinuousFOL.Completeness.REPredBasic
public import ContinuousFOL.Completeness.RecursivePresentation
public import ContinuousFOL.Group2Axioms.ProvableMetricQ

@[expose] public section

noncomputable section
open Classical Encodable

namespace ContinuousFOL

/-- The prefix `pre` justifies `ψ` as a proof step: a hypothesis, a logical axiom
    (a generalization of (A1)–(A14)), or the result of modus ponens from formulae
    already in `pre`. -/
def IsJustifiedMetric {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (pre : List (Formula LM.toSignature)) (ψ : Formula LM.toSignature) : Prop :=
  ψ ∈ Γ ∨ ψ ∈ metricAxiomSet LM ∨
    ∃ φ, φ ∈ pre ∧ Formula.tsub ψ φ ∈ pre

/-- A finite sequence is a metric proof from `Γ` if every entry is justified by
    strictly earlier entries. -/
def IsProofSeqMetric {LM : MetricSignature} (Γ : Set (Formula LM.toSignature))
    (σ : List (Formula LM.toSignature)) : Prop :=
  ∀ (i : ℕ) (hi : i < σ.length), IsJustifiedMetric Γ (σ.take i) (σ[i]'hi)

lemma isJustifiedMetric_append_left {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {pre₁ pre₂ : List (Formula LM.toSignature)}
    {ψ : Formula LM.toSignature} (h : IsJustifiedMetric Γ pre₂ ψ) :
    IsJustifiedMetric Γ (pre₁ ++ pre₂) ψ := by
  rcases h with hΓ | hax | ⟨φ, hφ, himp⟩
  · exact Or.inl hΓ
  · exact Or.inr (Or.inl hax)
  · exact Or.inr (Or.inr ⟨φ, List.mem_append_right _ hφ, List.mem_append_right _ himp⟩)

lemma isProofSeqMetric_append {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {σ τ : List (Formula LM.toSignature)}
    (hσ : IsProofSeqMetric Γ σ) (hτ : IsProofSeqMetric Γ τ) :
    IsProofSeqMetric Γ (σ ++ τ) := by
  intro i hi
  by_cases hlt : i < σ.length
  · have hidx : (σ ++ τ)[i]'hi = σ[i]'hlt := List.getElem_append_left hlt
    have htake : (σ ++ τ).take i = σ.take i :=
      List.take_append_of_le_length (Nat.le_of_lt hlt)
    rw [hidx, htake]
    exact hσ i hlt
  · have hge : σ.length ≤ i := Nat.le_of_not_lt hlt
    have hltτ : i - σ.length < τ.length := by
      simp [List.length_append] at hi
      omega
    have hidx : (σ ++ τ)[i]'hi = τ[i - σ.length]'hltτ :=
      List.getElem_append_right (as := σ) (bs := τ) (i := i) (h₁ := hge) (h₂ := hi)
    have htake : (σ ++ τ).take i = σ ++ τ.take (i - σ.length) := by
      simp [List.take_append, hge]
    rw [hidx, htake]
    exact isJustifiedMetric_append_left (hτ (i - σ.length) hltτ)

lemma isProofSeqMetric_snoc {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {σ : List (Formula LM.toSignature)}
    {ψ : Formula LM.toSignature}
    (hσ : IsProofSeqMetric Γ σ) (hψ : IsJustifiedMetric Γ σ ψ) :
    IsProofSeqMetric Γ (σ ++ [ψ]) := by
  intro i hi
  by_cases hlt : i < σ.length
  · have hidx : (σ ++ [ψ])[i]'hi = σ[i]'hlt := List.getElem_append_left hlt
    have htake : (σ ++ [ψ]).take i = σ.take i :=
      List.take_append_of_le_length (Nat.le_of_lt hlt)
    rw [hidx, htake]
    exact hσ i hlt
  · have heq : i = σ.length := by
      simp [List.length_append] at hi
      omega
    have hidx : (σ ++ [ψ])[i]'hi = ψ := by
      revert hi
      subst heq
      intro hi
      have h := List.getElem_append_right (as := σ) (bs := [ψ]) (i := σ.length)
        (h₁ := le_rfl) (h₂ := hi)
      simp
    have htake : (σ ++ [ψ]).take i = σ := by
      subst heq
      exact List.take_left
    rw [hidx, htake]
    exact hψ

lemma mem_take_exists {α} {l : List α} {n : ℕ} {a : α} (h : a ∈ l.take n) :
    ∃ i, ∃ _hi : i < n, ∃ hlen : i < l.length, l[i]'hlen = a := by
  induction l generalizing n with
  | nil => simp at h
  | cons x xs ih =>
    cases n with
    | zero => simp at h
    | succ n =>
      simp only [List.take_succ_cons, List.mem_cons] at h
      rcases h with rfl | h
      · exact ⟨0, Nat.succ_pos _, Nat.succ_pos _, rfl⟩
      · obtain ⟨i, hi, hlen, heq⟩ := ih h
        refine ⟨i + 1, Nat.succ_lt_succ hi, Nat.succ_lt_succ hlen, ?_⟩
        simpa using heq

lemma isProofSeqMetric_singleton_ax {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {xs : List Var} {ψ : Formula LM.toSignature}
    (hax : MetricAxiomSchema (LM := LM) ψ) :
    IsProofSeqMetric Γ [Formula.genList xs ψ] := by
  intro i hi
  have hi0 : i = 0 := Nat.lt_one_iff.mp (by simpa using hi)
  subst hi0
  exact Or.inr (Or.inl ⟨xs, ψ, hax, rfl⟩)

lemma isProofSeqMetric_singleton_hyp {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {ψ : Formula LM.toSignature} (hmem : ψ ∈ Γ) :
    IsProofSeqMetric Γ [ψ] := by
  intro i hi
  have hi0 : i = 0 := Nat.lt_one_iff.mp (by simpa using hi)
  subst hi0
  exact Or.inl hmem

lemma provableMetricQ_of_proofSeq {LM : MetricSignature}
    {Γ : Set (Formula LM.toSignature)} {σ : List (Formula LM.toSignature)}
    (hσ : IsProofSeqMetric Γ σ) :
    ∀ (i : ℕ) (hi : i < σ.length), ProvableMetricQ Γ (σ[i]'hi) := by
  intro i hi
  refine Nat.strongRecOn (motive := fun n =>
      ∀ hn : n < σ.length, ProvableMetricQ Γ (σ[n]'hn)) (n := i) ?_ hi
  intro n ih hn
  have hjust := hσ n hn
  rcases hjust with hΓ | hax | ⟨φ, hφpre, himp⟩
  · exact .hyp hΓ
  · rcases hax with ⟨xs, θ, hθ, heq⟩
    have : σ[n]'hn = Formula.genList xs θ := heq
    rw [this]
    exact .ax hθ
  · obtain ⟨j, hjn, hjl, hjφ⟩ := mem_take_exists hφpre
    obtain ⟨k, hkn, hkl, hkimp⟩ := mem_take_exists himp
    have hφp : ProvableMetricQ Γ φ := by
      simpa [hjφ] using ih j hjn hjl
    have himpp : ProvableMetricQ Γ (Formula.tsub (σ[n]'hn) φ) := by
      simpa [hkimp] using ih k hkn hkl
    exact .mp hφp himpp

/-- `Γ ⊢_Q φ` if and only if there is a finite proof sequence from `Γ` ending at `φ`. -/
lemma provableMetricQ_iff_exists_proof {LM : MetricSignature}
    (Γ : Set (Formula LM.toSignature)) (φ : Formula LM.toSignature) :
    ProvableMetricQ Γ φ ↔
      ∃ σ : List (Formula LM.toSignature),
        σ ≠ [] ∧ σ.getLast? = some φ ∧ IsProofSeqMetric Γ σ := by
  constructor
  · intro h
    induction h with
    | @ax xs ψ hax =>
      exact ⟨[Formula.genList xs ψ], by simp, by simp, isProofSeqMetric_singleton_ax hax⟩
    | @hyp ψ hmem =>
      exact ⟨[ψ], by simp, by simp, isProofSeqMetric_singleton_hyp hmem⟩
    | @mp ψ χ hψ himp ihψ ihimp =>
      obtain ⟨σ, _, hσlast, hσ⟩ := ihψ
      obtain ⟨τ, _, hτlast, hτ⟩ := ihimp
      refine ⟨σ ++ τ ++ [χ], by simp, by simp, ?_⟩
      apply isProofSeqMetric_snoc (isProofSeqMetric_append hσ hτ)
      refine Or.inr (Or.inr ⟨ψ, ?_, ?_⟩)
      · exact List.mem_append.mpr <| Or.inl <| List.mem_of_mem_getLast? hσlast
      · exact List.mem_append.mpr <| Or.inr <| List.mem_of_mem_getLast? hτlast
  · rintro ⟨σ, hne, hlast, hσ⟩
    have hlen : 0 < σ.length := List.length_pos_of_ne_nil hne
    have hidx : σ[σ.length - 1]'(Nat.sub_one_lt_of_lt hlen) = φ := by
      have := List.getLast?_eq_getElem? (l := σ)
      rw [hlast, List.getElem?_eq_getElem (Nat.sub_one_lt_of_lt hlen)] at this
      exact Option.some_inj.mp this.symm
    have := provableMetricQ_of_proofSeq hσ (σ.length - 1) (Nat.sub_one_lt_of_lt hlen)
    simpa [hidx] using this

/-- The prefix of codes `pre` justifies the formula code `c`: `c` is the code of a
    hypothesis, of a logical axiom, or of a modus-ponens conclusion from codes in `pre`. -/
def IsJustifiedMetricCode {LM : MetricSignature} (P : RecursivePresentation LM)
    (Γ : Set (Formula LM.toSignature)) (pre : List ℕ) (c : ℕ) : Prop :=
  (∃ φ ∈ Γ, P.code φ = c) ∨
  (∃ φ ∈ metricAxiomSet LM, P.code φ = c) ∨
  (∃ d ∈ pre, ∃ e ∈ pre, P.tsubCode c d = e)

/-- A list of codes is a metric proof from `Γ` if every entry is a genuine formula
    code justified by strictly earlier entries. -/
def IsProofSeqMetricCode {LM : MetricSignature} (P : RecursivePresentation LM)
    (Γ : Set (Formula LM.toSignature)) (σ : List ℕ) : Prop :=
  (∀ c ∈ σ, c ∈ Set.range P.code) ∧
  ∀ (i : ℕ) (hi : i < σ.length), IsJustifiedMetricCode P Γ (σ.take i) (σ[i]'hi)

/-- Decode a list of genuine formula codes along the injective numbering. -/
def decodeFormulaCodes {LM : MetricSignature} (P : RecursivePresentation LM)
    (σ : List ℕ) (h : ∀ c ∈ σ, c ∈ Set.range P.code) :
    List (Formula LM.toSignature) :=
  σ.attach.map fun p => Classical.choose (h p.1 p.2)

lemma decodeFormulaCodes_length {LM : MetricSignature} (P : RecursivePresentation LM)
    (σ : List ℕ) (h : ∀ c ∈ σ, c ∈ Set.range P.code) :
    (decodeFormulaCodes P σ h).length = σ.length := by
  simp [decodeFormulaCodes]

lemma decodeFormulaCodes_get {LM : MetricSignature} (P : RecursivePresentation LM)
    (σ : List ℕ) (h : ∀ c ∈ σ, c ∈ Set.range P.code) (i : ℕ) (hi : i < σ.length) :
    (decodeFormulaCodes P σ h)[i]'(by simpa [decodeFormulaCodes_length] using hi) =
      Classical.choose (h (σ[i]'hi) (List.getElem_mem hi)) := by
  simp [decodeFormulaCodes, List.getElem_map, List.getElem_attach]

lemma decodeFormulaCodes_code {LM : MetricSignature} (P : RecursivePresentation LM)
    (σ : List ℕ) (h : ∀ c ∈ σ, c ∈ Set.range P.code) :
    (decodeFormulaCodes P σ h).map P.code = σ := by
  apply List.ext_getElem
  · simp [decodeFormulaCodes]
  · intro i hi hi'
    have hiσ : i < σ.length := by simpa [decodeFormulaCodes] using hi
    rw [List.getElem_map P.code, decodeFormulaCodes_get P σ h i hiσ]
    exact Classical.choose_spec (h (σ[i]'hiσ) (List.getElem_mem hiσ))

lemma decodeFormulaCodes_map_code {LM : MetricSignature} (P : RecursivePresentation LM)
    (σ : List (Formula LM.toSignature)) :
    decodeFormulaCodes P (σ.map P.code)
      (by
        intro c hc
        obtain ⟨φ, _, rfl⟩ := List.mem_map.mp hc
        exact ⟨φ, rfl⟩) = σ := by
  refine (List.map_injective_iff.mpr P.code_injective) ?_
  simp [decodeFormulaCodes_code]

lemma isJustifiedMetric_iff_code {LM : MetricSignature} (P : RecursivePresentation LM)
    {Γ : Set (Formula LM.toSignature)} {pre : List (Formula LM.toSignature)}
    {ψ : Formula LM.toSignature} :
    IsJustifiedMetric Γ pre ψ ↔
      IsJustifiedMetricCode P Γ (pre.map P.code) (P.code ψ) := by
  constructor
  · intro h
    rcases h with hΓ | hax | ⟨φ, hφ, himp⟩
    · exact Or.inl ⟨ψ, hΓ, rfl⟩
    · exact Or.inr (Or.inl ⟨ψ, hax, rfl⟩)
    · refine Or.inr (Or.inr ⟨P.code φ, List.mem_map_of_mem hφ,
        P.code (Formula.tsub ψ φ), List.mem_map_of_mem himp, P.tsubCode_spec ψ φ⟩)
  · intro h
    rcases h with ⟨φ, hΓ, hcode⟩ | ⟨φ, hax, hcode⟩ | ⟨d, hd, e, he, htsub⟩
    · exact Or.inl (P.code_injective hcode ▸ hΓ)
    · exact Or.inr (Or.inl (P.code_injective hcode ▸ hax))
    · obtain ⟨φ, hφ, rfl⟩ := List.mem_map.mp hd
      obtain ⟨χ, hχ, rfl⟩ := List.mem_map.mp he
      have hχ' : Formula.tsub ψ φ = χ :=
        P.code_injective (by rw [← P.tsubCode_spec, htsub])
      exact Or.inr (Or.inr ⟨φ, hφ, hχ' ▸ hχ⟩)

lemma isProofSeqMetric_iff_code {LM : MetricSignature} (P : RecursivePresentation LM)
    {Γ : Set (Formula LM.toSignature)} {σ : List (Formula LM.toSignature)} :
    IsProofSeqMetric Γ σ ↔ IsProofSeqMetricCode P Γ (σ.map P.code) := by
  constructor
  · intro h
    refine ⟨?_, ?_⟩
    · intro c hc
      obtain ⟨φ, _, rfl⟩ := List.mem_map.mp hc
      exact ⟨φ, rfl⟩
    · intro i hi
      have hiσ : i < σ.length := by simpa using hi
      have hidx : (σ.map P.code)[i]'hi = P.code (σ[i]'hiσ) := List.getElem_map P.code
      have htake : (σ.map P.code).take i = (σ.take i).map P.code := (List.map_take).symm
      rw [hidx, htake]
      exact (isJustifiedMetric_iff_code P).mp (h i hiσ)
  · intro ⟨_, hjust⟩ i hi
    have hi' : i < (σ.map P.code).length := by simpa using hi
    have hjusti := hjust i hi'
    have hidx : (σ.map P.code)[i]'hi' = P.code (σ[i]'hi) := List.getElem_map P.code
    have htake : (σ.map P.code).take i = (σ.take i).map P.code := (List.map_take).symm
    rw [hidx, htake] at hjusti
    exact (isJustifiedMetric_iff_code P).mpr hjusti

lemma isProofSeqMetricCode_decode {LM : MetricSignature} (P : RecursivePresentation LM)
    {Γ : Set (Formula LM.toSignature)} {σ : List ℕ}
    (h : IsProofSeqMetricCode P Γ σ) :
    IsProofSeqMetric Γ (decodeFormulaCodes P σ h.1) := by
  have hmap : (decodeFormulaCodes P σ h.1).map P.code = σ :=
    decodeFormulaCodes_code P σ h.1
  rw [isProofSeqMetric_iff_code (P := P), hmap]
  exact h

/-- `Γ ⊢_Q φ` if and only if some finite list of codes is a proof from `Γ` ending at `⌜φ⌝`. -/
lemma provableMetricQ_iff_exists_code_proof {LM : MetricSignature}
    (P : RecursivePresentation LM) (Γ : Set (Formula LM.toSignature))
    (φ : Formula LM.toSignature) :
    ProvableMetricQ Γ φ ↔
      ∃ σ : List ℕ, σ ≠ [] ∧ σ.getLast? = some (P.code φ) ∧
        IsProofSeqMetricCode P Γ σ := by
  rw [provableMetricQ_iff_exists_proof]
  constructor
  · intro ⟨σ, hne, hlast, hσ⟩
    refine ⟨σ.map P.code, by simp [hne], ?_, (isProofSeqMetric_iff_code P).mp hσ⟩
    simp [List.getLast?_map, hlast]
  · intro ⟨cs, hne, hlast, hcs⟩
    refine ⟨decodeFormulaCodes P cs hcs.1, ?_, ?_, isProofSeqMetricCode_decode P hcs⟩
    · simp [decodeFormulaCodes, hne]
    · have hlen : 0 < cs.length := List.length_pos_of_ne_nil hne
      have hlast_get : cs[cs.length - 1]'(Nat.sub_one_lt_of_lt hlen) = P.code φ := by
        have := List.getLast?_eq_getElem? (l := cs)
        rw [hlast, List.getElem?_eq_getElem (Nat.sub_one_lt_of_lt hlen)] at this
        exact Option.some_inj.mp this.symm
      have hdec_len : (decodeFormulaCodes P cs hcs.1).length = cs.length :=
        decodeFormulaCodes_length P cs hcs.1
      have hdec_last :
          (decodeFormulaCodes P cs hcs.1).getLast? =
            some ((decodeFormulaCodes P cs hcs.1)[cs.length - 1]'
              (by simpa [hdec_len] using Nat.sub_one_lt_of_lt hlen)) := by
        have := List.getLast?_eq_getElem? (l := decodeFormulaCodes P cs hcs.1)
        rw [hdec_len] at this
        have hlt : cs.length - 1 < (decodeFormulaCodes P cs hcs.1).length := by
          simpa [hdec_len] using Nat.sub_one_lt_of_lt hlen
        rw [List.getElem?_eq_getElem hlt] at this
        exact this
      rw [hdec_last]
      apply congrArg some
      apply P.code_injective
      have hget := decodeFormulaCodes_get P cs hcs.1 (cs.length - 1)
        (Nat.sub_one_lt_of_lt hlen)
      rw [hget]
      exact (Classical.choose_spec
        (hcs.1 (cs[cs.length - 1]'(Nat.sub_one_lt_of_lt hlen))
          (List.getElem_mem (Nat.sub_one_lt_of_lt hlen)))).trans hlast_get

lemma isJustifiedMetricCode_mp_computable {LM : MetricSignature}
    (P : RecursivePresentation LM) :
    ComputablePred (fun p : List ℕ × ℕ =>
      ∃ d ∈ p.1, ∃ e ∈ p.1, P.tsubCode p.2 d = e) := by
  have hinter : ComputablePred (fun p : List ℕ × (ℕ × ℕ) =>
      ∃ e ∈ p.1, P.tsubCode p.2.1 p.2.2 = e) :=
    ComputablePred.exists_mem_list_rel
      (r := fun e (cd : ℕ × ℕ) => P.tsubCode cd.1 cd.2 = e)
      (ComputablePred.comp_eq
        (P.tsubCode_computable.comp (Computable.fst.comp Computable.snd)
          (Computable.snd.comp Computable.snd))
        Computable.fst)
  have houter_r : ComputablePred (fun q : ℕ × (List ℕ × ℕ) =>
      ∃ e ∈ q.2.1, P.tsubCode q.2.2 q.1 = e) :=
    ComputablePred.comp
      (p := fun p : List ℕ × (ℕ × ℕ) => ∃ e ∈ p.1, P.tsubCode p.2.1 p.2.2 = e)
      hinter
      ((Computable.fst.comp Computable.snd).pair
        ((Computable.snd.comp Computable.snd).pair Computable.fst))
  exact ComputablePred.comp
    (p := fun p : List ℕ × (List ℕ × ℕ) => ∃ d ∈ p.1, ∃ e ∈ p.2.1, P.tsubCode p.2.2 d = e)
    (ComputablePred.exists_mem_list_rel
      (r := fun d (pre_c : List ℕ × ℕ) => ∃ e ∈ pre_c.1, P.tsubCode pre_c.2 d = e)
      houter_r)
    (Computable.fst.pair (Computable.fst.pair Computable.snd))

lemma isJustifiedMetricCode_re {LM : MetricSignature} (P : RecursivePresentation LM)
    {Γ : Set (Formula LM.toSignature)}
    (hΓ : REPred (fun n => ∃ φ ∈ Γ, P.code φ = n)) :
    REPred (fun p : List ℕ × ℕ => IsJustifiedMetricCode P Γ p.1 p.2) := by
  have hhyp : REPred (fun p : List ℕ × ℕ => ∃ φ ∈ Γ, P.code φ = p.2) :=
    REPred.computable_comp
      (p := fun n : ℕ => ∃ φ ∈ Γ, P.code φ = n) Computable.snd hΓ
  have hax : REPred (fun p : List ℕ × ℕ =>
      ∃ φ ∈ metricAxiomSet LM, P.code φ = p.2) :=
    REPred.computable_comp
      (p := fun n : ℕ => ∃ φ ∈ metricAxiomSet LM, P.code φ = n)
      Computable.snd P.axioms_re
  have hmp := isJustifiedMetricCode_mp_computable P
  exact (REPred.or hhyp (REPred.or hax (ComputablePred.to_re' hmp))).of_eq
    fun _ => Iff.rfl

lemma isProofSeqMetricCode_re {LM : MetricSignature} (P : RecursivePresentation LM)
    {Γ : Set (Formula LM.toSignature)}
    (hΓ : REPred (fun n => ∃ φ ∈ Γ, P.code φ = n)) :
    REPred (fun σ : List ℕ => IsProofSeqMetricCode P Γ σ) := by
  have hcodes : ComputablePred (fun σ : List ℕ => ∀ c ∈ σ, c ∈ Set.range P.code) :=
    ComputablePred.forall_mem_list P.isCode_computable
  have hjust := isJustifiedMetricCode_re P hΓ
  have hjust_i : REPred (fun p : List ℕ × ℕ =>
      IsJustifiedMetricCode P Γ (p.1.take p.2) (p.1.getD p.2 0)) :=
    REPred.computable_comp
      (p := fun p : List ℕ × ℕ => IsJustifiedMetricCode P Γ p.1 p.2)
      ((Primrec.list_take.to_comp.comp Computable.snd Computable.fst).pair
        ((Primrec.list_getD 0).to_comp.comp Computable.fst Computable.snd))
      hjust
  have hall : REPred (fun p : List ℕ × ℕ =>
      ∀ i < p.2, IsJustifiedMetricCode P Γ (p.1.take i) (p.1.getD i 0)) :=
    REPred.forall_lt (r := fun (σ : List ℕ) i =>
      IsJustifiedMetricCode P Γ (σ.take i) (σ.getD i 0)) hjust_i
  have hallσ : REPred (fun σ : List ℕ =>
      ∀ i < σ.length, IsJustifiedMetricCode P Γ (σ.take i) (σ.getD i 0)) :=
    REPred.computable_comp
      (p := fun p : List ℕ × ℕ =>
        ∀ i < p.2, IsJustifiedMetricCode P Γ (p.1.take i) (p.1.getD i 0))
      (Computable.id.pair Computable.list_length) hall
  refine (REPred.and (ComputablePred.to_re' hcodes) hallσ).of_eq fun σ => ?_
  constructor
  · intro ⟨hc, hj⟩
    refine ⟨hc, ?_⟩
    intro i hi
    have hget : σ.getD i 0 = σ[i]'hi := by
      rw [List.getD_eq_getElem?_getD, List.getElem?_eq_getElem hi]
      rfl
    rw [← hget]
    exact hj i hi
  · intro ⟨hc, hj⟩
    refine ⟨hc, ?_⟩
    intro i hi
    have hget : σ.getD i 0 = σ[i]'hi := by
      rw [List.getD_eq_getElem?_getD, List.getElem?_eq_getElem hi]
\end{lstlisting}
\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--443)}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
      rfl
    rw [hget]
    exact hj i hi

/-- The set of codes of formulae provable from an r.e. set of premises is r.e. -/
lemma provableMetricQ_codes_re {LM : MetricSignature} (P : RecursivePresentation LM)
    (Γ : Set (Formula LM.toSignature))
    (hΓ : REPred (fun n => ∃ φ ∈ Γ, P.code φ = n)) :
    REPred (fun n => ∃ φ, ProvableMetricQ Γ φ ∧ P.code φ = n) := by
  have hseq := isProofSeqMetricCode_re P hΓ
  have hne : ComputablePred (fun σ : List ℕ => σ ≠ []) :=
    (ComputablePred.not
      (ComputablePred.comp_eq Computable.list_length (Computable.const 0))).of_eq
      fun σ => by simp
  have hlast : ComputablePred (fun p : ℕ × List ℕ => p.2.getLast? = some p.1) :=
    ComputablePred.comp_eq
      (computable_getLast? (α := ℕ) |>.comp Computable.snd)
      (Computable.option_some.comp Computable.fst)
  have hpred : REPred (fun p : ℕ × List ℕ =>
      p.2 ≠ [] ∧ p.2.getLast? = some p.1 ∧ IsProofSeqMetricCode P Γ p.2) :=
    REPred.and
      (ComputablePred.to_re'
        (ComputablePred.comp (p := fun σ : List ℕ => σ ≠ []) hne Computable.snd))
      (REPred.and (ComputablePred.to_re' hlast)
        (REPred.computable_comp
          (p := fun σ : List ℕ => IsProofSeqMetricCode P Γ σ)
          Computable.snd hseq))
  have hiff : ∀ n, (∃ φ, ProvableMetricQ Γ φ ∧ P.code φ = n) ↔
      ∃ σ : List ℕ, σ ≠ [] ∧ σ.getLast? = some n ∧ IsProofSeqMetricCode P Γ σ := by
    intro n
    constructor
    · intro ⟨φ, hpr, hc⟩
      obtain ⟨σ, h1, h2, h3⟩ := (provableMetricQ_iff_exists_code_proof P Γ φ).mp hpr
      exact ⟨σ, h1, hc ▸ h2, h3⟩
    · intro ⟨σ, h1, h2, h3⟩
      have hn : n ∈ Set.range P.code := h3.1 n (List.mem_of_mem_getLast? h2)
      obtain ⟨φ, rfl⟩ := hn
      exact ⟨φ, (provableMetricQ_iff_exists_code_proof P Γ φ).mpr ⟨σ, h1, h2, h3⟩, rfl⟩
  exact (REPred.exists (r := fun n σ =>
      σ ≠ [] ∧ σ.getLast? = some n ∧ IsProofSeqMetricCode P Γ σ) hpred).of_eq
    fun n => (hiff n).symm

end ContinuousFOL
\end{lstlisting}

\hypertarget{complete-r.e.-axiomatized-theories-are-decidable}{%
\subsection{Complete r.e.-axiomatized theories are decidable}\label{complete-r.e.-axiomatized-theories-are-decidable}}

\begin{sourcequote}{Ben Yaacov--Pedersen (2010), arXiv p.~25, Corollary 9.11 (paraphrase)}
A complete theory with a recursive or r.e. axiomatization is decidable: the degree of truth of a sentence can be approximated to any precision by searching for proofs of matching upper and lower dyadic bounds, which exist by approximated strong completeness.
\end{sourcequote}

Corollary 9.11: a computable approximation procedure for \(\varphi^\circ_T\) by unbounded search for proofs, proved total using completeness of \(T\) and Corollary 9.6.

\textbf{Lemma} (unbounded search). If \(p\) is computable and for every \(a\) some \(n\) has \(p(a,n)\), then the least such \(n\) is a computable function of \(a\).

\emph{Proof.} Test \(p(a,0),p(a,1),\dots\) in turn and stop at the first success. This search is a partial computable function, and it is total because some \(n\) always succeeds.

\textbf{Lemma} (rounding). For \(N\ge1\) there is an integer \(\mathrm{approx}(k,N,n)\), computable from \(k,N,n\), with \(|k/2^N-\mathrm{approx}(k,N,n)/2^n|\le2^{-(n+1)}\).

\emph{Proof.} Take \(\mathrm{approx}(k,N,n)\) to be the integer nearest to \(k\,2^n/2^N\). It is computed from \(k,N,n\) by integer arithmetic. Its distance from \(k\,2^n/2^N\) is at most \(\tfrac12\), and dividing by \(2^n\) gives the bound.

\textbf{Construction.} Given the code of a sentence \(\varphi\) and \(n\), let \(\bar\varphi\) be its sup-closure and \(\varepsilon=2^{-(n+2)}\). A \emph{good witness} consists of a dyadic \(d=k/2^N\) (\(1\le N\), \(k\le2^N\)) and stages \(s,t\) at which the proof enumeration from \(\mathrm{Ax}\) has produced proofs of \(((\bar\varphi\dot-d)\dot-\varepsilon)\dot-\varepsilon\) and \(((d\dot-\bar\varphi)\dot-\varepsilon)\dot-\varepsilon\). Goodness is decidable; on non-codes, accept the trivial witness.

\textbf{Lemma} (\texttt{good\allowbreak{}All\_\allowbreak{}total}). If \(T\) is complete and \(\mathrm{Ax}\) an axiomatization, every input has a good witness.

\emph{Proof.} Let \((\mathfrak M,\sigma)\) witness completeness and \(r=\mathfrak M(\bar\varphi,\sigma)\). Every model of \(\mathrm{Ax}\) satisfies the same sentences as \(\mathfrak M\), and since \(\bar\varphi\) is a sentence, the sentences \((\bar\varphi\dot-d)\dot-\varepsilon\) and \((d\dot-\bar\varphi)\dot-\varepsilon\) for a dyadic \(d\) with \(|d-r|\le\varepsilon\) have value \(0\) in \(\mathfrak M\), hence belong to \(T\) and are entailed by \(\mathrm{Ax}\). Approximated strong completeness gives proofs of those sentences minus \(\varepsilon\), which appear at some finite stages.

\textbf{Theorem} (\texttt{complete\_\allowbreak{}re\_\allowbreak{}theory\_\allowbreak{}decidable}, Corollary 9.11). If \(T\) is a complete theory with an axiomatization whose set of codes is decidable or r.e., then \(T\) is decidable.

\emph{Proof.} Provability from \(\mathrm{Ax}\) is r.e., so it has a computable stage-indexed enumeration. The search for the least good witness is total, hence computable, and the output is \(\mathrm{approx}(k,N,n)\). By soundness, a good witness gives \(|\bar\varphi^\circ_T-d|\le2\varepsilon=2^{-(n+1)}\), where \(\bar\varphi^\circ_T=\varphi^\circ_T\) because \(\varphi\) is a sentence; rounding adds at most \(2^{-(n+1)}\), so the output is within \(2^{-n}\) of \(\varphi^\circ_T\).

\textbf{\href{../../ContinuousFOL/Completeness/UniformlyComputableDegree.lean}{ContinuousFOL/Completeness/UniformlyComputableDegree.lean}}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1--400)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 401--800)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 801--1200)}}\par\vspace{0.25\baselineskip}

\noindent\textcolor{green!40!black}{\textbf{Lean 4 source (lines 1201--1450)}}\par\vspace{0.25\baselineskip}


\clearpage
\hypertarget{references}{%
\section{References}\label{references}}

\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}